\ifdefined\pdftrailerid\pdftrailerid{}\pdfinfoomitdate=1\fi
\documentclass[11pt,a4paper]{amsart}
\usepackage{longtable}
\usepackage{mathrsfs}
\usepackage{graphicx}
\usepackage{array}
\usepackage{tabularx}
\usepackage{xcolor}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\one}{\mathbf1}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\St}{\operatorname{St}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\mult}{\operatorname{mult}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\AGL}{\operatorname{AGL}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\Hilb}{\operatorname{Hilb}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\length}{\operatorname{length}}

\newcommand{\cA}{\mathcal A}
\newcommand{\cL}{\mathcal L}
\newcommand{\cG}{\mathcal G}
\newcommand{\cN}{\mathcal N}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\monic}{\operatorname{monic}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\cD}{\mathfrak d}
\newcommand{\DD}{\mathfrak d}
\newcommand{\PP}[1]{\Phi_{\{#1\}}}
\newcommand{\bk}{\Bbbk}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Prim}{\operatorname{Prim}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rad}{\operatorname{rad}}

\newcommand{\SNF}{\operatorname{SNF}}
\newcommand{\qb}[2]{\begin{bmatrix}#1\\#2\end{bmatrix}_q}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}

\theoremstyle{plain}\newtheorem{computationalresult}[theorem]{Computational result}

\theoremstyle{definition}

\definecolor{JournalInk}{RGB}{24,58,96}
\hypersetup{colorlinks=true,linkcolor=JournalInk,citecolor=JournalInk,urlcolor=JournalInk,
 pdfauthor={Eren Ercan},pdftitle={Cofactor ideals, Smith layers and density-one counterexamples to the Denham--Hanlon height conjecture},bookmarksnumbered=true,bookmarksdepth=2}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\theoremstyle{definition}
\newtheorem{researchquestion}{Question}
\title[Cofactor ideals and Smith layers]{Cofactor ideals, Smith layers and density-one counterexamples to the Denham--Hanlon height conjecture}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\newcounter{division}[part]
\renewcommand{\thedivision}{\arabic{part}\Alph{division}}

\newcommand{\divisionheading}[1]{\refstepcounter{division}\par\bigskip
\begin{center}\large\scshape \thedivision.\enspace #1\end{center}\nobreak}
\begin{document}

\begin{abstract}
For every finite Coxeter arrangement with independent side weights we determine the ideal of next-to-largest minors by maximal nested sets. Inverse entries attain the predicted denominators with unit numerators. The formula gives the largest Smith factor after specialization. For symmetric-group quantum symmetrizers we further determine the ordinary and signed Gram Smith forms on three-factor primitive lattices at prime-power roots, including the multiplicities at height three. For the braid matrix the largest cyclotomic Smith exponent is the maximum size of a laminar family of active subsets. Zagier's denominator prediction and Hanlon--Stanley Conjecture~4.1 hold exactly through seven letters and fail in every larger rank. At order $k(k-1)$ on $2k-1$ letters, the height is one while Denham and Hanlon's Conjecture~3.3 predicts two for all but $O(\log X)$ integers $4\le k\le X$, with every prime power $k\ge4$ giving a counterexample. Two Pell sequences describe the exceptions to the single-active-size criterion. Before the second active size the Smith exponents have a Bernoulli sum law, with an exact variance and a uniform Poisson approximation. We give the parabolic basis of the deepest layer throughout the single-size range, compute all layers at the first degree-nine collision, and classify integral Smith existence for chordal graphs. We include the negative answer to the integral Smith form question of Cai, Chen and Mu and the exact solution of the braid case raised by Boulware, Jing and Misra. The matrix on $n!$ chambers has an integral Smith form exactly for $n\le3$. We exhibit arithmetic Smith obstructions at every prime above $5000$ and primes of quadratic size in every sufficiently large degree.
\end{abstract}
\maketitle
\tableofcontents
\part{Coxeter cofactors and Smith factors}\label{book156}
\begingroup

\divisionheading{Cofactor ideals and pole orders}\label{c156-divisionA}
\begingroup

The Varchenko determinant identifies the resonance factors of a
chamber matrix. Its Smith factors also measure how the individual
singularities combine. For finite Coxeter arrangements, the
determinant was determined explicitly by Pfeiffer and Randriamaro
\cite{c156-PR}. Parabolic inversion and tree expansions in type $A$
were developed by Meljanac and Svrtan \cite{c156-MS,c156-MSlong}.
Our main result is an exact inverse-denominator and determinantal-ideal
formula indexed by the minimal-building-set nested complex.
The longest-element separation lemma supplies inverse entries
whose numerators cannot cancel under the stated specializations.
The argument includes the noncrystallographic finite types.
It determines the largest factor of the Varchenko Smith problem
discussed in \cite[Section~7]{c156-Stanley}; the complete Specht forms
in the prime-power type-$A$ interval are established separately
below. The version with independent half-space weights for
general real arrangements, its determinant factorization, and
inverse-denominator support are treated by Aguiar and Mahajan
\cite[Theorems~8.11--8.12 and Proposition~8.13]{c156-AM}.
Their face recursion also yields squarefree generic resonance
denominators. Here the fractional module generated by Coxeter
inverse entries is determined exactly, giving the penultimate
determinantal ideal and the pole orders under simultaneous
resonance specialization.

\section{Exact pole orders and minors of Coxeter chamber matrices}
\subsection{The chamber matrix and its localizations}

Let $\cA$ be an essential finite real Coxeter arrangement in a
Euclidean space $E$. Choose a normal $\alpha_H$ to each hyperplane
$H$, and give its positive and negative sides weights $x_H^+$ and
$x_H^-$. For chambers $C,D$, define the oriented chamber matrix by
\begin{equation}\label{c156-or:matrix}
 B_{\cA}(D,C)=\prod_{H\text{ separates }C,D}x_H^{\epsilon_H(C)},
 \qquad \epsilon_H(C)=\operatorname{sign}\langle\alpha_H,C\rangle.
\end{equation}
Thus a crossing uses its input-side weight. When $x_H^+=x_H^-$,
this is the usual Varchenko matrix.

Let $\cL$ be the finite lattice of spans of subsets of the normals,
ordered by inclusion, with zero included. For $U\in\cL$, put
\[
 \cA_U=\{H\cap U:H\in\cA,\ \alpha_H\in U\},
 \qquad Z_U=\prod_{\alpha_H\in U}x_H^+x_H^-.
\]
The arrangement $\cA_U$ is regarded in its essential space $U$;
it is a parabolic Coxeter arrangement. Its weights are inherited
from the physical hyperplanes of $\cA$. Write
$\cG=\{0\ne U\in\cL:\cA_U\text{ is irreducible}\}$.
The irreducible components of any localization are mutually
orthogonal and give a direct sum of its normal space.
For $U\ne0$, let
\[
 \mathcal P(U)=\{P\in\cL:P\subset U,\ \dim P=\dim U-1\}.
\]
At rank one this set consists of the zero space.

\begin{theorem}[Exact local exponent]\label{entry1}\label{orig156-1}\label{c156-or:dvr}
Let $R$ be a discrete valuation ring with valuation $v$, fraction
field $K$, and arbitrary residue characteristic. Give every side
weight a value in $R^\times$, and assume
\begin{equation}\label{c156-or:nonzero}
                         1-Z_U\ne0\qquad(U\in\cG).
\end{equation}
Then every $B_{\cA_U}$ is invertible over $K$. Its largest Smith
exponent $h(U)$ is determined by
\begin{align}
 h(0)&=0,\label{c156-or:h0}\\
 h(U_1\oplus\cdots\oplus U_t)&=\sum_{i=1}^t h(U_i)
       &&\text{for irreducible components }U_i,\label{c156-or:hp}\\
 h(U)&=v(1-Z_U)+\max_{P\in\mathcal P(U)}h(P)
       &&(U\in\cG).\label{c156-or:hr}
\end{align}
In particular, all orders of contact with the equations $Z_U=1$
enter with their actual valuations.
\end{theorem}

\begin{corollary}[Exact monomial Smith polynomial]\label{entry2}\label{orig156-2}\label{c156-or:polynomial}
Let $k$ be any field and let
$x_H^\pm=c_H^\pm q^{a_H^\pm}$ with
$c_H^\pm\in k^\times$ and $a_H^\pm>0$ integral.
The monic largest Smith factor $\cD(U)$ over $k[q]$ satisfies
\begin{align}
 \cD(0)&=1,\label{c156-or:d0}\\
 \cD(U_1\oplus\cdots\oplus U_t)&=\prod_i\cD(U_i),\label{c156-or:dp}\\
 \cD(U)&=\monic(1-Z_U)
            \lcm_{P\in\mathcal P(U)}\cD(P)
            &&(U\in\cG).\label{c156-or:dr}
\end{align}
No invariance of the side weights under the Coxeter group is assumed.
\end{corollary}

\subsection{Weighted galleries and parabolic inversion}

Fix a fundamental chamber $C_0$ and its finite Coxeter system
$(W,S)$. Write $\ell$ for Coxeter length, $W_J$ for the standard
parabolic generated by $J\subseteq S$, and $w_J$ for its longest
element. The support $\supp(g)$ is the set of simple reflections
in a reduced expression of $g$; braid relations make it
well-defined, and $g\in W_J$ exactly when $\supp(g)\subseteq J$.
Index the chamber basis by $e_w$, where the physical
chamber is $C_w=w^{-1}C_0$. For $s\in S$, let
\[
 T_s e_w=x_{H(w,s)}^{\epsilon_{H(w,s)}(C_w)}e_{sw},
\]
where $H(w,s)$ is the common wall of $C_w$ and $C_{sw}$.
The two reduced galleries in each braid relation cross exactly
the separating hyperplanes, each once, with the same input sides.
Their weight products therefore agree. Thus the $T_s$ satisfy the
positive braid relations. For a reduced expression of $g$, let
$T_g$ be its well-defined product. The underlying permutation
of this monomial operator is left multiplication by $g$, and
\begin{equation}\label{c156-or:sum}
                  B_{\cA}=\sum_{g\in W}T_g.
\end{equation}

Write $\Delta=T_{w_0}$ for the positive lift of the longest
element. It sends a chamber to its opposite and satisfies
\begin{equation}\label{c156-or:longest}
 \Delta e_w=\lambda(C_w)e_{w_0w},\qquad
 \lambda(C)=\prod_{H\in\cA}x_H^{\epsilon_H(C)},\qquad
 \Delta^2=Z_E I.
\end{equation}
The positive braid identity
$\Delta T_s=T_{\sigma(s)}\Delta$, with $\sigma$ opposition,
shows that $\Delta$ commutes with $B_{\cA}$.
For $J\subseteq S$, put $B_J=\sum_{g\in W_J}T_g$.
Its blocks on the left cosets $W_Jw$ are chamber matrices of the
physical parabolic localizations at the corresponding faces.
All parabolic localizations occur in this way: take a face whose
linear span is the perpendicular flat, and a chamber containing
that face in its closure. In particular, the blocks of the
$B_{S\setminus\{s\}}$, as $s$ and the coset vary, run through
all members of $\mathcal P(E)$, with possible repetitions.

\begin{lemma}[Inverse identity]\label{entry3}\label{orig156-3}\label{c156-or:inverse}
Suppose the proper parabolic blocks are invertible over $K$ and
$1-Z_E\ne0$. With $r=|S|$ and
\[
                      C=\sum_{J\subsetneq S}(-1)^{|J|}B_J^{-1},
\]
one has
\begin{equation}\label{c156-or:identity}
                 (Z_E-1)B_{\cA}^{-1}=(\Delta+(-1)^r)C.
\end{equation}
If $I\subseteq J$, every denominator clearing $B_J^{-1}$ also
clears $B_I^{-1}$.
\end{lemma}
\begin{proof}
The length-additive parabolic factorization gives
$B_{\cA}B_J^{-1}$ as the sum of $T_g$ over minimal right coset
representatives. Inclusion-exclusion over $J$ retains exactly
the element with every simple right descent, namely $w_0$.
Thus $B_{\cA}C=\Delta-(-1)^r$.
The right side is invertible, because multiplying by
$\Delta+(-1)^r$ gives $(Z_E-1)I$. Hence $B_{\cA}$ is invertible.
It commutes with $\Delta$, which proves \eqref{c156-or:identity}.
The two parabolic factorizations also give
$B_J=B_I A'=A B_I$, with polynomial matrices $A,A'$ in the
side weights. Then $B_I^{-1}=A'B_J^{-1}$, proving the last claim.
\end{proof}

\subsection{Actual entries attaining the denominator}

We first establish the separation property that makes the lower
bound exact: in an irreducible finite Coxeter system,
\begin{equation}\label{c156-or:separation}
              w_0\notin W_IW_J\quad(I,J\subsetneq S).
\end{equation}
For completeness, take unit simple roots $\alpha_s$ in the
finite real reflection representation. Their positive definite
Gram matrix is $G_{ss}=1$ and
$G_{st}=-\cos(\pi/m_{st})$ for $s\ne t$.
The nonzero off-diagonal graph is connected. If
$c>\lambda_{\max}(G)\ge1$, then $I-G/c$ is entrywise
nonnegative with spectrum in $(0,1)$, and
\[
                    G^{-1}=c^{-1}\sum_{m\ge0}(I-G/c)^m.
\]
A path in the diagram makes some power positive in each
off-diagonal position, and the zeroth power handles the diagonal.
Let $\omega_s$ be the dual fundamental weights, defined by
$\langle\omega_s,\alpha_t\rangle=\delta_{st}$.
Then $\langle\omega_s,\omega_t\rangle=(G^{-1})_{st}>0$.
If $w_0=uv$ with $u\in W_I,v\in W_J$,
choose $t\notin I,s\notin J$. The pairing
$\langle\omega_t,w_0\omega_s\rangle$ equals the positive
$\langle\omega_t,\omega_s\rangle$, since the parabolics fix
the corresponding weights. Opposition instead makes it
$-\langle\omega_t,\omega_{\sigma(s)}\rangle<0$, a contradiction.

\begin{lemma}[Two isolated entries]\label{entry4}\label{orig156-4}\label{c156-or:witness-step}
Suppose $W$ is irreducible, $J=S\setminus\{s\}$, and
$g\in W_J$ has support exactly $J$. For an arbitrary column $w$,
write $\alpha=(B_J^{-1})_{gw,w}$. Then
\begin{align}
 (B_{\cA}^{-1})_{gw,w}&=\frac{\alpha}{1-Z_E},\label{c156-or:plus}\\
 (B_{\cA}^{-1})_{w_0gw,w}
       &=\frac{(-1)^r\lambda(C_{gw})\alpha}{1-Z_E}.
                                                        \label{c156-or:minus}
\end{align}
The relative element $w_0g$ in the second entry has full support.
\end{lemma}
\begin{proof}
Only $J$ among the proper subsets of $S$ can contain
$\supp(g)=J$, so $C_{gw,w}=(-1)^{r-1}\alpha$.
Equation~\eqref{c156-or:separation} gives full support for $w_0g$;
therefore $C_{w_0gw,w}=0$. Taking these two entries in
\eqref{c156-or:identity} proves the formulas. In the second formula
the longest lift acts on the row chamber $C_{gw}$, which accounts
for the displayed side-weight product.
\end{proof}

A localization forest is defined recursively. At an irreducible
nonzero space $U$, record the node $U$, choose a corank-one
$P\in\mathcal P(U)$, and recurse independently on the
irreducible components of $\cA_P$. At a reducible space take the
union of the component forests; at zero take the empty forest.
Let $\mathfrak F(U)$ be the resulting finite set of forests.

\begin{proposition}[Every forest is an inverse denominator]\label{entry5}\label{orig156-5}
\label{c156-or:witness}
For every $\mathcal T\in\mathfrak F(U)$ there is an actual entry
of $B_{\cA_U}^{-1}$ of the form
\begin{equation}\label{c156-or:forest-entry}
                 \frac{\eta_{\mathcal T}}
                      {\prod_{V\in\mathcal T}(1-Z_V)},
\end{equation}
where $\eta_{\mathcal T}$ is a signed product of side weights.
The row relative to the column has full support in the chosen
Coxeter system for $\cA_U$.
\end{proposition}
\begin{proof}
Induct on rank. For a product, use independent component entries;
the matrix is a tensor product and the relative supports unite.
At an irreducible root, realize the chosen localization $P$ as
a block of some maximal proper $B_J$. Apply the induction
hypothesis inside this block and use \eqref{c156-or:minus}.
The new numerator is the old numerator times a signed product
of side weights; the new relative support is full.

This reasoning permits arbitrary physical hyperplane weights.
The column in a chosen residue is free to be the column supplied
by the induction, and the component columns combine independently.
Under any chosen chamber frame, a block entry with full relative
support $J$ has indices $gw,w$ with $\supp(g)=J$.
Thus the two isolated-entry formulas apply to every localization
forest, including those using nonstandard physical parabolics.
No conjugation of the weights is made in this argument.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{c156-or:dvr}]
Induction, the tensor-product rule, and Lemma~\ref{c156-or:inverse}
first prove invertibility. Over a DVR, the largest Smith exponent
is the least integer $a\ge0$ such that a uniformizer to power
$a$ clears every entry of the inverse. The product rule follows
by tensoring Smith transformations.
For irreducible $U$, every proper parabolic denominator is
bounded by a maximal proper one, by Lemma~\ref{c156-or:inverse}.
Equation~\eqref{c156-or:identity} therefore gives the upper bound
in \eqref{c156-or:hr}.
Every numerator in \eqref{c156-or:forest-entry} is a unit. The entry
has pole order exactly $\sum_{V\in\mathcal T}v(1-Z_V)$.
Taking the maximum over the independent forest choices gives
exactly the same recurrence as the upper bound. This proves
equality.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{c156-or:polynomial}]
All matrices equal the identity at $q=0$, so no largest Smith
factor has a factor $q$. At every other irreducible polynomial
$p(q)$, all side weights are units in the DVR $k[q]_{(p)}$.
Every $1-Z_U$ is nonzero because its monomial has positive degree.
Apply Theorem~\ref{c156-or:dvr} at each $p$ and combine the valuations.
Alternatively, each numerator in \eqref{c156-or:forest-entry} is a
nonzero monomial and each denominator has constant term one,
so each displayed fraction is already reduced over $k[q]$.
\end{proof}

\subsection{Nested sets and resonance valuations}

A subset $\cN\subseteq\cG$ is nested if for every collection
of at least two pairwise incomparable members
$U_1,\ldots,U_t\in\cN$, their sum does not belong to $\cG$.
This is the minimal-building-set convention of \cite{c156-Feichtner};
we include the maximal irreducible components in maximal nested
sets. No choice of a Coxeter chamber enters this definition.

\begin{lemma}\label{entry6}\label{orig156-6}\label{c156-or:nested}
The localization forests above are precisely the maximal nested
sets of $\cG$, with edges given by immediate containment.
Every maximal nested set in $U$ has $\dim U$ members.
\end{lemma}
\begin{proof}
For incomparable nested members, let $P$ be their sum. Each
irreducible member lies in one irreducible component of
$\cA_P$. If a component contained two or more of the members,
those members would span that component: the others lie in the
remaining orthogonal components, and together all members span
$P$. Their sum would then be irreducible, contradicting
nestedness. Thus the members are exactly the mutually orthogonal
irreducible components of $\cA_P$.

Consider a maximal nested set in irreducible $U$.
It contains $U$, which can always be added. Let its maximal
proper members be $U_1,\ldots,U_t$ and put $P=\sum_iU_i$.
The preceding argument identifies these members with the
irreducible components at $P$; with one member the assertion is
immediate, and with no members take $P=0$.
If $\dim P\le\dim U-2$, extend a root basis of $P$ to a
corank-one root span $Q\subset U$. Every irreducible component
of $\cA_Q$ contains some of the $U_i$ or is orthogonal to them.
It can be adjoined compatibly to the nested set: it contains all
descendants belonging to those children and is orthogonal to
the others. At least one such component is new because
$\dim Q>\dim P$, contradicting maximality.
Hence $P$ has corank one. The descendants inside each $U_i$
are themselves maximal nested sets, since an additional
compatible member there would also be compatible globally.
Induction proves that every maximal nested set is a localization
forest and has $1+\sum_i\dim U_i=\dim U$ nodes.

Conversely, incomparable branches lie in distinct irreducible
components of a common parabolic localization. Any root span
meeting at least two such components therefore has a reducible
localization; induction inside one branch proves nestedness for
every incomparable collection. A localization forest has $\dim U$ nodes.
It extends to a maximal nested set in the finite poset; the
just-proved cardinality forces equality. For a reducible $U$
the argument applies independently to its components.
\end{proof}

\begin{corollary}[Nested-set formula]\label{entry7}\label{orig156-7}\label{c156-or:nested-formula}
Let $\operatorname{MaxNest}(U)$ denote these maximal nested sets.
Under the hypotheses of Theorem~\ref{c156-or:dvr},
\begin{equation}\label{c156-or:nested-height}
 \boxed{\quad h(U)=\max_{\cN\in\operatorname{MaxNest}(U)}
                         \sum_{V\in\cN}v(1-Z_V).\quad}
\end{equation}
Under the hypotheses of Corollary~\ref{c156-or:polynomial},
\begin{equation}\label{c156-or:nested-polynomial}
 \boxed{\quad\cD(U)=
      \lcm_{\cN\in\operatorname{MaxNest}(U)}
                         \prod_{V\in\cN}\monic(1-Z_V).\quad}
\end{equation}
Every product in the second formula is a reduced denominator of
an actual inverse entry. The first formula is the maximum of
finitely many linear functions of the resonance valuations.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{c156-or:nested} to the proven forest formulas.
\end{proof}

These are the nested sets of the minimal De Concini--Procesi
building set \cite{c156-Feichtner}. Here it records the exact
simultaneous pole orders of the chamber inverse, including
specializations at which several resonance equations vanish.
The proof above establishes the required combinatorial
identification directly.

\subsection{The penultimate determinantal ideal over the universal ring}

The same entries determine an ideal over the universal coefficient
ring, before any one-parameter specialization. Put
\[
 A=\mathbb Z[(x_H^+)^{\pm1},(x_H^-)^{\pm1}:H\in\cA],
 \qquad F_{\cN}=\prod_{U\in\cN}(1-Z_U),
\]
and let $b$ be the number of chambers. Let $I_{b-1}(B_{\cA})$
denote the ideal generated by all $(b-1)\times(b-1)$ minors;
for $b=1$ use $I_0=A$.

\begin{theorem}[Exact penultimate determinantal ideal]\label{entry8}\label{orig156-8}
\label{c156-or:minors}
For every finite Coxeter arrangement,
\begin{equation}\label{c156-or:minor-ideal}
 \boxed{\quad I_{b-1}(B_{\cA})=
       \left(\frac{\det B_{\cA}}{F_{\cN}}:
              \cN\in\operatorname{MaxNest}(E)\right)\subseteq A.\quad}
\end{equation}
Every displayed quotient is a Laurent polynomial with integral
coefficients. This ideal identity specializes to every commutative
ring in which all side weights are units. At a singular
specialization, first form the displayed universal Laurent
polynomials and then specialize; no division by a zero value is
involved.
\end{theorem}
\begin{proof}
Work first in the fraction field of $A$. Let $M(U)$ be the
$A$-submodule generated by all entries of $B_{\cA_U}^{-1}$,
with the smaller localization rings extended to $A$.
We prove the equality of fractional modules
\begin{equation}\label{c156-or:fractional-module}
                    M(U)=\sum_{\cN\in\operatorname{MaxNest}(U)}
                                      A\,F_{\cN}^{-1}.
\end{equation}
The lower inclusion follows from Proposition~\ref{c156-or:witness}:
its numerator is a signed Laurent monomial, hence a unit of $A$.
For the upper inclusion, induct on rank. Products of arrangements
give products of these modules because their inverse matrices
are tensor products. In the irreducible case, every proper
parabolic inverse is a polynomial matrix multiple of a maximal
proper one, by Lemma~\ref{c156-or:inverse}. Thus every entry in the
alternating sum belongs to the sum of the fractional modules
for the maximal proper physical localizations. Multiplication
by $\Delta+(-1)^r$ has coefficients in $A$. Division by
$Z_U-1$ appends the root factor to the denominators supplied
by the induction. Lemma~\ref{c156-or:nested} identifies the resulting
denominators with precisely the maximal nested-set products.
This proves \eqref{c156-or:fractional-module}.

The entries of the adjugate are, up to signs and transposition,
the $(b-1)\times(b-1)$ minors. Multiplying
\eqref{c156-or:fractional-module} by $\det B_{\cA}$ proves
\eqref{c156-or:minor-ideal} as an equality of fractional modules.
For each $\cN$, its witness gives an adjugate entry equal to
a Laurent unit times $\det B_{\cA}/F_{\cN}$. Therefore each
quotient already lies in $A$, and the equality is an ideal
identity in $A$. All minors and all generators are integral
Laurent polynomials. Any ring homomorphism out of $A$ preserves
the ideal identity, proving the specialization assertion.
\end{proof}

\begin{corollary}[Alexander-dual form of the ideal]\label{entry9}\label{orig156-9}\label{c156-or:alexander}
Let $\mathcal K$ be the nested-set simplicial complex on $\cG$,
let $I_{\mathcal K^\vee}\subseteq\mathbb Z[y_U:U\in\cG]$ be
the Stanley--Reisner ideal of its Alexander dual, and put
$P=\prod_{U\in\cG}(1-Z_U)$. Then $P\mid\det B_{\cA}$ in $A$ and
\begin{equation}\label{c156-or:alexander-ideal}
 I_{b-1}(B_{\cA})=
       \frac{\det B_{\cA}}{P}\,
       \left.I_{\mathcal K^\vee}\right|_{y_U\mapsto1-Z_U}A.
\end{equation}
Here the rightmost ideal means extension under the displayed ring
homomorphism, not an identification of the two coefficient rings.
\end{corollary}
\begin{proof}
The exponent vector of $Z_U$ is a nonzero primitive $0/1$ vector.
A unimodular change of Laurent monomials therefore sends
$1-Z_U$ to $1-z_1$, proving that it is prime over $\mathbb Z$.
Different $U$ have different sets of hyperplanes and give
nonassociate primes. Every $U$ lies in some maximal nested set.
Theorem~\ref{c156-or:minors} consequently implies $P\mid\det B_{\cA}$.
The ideal $I_{\mathcal K^\vee}$ is generated by
$\prod_{U\notin\cN}y_U$ as $\cN$ ranges over the facets of
$\mathcal K$. Factoring $\det B_{\cA}/P$ out of
\eqref{c156-or:minor-ideal} proves \eqref{c156-or:alexander-ideal}.
\end{proof}

In particular, the theorem determines the ideal defining the
chamber-matrix locus of corank at least two in the parameter
torus, with its scheme structure. It does not determine the
ideals of all smaller minors. Over a DVR where the matrix is
generically invertible, the valuation of this ideal is
$v(\det B)-h(E)$, so Theorem~\ref{c156-or:dvr} is also the valuative
consequence of \eqref{c156-or:minor-ideal}.

\subsection{Equal parameters and scope}

If every side weight is $q$, then $Z_U=q^{2|\cA_U|}$.
For a parabolic of type $W_J$, the number of its reflecting
hyperplanes is $\ell(w_J)$. Physical conjugate parabolics
then have the same weights and the same largest factor, so
\eqref{c156-or:dr} reduces to
\[
 \cD(W)=(q^{2\ell(w_0)}-1)
              \lcm_{s\in S}\cD(W_{S\setminus\{s\}})
 \qquad(W\text{ irreducible}).
\]
More generally, for positive integers $a_{[H]}$ constant on
reflection conjugacy classes, the symmetric assignment
$x_H^+=x_H^-=q^{a_{[H]}}$ gives the positive Coxeter-weight
version. Returning to equal side weights $q$, at a primitive
$d$th root in characteristic zero,
\[
 h_d(W)=\max_{\cN\in\operatorname{MaxNest}(E)}
                   \#\{U\in\cN:d\mid2|\cA_U|\}.
\]
The result concerns the largest invariant factor. A full Smith
decomposition still requires the multiplicities of all lower
exponents. The unit hypothesis in the DVR theorem is used
exactly to prevent cancellation in the witness numerator;
no assertion for nonunit side weights is implicit.
\section{Explicit largest factors in finite Coxeter types}
\subsection{Weighted braid arrangements}

Let $S$ be a finite nonempty labelled set. Give each ordered pair
of distinct labels a weight
\[
 x_{ij}(q)=c_{ij}q^{a_{ij}},\qquad
 c_{ij}\in k^\times,\quad a_{ij}\in\mathbb Z_{>0},
\]
where $k$ is any field. Symmetry between
$x_{ij}$ and $x_{ji}$ is not required. Index a word space by the
orderings of $S$, and set
\[
 B_S(q)_{u,v}=
 \prod_{\substack{i\text{ before }j\text{ in }v\\
                    j\text{ before }i\text{ in }u}}x_{ij}(q).
\]
This is the matrix of the diagonal quantum symmetrizer on distinct
labels. When $x_{ij}=x_{ji}$ it is the Varchenko matrix of the braid
arrangement. Since $B_S(0)=I$, it has a Smith form over $k[q]$.
For $|S|\geq2$, write
\[
 Z_S(q)=\prod_{\{i,j\}\subseteq S}x_{ij}(q)x_{ji}(q),\qquad
 F_S(q)=\operatorname{monic}\bigl(1-Z_S(q)\bigr).
\]
Here $\operatorname{monic}$ denotes the monic associate.

\begin{corollary}\label{entry10}\label{orig156-10}\label{c156-thm:largest}
Let $\mathfrak d(S)$ be the largest Smith invariant factor of
$B_S(q)$, normalized to be monic. Then
\begin{equation}\label{c156-eq:weighted-largest}
 \boxed{\begin{aligned}
 \mathfrak d(\{i\})&=1,\\
 \mathfrak d(S)&=F_S
       \operatorname{lcm}_{\varnothing\ne U\subsetneq S}
       \bigl(\mathfrak d(U)\mathfrak d(S\setminus U)\bigr).
 \end{aligned}}
\end{equation}
Equivalently, let $\mathcal T(S)$ be the rooted full binary trees
whose leaves are labelled bijectively by $S$. If $S_v$ is the leaf
set below an internal vertex $v$, then
\begin{equation}\label{c156-eq:tree-largest}
 \mathfrak d(S)=
 \operatorname{lcm}_{T\in\mathcal T(S)}
                  \prod_{v\text{ internal}}F_{S_v}.
\end{equation}
Each tree product is the reduced denominator of an explicit entry
of $B_S^{-1}$, up to multiplication by a nonzero constant.
\end{corollary}
\begin{proof}
Irreducible normal localizations of the braid arrangement are
indexed by subsets of labels of size at least two. The
corank-one localizations inside a connected label set split
it into two nonempty blocks. Their irreducible factors are
the nonsingleton blocks. Thus the recurrence in
Corollary~\ref{c156-or:polynomial} is exactly
\eqref{c156-eq:weighted-largest}, and its maximal nested sets are
the internal label sets of full binary trees. The witness
assertion follows from Proposition~\ref{c156-or:witness}.
\end{proof}

For the unweighted matrix put
$\Theta_m(q)=\sum_{w\in S_m}q^{\ell(w)}w$ and
$\mathfrak d_m=\mathfrak d(\{1,\ldots,m\})$.
Its regular matrix is $B_S$ when every $x_{ij}=q$.
The theorem gives
\begin{equation}\label{c156-eq:largest}
 \boxed{\mathfrak d_1=1,\qquad
 \mathfrak d_m=(q^{m(m-1)}-1)
       \operatorname{lcm}_{1\leq a<m}
               (\mathfrak d_a\mathfrak d_{m-a}).}
\end{equation}
This determines the largest invariant factor for every $m$.
The parabolic inverse recursions and tree-like coefficients of
Meljanac and Svrtan \cite{c156-MS,c156-MSlong} supply the relevant framework.
Their generic inverse theory precedes the argument here. Under
monomial specialization, different subset factors can acquire common
factors. The binary-tree recurrence computes the exact least
denominator after these collisions, and explicit monomial numerators
prove the required lower bound.
The complete Smith form remains a finer problem
\cite[Section~7]{c156-Stanley}; later sections determine it throughout
the prime-power interval $m<2d$.

\subsection{Every type-A cyclotomic order}

For the cyclotomic statements in this subsection assume
characteristic zero. Over any field, the polynomial recurrence
\eqref{c156-eq:weighted-largest} remains valid, with the valuation of
$F_S$ as the local increment, including its inseparable multiplicity.

\begin{corollary}\label{entry11}\label{orig156-11}\label{c156-cor:height-all}
Let $H_d(m)$ be the largest exponent of $\Phi_d(q)$ in the
regular Smith form of $\Theta_m$. For every $d\geq1$,
\begin{equation}\label{c156-eq:height-all}
 H_d(1)=0,\qquad
 H_d(m)=\mathbf1_{d\mid m(m-1)}
        +\max_{1\leq a<m}\bigl(H_d(a)+H_d(m-a)\bigr).
\end{equation}
For every prime power $d=p^e\geq2$,
\begin{equation}\label{c156-eq:height-prime}
 \boxed{H_d(m)=
       \left\lfloor\frac md\right\rfloor+
       \left\lfloor\frac{m-1}{d}\right\rfloor.}
\end{equation}
Also $H_1(m)=H_2(m)=m-1$ and $H_{2d}(m)=H_d(m)$ for odd $d$.
\end{corollary}

\begin{proof}
Each $q^{j(j-1)}-1$ is squarefree in characteristic zero.
Taking $\Phi_d$-valuations in \eqref{c156-eq:largest} proves
\eqref{c156-eq:height-all}.
For prime-power $d$, its indicator is
$\mathbf1_{m\equiv0,1\pmod d}$. Put
$f_d(m)=\lfloor m/d\rfloor+\lfloor(m-1)/d\rfloor$.
If $a=ud+s$, $b=vd+t$, and $s+t=kd+r$, with residues in
$\{0,\ldots,d-1\}$ and $k\in\{0,1\}$, then
\[
 f_d(a+b)-f_d(a)-f_d(b)
    =2k+\mathbf1_{s=0}+\mathbf1_{t=0}-\mathbf1_{r=0}.
\]
This is at least one for $r=0,1$ and at least zero otherwise.
Equality in the resulting recurrence is attained by
$a=1,b=m-1$. Thus $f_d$ satisfies \eqref{c156-eq:height-all}.
Equivalently, a comb tree has internal sizes $2,3,\ldots,m$,
and its reduced denominator attains exactly $f_d(m)$.
The remaining assertions follow because every $j(j-1)$ is even.
\end{proof}

For positive integer directed weights $a_{ij}$ with $c_{ij}=1$, the
same statement holds on label sets, replacing
$\mathbf1_{d\mid m(m-1)}$ by
$\mathbf1_{d\mid\sum_{\{i,j\}\subseteq S}(a_{ij}+a_{ji})}$ and the maximum
by the one over $U,S\setminus U$.
For general monomial weights, valuations of $F_S$ give the
corresponding formula at every irreducible polynomial.
These are exact heights of the full matrices; an individual
Specht block in the unweighted case can have a smaller height.

For example, $H_{12}(8)=2$. A tree with two four-leaf children
has two active vertices, while the comb has only the active
size $4$. This explains the order-$12$ obstruction behind the
degree-eight failure of Zagier's original denominator bound
reported in \cite[Remark~2.2.9]{c156-MSlong}.

\subsection{Setting and exact deletion recurrences}

For the remainder of this section all chamber side weights are $q$,
and Smith forms are over $\mathbb Q[q]$. For a finite Coxeter system $(W,S)$, let
\[
 \Theta_W(q)=\sum_{w\in W}q^{\ell(w)}w,
 \qquad h_d(W)=v_{\Phi_d}\bigl(\DD(W)\bigr),
\]
where $\DD(W)$ is the monic largest Smith factor of the regular matrix.
Theorem~\ref{c156-or:dvr} gives, for connected $W$,
\begin{equation}\label{c156-cl:eq:core}
 h_d(W)=\one_{d\mid2N_W}+
       \max_{s\in S}\sum_{C\in\operatorname{cc}(S\setminus\{s\})}
                    h_d(W_C),
 \qquad N_W=\ell(w_S).
\end{equation}
For a disconnected diagram the heights add. In particular,
\begin{equation}\label{c156-cl:eq:rank}
 h_1(W)=h_2(W)=|S|,
 \qquad h_{2d}(W)=h_d(W)\quad(d\text{ odd}).
\end{equation}
The first assertion follows because each diagram-deletion forest has
$|S|$ nodes and every node is active at orders one and two. The second
follows because $d\mid2N$ is equivalent to $2d\mid2N$ when $d$ is odd.

The standard diagram classifications and root counts used below are
recorded in \cite[Table~1]{c156-PR}. They are
\[
 N_{A_n}=\frac{n(n+1)}2,\quad N_{B_n}=n^2,\quad
 N_{D_n}=n(n-1),\quad N_{I_2(m)}=m.
\]
Write $a_n=h_d(A_n)$, $b_n=h_d(B_n)$, and $c_n=h_d(D_n)$.
Set $a_0=b_0=0$. Deleting a vertex of the chain gives
\begin{align}
 a_n&=\one_{d\mid n(n+1)}+
             \max_{0\le j<n}(a_j+a_{n-j-1}),\label{c156-cl:eq:A}\\
 b_n&=\one_{d\mid2n^2}+
             \max_{0\le j<n}(b_j+a_{n-j-1}).\label{c156-cl:eq:B}
\end{align}
For the forked diagram, deleting an end of the fork gives $A_{n-1}$;
the other deletions give $D_j\times A_{n-j-1}$, $2\le j<n$. Thus
\begin{equation}\label{c156-cl:eq:D}
 c_n=\one_{d\mid2n(n-1)}+
       \max\left(a_{n-1},\max_{2\le j<n}(c_j+a_{n-j-1})\right).
\end{equation}
Here $D_2=A_1\times A_1$ and $D_3=A_3$, so $c_2=2a_1$ and
$c_3=a_3$. Equation~\eqref{c156-cl:eq:D} is valid already for $n=3$ with this
$D_2$ convention; the irreducible family usually called $D_n$ starts at
$n=4$.

\subsection{Two floor inequalities}

For $d\ge2$ and $n\ge1$, put
\[
 F_d(n)=\left\lfloor\frac nd\right\rfloor+
        \left\lfloor\frac{n-1}d\right\rfloor.
\]
Its successive difference is
\begin{equation}\label{c156-cl:eq:increment}
 F_d(n)-F_d(n-1)=\one_{d\mid n}+\one_{d\mid n-1}
 \qquad(n\ge2).
\end{equation}

\begin{lemma}\label{entry12}\label{orig156-12}\label{c156-cl:lem:floors}
If $d\ge2$ and $x,y\ge1$, then
\begin{equation}\label{c156-cl:eq:floor-split}
                  F_d(x)+F_d(y)\le F_d(x+y-1).
\end{equation}
If $t\ge1$, $d\ge2t$, and $k\ge1$, then
\begin{equation}\label{c156-cl:eq:floor-dominate}
                  F_d(k)\le\left\lfloor\frac{k-1}{t}\right\rfloor.
\end{equation}
\end{lemma}

\begin{proof}
Write $x=ad+r$ and $y=bd+s$, with $0\le r,s<d$.
Since $F_d(x)=2a-\one_{r=0}$, the difference
$F_d(x+y)-F_d(x)-F_d(y)$ is
\[
 2\left\lfloor\frac{r+s}{d}\right\rfloor+
 \one_{r=0}+\one_{s=0}-\one_{r+s\equiv0\pmod d}.
\]
It is nonnegative. When $x+y\equiv0\pmod d$ it equals one:
either $r=s=0$ or $r+s=d$. When $x+y\equiv1\pmod d$, it is at
least one: either $r+s=1$, so one residue is zero, or $r+s=d+1$.
Together with \eqref{c156-cl:eq:increment}, this proves
\eqref{c156-cl:eq:floor-split}.

For the second inequality, $F_d(k)\le F_{2t}(k)$. Write
$k-1=2ut+v$ with $0\le v<2t$. Then
\[
 F_{2t}(k)=2u+\one_{v=2t-1}
 \le2u+\one_{v\ge t}=\left\lfloor\frac{k-1}{t}\right\rfloor.
\]
\end{proof}

For a prime power $d$, the condition $d\mid n(n+1)$ means
$n\equiv0,-1\pmod d$. Using \eqref{c156-cl:eq:A},
\eqref{c156-cl:eq:floor-split}, and the end-vertex branch proves by induction
the familiar type-$A$ formula
\begin{equation}\label{c156-cl:eq:A-closed}
                         a_n=F_d(n+1).
\end{equation}
This also proves the type-$A$ input here directly from the Coxeter
recurrence.

\subsection{Closed prime-power heights in type B}

\begin{theorem}\label{entry13}\label{orig156-13}\label{c156-cl:thm:B}
Let $n\ge1$, let $p$ be prime, and let $e\ge1$. Then
\begin{align}
 h_{2^e}(B_n)&=\left\lfloor\frac{n}{2^{\lfloor e/2\rfloor}}\right\rfloor,
                                                        \label{c156-cl:eq:B-two}\\
 h_p(B_n)&=2\left\lfloor\frac np\right\rfloor
                   &&(p\text{ odd}),                    \label{c156-cl:eq:B-odd-prime}\\
 h_{p^e}(B_n)&=\left\lfloor\frac{n}{p^{\lceil e/2\rceil}}\right\rfloor
                   &&(p\text{ odd},\ e\ge2).            \label{c156-cl:eq:B-odd-power}
\end{align}
For odd $p$, the same formulas hold at order $2p^e$.
\end{theorem}

\begin{proof}
First suppose $d=p$ is odd prime. Its $B_n$ activity condition is
$p\mid n$. Assume inductively that $b_j=2\lfloor j/p\rfloor$.
Every branch in \eqref{c156-cl:eq:B} has height
\[
 2\left\lfloor\frac jp\right\rfloor+F_p(n-j).
\]
This is at most $2\lfloor n/p\rfloor$. If $p\mid n$, it is at
most $2\lfloor n/p\rfloor-1$: when $p\mid j$, the subtracted
indicator in $F_p(n-j)$ supplies one; otherwise the sum of the two
quotients loses one before being doubled. Thus every branch is at
most $F_p(n)$, and $j=0$ attains $F_p(n)$. Adding the activity at
$B_n$ gives $2\lfloor n/p\rfloor$.

In every other case in the theorem, define
\[
 t=\begin{cases}
      2^{\lfloor e/2\rfloor},&p=2,\\
      p^{\lceil e/2\rceil},&p\text{ odd},\ e\ge2.
    \end{cases}
\]
Then $d\mid2n^2$ is equivalent to $t\mid n$, and $d\ge2t$.
Assuming $b_j=\lfloor j/t\rfloor$, Lemma~\ref{c156-cl:lem:floors} gives
\[
 b_j+a_{n-j-1}
 =\left\lfloor\frac jt\right\rfloor+F_d(n-j)
 \le\left\lfloor\frac jt\right\rfloor+
       \left\lfloor\frac{n-j-1}{t}\right\rfloor
 \le\left\lfloor\frac{n-1}{t}\right\rfloor.
\]
The branch $j=n-1$ attains this bound. Adding $\one_{t\mid n}$
proves $b_n=\lfloor n/t\rfloor$.
The doubled odd orders follow from \eqref{c156-cl:eq:rank}.
\end{proof}

The first singular rank can be much smaller than in type $A$.
For example, a primitive ninth root already gives height one in $B_3$,
while the first type-$A$ singularity is at $A_8$.
More generally, for an odd prime power $p^e$ with $e\ge2$, the first
singular $B$ rank is $p^{\lceil e/2\rceil}$.

\subsection{Closed prime-power heights in type D}

\begin{theorem}\label{entry14}\label{orig156-14}\label{c156-cl:thm:D}
Let $n\ge4$. For every odd prime power $d$,
\begin{equation}\label{c156-cl:eq:D-odd}
 h_d(D_n)=F_d(n)+\one_{n\ge d}.
\end{equation}
At powers of two,
\begin{align}
 h_2(D_n)&=n,\label{c156-cl:eq:D-two}\\
 h_4(D_n)&=n-2,\label{c156-cl:eq:D-four}\\
 h_{2^e}(D_n)&=F_{2^{e-1}}(n)\qquad(e\ge3).
                                                    \label{c156-cl:eq:D-two-power}
\end{align}
Formula~\eqref{c156-cl:eq:D-odd} also holds at order $2d$.
\end{theorem}

\begin{proof}
For odd $d$, the $D_n$ activity condition is $n\equiv0,1\pmod d$.
The stated formula holds for $D_2$ and $D_3$ with the conventions
above. Below rank $d$ every branch and the activity vanish. At rank
$d$, the branch $A_{d-1}$ contributes one and the new activity
contributes one, giving height two.

Now let $n>d$ and assume the result below $n$. The branch $D_{n-1}$
has height $F_d(n-1)+1$, which equals the target height minus the
new activity by \eqref{c156-cl:eq:increment}. This gives the lower bound.
The $A_{n-1}$ branch has height $F_d(n)$, which is no larger because
the activity is at most one. For a branch $D_j\times A_{n-j-1}$
with $j<d$, its first factor has height zero and monotonicity bounds
the second by the $A_{n-1}$ height. For $j\ge d$, its height is
\[
 F_d(j)+1+F_d(n-j)\le F_d(n-1)+1
\]
by Lemma~\ref{c156-cl:lem:floors}. This proves \eqref{c156-cl:eq:D-odd}.

At order two, \eqref{c156-cl:eq:rank} applies. At order four, the $D_n$
activity equals one in every rank $n\ge3$, while $c_2=0$ and
$c_3=1$. Inductively the $D_{n-1}$ branch has height $n-3$.
Every other branch satisfies
\[
 c_j+a_{n-j-1}\le(j-2)+(n-j-1)=n-3.
\]
Also $a_{n-1}=F_4(n)\le\lfloor(n-1)/2\rfloor\le n-3$
for $n\ge4$. Hence $c_n=n-2$.

Finally put $r=2^{e-1}\ge4$, so $d=2r$.
The activity is $n\equiv0,1\pmod r$, and both $D_2,D_3$ have
height $F_r(2)=F_r(3)=0$. Assuming $c_j=F_r(j)$, every mixed
branch has height
\[
 F_r(j)+F_{2r}(n-j)
 \le F_r(j)+F_r(n-j)\le F_r(n-1).
\]
The $A_{n-1}$ branch is bounded by
\[
 F_{2r}(n)\le\left\lfloor\frac{n-1}{r}\right\rfloor
               \le F_r(n-1).
\]
The $D_{n-1}$ branch attains $F_r(n-1)$; adding the activity gives
$F_r(n)$. This proves \eqref{c156-cl:eq:D-two-power}.
\end{proof}

\subsection{The complete dihedral Smith form}

The following formula is the dihedral Smith form of Denham and Hanlon
\cite[Theorem~5.2]{c324-DH}. We include a direct cyclic proof as a check
on the largest-factor recurrence.

\begin{theorem}\label{entry15}\label{orig156-15}\label{c156-cl:thm:dihedral}
For $W=I_2(m)$ with $m\ge3$, the $2m$ monic Smith factors, in
divisibility order, are
\[
 \begin{array}{c|c}
  \text{Smith factor}&\text{multiplicity}\\\hline
  1&1\\
  q^2-1&m\\
  (q^2-1)^2&1\\
  (q^2-1)(q^{2m}-1)&m-2
 \end{array}
\]
At each of $\Phi_1$ and $\Phi_2$, the numbers of exponents
$(0,1,2)$ are $(1,m,m-1)$. At any other $d\mid2m$, the numbers
of exponents $(0,1)$ are $(m+2,m-2)$. All other local exponents
are zero.
\end{theorem}

\begin{proof}
Order the chambers cyclically. Their adjacency graph is a cycle of
length $2m$, and the matrix entry depends only on cyclic distance.
Let $R$ denote the cyclic shift. Then
\[
 B=I+\sum_{j=1}^{m-1}q^j(R^j+R^{-j})+q^mR^m.
\]
Direct multiplication gives
\[
 B\bigl((1+q^2)I-q(R+R^{-1})\bigr)
                 =(1-q^2)(I-q^mR^m).
\]
Since $(R^m)^2=I$,
\begin{equation}\label{c156-cl:eq:dihedral-inverse}
 B^{-1}=
 \frac{\bigl((1+q^2)I-q(R+R^{-1})\bigr)(I+q^mR^m)}
      {(1-q^2)(1-q^{2m})}.
\end{equation}
For $m\ge3$ its cyclic-shift coefficient at $R$ is exactly
$-q/((1-q^2)(1-q^{2m}))$. The denominator is therefore reduced,
so \eqref{c156-cl:eq:dihedral-inverse} proves the largest factor directly.

For completeness, let $\omega=e^{\pi i/m}$. The Fourier eigenvalue
of $B$ at $\omega^j$, $0\le j<2m$, is
\[
 \frac{(1-q^2)(1-(-1)^jq^m)}
 {(1-q\omega^j)(1-q\omega^{-j})}.
\]
Taking their product gives the polynomial identity
\begin{equation}\label{c156-cl:eq:dihedral-det}
                  \det B=(1-q^2)^{2m}(1-q^{2m})^{m-2}.
\end{equation}
At either $q=1$ or $q=-1$, $B$ has rank one: it is respectively
the all-ones matrix or the outer product of the alternating sign
vector with itself. Thus the number of positive exponents is
$2m-1$. Their sum is $3m-2$ by \eqref{c156-cl:eq:dihedral-det}, and each
is at most two by \eqref{c156-cl:eq:dihedral-inverse}. The counts are
therefore $m$ exponents one and $m-1$ exponents two.
At every other cyclotomic divisor of $q^{2m}-1$, the inverse bound
is one and the determinant valuation is $m-2$, giving the stated
counts. Ordering these local lists gives the displayed global
Smith factors.
\end{proof}

This is a complete calculation in all dihedral ranks and parameters
$m$ with equal weights. It is recorded as an explicit consequence
and independent check; no assertion of priority for the dihedral
Smith form is made here.

\subsection{Complete exceptional largest factors at every order}

For a finite set $J$ of positive integers, abbreviate
$\Phi_J=\prod_{j\in J}\Phi_j(q)$. A missing cyclotomic factor has
height zero. Repeated maximal-parabolic deletion in
\eqref{c156-cl:eq:core} gives the following complete factors:
\begin{align*}
 \DD(F_4)
 &=\PP{1,2}^{4}\PP{3,6}^{3}\PP{4,8}^{2}
       \PP{9,12,16,18,24,48},\\
 \DD(H_3)
 &=\PP{1,2}^{3}\PP{3,5,6,10}^{2}\PP{15,30},\\
 \DD(H_4)
 &=\PP{1,2}^{4}\PP{3,5,6,10}^{3}\PP{4,12,15,30}^{2}
       \PP{8,20,24,40,60,120},\\
 \DD(E_6)
 &=\PP{1,2}^{6}\PP{3,4,6}^{4}\PP{8,12}^{3}
       \PP{5,10,20,24}^{2}\PP{9,15,18,30,36,40,72},\\
 \DD(E_7)
 &=\PP{1,2}^{7}\PP{3,6}^{5}\Phi_4^{4}
       \PP{5,8,10,12,20}^{3}\\
 &\qquad\cdot\PP{7,9,14,15,18,21,24,30,42}^{2}
       \PP{36,40,60,63,72,126},\\
 \DD(E_8)
 &=\PP{1,2}^{8}\PP{3,4,6}^{6}\Phi_{12}^{5}
       \PP{5,8,10,20}^{4}\PP{15,24,30}^{3}\\
 &\qquad\cdot\PP{7,9,14,18,21,40,42,60}^{2}
       \PP{16,28,36,48,56,63,72,80,84,120,126,240}.
\end{align*}
Their degrees provide compact checks:
\[
\begin{array}{c|rrrrrr}
 W&F_4&H_3&H_4&E_6&E_7&E_8\\\hline
 \deg\DD(W)&80&46&172&188&398&704.
\end{array}
\]
These factors include orders that do not divide $2N_W$: they arise
from proper parabolics. For example, $\Phi_9$ occurs in $F_4$
through a $B_3$ parabolic, and $\Phi_{126}$ occurs in $E_8$
through its $E_7$ parabolic. Taking only the full-system factor
would miss such singularities.

One can compute each row recursively. For each maximal parabolic
add the cyclotomic height vectors of its irreducible factors,
then take the coordinatewise maximum over the parabolics and
include the full-system factor as in the recursion above.

\begin{researchquestion}\label{entry16}\label{orig156-16}
For which intersection lattices do the nested-set monomials determine every higher Fitting ideal of the Varchenko matrix, including embedded components?
\end{researchquestion}

\section{The complete Smith formula below degree \texorpdfstring{$2d$}{2d}}

For an indeterminate $q$, put
\[
 \Theta_m(q)=\sum_{w\in S_m}q^{\ell(w)}w\in\Q[q]S_m,
\]
where $\ell(w)$ is the inversion number. Fix a prime power
$d=p^e\geq3$, put $n=d+1$, and work over the discrete valuation ring
\[
 R=\Q[q]_{(\Phi_d)},\qquad \pi=\Phi_d(q),\qquad
 K=R/\pi R=\Q(\zeta_d).
\]
For an ambient degree $m$ and $\lambda\vdash m$, let $e_i^\lambda$
count the elementary divisors of $\Theta_m$ on a rational Specht
lattice $S_R^\lambda$ that have
valuation exactly $i$. The lattice is obtained by extending a
$\Q$-basis; a change of such basis is unimodular over $R$.
Encode the positive exponents by the $KS_m$-modules
\[
 E_i(m)=\bigoplus_{\lambda\vdash m}
        (S_K^\lambda)^{\oplus e_i^\lambda},\qquad i\geq1.
\]
At $m=n=d+1$, abbreviate $E_i(n)$ to $E_i$.
This records every irreducible Smith form, including the multiplicity
of exponent zero, which is $\dim S^\lambda-\sum_{i\geq1}e_i^\lambda$.
Position operators on the multilinear regular representation commute
with relabelling the letters. Since Specht modules are self-dual,
their kernel multiplicities for relabelling equal the corresponding
Specht nullities of the position operator.

Let $G=S_{d+1}$ and embed $P=\PGL_2(\F_d)$ in $G$ by its action on
$\mathbb P^1(\F_d)$. The augmentation module of this permutation action
is the $d$-dimensional Steinberg module $\St_d$.

\begin{theorem}\label{entry17}\label{orig156-17}\label{c156-thm:smith}
For every $d+1\leq m<2d$, embed $P$ in $S_m$ by fixing the remaining
$m-d-1$ letters. The complete local Smith layers of $\Theta_m$ are
\begin{equation}\label{c156-eq:main}
 \boxed{\begin{aligned}
 E_1(m)&=\Ind_P^{S_m}(\one\oplus\St_d),\\
 E_2(m)&=(m-d)\Ind_P^{S_m}\St_d,\qquad E_i(m)=0\quad(i>2).
 \end{aligned}}
\end{equation}
Its regular Smith profile is $0^{[m!-a_m-b_m]},1^{[a_m]},2^{[b_m]}$,
where
\begin{equation}\label{c156-eq:regular-window}
 a_m=\frac{m!}{d(d-1)},\qquad
 b_m=\frac{(m-d)m!}{d^2-1}.
\end{equation}
In particular, the first collision $m=d+1$ has profile
\begin{equation}\label{c156-eq:regular}
 0^{[\,(d+1)!-(2d+1)(d-2)!\,]},\qquad
 1^{[\,(d+1)(d-2)!\,]},\qquad
 2^{[\,d(d-2)!\,]}.
\end{equation}
The specialized kernel throughout the interval, as a module for
relabelling the letters, is
\[
 \ker\Theta_m(\zeta_d)
       \cong\Ind_P^{S_m}\bigl(\one\oplus(m-d+1)\St_d\bigr).
\]
\end{theorem}

Thus a single finite-group character determines the two positive
exponents for every partition throughout the interval, uniformly in
$d$. For $\lambda\vdash m$, put
\[
 u_\lambda=\frac1{|P|}\sum_{g\in P}
       \chi^\lambda(g)\bigl(\#\Fix_{\mathbb P^1}(g)-1\bigr),
 \qquad
 z_\lambda=\dim(S^\lambda)^P.
\]
Then $e_1^\lambda=z_\lambda+u_\lambda$ and
$e_2^\lambda=(m-d)u_\lambda$.
All characters in this formula are real valued.

The first singular degree is $d$. Its cyclic-character formula belongs
to the first-root results of Hanlon and Stanley and Denham
\cite{c324-HS,c156-Denham}. Theorem~\ref{c156-thm:smith}
treats the next degree, where two resonant factors occur and determinant
valuations alone do not determine the elementary divisors, and then
propagates the formula through every remaining degree below $2d$.
We recall the needed first-degree calculation within the proof.
The general Smith problem for $\Theta_m$ is discussed in
\cite[Section~7]{c156-Stanley}; the theorem resolves the entire family
of prime-power orders and ambient degrees $m<2d$.

\begin{theorem}\label{entry18}\label{orig156-18}\label{c156-thm:relations}
Let $V$ be any vector space over a characteristic-zero field containing
a primitive $d$-th root $q$, with braiding
$c(x\otimes y)=q\,y\otimes x$. Set $R_d(V)=\ker\Theta_d(q)$.
Then
\begin{equation}\label{c156-eq:generation}
 \ker\Theta_{d+1}(q)=R_d(V)V+VR_d(V).
\end{equation}
Every right constant of degree $d+1$ is primitive and is a linear
combination of $xr-rx$, with $x\in V$ and $r\in R_d(V)$.
The ordinary homogeneous ideal generated by $R_d(V)$ agrees with the
Nichols defining ideal in every degree strictly less than $2d$.
\end{theorem}

In multilinear degree $d+1$, the intersection of the two summands
in \eqref{c156-eq:generation} has the following explicit construction.

\begin{theorem}\label{entry19}\label{orig156-19}\label{c156-thm:overlap}
Let $c_n$ move the first letter of a word to its end, and let $x$ be
a distinguished letter. Cyclic completion
\begin{equation}\label{c156-eq:completion}
 r\longmapsto\sum_{j=0}^{d}c_n^j(rx)
\end{equation}
is inverse to projection onto words ending in $x$, followed by deletion
of $x$, on the overlap $Z=R_dV\cap VR_d$.
Consequently
\[
 \Res_{S_d}^{S_{d+1}} Z\cong R_d,
 \qquad \dim Z=(d-2)!,
 \qquad Z\cong\Ind_P^G\one.
\]
The last character identification follows from the Smith argument;
the construction proves the first two assertions directly.
\end{theorem}

\section{Operators and local bounds}

The tensor algebra $T(V)$ carries the braided Hopf coproduct making
$V$ primitive. Its Nichols ideal is
$I(V)=\bigoplus_{m\geq2}\ker\Theta_m$; see
\cite[Proposition~3.1]{c156-Fang14}.
On words of degree $m$, let $s_i$ interchange positions $i,i+1$, and
put $\sigma_i=q s_i$. Products act from right to left, so
$c_m=s_{m-1}\cdots s_1$ moves the first letter to the end.
Write
\begin{align}
 T_m&=1+\sigma_{m-1}+\sigma_{m-1}\sigma_{m-2}
                   +\cdots+\sigma_{m-1}\cdots\sigma_1,
                                                        \label{c156-eq:T}\\
 P_m&=(1-\sigma_{m-1}\cdots\sigma_1)
                 (1-\sigma_{m-1}\cdots\sigma_2)
                         \cdots(1-\sigma_{m-1}),          \label{c156-eq:P}\\
 T'_m&=\prod_{a=1}^{m-1}
       (1-\sigma_{m-1}^2\sigma_{m-2}\cdots\sigma_a).
                                                        \label{c156-eq:Tprime}
\end{align}
In \eqref{c156-eq:Tprime} the factor with $a=1$ is leftmost.
The standard shuffle and Dynkin identities are
\begin{equation}\label{c156-eq:identities}
 \Theta_m=\Theta_{m-1}^{\mathrm{first}}T_m,
 \qquad T_mP_m=T'_m,
 \qquad P_m=(Y*S)|_{V^{\otimes m}},
\end{equation}
where $Y$ multiplies a homogeneous element by its degree, $S$ is the
antipode, and $*$ is convolution. These identities follow by expansion
of the products and the braided coproduct; see
\cite[Section~3, Corollary~1]{c156-Fang11} and
\cite[Definition~3.2, Proposition~3.3]{c156-Fang14}.
The order $Y*S$ gives the right-nested Dynkin operator in
\eqref{c156-eq:P}.

For a basis $\{x_i\}$ of $V$, the left and right derivatives on a word
are the sums over occurrences prescribed by
\begin{equation}\label{c156-eq:derivatives}
 \partial_i^R(u x_i v)=q^{|v|}uv,
 \qquad \partial_i^L(u x_i v)=q^{|u|}uv.
\end{equation}
Thus $T_m z=\sum_i(\partial_i^Rz)x_i$, and
\begin{equation}\label{c156-eq:two-factorizations}
 \Theta_m z=\sum_i\Theta_{m-1}(\partial_i^Rz)x_i
           =\sum_i x_i\Theta_{m-1}(\partial_i^Lz).
\end{equation}
A right constant is killed by every $\partial_i^R$.
Coassociativity gives
\begin{equation}\label{c156-eq:coassoc}
 \Delta(\partial_i^R z)=(1\otimes\partial_i^R)\Delta z.
\end{equation}
All these identities hold with repeated letters.

\begin{lemma}\label{entry20}\label{orig156-20}\label{c156-lem:height}
At $\Phi_d$, $\Theta_m^{-1}$ is integral for $m<d$,
has pole order at most one for $m=d$, and has pole order at most two
for every $d<m<2d$. The inverse of $T_m$ also has pole order at most
two throughout the latter interval.
\end{lemma}

\begin{proof}
Corollary~\ref{c156-cor:height-all} gives the stated bounds for the
regular matrix, hence for every rational Specht block.
The inverse of $T_m$ satisfies
$T_m^{-1}=\Theta_m^{-1}\Theta_{m-1}^{\mathrm{first}}$.
\end{proof}

In particular, there are no relations or nonzero right constants in
degrees below $d$. Every element of $R_d$ is primitive: each proper
component of its coproduct maps to zero in a tensor product of smaller
Nichols degrees, where the quotient maps are injective.
Moreover, $\ker T_d=R_d$ by \eqref{c156-eq:identities}.

We also recall the dimension of this first kernel directly.
For a generically invertible group-algebra matrix $A$, write
$W(A)=\sum_\lambda v_\pi(\det A_\lambda)[S^\lambda]$ for its weighted
torsion character. It is additive on products.
A singular factor $1-q^a c_b$ contributes the character induced from
the one-dimensional cyclic character selected by $q^a c_b=1$, once,
because that scalar zero is simple. In \eqref{c156-eq:Tprime} at $m=d$,
only the first factor is singular; its permutation is a
$(d-1)$-cycle and its scalar is $q^d=1$. In \eqref{c156-eq:P}, only the
first factor is singular, with a faithful eigenvalue on a $d$-cycle.
Thus
\begin{equation}\label{c156-eq:first-character}
 [R_d]=\Ind_{C_{d-1}}^{S_d}\one-
             \Ind_{C_d}^{S_d}\psi,
 \qquad \dim R_d=(d-2)!,
\end{equation}
where $\psi$ is any faithful character of $C_d$.
Here the equality of weighted torsion and kernel characters follows
from Lemma~\ref{c156-lem:height}.
Faithful choices give the same induced character because all
generators of $C_d$ are conjugate in $S_d$.
The affine description of \eqref{c156-eq:first-character} follows from
an elementary cycle count. In $\AGL_1(\F_d)$, the $d-1$ nonidentity
translations have type $p^{d/p}$. For each $\ell>1$ dividing $d-1$,
there are $d\varphi(\ell)$ elements of type
$1\,\ell^{(d-1)/\ell}$. Including the identity, and dividing these
counts by $d(d-1)$, gives the Frobenius characteristic of the
difference in \eqref{c156-eq:first-character}. Thus
$R_d\cong\Ind_{\AGL_1(\F_d)}^{S_d}\one$.

\section{Cyclic completion of the overlap}

Work first in the multilinear word space on $n=d+1$ letters, and put
\[
 K_L=R_dV,\qquad K_R=VR_d=c_n^{-1}K_L,
 \qquad E=\frac1n\sum_{j=0}^{n-1}c_n^j.
\]
All these spaces are stable under relabelling the letters.

\begin{lemma}\label{entry21}\label{orig156-21}\label{c156-lem:cyclic}
The averaging operator $E$ preserves $K_L$.
\end{lemma}

\begin{proof}
Let $r\in R_d$ involve the $d$ letters other than a distinguished
letter $x$, and set $F=\sum_{j=0}^d c_n^j(rx)$.
Write $F=\sum_i f_i x_i$. Then $f_x=r$, while, for an original letter
$i$, coefficient extraction gives
\begin{equation}\label{c156-eq:cut}
 f_i=\sum_{u,v}[u x_i v]r\;v x u.
\end{equation}
Fix another original letter $j\ne i$. Every output word of
$\partial_j^Rf_i$ or $\partial_j^Lf_i$ is of the form $a x b$, where
$|a|+|b|=d-2$. Splitting the insertion of $x_j$ according to the side
of $x_i$ in the original word gives
\begin{align}
 [a x b]\partial_j^Rf_i
   &=q^{|b|+1}[b x_i a]\partial_j^Rr,                 \label{c156-eq:rightcut}\\
 [a x b]\partial_j^Lf_i
   &=q^{|a|+1}[b x_i a]\partial_j^Lr.                 \label{c156-eq:leftcut}
\end{align}
For completeness, the left side of \eqref{c156-eq:rightcut} expands as
\[
 \sum_{a=a_1a_2}q^{|a_2|+1+|b|}[b x_i a_1x_j a_2]r
 +\sum_{b=b_1b_2}q^{|b_2|}[b_1x_jb_2 x_i a]r.
\]
After factoring $q^{|b|+1}$, the second insertion weight agrees with
the derivative of $r$ because
$q^{|b|+1+|b_2|+1+|a|}=q^{d+|b_2|}=q^{|b_2|}$.
The left-derivative identity follows by the same two insertions,
using the prefix lengths in \eqref{c156-eq:derivatives}.

Primitivity of $r$ makes the right sides of
\eqref{c156-eq:rightcut}--\eqref{c156-eq:leftcut} zero. Therefore every left and
right derivative of $f_i$, except possibly the derivative in $x$,
vanishes. The first expression in \eqref{c156-eq:two-factorizations} for
$\Theta_df_i$ is supported on words ending in $x$; the second is
supported on words beginning in $x$. These supports are disjoint in
multilinear degree $d\geq2$. Hence $\Theta_df_i=0$ for every $i$,
and $F\in K_L$. Relabelling the distinguished letter proves the lemma.
\end{proof}

\begin{lemma}\label{entry22}\label{orig156-22}\label{c156-lem:overlap}
The overlap satisfies
\[
 Z=K_L\cap K_R=K_L\cap\Fix(c_n)=EK_L,
 \qquad \dim Z=(d-2)!.
\]
Projection onto words ending in $x$ and deletion of $x$ give an
$S_d$-module isomorphism $Z\to R_d$, with inverse
\eqref{c156-eq:completion}.
\end{lemma}

\begin{proof}
For $z\in K_L$, primitivity of its degree-$d$ factors and $q^d=1$
show that the $(d,1)$ component of $\Delta z$, after concatenation,
is $z$. For $z\in K_R$, that same component is $c_nz$.
Thus membership in both spaces forces $c_nz=z$.
Conversely, if $z\in K_L$ is cyclically fixed, then
$z=c_n^{-1}z\in K_R$. Lemma~\ref{c156-lem:cyclic} now gives $Z=EK_L$.
Each cyclic orbit of multilinear words contains exactly one word
ending in $x$, so the projection is injective on cyclic invariants.
The constructed completion projects to $r$, proving surjectivity.
Its dimension follows from \eqref{c156-eq:first-character}.
\end{proof}

\section{Generation of the next degree}

\begin{lemma}\label{entry23}\label{orig156-23}\label{c156-lem:cycles}
Let $m\geq3$, let $c$ rotate $m$ positions, and let $a$ rotate the
first $m-1$ positions. Suppose $q^m=1$ and $\Theta_{m-1}(q)$ is
invertible. Then in every characteristic-zero representation of $S_m$,
\begin{equation}\label{c156-eq:cycle-injection}
 \ker(1-qc)\cap\im(1-a)=0.
\end{equation}
The assertion also holds with $a$ on the last $m-1$ positions.
\end{lemma}

\begin{proof}
It suffices to use the multilinear regular representation, since
$KS_m$ is semisimple. Put $\lambda=q^{-1}$ and suppose
$cv=\lambda v$ and $(1+a+\cdots+a^{m-2})v=0$.
Let $u$ be the coefficient slice of $v$ ending in $x_m$, with $x_m$
deleted. Each cyclic orbit has one such representative, and
\[
 [c^kw]v=\lambda^{-k}[w]v.
\]
Fix $i\ne m$ and order the remaining letters as
$a_1,\ldots,a_{m-2}$. The rotations of the first $m-1$ positions of
$a_1\cdots a_{m-2}x_mx_i$ are
\[
 w_j=a_{j+1}\cdots a_{m-2}x_m a_1\cdots a_jx_i,
 \qquad 0\leq j\leq m-2.
\]
If $u_j=a_1\cdots a_jx_i a_{j+1}\cdots a_{m-2}$, then
$w_j=c^{j+1}(u_jx_m)$. The averaging equation therefore reads
\[
 0=\sum_{j=0}^{m-2}[w_j]v
   =\lambda^{-1}\sum_{j=0}^{m-2}q^j[u_j]u.
\]
This is precisely the coefficient equation $\partial_i^Lu=0$.
All left derivatives vanish, so \eqref{c156-eq:two-factorizations} gives
$\Theta_{m-1}u=0$. Invertibility yields $u=0$ and then $v=0$.
The last interval is conjugate to the first by a power of $c$.
\end{proof}

\begin{lemma}\label{entry24}\label{orig156-24}\label{c156-lem:unitary}
Every degree-$(d+1)$ right constant is primitive.
\end{lemma}

\begin{proof}
Work over $\C$ with $|q|=1$, and give the word basis its orthonormal
inner product. The resulting kernel identities descend to $\Q(\zeta_d)$
and extend to any characteristic-zero field containing $q$.
Let $p\in\ker T_n$, $n=d+1$. By \eqref{c156-eq:coassoc}, all right tensor
factors in every proper component of $\Delta p$ are right constants.
The lower-degree vanishing therefore leaves only
\begin{equation}\label{c156-eq:reduced}
 \Delta p=p\otimes1+1\otimes p+\sum_i x_i\otimes r_i,
 \qquad r_i\in R_d.
\end{equation}
Here the $x_i$ may be chosen from a basis of $V$.
Set $h=\sum_i x_i r_i$. The antipode identity gives
\begin{equation}\label{c156-eq:Sp}
 Sp=-p+h.
\end{equation}
On words of degree $n$, the antipode is
$(-1)^nq^{n(n-1)/2}$ times reversal. It is unitary, and
$S^2=q^{n(n-1)}=1$ in this degree. Since each $r_i$ is primitive and
$q^d=1$, we have $S(x_ir_i)=r_ix_i$. Applying $S$ once more to
\eqref{c156-eq:Sp} gives $Sh=h$, or $c_nh=h$.

Using $P_n=Y*S$ in \eqref{c156-eq:reduced} gives
\begin{equation}\label{c156-eq:Dynkinp}
 P_np=np-h.
\end{equation}
The first factor in \eqref{c156-eq:P} is $1-c_n$, so $EP_n=0$ for the
orthogonal averaging projector $E$. Applying it to
\eqref{c156-eq:Dynkinp} yields $h=nEp$.
On the other hand, unitarity in \eqref{c156-eq:Sp} and orthogonality of $E$
give respectively
\[
 2\operatorname{Re}\langle p,h\rangle=\|h\|^2,
 \qquad
 \operatorname{Re}\langle p,h\rangle=\frac{\|h\|^2}{n}.
\]
Since $n>2$, these equalities force $h=0$.
Multiplication $V\otimes R_d\to V^{\otimes n}$ is injective, so the
reduced coproduct in \eqref{c156-eq:reduced} is zero. Thus $p$ is primitive
and $P_np=np$.
\end{proof}

\begin{proposition}\label{entry25}\label{orig156-25}\label{c156-prop:constants}
In every generating rank,
\begin{equation}\label{c156-eq:constant-generation}
 \ker T_{d+1}=(1-c_n)(VR_d).
\end{equation}
\end{proposition}

\begin{proof}
At $n=d+1$, specialize \eqref{c156-eq:Tprime} to obtain
\[
 T'_n=(1-qc_d)X,\qquad
 X=(1-a_{d-1})A,
\]
where $c_d$ rotates positions $1,\ldots,d$, $a_{d-1}$ rotates
$2,\ldots,d$, and $A$ is invertible. Its factors have the form
$1-q^k c_{k-1}$ for $2\leq k\leq d-1$ on nested intervals.
Such a factor can be singular only if $q^{k(k-1)}=1$, which the
prime-power hypothesis excludes. Hence
$\im X=\im(1-a_{d-1})$, and Lemma~\ref{c156-lem:cycles} implies
\begin{equation}\label{c156-eq:kernelX}
 \ker T'_n=\ker X.
\end{equation}
Notice also that $X$ is exactly $T'_d$ on the last $d$ positions.

Given $p\in\ker T_n$, put $w=p/n$.
Lemma~\ref{c156-lem:unitary} gives $P_nw=p$, so
$T'_nw=T_np=0$. By \eqref{c156-eq:kernelX}, $Xw=0$.
Since $T'_d=T_dP_d$ and $\ker T_d=R_d$, it follows that
$z=P_d^{\mathrm{last}}w\in VR_d$.
The first Dynkin factor gives $p=(1-c_n)z$.
Conversely, $xr-rx$ is primitive for $r\in R_d$ because $q^d=1$;
it is therefore a right constant.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{c156-thm:relations}]
If $v\in\ker\Theta_n$, then \eqref{c156-eq:two-factorizations} shows that
$r_i=\partial_i^Rv\in R_d$ for every $i$.
Put $b=\sum_i r_i x_i\in R_dV$.
Since $r_i$ is a right constant, $\partial_j^Rb=r_j$.
Thus $v-b\in\ker T_n$, and Proposition~\ref{c156-prop:constants} proves
\eqref{c156-eq:generation}. The reverse inclusion follows from the ideal
property of $I(V)$.

Let $A=T(V)/(R_d)$, where $(R_d)$ is the ordinary two-sided ideal.
Its primitive generators make it a braided Hopf ideal.
The quotient map $A\to\mathcal B(V)$ is injective through degree
$d+1$. If its kernel first became nonzero in degree $m$ with
$d+2\leq m<2d$, every element of that component would be primitive
in $A$, since the maps in all proper coproduct degrees are injective.
On a primitive, $S_A^2$ is the identity. The tensor-antipode formula
descends to $A$, where it acts on degree $m$ as $q^{m(m-1)}$.
For prime-power $d$, this scalar is not one in the stated interval.
Thus the purported primitive is zero, a contradiction.
\end{proof}

\section{Determinant characters and the two Smith layers}

Let the cyclic subgroups below act on the indicated number of letters,
fixing all others, and define $G$-characters
\begin{equation}\label{c156-eq:UBCJ}
 U=\Ind_{C_{d-1}}^G\one,\qquad
 B=\Ind_{C_d}^G\psi,\qquad
 C=\Ind_{C_{d+1}}^G\one,\qquad
 J=\Ind_{S_d}^G R_d=U-B.
\end{equation}
The exact meaning of $B$ is independent of the faithful choice $\psi$.

\begin{lemma}\label{entry26}\label{orig156-26}\label{c156-lem:lengths}
The weighted torsion characters at $\Phi_d$ are
\begin{equation}\label{c156-eq:lengths}
 W(T_n)=U-C,\qquad W(\Theta_n)=2U-B-C.
\end{equation}
\end{lemma}

\begin{proof}
In \eqref{c156-eq:Tprime} at $m=n$, the first two factors are singular.
They select a faithful eigenspace of a $d$-cycle and the invariant
space of a $(d-1)$-cycle. All remaining factors are units, so
$W(T'_n)=B+U$.
In \eqref{c156-eq:P}, the first two factors select the invariant space
of an $n$-cycle and a faithful eigenspace of a $d$-cycle.
Thus $W(P_n)=C+B$.
Additivity in $T_nP_n=T'_n$ gives $W(T_n)=U-C$.
Induction of \eqref{c156-eq:first-character} and
$\Theta_n=\Theta_d^{\mathrm{first}}T_n$ give the other identity.
\end{proof}

\begin{proposition}\label{entry27}\label{orig156-27}\label{c156-prop:characters}
The actual overlap and shuffle kernel have characters
\begin{equation}\label{c156-eq:ZandK}
 [Z]=\frac{U-2B+C}{2},\qquad
 [\ker T_n]=\frac{U-C}{2}.
\end{equation}
Every positive elementary divisor of $T_n$ has valuation two.
\end{proposition}

\begin{proof}
By Proposition~\ref{c156-prop:constants}, the shuffle kernel has character
$J-Z$. The kernel of $1-c_n$ on $K_R$ is exactly $Z$, by
Lemma~\ref{c156-lem:overlap}. Put $r=(d-2)!$.
Then $\dim J=(d+1)r$, $\dim Z=r$, and
$\dim\ker T_n=dr$.
Meanwhile
\[
 \dim W(T_n)=\frac{(d+1)!}{d-1}-\frac{(d+1)!}{d+1}=2dr.
\]
Lemma~\ref{c156-lem:height} bounds each positive shuffle exponent by two.
Since their weighted sum is twice their number in the regular
representation, every one equals two.
Each irreducible contributes with its positive dimension to the
regular representation, so this conclusion holds in every Specht
module. Thus $2[\ker T_n]=W(T_n)=U-C$, and subtracting from
$J=U-B$ proves \eqref{c156-eq:ZandK}.
\end{proof}

We identify these characters by an explicit cycle count.
An element of $P=\PGL_2(\F_d)$ is the identity, unipotent, split
semisimple, or nonsplit semisimple. The counts and permutation types
on $\mathbb P^1(\F_d)$ are
\[
\begin{array}{c|c|c|c}
\text{type}&\text{number}&\text{cycle type}&\St_d(g)\\ \hline
1&1&1^{d+1}&d\\
\text{unipotent}&d^2-1&1\,p^{d/p}&0\\
\text{split, order }\ell>1&
 \frac{d(d+1)}2\varphi(\ell)&
 1^2\ell^{(d-1)/\ell}&1\\
\text{nonsplit, order }\ell>1&
 \frac{d(d-1)}2\varphi(\ell)&
 \ell^{(d+1)/\ell}&-1
\end{array}
\]
In the split row $\ell\mid d-1$; in the nonsplit row $\ell\mid d+1$.
For the split row, choose the unordered pair of rational eigenlines
and then an element of order $\ell$ in its cyclic torus.
The nonsplit row uses the $d(d-1)/2$ conjugate pairs of eigenlines
over $\F_{d^2}$. A nonidentity unipotent has a unique rational
fixed point, giving $(d+1)(d-1)=d^2-1$ elements.
These counts include both kinds of involution when $d$ is odd.

For power sums $p_j$, the induced trivial character from a cyclic
group has Frobenius characteristic
\begin{equation}\label{c156-eq:necklace-ch}
 \ch\Ind_{C_m}^{S_m}\one
        =\frac1m\sum_{\ell\mid m}\varphi(\ell)p_\ell^{m/\ell}.
\end{equation}
For a faithful cyclic character, $\varphi(\ell)$ is replaced by
$\mu(\ell)$. Since $d$ is a prime power, the only nonzero terms
for that faithful character occur at $\ell=1,p$.
The displayed projective-group count, with weights one and
$\St_d(g)=\#\Fix(g)-1$, therefore gives
\begin{equation}\label{c156-eq:PGL}
 \Ind_P^G\one=\frac{U-2B+C}{2},\qquad
 \Ind_P^G\St_d=\frac{U-C}{2},\qquad
 J=\Ind_P^G(\one\oplus\St_d).
\end{equation}
This also identifies $J$ by induction from the point stabilizer
$\AGL_1(\F_d)$.

\begin{proof}[Proof of Theorem~\ref{c156-thm:overlap} and the first-collision case]
The generation theorem gives
$[\ker\Theta_n]=2J-Z$.
By Lemma~\ref{c156-lem:height}, only positive exponents one and two
occur. Consequently
\[
 E_1+E_2=2J-Z,
 \qquad E_1+2E_2=W(\Theta_n)=2U-B-C.
\]
Equations \eqref{c156-eq:ZandK} yield $E_1=J$ and $E_2=J-Z$.
Now \eqref{c156-eq:PGL} proves \eqref{c156-eq:main} at $m=d+1$ and the
remaining overlap identification. Since $|P|=d(d^2-1)$, $[G:P]=(d-2)!$,
which gives the regular multiplicities in \eqref{c156-eq:regular}.
\end{proof}

\subsection{Propagation through the whole interval}

Let $\eta$ shift every generator index by one.
Factoring the first terms from $P_m$ and $T'_m$ in
\eqref{c156-eq:identities}, and cancelling the generically invertible
$\eta(P_{m-1})$, gives the polynomial identity
\begin{equation}\label{c156-eq:HS-recurrence}
 T_m(1-q^{m-1}c_m)
       =(1-q^m c_{m-1})\eta(T_{m-1}).
\end{equation}
Here $c_{m-1}$ acts on the first $m-1$ positions, whereas
$\eta(T_{m-1})$ acts on the last $m-1$ positions.
This is also \cite[Equation~(2.2)]{c324-HS}.
For $d+2\leq m<2d$, both outside factors in
\eqref{c156-eq:HS-recurrence} are units over $R$, because their possible
singularities require $q^{m(m-1)}=1$.
Thus $T_m$ is integrally equivalent to $\eta(T_{m-1})$.
Specht branching uses a constant rational change of basis, hence an
$R$-unimodular one. Proposition~\ref{c156-prop:characters} therefore implies
that the only positive shuffle exponent remains two, with module
\begin{equation}\label{c156-eq:shuffle-window}
 E_2(T_m)=\Ind_P^{S_m}\St_d.
\end{equation}

\begin{lemma}\label{entry28}\label{orig156-28}\label{c156-lem:splitting}
Let $M$ be a finite $R$-module killed by $\pi^2$.
Every injection $(R/\pi^2)^t\hookrightarrow M$ splits.
\end{lemma}

\begin{proof}
Write $M=(R/\pi^2)^a\oplus(R/\pi)^b$ and project the injection onto
the first summand, obtaining a matrix $F$ over $R/\pi^2$.
Its reduction modulo $\pi$ has full column rank.
Otherwise a lift $v$ of a nonzero residue kernel vector would satisfy
$\pi v\ne0$ while the image of $\pi v$ in both summands of $M$
would vanish, contradicting injectivity. A unit $t$ by $t$ minor of
$F$ gives a left inverse, hence a retraction of the original injection.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{c156-thm:smith}]
On each Specht lattice, put
$A=\Theta_{m-1}^{\mathrm{first}}$ and $B=T_m$.
Generic invertibility gives an exact sequence
\[
 0\longrightarrow\operatorname{coker}B
   \xrightarrow{\ A\ }\operatorname{coker}(AB)
   \longrightarrow\operatorname{coker}A\longrightarrow0.
\]
By \eqref{c156-eq:shuffle-window}, its first term is free over $R/\pi^2$.
By Lemma~\ref{c156-lem:height}, its middle term is killed by $\pi^2$.
Lemma~\ref{c156-lem:splitting} makes the sequence split.
Consequently the exact-exponent multiplicities add, and induction
from $m=d+1$ gives
\[
 E_1(m)=\Ind_P^{S_m}(\one\oplus\St_d),\qquad
 E_2(m)=(m-d)\Ind_P^{S_m}\St_d.
\]
The dimensions of these induced modules give
\eqref{c156-eq:regular-window} and the stated kernel character.
Together with integrality below $d$ and
\eqref{c156-eq:first-character}, this determines every Smith form below
ambient degree $2d$.
\end{proof}

\begin{remark}\label{c156-rem:two}
The formulas also hold at $d=2$, where $P=S_3$.
The cyclic injection at $m=2$ is immediate because
$\im(1-c_1)=0$; the unitary proof still has $n=3>2$.
The regular profile is $0^{[1]},1^{[3]},2^{[2]}$.
\end{remark}

\begin{corollary}\label{entry29}\label{orig156-29}\label{c156-cor:sign}
For every odd prime power $d$, the complete Smith formula at the
primitive root order $2d$ in every $S_m$ with $d<m<2d$ is obtained from
\eqref{c156-eq:main} by tensoring both $E_1,E_2$ with $\sgn$.
Equivalently, transpose the Specht partition in each formula.
\end{corollary}

\begin{proof}
The algebra automorphism $w\mapsto\sgn(w)w$ sends $\Theta_m(q)$
to $\Theta_m(-q)$. For odd $d$, multiplication by $-1$ exchanges
primitive root orders $d$ and $2d$ and their local valuation rings.
\end{proof}

\section{Nichols multiplicities below degree \texorpdfstring{$2d$}{2d}}

Let $V$ have basis $x_1,\ldots,x_s$ and scalar braiding of primitive
prime-power order $d\geq3$. For every nonzero content
$\alpha=(\alpha_1,\ldots,\alpha_s)\in\mathbb N_0^s$, write
$\mult_d(\alpha)$ for its Nichols root multiplicity.
We use the PBW convention of
\cite[Definitions~3.2--3.3, Theorem~3.7]{c156-HZ}, including root-vector
power candidates. Put $n=d+1$. We first state the formula in degree
$n$, where
those extra power candidates cannot occur, and then give the complete
formula for every degree below $2d$.

For any nonzero content $\gamma$, define its necklace number by
\begin{equation}\label{c156-eq:necklace}
 N(\gamma)=\frac1{|\gamma|}
       \sum_{\ell\mid\gcd(\gamma)}\varphi(\ell)
       \binom{|\gamma|/\ell}{\gamma_1/\ell,\ldots,\gamma_s/\ell}.
\end{equation}
Set $N(\gamma)=0$ if a coordinate is negative.
For any nonzero content, the multigraded Witt number is
\begin{equation}\label{c156-eq:witt}
 L(\alpha)=\frac1{|\alpha|}\sum_{\ell\mid\gcd(\alpha)}\mu(\ell)
       \binom{|\alpha|/\ell}{\alpha_1/\ell,\ldots,\alpha_s/\ell}.
\end{equation}

\begin{theorem}\label{entry30}\label{orig156-31}\label{c156-thm:nichols}
For every $\alpha$ of total degree $d+1$, in every finite rank,
\begin{equation}\label{c156-eq:nichols}
 \boxed{\quad\mult_d(\alpha)=L(\alpha)-D(\alpha),\quad}
\end{equation}
where the explicit nonnegative integer deficit is
\begin{equation}\label{c156-eq:delta-necklaces}
 D(\alpha)=\frac12\left(
       \sum_iN(\alpha-2e_i)
       +2\sum_{i<j}N(\alpha-e_i-e_j)-N(\alpha)\right).
\end{equation}
Equivalently, put $p_j(z)=\sum_{i=1}^s z_i^j$ and
\begin{equation}\label{c156-eq:deficit-polynomial}
 D_n(z)=\frac{p_1(z)^2}{2(n-2)}
       \sum_{\ell\mid n-2}\varphi(\ell)p_\ell(z)^{(n-2)/\ell}
       -\frac1{2n}\sum_{\ell\mid n}\varphi(\ell)p_\ell(z)^{n/\ell}.
\end{equation}
Then $D(\alpha)=[z^\alpha]D_n(z)$.
\end{theorem}

\begin{proof}
Let $T(z)=(1-p_1(z))^{-1}$ be the tensor-algebra Hilbert series,
and write $H(z)=\Hilb\mathcal B(V)=T(z)-K(z)$.
The kernel series $K$ begins in degree $d$. Theorem~\ref{c156-thm:smith},
Schur--Weyl decomposition, and multiplication of Frobenius
characteristics under induction give
\begin{equation}\label{c156-eq:Hilb-deficit}
 K_n-p_1K_d=\ch(\Ind_P^G\St_d)
                  =\frac{\ch U-\ch C}{2}=D_n.
\end{equation}
Frobenius characteristics here are evaluated in $s$ variables;
their ordinary monomial coefficients are the weight dimensions,
with no extra factorial factors. Equation \eqref{c156-eq:necklace-ch}
gives \eqref{c156-eq:deficit-polynomial}.

Because $2d>n$,
\[
 \log H=\log T-(1-p_1)K
           \pmod{\text{terms of total degree }>n}.
\]
Thus the degree-$n$ logarithmic Hilbert deficit is precisely $D_n$.

We justify extracting root multiplicities, including noncoprime
contents. A PBW generator of degree $\beta$ has self-braiding
$q_{\beta,\beta}=q^{|\beta|^2}$.
In characteristic zero, any finite PBW height is a nontrivial
$p$-power; see \cite[Section~3]{c156-HZ} and the PBW theorem cited there.
Its numerator $1-z^{h\beta}$ can contribute to a coefficient of
$\log H$ only at contents divisible by $h$.
Every degree dividing $\alpha$ has total degree dividing $d+1$,
which is coprime to $p$. No such numerator contributes to any
coefficient used in the M\"obius inversion at $\alpha$.
The same divisibility excludes root-vector power candidates there.
Writing $b_\gamma=[z^\gamma]\log H$, the inversion is therefore
\[
 \mult_d(\alpha)=\sum_{k\mid\gcd(\alpha)}
                         \frac{\mu(k)}k\,b_{\alpha/k}.
\]

Every proper divisor $\alpha/k$, $k>1$, has total degree at most
$(d+1)/2<d$, where $H$ agrees with the tensor algebra.
Euler-product inversion at those contents therefore gives their
free-Lie Witt values. At $\alpha$ itself, inversion subtracts
exactly the new coefficient $D(\alpha)$, proving
\eqref{c156-eq:nichols}. Finally, expanding $p_1^2$ in
\eqref{c156-eq:deficit-polynomial} gives \eqref{c156-eq:delta-necklaces}.
\end{proof}

There is also a direct orbit interpretation of the deficit.
Let $X_\alpha$ be the set of colorings of
$\mathbb P^1(\F_d)$ with content $\alpha$, and let
$M_\alpha=K[X_\alpha]$ be its permutation module.
Frobenius reciprocity in \eqref{c156-eq:Hilb-deficit} gives
\begin{equation}\label{c156-eq:colorings}
 D(\alpha)=\langle\Res_P M_\alpha,\St_d\rangle_P
     =\#(\AGL_1(\F_d)\backslash X_\alpha)
         -\#(P\backslash X_\alpha),
\end{equation}
where the last two expressions are orbit counts. This proves
integrality and nonnegativity independently of
the necklace expression.

\subsection{Rank two and unbounded support}

Put
\[
 N(m,b)=\frac1m\sum_{\ell\mid\gcd(m,b)}
              \varphi(\ell)\binom{m/\ell}{b/\ell},
 \qquad 0\leq b\leq m,
\]
and set it to zero outside this range.
For $n=d+1$, Theorem~\ref{c156-thm:nichols} becomes
\begin{align}
 \mult_d(n-b,b)
  ={}&\frac1n\sum_{\ell\mid\gcd(n,b)}
                    \mu(\ell)\binom{n/\ell}{b/\ell} \notag\\
   &-\frac{N(n-2,b)+2N(n-2,b-1)+N(n-2,b-2)-N(n,b)}2.
                                                        \label{c156-eq:binary}
\end{align}
It treats every height $b$, including noncoprime contents.
Some values are
\[
\begin{array}{c|c|r|r|r}
d&\alpha&L(\alpha)&D(\alpha)&\mult_d(\alpha)\\ \hline
7&(4,4)&8&2&6\\
8&(5,4)&14&2&12\\
9&(6,4)&20&3&17\\
9&(5,5)&25&4&21
\\
7&(2,2,2,2)&312&53&259\\
8&(3,3,3)&186&26&160\\
9&(2,2,2,2,2)&11328&1419&9909
\end{array}
\]
For the rank-two Kac--Moody matrix
$\left(\begin{smallmatrix}2&2-d\\2-d&2\end{smallmatrix}\right)$,
the Serre generators have degrees $(d-1,1)$ and $(1,d-1)$.
They do not reach $(n-b,b)$ when $3\leq b\leq d-2$.
In this range the classical root multiplicity is $L(n-b,b)$, so
the deficit in \eqref{c156-eq:binary} is exactly the classical minus
Nichols multiplicity. The boundary contents require the Serre
correction in the classical comparison; the Nichols formula itself
still applies.

In rank at least $d+1$, the multilinear content
$\alpha=(1,\ldots,1)$ gives the particularly simple infinite family
\begin{equation}\label{c156-eq:multilinear}
 L(1^{d+1})=d!,\qquad D(1^{d+1})=d(d-2)!,\qquad
 \boxed{\mult_d(1^{d+1})=d(d-2)(d-2)!.}
\end{equation}

\subsection{All degrees and the finite-height correction}

Retain $n=d+1$ and $D_n$ from \eqref{c156-eq:deficit-polynomial}.
The first-degree relation character has polynomial
\begin{equation}\label{c156-eq:A-d}
 A_d(z)=\frac{p_1(z)}{d-1}
       \sum_{\ell\mid d-1}\varphi(\ell)p_\ell(z)^{(d-1)/\ell}
       -\frac{p_1(z)^d-p_p(z)^{d/p}}d.
\end{equation}
For $1\leq m<2d$, define
\begin{equation}\label{c156-eq:delta-m}
 \delta_m(z)=
 \begin{cases}
 0,&m<d,\\
 A_d(z),&m=d,\\
 p_1(z)^{m-d-1}D_n(z),&d<m<2d.
 \end{cases}
\end{equation}
These are explicit symmetric polynomials with nonnegative integer
monomial coefficients.

\begin{theorem}\label{entry31}\label{orig156-32}\label{c156-thm:allroots}
For every nonzero content $\alpha\in\mathbb N_0^s$ of total degree
$m<2d$, put
$v=v_p(m)$. Then
\begin{equation}\label{c156-eq:allroots}
 \boxed{\mult_d(\alpha)
       =L(\alpha)-[z^\alpha]\delta_m(z)+\mathcal P_d(\alpha),}
\end{equation}
where the entire finite-height correction is
\begin{equation}\label{c156-eq:power-correction}
 \mathcal P_d(\alpha)=
 \begin{cases}
 L(\alpha/k),&2v>e,\quad k=p^{2v-e}\mid\gcd(\alpha),\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
In particular, no coprimality condition on the content or its total
degree is required.
\end{theorem}

\begin{proof}
Write $t=p_1(z)$. Theorem~\ref{c156-thm:smith} gives
\[
 K_m=t^{m-d}A_d+(m-d)t^{m-d-1}D_n\qquad(d<m<2d).
\]
Since $K$ starts in degree $d$, the degree-$m$ coefficient of
$\log T-\log H$ is $K_m-tK_{m-1}=\delta_m$ throughout $m<2d$.
Let $a_\alpha$ denote the formal infinite Euler exponents of $H$:
$H=\prod_\alpha(1-z^\alpha)^{-a_\alpha}$.
Every proper divisor content in their M\"obius inversion has total
at most $m/2<d$. Therefore
\begin{equation}\label{c156-eq:Euler-a}
             a_\alpha=L(\alpha)-[z^\alpha]\delta_m.
\end{equation}

For the chosen PBW convention, let
$h_\beta=\operatorname{ord}(q^{|\beta|^2})$ if this order exceeds
one, and let $h_\beta=\infty$ otherwise.
Theorem~3.7 of \cite{c156-HZ} gives
\[
 H=\prod_\beta
   \left(\frac{1-z^{h_\beta\beta}}{1-z^\beta}\right)^{\mult_d(\beta)},
\]
where the numerator is omitted at infinite height.
Comparison with the infinite Euler product yields
\begin{equation}\label{c156-eq:incoming}
 a_\alpha=\mult_d(\alpha)
              -\sum_{\substack{\beta:\,h_\beta\beta=\alpha\\h_\beta<\infty}}
                    \mult_d(\beta).
\end{equation}
Whenever $h_\beta$ is finite, $q_{h_\beta\beta,h_\beta\beta}=1$,
whereas $q_{\beta,\beta}$ has order $h_\beta>1$.
Such a $\beta$ cannot itself receive a finite-height term in
\eqref{c156-eq:incoming}. Its total degree is at most $m/2<d$, so
\eqref{c156-eq:Euler-a} gives $\mult_d(\beta)=L(\beta)$.

It remains to locate the possible incoming term. Write
$h_\beta=p^a$ with $a\geq1$.
Since $|\alpha|=m<2p^e$, we have $v=v_p(m)\leq e$.
The equations $p^a\beta=\alpha$ and
$h_\beta=p^{e-2v_p(|\beta|)}$ force
\[
                  a=e-2(v-a),\qquad a=2v-e.
\]
There is therefore exactly one possible height, $k=p^{2v-e}$,
and it occurs precisely under the condition in
\eqref{c156-eq:power-correction}. Conversely that condition gives
$v_p(|\alpha/k|)=e-v$ and exactly the required finite height $k$.
Substituting the resulting $L(\alpha/k)$ in \eqref{c156-eq:incoming}
proves the formula.
\end{proof}

At $m=d$, the correction is one precisely for pure contents $de_i$;
it is zero for all other contents. At $d=8$, the content $(2,2)$
below the first relation degree has $L=1$ and correction one, hence
two PBW roots. The finite-height correction also matters after the
first relations:
\[
\begin{array}{c|c|r|r|r|r}
d&\alpha&L(\alpha)&[z^\alpha]\delta_m&\mathcal P_d(\alpha)&\mult_d(\alpha)\\ \hline
8&(6,6)&75&14&3&64\\
9&(6,6)&75&14&0&61
\end{array}
\]
In both displayed cases, each coordinate is at most $d-2$, so the
corresponding rank-two Kac--Moody multiplicity is the Witt value 75.
The exact deficits are 11 and 14 respectively.

In multilinear content the correction is always zero, since
$\gcd(1^m)=1$. Only the $\ell=1$ power-sum terms contribute to the
all-distinct-letter monomial. Therefore
\begin{equation}\label{c156-eq:multilinear-window}
 \boxed{\mult_d(1^m)=(m-1)!-\frac{m!}{d^2-1}
             \qquad(d<m<2d).}
\end{equation}
Indeed, the relevant term of $\delta_m$ is
$p_1^m/(d^2-1)$, whose multilinear coefficient is $m!/(d^2-1)$.
This includes all degrees in the interval, even when $p\mid m$.

\begin{corollary}\label{entry32}\label{orig156-33}\label{c156-cor:twist}
The multigraded Hilbert and root-multiplicity formulas above hold for
every diagonal braiding satisfying
\[
 q_{ii}=q,\qquad q_{ij}q_{ji}=q^2\quad(i\ne j).
\]
\end{corollary}

\begin{proof}
For $i<j$, put $a_{ij}=q_{ij}/q$. Define a diagonal operator on words
by multiplying a word by the product of $a_{ij}$ over its inversions
of letters $j,i$ with $i<j$.
Swapping adjacent letters $i<j$ multiplies this coefficient by
$a_{ij}$; the reverse swap multiplies it by $a_{ij}^{-1}$.
This operator conjugates every scalar braid $q s_k$ to the specified
diagonal braid, and hence conjugates each quantum symmetrizer within
each content space. Their Hilbert series agree.
Moreover
\[
 q_{\alpha,\alpha}
   =\prod_iq^{\alpha_i^2}
         \prod_{i<j}(q_{ij}q_{ji})^{\alpha_i\alpha_j}
   =q^{|\alpha|^2}.
\]
The finite-height computation in Theorem~\ref{c156-thm:allroots} is
therefore unchanged, giving the same root multiplicities.
\end{proof}

\section{New Nichols relations in degree \texorpdfstring{$2d$}{2d}}

Let $V$ be a finite-dimensional vector space over a characteristic-zero
field $k$ containing the specified root $q$. An ordinary defining
relation not generated by smaller relations can occur only when
$q^{m(m-1)}=1$. Indeed, quotient by the lower homogeneous Nichols
components. Their ideal is a Hopf ideal because each component of a
reduced coproduct has smaller degree. A relation in the first new
degree is then primitive, and $S^2=q^{m(m-1)}$ fixes it.
For prime-power order $d$, the eligible degrees satisfy
$m\equiv0,1\pmod d$. Theorem~\ref{c156-thm:relations} eliminates $d+1$
and gives generation by $R_d$ through $2d-1$. We now determine the
first new quotient at $d=3$ and construct an alternating family for
every odd order.

\subsection{Alternating generators at odd order}

\begin{proposition}\label{entry33}\label{orig156-34}\label{c156-prop:alternating}
Let $q$ have odd order $d\geq3$, without a prime-power assumption, and
let $I=\bigoplus_{m\geq2}\ker\Theta_m$ be the Nichols ideal for scalar
braiding $q\,\mathrm{flip}$. Then $\bigwedge^{2d}V$ occurs with
multiplicity exactly one in
\[
 I_{2d}/(T(V)_{>0}I+IT(V)_{>0})_{2d}.
\]
The usual alternating tensors furnishing this summand are primitive
already in $T(V)$. In particular they give a copy of
$\bigwedge^{2d}V$ modulo the ideal generated by $\ker\Theta_d$.
\end{proposition}

\begin{proof}
On the sign representation in degree $m$, the symmetrizer is the scalar
\[
 [m]_{-q}!=\prod_{j=1}^m(1+(-q)+\cdots+(-q)^{j-1}).
\]
The number $-q$ has exact order $2d$, so this scalar is nonzero for
$m<2d$ and zero for $m=2d$. The sign representation has multiplicity
one in the regular $S_{2d}$ module. No ideal placement of any smaller
Nichols relation can contain it: Frobenius reciprocity would require
the sign representation in that relation's own degree, which the
preceding nonvanishing excludes. Thus its multiplicity in the minimal
relation quotient is exactly one. Schur--Weyl duality gives the stated
polynomial-functor summand, which is zero when $\dim V<2d$.

For primitiveness, the $(a,2d-a)$ coproduct on an alternating tensor is
the ordinary tensor split multiplied by the Gaussian coefficient
$\genfrac{[}{]}{0pt}{}{2d}{a}_{-q}$. If $0<a<2d$, the factorial formula
for this coefficient has the zero factor $[2d]_{-q}$ in the numerator
and no zero in either denominator. Therefore every proper coproduct
component vanishes.
\end{proof}

\subsection{The cubic quotient and an explicit generator}

\begin{proposition}\label{entry34}\label{orig156-35}\label{c156-prop:cubic-generator}
Let $q^2+q+1=0$ and let
\[
 A(V)=T(V)/(\operatorname{Sym}^3V)
\]
with scalar braiding $q\,\mathrm{flip}$. For $x,y\in V$, put
$z=xy-qyx$. Then $z^3$ is primitive in $A(V)$. If $x,y$ are
linearly independent, it is nonzero and its $\mathrm{GL}(V)$ span
is a copy of $\mathbf S_{(3,3)}V$. Consequently the degree-six new-relation
module contains $\mathbf S_{(3,3)}V$.
\end{proposition}

\begin{proof}
It suffices initially to work in the two-dimensional span of $x,y$.
The cubic symmetrizations are primitive: cubes are primitive by the
quantum binomial formula at $q^3=1$, and their polarizations span
$\operatorname{Sym}^3V$. Thus the displayed quotient is a braided
Hopf algebra.
The four defining relations are
\[
 x^3=y^3=0,\qquad
 x^2y+xyx+yx^2=0,\qquad xy^2+yxy+y^2x=0.
\]
The latter two relations are equivalent to
\[
 zx=q xz,\qquad yz=q zy,
 \qquad z=xy-qyx.
\]
The coproduct of $z$ is
\[
 \Delta z=z\otimes1+(1-q^2)x\otimes y+1\otimes z.
\]
Write the three summands, in that order, as $a,b,c$. Multiplication
in the braided tensor product gives
\[
 ba=q ab,\qquad ca=q ac,\qquad cb=q bc.
\]
For example,
$ba=(1-q^2)q^2xz\otimes y=q ab$, using $zx=q xz$;
similarly $cb=(1-q^2)q^2x\otimes zy=q bc$, using $yz=qzy$.
The quantum multinomial formula at a primitive cube root now yields
\[
 (a+b+c)^3=a^3+b^3+c^3.
\]
Since $b^3=(1-q^2)^3q^3x^3\otimes y^3=0$, we obtain
\[
 \Delta(z^3)=z^3\otimes1+1\otimes z^3.
\]

Here is an algebraic verification that $z^3$ is nonzero, independent
of any matrix computation. Begin with the skew polynomial algebra
\[
 B=k\langle y,z\rangle/(zy-q^2yz).
\]
Let $\sigma(y)=qy$, $\sigma(z)=q^2z$, and let $\delta$ be the
$\sigma$-derivation defined by $\delta(y)=z$, $\delta(z)=0$.
It respects the defining relation because both
$\delta(zy)$ and $\delta(q^2yz)$ equal $q^2z^2$.
The Ore extension $B[x;\sigma,\delta]$ therefore has the basis
\[
 y^a z^b x^c\qquad (a,b,c\geq0)
\]
and the presentation
\[
 zy=q^2yz,\qquad xz=q^2zx,\qquad xy=qyx+z.
\]
Eliminating $z$ gives exactly the two mixed cubic relations above.
Both $x^3$ and $y^3$ are central in this Ore extension: the relations
give $x^3y=yx^3$, $xy^3=y^3x$, and commutation with $z$ follows from
$q^3=1$. The quotient by $(x^3,y^3)$ consequently has the basis
\[
 y^a z^b x^c\qquad (0\leq a,c\leq2,\ b\geq0).
\]
This quotient is $A(kx+ky)$, so $z^3$ is nonzero.

Finally the substitutions $x\mapsto x+ty$ and $y\mapsto y+tx$ send
$z$ to $z+t(1-q)y^2$ and $z+t(1-q)x^2$, respectively. In the first
case $zy^2=qy^2z$, and in the second case $x^2z=qzx^2$.
The quantum binomial formula and $x^3=y^3=0$ show that both
substitutions fix $z^3$. A diagonal substitution
$(x,y)\mapsto(ux,vy)$ multiplies it by $(uv)^3$. Thus the line it
spans affords $(\det)^3$ under $\mathrm{GL}_2$.

For any larger $V$, take $x,y$ as the first two basis vectors. The
same vector is a highest-weight vector of weight $(3,3,0,\ldots)$,
and hence generates $\mathbf S_{(3,3)}V$. It remains nonzero because
the inclusion of the two-dimensional span is split by a linear
projection, and this splitting descends to $A$. Every positive-degree
primitive beyond degree one maps to zero in the Nichols algebra.
Theorem~\ref{c156-thm:relations} therefore places
this module in the degree-six minimal relation quotient.
\end{proof}

In rank two, $(xy-qyx)^3=0$ is the standard type-$A_2$
root-vector power relation; see \cite[Theorem~5.14]{c156-Angiono}.
The following theorem determines the entire degree-six quotient
as a polynomial functor.

\subsection{The exact degree-six relation quotient}

\begin{theorem}\label{entry35}\label{orig156-36}\label{c156-thm:q6}
Let $q$ be a primitive cube root. Then for every finite-dimensional
vector space $V$ over $k$,
\[
 \frac{\ker\Theta_6(V)}{\sum_{a+b=3}
       V^{\otimes a}\operatorname{Sym}^3(V)V^{\otimes b}}
 \cong \mathbf S_{(3,3)}V\oplus\bigwedge^6V.
\]
\end{theorem}

\begin{proof}
Proposition~\ref{c156-prop:cubic-generator} supplies $\mathbf S_{(3,3)}V$;
Proposition~\ref{c156-prop:alternating} supplies $\bigwedge^6V$. In the multilinear $S_6$ module
their dimensions are $5$ and $1$, so the new-relation quotient has
dimension at least six.

For the upper bound, use the integral cyclotomic ring
$\mathcal O=\mathbb Z[1/720,q]/(q^2+q+1)$. Reduction
modulo $q-8964$ and $10009$ is valid, since $8964$ has order three
in $\mathbb F_{10009}$ and all those denominators are invertible.
The first relation module has the flat model $\operatorname{Sym}^3$.
Its four placement spaces in a Specht representation are the images
of the ordinary averaging idempotents
\[
 e_i=\frac16\sum_{w\in S_{\{i,i+1,i+2\}}}\rho(w),
 \qquad 1\leq i\leq4.
\]
Let $E=(e_1\ e_2\ e_3\ e_4)$. Over either field, the sum of
the placement spaces is $\operatorname{im}E$, so its multiplicity
is $\operatorname{rank}E$. A nonzero
minor after reduction remains nonzero in characteristic zero, so
both $\operatorname{rank}\Theta_6$ and $\operatorname{rank}E$ can
only increase on passing to characteristic zero. Therefore
\[
 \dim Q_6^\lambda
 =f^\lambda-\operatorname{rank}\Theta_6^\lambda
               -\operatorname{rank}E^\lambda
 \leq f^\lambda-r_\lambda-s_\lambda,
\]
where the certified lower bounds $r_\lambda,s_\lambda$ are
\[
\begin{array}{c|r|r|r|r}
\lambda&f^\lambda&r_\lambda&s_\lambda&f^\lambda-r_\lambda-s_\lambda\\
\hline
(6)&1&0&1&0\\
(5,1)&5&0&5&0\\
(4,2)&9&1&8&0\\
(4,1,1)&10&1&9&0\\
(3,3)&5&1&3&1\\
(3,2,1)&16&8&8&0\\
(3,1,1,1)&10&6&4&0\\
(2,2,2)&5&5&0&0\\
(2,2,1,1)&9&9&0&0\\
(2,1,1,1,1)&5&5&0&0\\
(1^6)&1&0&0&1
\end{array}
\]
Only lower rank bounds, each exhibited by a nonzero minor, are needed;
no upper rank assertion is transferred from finite characteristic.
The last column bounds the characteristic-zero multiplicities by
one in shapes $(3,3)$ and $(1^6)$, and by zero in all other shapes.
The explicit lower bounds force equality. Schur--Weyl duality gives
the displayed formula for every $V$.
\end{proof}

For a vector space of dimension $r$, the hook formula gives
\[
 \dim Q_6(k^r)
 =\frac{r^2(r-1)(r+1)^2(r+2)}{144}+\binom r6.
\]
For $r=2,3,4,5,6$, these dimensions are $1,10,50,175,491$.

\subsection{Failure of primitive lifting}

\begin{proposition}\label{entry36}\label{orig156-37}\label{c156-prop:nonlifting}
For a primitive cube root and $\dim V\geq2$, the copy of $\mathbf S_{(3,3)}V$ in the
degree-six new-relation quotient is not in the image of
$\operatorname{Prim}(T(V))_6$. In particular the Nichols ideal is not
generated, as an ordinary two-sided ideal, by primitive elements of
the original tensor braided Hopf algebra.
\end{proposition}

\begin{proof}
Use the conventions
\[
 T_6=1+qs_5+q^2s_5s_4+\cdots+q^5s_5s_4s_3s_2s_1,
 \qquad U_6=w_0T_6w_0.
\]
Here $T_6$ is concatenation after the $(5,1)$ coproduct and $U_6$ is
concatenation after the $(1,5)$ coproduct. Their kernels are respectively
the simultaneous right and simultaneous left derivative kernels.
In particular every degree-six tensor primitive lies in
$\ker T_6\cap\ker U_6$.

The required containment in the old ideal can be checked over
$K=\mathbb Q[q]/(q^2+q+1)$ in a single five-dimensional Specht block.
For completeness, the following small exact calculation specifies the
basis and a nonzero minor. Order the standard tableaux of shape $(3,3)$
as
\[
 \begin{pmatrix}1&3&5\\2&4&6\end{pmatrix},\quad
 \begin{pmatrix}1&2&5\\3&4&6\end{pmatrix},\quad
 \begin{pmatrix}1&3&4\\2&5&6\end{pmatrix},\quad
 \begin{pmatrix}1&2&4\\3&5&6\end{pmatrix},\quad
 \begin{pmatrix}1&2&3\\4&5&6\end{pmatrix},
\]
and let $v_1,\ldots,v_5$ be the rational seminormal basis, with
\[
 s_i v_t=a_i(t)v_t+(1+a_i(t))v_{s_it},\qquad
 a_i(t)=\frac1{c_t(i+1)-c_t(i)},
\]
where $c_t(j)$ is column minus row and a nonstandard tableau vector
means zero. Substitution into the displayed formulas for $T_6,U_6$
shows that both fifth columns vanish. Rows $1,2,5$ of $T_6$ and row $5$
of $U_6$, restricted to columns $1,2,3,4$, form the matrix
\[
 M=\begin{pmatrix}
 9/4&-1/4&-1/4&1/4\\
 -3/4-3q/2&3/4-q/2&-1/4-q/2&1/4+q/2\\
 0&0&2+4q&2\\
 0&2+4q&0&2
 \end{pmatrix},
 \qquad \det M=36(1+q)\ne0.
\]
Consequently
\[
 \ker\begin{pmatrix}T_6\\U_6\end{pmatrix}=Kv_5.
\]
The first cubic averaging projector
$e_1=\frac16\sum_{w\in S_{\{1,2,3\}}}w$ fixes $v_5$, since
$s_1$ and $s_2$ fix its tableau. Thus
\[
 \ker T_6\cap\ker U_6\subseteq\operatorname{im}e_1
 \subseteq J_6^{(3,3)},\qquad J=(\operatorname{Sym}^3V).
\]
Every tensor-primitive vector of shape $(3,3)$ therefore dies modulo
the old ideal. Theorem~\ref{c156-thm:q6} supplies a
nonzero copy of that shape in $Q_6$, so this copy has no tensor-primitive
lift. The vector $z^3$ constructed above is a primitive in $A=T/J$;
the containment proves that its entire quotient summand has no
primitive lift to $T$.

Below degree six the full Nichols ideal is generated by $R_3$. Any
ordinary ideal generated by tensor primitives could add in degree six
only images of degree-six tensor primitives to that old ideal. It would
therefore miss the new $(3,3)$ summand, proving the final assertion.
\end{proof}

\begin{remark}[A conceptual check on the nonlifting calculation]
The one-dimensional multiplicity space found above has an intrinsic
source. The space $R_3=\operatorname{Sym}^3V$ consists of primitives,
and the braiding between two degree-three tensors is the ordinary
flip. Their commutators are therefore primitive. Concatenation embeds
the commutator space as $\bigwedge^2(\operatorname{Sym}^3V)$, and
\[
 \bigwedge^2(\operatorname{Sym}^3V)
 \cong\mathbf S_{(5,1)}V\oplus\mathbf S_{(3,3)}V.
\]
Hence the entire tensor-primitive $(3,3)$ multiplicity is already
accounted for by commutators of old cubic relations. Alternatively,
the nonzero stacked minor can be reduced modulo $10009$, where it
again bounds the characteristic-zero multiplicity by one; the old
commutator copy then forces the same conclusion.
\end{remark}

The need to take primitives successively in quotients is measured
by combinatorial rank. The two-dimensional scalar cubic case
already has combinatorial rank two by \cite[Example~7.4]{c156-Ardizzoni},
which records the Cartan-type result of Kharchenko and Andrade
\'Alvarez. The calculation above identifies the obstructing Schur
component inside the complete relation functor in arbitrary rank.

\subsection{The finite rank certificate}

The rank bounds in Theorem~\ref{c156-thm:q6} admit the following explicit
certificate. It also fixes the representation conventions for the
small calculation in Proposition~\ref{c156-prop:nonlifting}.
Order standard tableaux recursively by removing the largest entry
at a removable corner, scanning corners from the top row down, and
using the same order on each smaller shape. Use zero-based matrix
indices in the tables below. If $c_t(j)$ is the column minus the row of
$j$ in $t$, use the rational seminormal action
\begin{equation}\label{c156-eq:seminormal-certificate}
 s_iv_t=a_i(t)v_t+(1+a_i(t))v_{s_it},\qquad
 a_i(t)=\frac1{c_t(i+1)-c_t(i)},
\end{equation}
where a nonstandard tableau vector is zero. Construct
$\Theta_6=\Theta_5^{\rm first}T_6$ recursively from these matrices,
and form $E=(e_1\ e_2\ e_3\ e_4)$ as in the proof.
All entries belong to $\mathbb Z[1/720,q]/(q^2+q+1)$.
Reduce at $q=8964$ in $\mathbb F_{10009}$.

Every positive rank bound for $\Theta_6$ uses a principal minor.
The ordered index tuple $I$ and its determinant are
\begin{center}
\begin{tabular}{@{}c l r@{}}
\toprule
$\lambda$ & $I$ & $\det\overline\Theta_6[I,I]$\\
\midrule
$(4,2)$ & $(0)$ & 7506\\
$(4,1,1)$ & $(1)$ & 8910\\
$(3,3)$ & $(0)$ & 236\\
$(3,2,1)$ & $(0,1,2,3,4,5,6,11)$ & 6010\\
$(3,1,1,1)$ & $(0,1,2,3,5,6)$ & 5776\\
$(2,2,2)$ & $(0,1,2,3,4)$ & 7467\\
$(2,2,1,1)$ & $(0,1,2,3,4,5,6,7,8)$ & 7514\\
$(2,1,1,1,1)$ & $(0,1,2,3,4)$ & 1367\\
\bottomrule
\end{tabular}
\end{center}
The nonzero minors for $E$ use the following ordered row and column
tuples. Column indices refer to the concatenation of the four full
projector matrices, without deleting any zero columns.
\begin{center}
\footnotesize
\begin{tabular}{@{}c l l r@{}}
\toprule
$\lambda$ & Rows & Columns & $\det\overline E$\\
\midrule
$(6)$ & $(0)$ & $(0)$ & 1\\
$(5,1)$ & $(2,3,4,1,0)$ & $(2,3,4,5,10)$ & 3337\\
$(4,2)$ & $(4,7,8,3,5,1,6,0)$ & $(4,7,8,11,14,19,23,27)$ & 3089\\
$(4,1,1)$ & $(5,8,9,3,6,0,7,4,1)$ & $(5,8,9,13,16,20,26,30,32)$ & 5684\\
$(3,3)$ & $(4,2,1)$ & $(4,7,11)$ & 5561\\
$(3,2,1)$ & $(10,15,8,13,5,12,6,7)$ & $(10,15,24,29,37,44,49,50)$ & 4434\\
$(3,1,1,1)$ & $(9,7,4,5)$ & $(9,17,24,30)$ & 8526\\
\bottomrule
\end{tabular}
\end{center}
An omitted rank bound is zero and uses the empty minor of determinant
one. These tables provide all the lower bounds used in the proof.
The listed residues can be obtained by reducing the rational Coxeter
matrices and projectors before taking the indicated minors. The separate
five-dimensional calculation takes place over the cyclotomic field.

\section{Right constants and the degree-\texorpdfstring{$2d$}{2d} kernel}
The noncommutative Taylor method is classical: see Fr\o nsdal--Galindo
\cite[Lemma~1.6.3(c)]{c156-FG}, Kharchenko \cite{c156-Kharchenko03},
and Fang \cite[Lemma~4.2 and Theorem~4.4]{c156-Fang14}.
Freeness of the algebra of constants and its adjoint invariance
are also established in \cite{c156-Kharchenko03}.
We give the filtration and its associated graded explicitly, then use
the proved first-interval characters to obtain a uniform boundary identity.

\subsection{Conventions and the differential pairing}

Let $V$ be finite dimensional over a characteristic-zero field $\bk$,
and give $T=T(V)$ the braided tensor Hopf algebra structure with
braiding $q\,\mathrm{flip}$, where $q\ne0$. Write
\[
 I_m=\ker\Theta_m(q),\qquad I=\bigoplus_{m\ge2}I_m,
 \qquad B=T/I.
\]
No root-of-unity hypothesis is needed until Section~\ref{c156-qt:sec:boundary}.
For $\phi\in V^*$ put
\[
 \partial_\phi=(\mathrm{id}\otimes\phi)\Delta_{m-1,1}:T_m\longrightarrow T_{m-1}.
\]
For homogeneous $u,v$ the right derivative rule is
\begin{equation}\label{c156-qt:eq:leibniz}
 \partial_\phi(uv)=u\partial_\phi(v)+q^{\deg v}\partial_\phi(u)v.
\end{equation}
Let $C_0=\bk$ and $C_m=\bigcap_{\phi}\ker\partial_\phi$ for $m>0$.
Thus $C=\bigoplus_m C_m$ is a subalgebra. Write $\mathsf T_m$ for
the right-unshuffle operator, to distinguish it from the homogeneous
tensor space $T_m$; then $C_m=\ker\mathsf T_m$.

For a word $a=\phi_1\cdots\phi_k\in T_k(V^*)$ define
\begin{equation}\label{c156-qt:eq:ordering}
 D_a=\partial_{\phi_1}\circ\cdots\circ\partial_{\phi_k}.
\end{equation}
In particular, $\partial_{\phi_k}$ is applied first. On $T_k$ put
\[
 \beta_k(a,b)=D_a(b)
     =\langle a,\Theta_k(q)b\rangle.
\]
The last equality follows by iterating the coproduct into $k$ factors
of degree one; its matrix is the quantum symmetrizer. In degree two,
for example,
\[
 \partial_{\phi_1}\partial_{\phi_2}(xy)
 =\phi_1(x)\phi_2(y)+q\phi_1(y)\phi_2(x),
\]
which fixes the derivative ordering without a reversal ambiguity.

\begin{lemma}\label{entry37}\label{orig156-38}\label{c156-qt:lem:factor}
The operators $D_a$ factor through $B_k(V^*)$. The pairing $\beta_k$
induces a perfect pairing $B_k(V^*)\times B_k(V)\to\bk$.
For $m\ge k$ one has
\begin{equation}\label{c156-qt:eq:copair}
 D_a(x)=(\mathrm{id}\otimes\beta_k(a,-))\Delta_{m-k,k}(x).
\end{equation}
\end{lemma}
\begin{proof}
Coassociativity identifies the iterated degree-one coproduct on the
last $k$ tensorands with $\Theta_k$. This proves \eqref{c156-qt:eq:copair}.
The matrix of $\Theta_k$ is symmetric for the usual tensor pairing:
inversion preserves Coxeter length. Its left and right radicals are
therefore the respective degree-$k$ Nichols relation spaces. If
$a$ is in the left radical, \eqref{c156-qt:eq:copair} makes $D_a$ zero on
every $T_m$, not merely on $T_k$. Quotienting the two radicals gives
a perfect pairing between the finite-dimensional quotient spaces.
\end{proof}

\subsection{A natural filtration and a multiplication normal form}

For $-1\le k\le m$ set $F_{-1}T_m=0$ and
\[
 F_kT_m=\{x\in T_m:D_a(x)=0\text{ for every }a\in T_{k+1}(V^*)\}.
\]
Then $F_0T_m=C_m$ and $F_mT_m=T_m$.

\begin{theorem}[Quantum Taylor filtration]\label{entry38}\label{orig156-39}\label{c156-qt:thm:taylor}
There are natural isomorphisms
\begin{equation}\label{c156-qt:eq:graded}
 F_kT_m/F_{k-1}T_m\ \cong\ C_{m-k}\otimes B_k.
\end{equation}
If $\sigma:B\to T$ is any homogeneous linear section of the quotient
map, with $\sigma(1)=1$, multiplication gives an isomorphism of graded
vector spaces and left $C$-modules
\begin{equation}\label{c156-qt:eq:normalform}
 C\otimes B\longrightarrow T,\qquad c\otimes b\longmapsto c\sigma(b).
\end{equation}
The isomorphism \eqref{c156-qt:eq:normalform} depends on $\sigma$; the filtration
and associated graded isomorphisms do not.
\end{theorem}
\begin{proof}
For $x\in F_kT_m$ and $a\in T_k(V^*)$, the element $D_a(x)$ is in
$C_{m-k}$: applying one more right derivative gives a derivative of
order $k+1$. Lemma~\ref{c156-qt:lem:factor} makes the map $a\mapsto D_a(x)$ a
well-defined element of
\[
 \operatorname{Hom}(B_k(V^*),C_{m-k})
       \cong C_{m-k}\otimes B_k.
\]
Its kernel as a map on $F_kT_m$ is exactly $F_{k-1}T_m$.

For $c\in C$ all derivatives of $c\sigma(b)$ stay $c$ times the
corresponding derivatives of $\sigma(b)$, by \eqref{c156-qt:eq:leibniz}.
If $b\in B_k$, this product lies in $F_k$, and its order-$k$
derivative is
\[
 D_a(c\sigma(b))=c\,\beta_k(a,b).
\]
Hence every tensor $c\otimes b$ is attained. This proves
\eqref{c156-qt:eq:graded}.

Explicitly choose a basis $b_1,\ldots,b_t$ of $B_k$ and a
$\beta_k$-dual basis $a_1,\ldots,a_t$ of $B_k(V^*)$.
For $x\in F_kT_m$ the element
\[
 x-\sum_{j=1}^t D_{a_j}(x)\sigma(b_j)
\]
lies in $F_{k-1}T_m$. Repetition constructs \eqref{c156-qt:eq:normalform}.
For injectivity, in a nonzero proposed relation choose the largest
$k$ occurring among the right factors. Applying all order-$k$
derivatives isolates its coefficients via the perfect pairing;
they must all vanish. Descend on $k$.
\end{proof}

The construction is functorial under linear maps on $V$. In
characteristic zero it gives, without requiring a preferred section,
the all-degree polynomial-functor and multilinear-character identity
\begin{equation}\label{c156-qt:eq:allcharacter}
 \boxed{\ \mathbf T=\mathbf C\,\mathbf B,\qquad
      \mathbf C=\frac{1}{(1-p_1)\mathbf B}\ },
\end{equation}
where $\mathbf T=\sum_{m\ge0}p_1^m=(1-p_1)^{-1}$, and $\mathbf B$
and $\mathbf C$ are the completed Frobenius-character series of
$B_m$ and $C_m$. Products mean induction from the two symmetric groups.
For each fixed finite rank the same assertion is an ordinary graded,
or multigraded, Hilbert-series identity.

\begin{corollary}[Stable right ideals and constant lifts]\label{entry39}\label{orig156-40}\label{c156-qt:cor:stable}
Let $J\subseteq T$ be a graded right ideal stable under all right
derivatives. Under \eqref{c156-qt:eq:normalform},
\[
 J\cong(C\cap J)\otimes B.
\]
Every right constant of $T/J$ has a representative in $C$.
In particular, if $J\subseteq I$ agrees with $I$ below degree $n\ge1$,
then the natural map
\begin{equation}\label{c156-qt:eq:rightlift}
 C_n\longrightarrow I_n/J_n
\end{equation}
is surjective, with kernel $C_n\cap J_n$.
\end{corollary}
\begin{proof}
For $x\in J$, every coefficient $D_{a_j}(x)$ in the reconstruction
belongs to $C\cap J$. Each reconstructed product stays in $J$ because
$J$ is a right ideal. This proves the restricted normal form.
If a class is a right constant in $T/J$, use its normal form and
take the largest positive right-factor degree $k$. Its order-$k$
derivatives show that every coefficient in that degree belongs to
$C\cap J$; remove these terms and descend. Only a constant
representative remains.
For the final assertion, the right derivatives of an element of
$I_n$ lie in $I_{n-1}=J_{n-1}$, so its quotient class is a right
constant. The kernel statement is immediate.
\end{proof}

\begin{remark}[Relation to primitive lifting]
Surjectivity in \eqref{c156-qt:eq:rightlift} asserts a lift killed by all
right derivatives. It does not assert a lift killed on both sides.
The nonlifting theorem above for the new $(3,3)$ component at a cubic
root is consequently consistent with this normal form.
\end{remark}

\subsection{Free constants and minimal right-ideal generators}

The normal form also describes the minimal generators of the
right-constant algebra. Put $C_+=\bigoplus_{m>0}C_m$.

\begin{proposition}\label{entry40}\label{orig156-41}\label{c156-qt:prop:free}
There is a natural isomorphism
\[
 C_+/C_+^2\ \cong\ I/(IT_{>0}).
\]
Any homogeneous section $G\subseteq C_+$ of $C_+/C_+^2$ freely
generates the associative algebra $C$. Let $\mathbf G$ denote the
character series of the canonical quotient $C_+/C_+^2$, independently
of this choice of section. Then
\[
 \mathbf G=1-(1-p_1)\mathbf B.
\]
\end{proposition}
\begin{proof}
Positive constants lie in $I$, because a full derivative pairing
annihilates them. Applying the quotient $T\to B$ to the normal form
shows $I=C_+\sigma(B)=C_+T$.
Let $P:T\to C$ be projection to the right-factor degree-zero term
of \eqref{c156-qt:eq:normalform}. It is left $C$-linear and maps $T_{>0}$
into $C_+$. Therefore
\[
 C\cap(IT_{>0})=C_+^2:
\]
one inclusion follows by applying $P$ to sums $\sum c_i t_i$ with
$c_i\in C_+$ and $t_i\in T_{>0}$, and the reverse inclusion is
immediate. This proves the displayed natural isomorphism.

A homogeneous lift of a basis of $I/(IT_{>0})$ freely generates
$I$ as a right $T$-module. Here is the elementary argument specific
to a tensor algebra. Surjectivity follows by induction on degree.
In a putative homogeneous relation among the lifted generators,
reduce modulo $IT_{>0}$ to remove all constant right coefficients.
Write the remaining coefficients uniquely by their last letters.
The injectivity of concatenation $T\otimes V\to T_{>0}$ reduces the
relation to relations of smaller degree. Induction gives injectivity.
Thus multiplication $G\otimes T\to I$ is injective. Since $G$
generates $C$ modulo $C_+^2$, it generates $C$ by degree induction;
the same injectivity, applied to the first $G$ factor, proves that
the resulting map from the free algebra $T(G)$ is injective.
Finally $\mathbf C=(1-\mathbf G)^{-1}$ and
\eqref{c156-qt:eq:allcharacter} give the formula for $\mathbf G$.
\end{proof}

\subsection{The degree-\texorpdfstring{$2d$}{2d} kernel identity}\label{c156-qt:sec:boundary}

Now let $q$ have primitive prime-power order $d\ge3$ and use Theorems~\ref{c156-thm:smith} and \ref{c156-thm:relations}. Write
\[
 A=\ch R_d,\qquad R_d=I_d=C_d,
 \qquad D_0=\ch\Ind_{\PGL_2(\mathbb F_d)}^{S_{d+1}}\St_d,
\]
and set $J_0=p_1^dA$, $D=p_1^{d-1}D_0$. The new notation $J_0$
is a character, not the old-relation ideal.

\begin{theorem}[Uniform boundary kernel identity]\label{entry41}\label{orig156-42}\label{c156-qt:thm:boundary}
At degree $2d$,
\begin{equation}\label{c156-qt:eq:boundary}
 \boxed{\quad
 \ch\ker\Theta_{2d}
 =J_0+(d-1)D+\ch\ker\mathsf T_{2d}-A^2.
 \quad}
\end{equation}
This holds as an equality of multilinear $S_{2d}$ characters and of
the associated polynomial functors in every finite generating rank.
\end{theorem}
\begin{proof}
The first-interval results give
\[
 C_m=0\ (1\le m<d),\qquad \ch C_d=A,
 \qquad \ch C_m=p_1^{m-d-1}D_0\ (d<m<2d),
\]
and $\ch B_m=p_1^m$ for $m<d$, while
$\ch B_d=p_1^d-A$. The coefficient of degree $2d$ in
$\mathbf T=\mathbf C\mathbf B$ is therefore
\[
 p_1^{2d}
 =\ch B_{2d}+\ch C_{2d}
       +A(p_1^d-A)
       +\sum_{m=d+1}^{2d-1}
          p_1^{m-d-1}D_0\,p_1^{2d-m}.
\]
The sum has $d-1$ terms, each equal to $D$. Rearranging and using
$\ch I_{2d}=p_1^{2d}-\ch B_{2d}$ proves \eqref{c156-qt:eq:boundary}.
\end{proof}

\begin{corollary}[An actual boundary exact sequence]\label{entry42}\label{orig156-43}
Let $G_{2d}=I_{2d}/(I_{2d-1}V)$ be the minimal right-ideal generator
space in degree $2d$. There is a natural exact sequence
\[
 0\longrightarrow R_d\otimes R_d
   \xrightarrow{\,\mathrm{concatenation}\,}C_{2d}
   \longrightarrow G_{2d}\longrightarrow0.
\]
If $J=(R_d)$ and $Q_{2d}=I_{2d}/J_{2d}$, every element of $Q_{2d}$
admits a right-constant lift.
\end{corollary}
\begin{proof}
In degree $2d$, the product space $C_+^2$ is precisely
$C_dC_d=R_dR_d$, and concatenation of two degree-$d$ tensors is
injective. Also $(IT_{>0})_{2d}=I_{2d-1}V$, by successively taking
the last letter of each positive right factor. Proposition~\ref{c156-qt:prop:free}
gives the exact sequence. The last assertion is
Corollary~\ref{c156-qt:cor:stable}, since $J$ is derivative-stable and the
first-interval theorem gives $J_m=I_m$ for $m<2d$.
\end{proof}

\section{Old adjoints and the first boundary Smith layer}

\subsection{Setup and exact-exponent layers}

Work over a characteristic-zero field containing a primitive prime-power
$d$th root $q$, with $d\ge3$. Put $n=2d$, and let $T=T(V)$ have scalar
braiding $q\,\mathrm{flip}$. Use $\mathsf T_m$ for the right-unshuffle
operator, $C_m=\ker\mathsf T_m$ for the right constants, and
\[
 R=\ker\Theta_d=C_d,\qquad J=(R),\qquad
 I_m=\ker\Theta_m,\qquad Q=I_n/J_n.
\]
All tensor spaces refer to the fixed vector space $V$.
The first-interval theorem gives $I_m=J_m$ for $m<n$,
$C_m=0$ for $0<m<d$, exponent one for every positive Smith factor
of $\mathsf T_d$, and exponent two for every positive Smith factor
of $\mathsf T_m$ when $d<m<n$.

Set $t=q+\pi$ and work over $\mathcal O=\bk[[\pi]]$; negative
powers of $t$ are units. For any generically invertible polynomial
matrix $M(t)$ define
\[
 K_j(M)=\{p\in\ker M(q):\exists\widetilde p(t)\equiv p\pmod\pi,
                         \ M(t)\widetilde p(t)\in\pi^j\mathcal O^N\}.
\]
Thus $K_1(M)=\ker M(q)$ and the exact exponent-one layer is
$E_1(M)=K_1(M)/K_2(M)$. Write $K_2=K_2(\mathsf T_n)$ below.
The first interval says $K_2(\mathsf T_d)=0$ and
$K_2(\mathsf T_m)=C_m$ for $d<m<n$.

For a homogeneous right constant $c$ of degree $m$ and $x\in V$ put
\begin{equation}\label{c156-bj:eq:adjoint}
 \alpha_x(c)=cx-q^{-m}xc.
\end{equation}
Define the old-adjoint subspace at the boundary by
\[
 L=\operatorname{span}\{\alpha_x(c):c\in C_{n-1},\ x\in V\}
       \subseteq C_n.
\]
All spaces and maps used below are natural in $V$.

\subsection{The old constants and their products}

We use Theorem~\ref{c156-qt:thm:taylor}:
for any homogeneous section $\sigma:B=T/I\to T$ with $\sigma(1)=1$,
\[
 C\otimes B\longrightarrow T,\qquad c\otimes b\longmapsto c\sigma(b)
\]
is an isomorphism. Its projection $P_C:T\to C$ onto right-factor
degree zero is homogeneous and left $C$-linear. It restricts to
every derivative-stable right ideal, and therefore $C_n\to Q$ is
surjective.

\begin{lemma}\label{entry43}\label{orig156-44}\label{c156-bj:lem:old}
At degree $n=2d$,
\begin{equation}\label{c156-bj:eq:old}
 C_n\cap J_n=L+RR.
\end{equation}
Here $RR$ denotes concatenation of $R\otimes R$ inside $T_n$.
\end{lemma}
\begin{proof}
The derivative rule gives, for all homogeneous $c$,
\begin{equation}\label{c156-bj:eq:adjoint-derivative}
 \partial_\phi\bigl(cx-q^{-m}xc\bigr)
 =q\,\partial_\phi(c)x-q^{-m}x\partial_\phi(c).
\end{equation}
Let $W$ be the span of all iterated $\alpha$-adjoints of elements
of $R$, including adjoint length zero. Equation
\eqref{c156-bj:eq:adjoint-derivative} gives $W\subseteq C\cap J$.
The right ideal $WT$ is also a left ideal: for $w\in W_m$,
\[
 xw=q^m\bigl(wx-\alpha_x(w)\bigr)\in WT.
\]
Consequently $WT=J$. Apply the Taylor projection to obtain
\[
 C\cap J=P_C(J)=P_C(WT)=WC.
\]
Both $W$ and $C_{>0}$ begin in degree $d$, and $W_d=C_d=R$.
It follows that $(C\cap J)_m=W_m$ for $m<2d$. In particular
$W_{n-1}=C_{n-1}$, because $I_{n-1}=J_{n-1}$ and all positive
constants belong to $I$. Thus $W_n=L$, and the only additional
product term in $(WC)_n$ is $W_dC_d=RR$.
\end{proof}

\subsection{Second-order lifts and the middle coproduct}

\begin{lemma}\label{entry44}\label{orig156-45}\label{c156-bj:lem:coproduct}
For $m\ge d$ one has
\begin{equation}\label{c156-bj:eq:middle-vanish}
 \Delta_{m-d,d}\bigl(K_2(\mathsf T_m)\bigr)=0.
\end{equation}
Moreover $L\subseteq K_2$ and $\Delta_{d,d}(L)=0$.
\end{lemma}
\begin{proof}
Let $\widetilde c(t)$ be a lift with all right derivatives divisible
by $\pi^2$. Coassociativity of the coproduct, or equivalently the
coderivative identity, gives
\[
 (\mathrm{id}\otimes\mathsf T_d(t))
       \Delta^{(t)}_{m-d,d}(\widetilde c(t))\in\pi^2(T_{m-d}\otimes T_d).
\]
Since $\mathsf T_d(t)^{-1}$ has pole at most one, the displayed
coproduct is divisible by $\pi$. Reduction proves
\eqref{c156-bj:eq:middle-vanish}.

Every $c\in C_{n-1}$ has a right-constant lift to order two by the
first-interval theorem. Formula \eqref{c156-bj:eq:adjoint-derivative} holds
over $\mathcal O$ with $q$ replaced by $t$. Applying it to the lift
shows that $\widetilde c(t)x-t^{-(n-1)}x\widetilde c(t)$ is also a
right-constant lift to order two. Hence $L\subseteq K_2$.
The last assertion is \eqref{c156-bj:eq:middle-vanish} with $m=n$.
\end{proof}

\begin{lemma}\label{entry45}\label{orig156-46}\label{c156-bj:lem:intersection}
One has
\[
 L\cap RR=\bigwedge^2R
       =\operatorname{span}\{rs-sr:r,s\in R\}.
\]
\end{lemma}
\begin{proof}
The braiding between degree-$d$ primitives is the ordinary flip,
since $q^{d^2}=1$. Thus, under the injective concatenation
$R\otimes R\to T_{2d}$,
\[
 \Delta_{d,d}(rs)=r\otimes s+s\otimes r.
\]
Lemma~\ref{c156-bj:lem:coproduct} shows that $L\cap RR$ is contained in
the antisymmetric tensors.

For the reverse inclusion, consider the scalar braided tensor Hopf
algebra with inverse parameter $q^{-1}$. Its degree-$d$ first
relation space is again $R$, because
\[
 \Theta_d(q^{-1})=q^{-d(d-1)/2}w_0\Theta_d(q).
\]
There are no smaller relations for this inverse parameter, so $R$
again consists of primitives. Its braided right adjoint action on
a homogeneous $c$ is
\[
 c\mathbin{\triangleleft}u
 =\sum q^{-|c||u_{(1)}|}S^{-}(u_{(1)})\,c\,u_{(2)}.
\]
For a letter this is exactly $c\triangleleft x=\alpha_x(c)$.
The Hopf identities show that
$c\triangleleft(uv)=(c\triangleleft u)\triangleleft v$.
Indeed, put $z=q^{-1}$. Expanding $\Delta(uv)$ contributes
$z^{|u_{(2)}||v_{(1)}|}$ and the braided antipode contributes
$z^{|u_{(1)}||v_{(1)}|}$; the total coefficient is
$z^{|c||u_{(1)}|+(|c|+|u|)|v_{(1)}|}$, exactly the coefficient
in the iterated right action. Thus the action of a word is the
iterated adjoint already used.
For a primitive $s\in R$ and $r\in R$, the formula reduces to
\[
 r\triangleleft s=rs-q^{-d^2}sr=rs-sr.
\]
It is an adjoint of length $d$, hence lies in $W_{2d}=L$.
\end{proof}

\begin{theorem}[Boundary quotient by old adjoints]\label{entry46}\label{orig156-47}\label{c156-bj:thm:adjoint-quotient}
There is a natural exact sequence
\begin{equation}\label{c156-bj:eq:constant-sequence}
 0\longrightarrow\Sym^2R\longrightarrow C_n/L
        \longrightarrow Q\longrightarrow0,
\end{equation}
where the left map is symmetric multiplication and the right map
is passage modulo $J_n$.
\end{theorem}
\begin{proof}
The Taylor normal form gives surjectivity $C_n\to Q$.
Lemmas~\ref{c156-bj:lem:old} and \ref{c156-bj:lem:intersection} identify its kernel
after quotienting by $L$ as $RR/(L\cap RR)=\Sym^2R$.
\end{proof}

\subsection{The actual first Smith layer}

\begin{theorem}\label{entry47}\label{orig156-48}\label{c156-bj:thm:first-layer}
The following equalities and exact sequences hold:
\begin{align}
 K_2\cap J_n&=L,\label{c156-bj:eq:K2-old}\\
 \mathcal H:=K_2/L&\ \hookrightarrow\ Q,\label{c156-bj:eq:obstruction}\\
 0\longrightarrow\Sym^2R&\longrightarrow E_1(\mathsf T_n)
      \longrightarrow Q/\mathcal H\longrightarrow0.\label{c156-bj:eq:first-layer}
\end{align}
Consequently
\[
 \ch E_1(\mathsf T_{2d})
       =h_2[\ch R]+\ch Q-\ch\mathcal H.
\]
The conjectured identity $\ch E_1(\mathsf T_{2d})=h_2[\ch R]+\ch Q$
is equivalent to the vanishing of the concretely defined subspace
$\mathcal H=K_2/L$.
\end{theorem}
\begin{proof}
If $p\in K_2\cap J_n$, then $p\in C_n\cap J_n=L+RR$.
Write $p=\ell+u$ with $\ell\in L$, $u\in RR$.
Both $p$ and $\ell$ have zero $(d,d)$ coproduct. Thus $u$ is
antisymmetric and belongs to $L$ by Lemma~\ref{c156-bj:lem:intersection}.
The reverse inclusion in \eqref{c156-bj:eq:K2-old} is already proved.
This gives \eqref{c156-bj:eq:obstruction}. Quotient
\eqref{c156-bj:eq:constant-sequence} by $K_2/L$; its intersection with
the symmetric-product kernel is zero by \eqref{c156-bj:eq:K2-old}.
Since $C_n/K_2=E_1(\mathsf T_n)$, this is \eqref{c156-bj:eq:first-layer}.
\end{proof}

\subsection{A new tensor primitive cannot have a second-order lift}

The next argument does not require the prime-power hypothesis or the
first-interval theorem. It explains a restriction on $\mathcal H$.

\begin{proposition}[Infinitesimal antipode obstruction]\label{entry48}\label{orig156-49}\label{c156-bj:prop:primitive}
Let $q\ne0$ have $q^{m(m-1)}=1$, with $m\ge2$, over a
characteristic-zero field. Let $J$ be a graded Hopf ideal containing
every positive right constant of degree less than $m$.
If
\[
 p\in\Prim(T)_m\cap K_2(\mathsf T_m),
\]
then $p\in J_m$.
\end{proposition}
\begin{proof}
Choose a lift $\widetilde p(t)=p+\pi p_1+O(\pi^2)$ annihilated by
all right derivatives modulo $\pi^2$. Since $p$ is primitive,
every proper coproduct component has the form
\[
 \Delta^{(t)}_{a,b}(\widetilde p(t))=\pi z_{a,b}+O(\pi^2),
                    \qquad a,b>0.
\]
Coassociativity and the right-constant condition imply
$(\mathrm{id}\otimes\mathsf T_b(q))z_{a,b}=0$. Hence
$z_{a,b}\in T_a\otimes C_b$, with $C_b\subseteq J_b$.
The antipode axiom now gives
\[
 S_t\widetilde p(t)+\widetilde p(t)
  =-\sum_{a,b>0}\mathrm{mult}(S_t\otimes\mathrm{id})
                   \Delta^{(t)}_{a,b}(\widetilde p(t))
  =\pi h+O(\pi^2),\qquad h\in J_m.
\]
Put $N=m(m-1)/2$. On degree $m$ the tensor antipode is
\[
 S_t=(-1)^m t^Nw_0,\qquad
 S_q^2=1,\qquad \left.\frac{dS_t}{dt}\right|_{t=q}=\frac NqS_q.
\]
Since $S_qp=-p$, comparison of coefficients gives
\[
 h=(S_q+1)p_1-\frac Nq p.
\]
The ideal $J_m$ is stable under $S_q$. Apply $(1-S_q)/2$:
\[
 -\frac Nq p\in J_m.
\]
The scalar $N/q$ is nonzero in characteristic zero, which proves
the assertion.
\end{proof}

\begin{corollary}[The surviving primitive part]\label{entry49}\label{orig156-50}
At the prime-power boundary $n=2d$, let
\[
 Q_{\mathrm{prim}}=\operatorname{im}(\Prim(T)_n\longrightarrow Q).
\]
Then $\mathcal H\cap Q_{\mathrm{prim}}=0$, and the first shuffle
layer contains a natural copy of
\[
 \Sym^2R\ \oplus\ Q_{\mathrm{prim}}.
\]
In particular, for odd $d$, its alternating new-generator summand
$\bigwedge^{2d}V$ survives in the exact exponent-one layer.
\end{corollary}
\begin{proof}
An old tensor primitive belongs to $C_n\cap J_n=L+RR$, and its
middle coproduct vanishes. Therefore it belongs to $L\subseteq K_2$.
This makes the map from $Q_{\mathrm{prim}}$ to $C_n/K_2$ well-defined.
Proposition~\ref{c156-bj:prop:primitive} makes it injective. Its intersection
with the symmetric-product image is zero: if a primitive is congruent
to a symmetric product modulo $K_2$, applying $\Delta_{d,d}$ kills
the primitive and $K_2$, while it is twice the symmetric tensor on
the product. Finally, suppose a primitive $p$ and $k\in K_2$
have the same class in $Q$. Then $j=p-k\in C_n\cap J_n$ has
zero middle coproduct. The decomposition $C_n\cap J_n=L+RR$
and Lemma~\ref{c156-bj:lem:intersection} give $j\in L$. Therefore
$p=k+j\in K_2$, and Proposition~\ref{c156-bj:prop:primitive} makes its
class in $Q$ zero. This proves $\mathcal H\cap Q_{\mathrm{prim}}=0$.
\end{proof}

\subsection{The alternating middle-coproduct obstruction}

\begin{proposition}\label{entry50}\label{orig156-51}\label{c156-bj:prop:middle-map}
The middle coproduct of a boundary right constant lies in
$R\otimes R$. Antisymmetrization therefore induces a natural map
\[
 \psi:Q\longrightarrow\bigwedge^2R,\qquad
 \psi([c])=\frac{1-\tau}{2}\Delta_{d,d}(c),
\]
where $c\in C_n$ is any right-constant lift and $\tau$ is the
ordinary interchange of the two degree-$d$ factors. Equivalently,
the same formula may be evaluated on any representative in $I_n$.
One has
\[
 \mathcal H\subseteq\ker\psi,
 \qquad Q_{\mathrm{prim}}\subseteq\ker\psi.
\]
\end{proposition}
\begin{proof}
Right constancy and coassociativity imply
$\Delta_{a,b}(C_n)\subseteq T_a\otimes C_b$ for every $a,b>0$.
In particular $\Delta_{d,d}(C_n)\subseteq T_d\otimes R$.
Coassociativity also gives
\[
 (\Delta_{d-1,1}\otimes\mathrm{id})\Delta_{d,d}(c)
 =(\mathrm{id}\otimes\Delta_{1,d})\Delta_{d-1,d+1}(c)=0:
\]
the right factor of the last coproduct belongs to $C_{d+1}$,
which is primitive. To see the latter directly, the first-interval
equality $C_{d+1}=K_2(\mathsf T_{d+1})$ and
Lemma~\ref{c156-bj:lem:coproduct} kill $\Delta_{1,d}(C_{d+1})$;
every other proper component has positive right degree less than
$d$, and so vanishes by the absence of smaller constants.
Thus the first factor of $\Delta_{d,d}(c)$ is in $C_d=R$.

In fact the middle coproduct is symmetric on all of $J_n$.
For a spanning element $u r v$ with $r\in R$ and
$|u|+|v|=d$, primitivity of $r$ gives
\[
 \Delta_{d,d}(urv)
 =q^{d|u|}r\otimes uv+q^{d|v|}uv\otimes r
 =r\otimes uv+uv\otimes r.
\]
There are only these two terms: the degree-$d$ primitive occupies
one whole side of the middle coproduct. Hence antisymmetrization
vanishes on $J_n$. The existence of right-constant lifts shows
that its value on any representative in $I_n$ belongs to
$\bigwedge^2R$, and proves well-definedness.
Lemma~\ref{c156-bj:lem:coproduct} kills the middle
coproduct on $K_2$, and every proper coproduct of a tensor
primitive vanishes. These give the two stated inclusions.
\end{proof}

\section{Complete Smith forms at the cubic boundary}

\subsection{Statement and structural inputs}

Let $\bk$ have characteristic zero, let $q^2+q+1=0$, and let
$T=T(V)$ have scalar braiding $q\,\mathrm{flip}$ for a finite-dimensional
vector space $V$. Put
\[
 R=\ker\Theta_3=\Sym^3V,\quad J=(R),\quad
 I_m=\ker\Theta_m,\quad Q=I_6/J_6,
 \quad C_m=\ker\mathsf T_m,
\]
where $\mathsf T_m$ is the right-unshuffle operator.
Let $K_2=K_2(\mathsf T_6)$ denote the reductions of right-constant
lifts modulo $(t-q)^2$, and put
\[
 L=\operatorname{span}\{cx-q^{-5}xc:c\in C_5,\ x\in V\}.
\]
Theorems~\ref{c156-bj:thm:adjoint-quotient} and \ref{c156-bj:thm:first-layer},
Lemma~\ref{c156-bj:lem:coproduct}, and Proposition~\ref{c156-bj:prop:primitive}
give the following structural inputs:
\begin{align}
 C_6\cap J_6&=L+RR,& L\cap RR&=\bigwedge^2R,\label{c156-cu:eq:old}\\
 L&\subseteq K_2,& \Delta_{3,3}(K_2)&=0,\label{c156-cu:eq:jets}\\
 \mathcal H=K_2/L&\hookrightarrow Q,&
 \mathcal H\cap Q_{\mathrm{prim}}&=0,\label{c156-cu:eq:H}
\end{align}
where $Q_{\mathrm{prim}}=\im(\Prim(T)_6\to Q)$. It also gives
\begin{equation}\label{c156-cu:eq:E1}
 0\longrightarrow\Sym^2R\longrightarrow E_1(\mathsf T_6)
      \longrightarrow Q/\mathcal H\longrightarrow0.
\end{equation}
Theorem~\ref{c156-thm:q6} gives
\begin{equation}\label{c156-cu:eq:Q}
 Q\cong S_{(3,3)}V\oplus\bigwedge^6V,
\end{equation}
and the alternating summand has tensor-primitive representatives.
The nonlifting assertion for the other summand is not assumed below.

\begin{theorem}\label{entry51}\label{orig156-53}\label{c156-cu:thm:main}
For every finite-dimensional $V$ one has
\[
 K_2(\mathsf T_6)=L,
 \qquad
 E_1(\mathsf T_6)
   \cong\Sym^2(\Sym^3V)\oplus S_{(3,3)}V\oplus\bigwedge^6V.
\]
Equivalently its multilinear Frobenius character is
\[
 \boxed{\ \ch E_1(\mathsf T_6)=s_{(6)}+s_{(4,2)}
                      +s_{(3,3)}+s_{(1^6)}\ }.
\]
Moreover the alternating middle coproduct gives a natural exact sequence
\[
 0\longrightarrow\bigwedge^6V\longrightarrow Q
   \xrightarrow{\ \psi\ }S_{(3,3)}V\longrightarrow0,
\]
where the last term is the $S_{(3,3)}$ submodule of
$\bigwedge^2(\Sym^3V)$. In particular
$Q_{\mathrm{prim}}=\bigwedge^6V$.
\end{theorem}

\subsection{The middle-coproduct map}

Proposition~\ref{c156-bj:prop:middle-map} proves that $\Delta_{3,3}(C_6)\subseteq R\otimes R$.
For completeness, right constancy gives
$\Delta_{a,b}(C_6)\subseteq T_a\otimes C_b$. Thus the middle image
lies in $T_3\otimes R$. Applying $\Delta_{2,1}$ to its first factor
equals applying $\Delta_{1,3}$ to the $C_4$ factor of
$\Delta_{2,4}(C_6)$. This vanishes, because $C_4$ is primitive.
Hence the first factor also belongs to $R$.

For $r\in R$ and homogeneous $u,v$ with $|u|+|v|=3$,
primitivity and $q^3=1$ give
\begin{equation}\label{c156-cu:eq:old-middle}
 \Delta_{3,3}(urv)
 =q^{3|u|}r\otimes uv+q^{3|v|}uv\otimes r
 =r\otimes uv+uv\otimes r.
\end{equation}
The two displayed terms are the only possibilities: the degree-three
primitive occupies one whole side of the middle coproduct.
Therefore antisymmetrization kills all of $J_6$.
Since every class in $Q$ has a right-constant lift, the formula
\begin{equation}\label{c156-cu:eq:psi}
 \psi([f])=\frac{1-\tau}{2}\Delta_{3,3}(f),\qquad f\in I_6,
\end{equation}
defines a natural map $Q\to\bigwedge^2R$; it may be evaluated on
any representative, even one that is not itself right constant.
Equations~\eqref{c156-cu:eq:jets} show $\mathcal H\subseteq\ker\psi$,
and every tensor primitive also maps to zero.

\subsection{An analytic nonzero witness}

Take two independent letters $x,y$ and let $z=xy-qyx$.
The proof of Theorem~\ref{c156-thm:q6} establishes $z^3\in I_6$;
its class generates $Q(\bk x+\bk y)$, the degree-six
root-vector cube of the rank-two Nichols algebra of Cartan type $A_2$.
This is the familiar rank-two relation of \cite[Theorem~5.14]{c156-Angiono},
used here to evaluate
the natural map~\eqref{c156-cu:eq:psi}.

Directly in the braided tensor algebra,
\[
 \Delta z=z\otimes1+1\otimes z+(1-q^2)x\otimes y.
\]
The coefficient of $x^3\otimes y^3$ in $\Delta(z^3)$ comes only
from taking the last term in all three factors. Braided multiplication
gives the scalar $q^{1+2}=q^3=1$, so
\[
 [x^3\otimes y^3]\Delta(z^3)=(1-q^2)^3,
 \qquad [y^3\otimes x^3]\Delta(z^3)=0.
\]
The second equality follows because there is no $y\otimes x$ term
in $\Delta z$. Consequently
\[
 [x^3\otimes y^3]\psi([z^3])=\frac{(1-q^2)^3}{2}\ne0.
\]
This is an exact calculation in characteristic zero at either primitive
cubic root, with no rank computation or numerical approximation.

\subsection{Completion of the proof and consequences}

\begin{proof}[Proof of Theorem~\ref{c156-cu:thm:main}]
In characteristic zero,
\[
 \bigwedge^2(\Sym^3V)=S_{(5,1)}V\oplus S_{(3,3)}V.
\]
By~\eqref{c156-cu:eq:Q} the only possible nonzero irreducible image of $\psi$
is its $S_{(3,3)}$ summand. The rank-two calculation proves that
this map is nonzero, and hence injective on that irreducible
polynomial functor. Thus
\[
 \ker\psi=\bigwedge^6V=Q_{\mathrm{prim}}.
\]
Here the second equality uses the known alternating primitive
representatives for one inclusion and $Q_{\mathrm{prim}}\subseteq
\ker\psi$ for the other. Since
$\mathcal H\subseteq\ker\psi$ and
$\mathcal H\cap Q_{\mathrm{prim}}=0$ by~\eqref{c156-cu:eq:H}, one has
$\mathcal H=0$. Equation~\eqref{c156-cu:eq:E1} now proves the first-layer
formula. Semisimplicity of homogeneous polynomial functors in
characteristic zero permits the stated direct-sum form, and
$\Sym^2(\Sym^3V)=S_{(6)}V\oplus S_{(4,2)}V$ gives its Schur expansion.
All constructions are natural, so this establishes the result in
every generating rank; summands with too many rows vanish on
specialization.
\end{proof}

\begin{corollary}\label{entry52}\label{orig156-54}\label{c156-cu:cor:kernel}
In characteristic zero at a cubic root,
\[
 \ker(\Delta_{3,3}|C_6)=L+\Prim(T)_6,
 \qquad
 \im(\Delta_{3,3}|C_6)=\Sym^2R\oplus S_{(3,3)}V
                         \ \subseteq R\otimes R.
\]
The $S_{(3,3)}$ new-relation summand has no tensor-primitive lift.
\end{corollary}
\begin{proof}
For a middle-kernel constant $c$, Theorem~\ref{c156-cu:thm:main} makes
its class in $Q$ primitive. Choose a tensor-primitive representative
$p$ of that class. Then $c-p\in C_6\cap J_6=L+RR$ and has zero
middle coproduct. On $RR$ the middle coproduct is $1+\tau$,
so its kernel is $\bigwedge^2R\subseteq L$ by~\eqref{c156-cu:eq:old}.
Thus $c\in L+\Prim(T)_6$. The reverse inclusion is immediate.
The image contains all symmetric tensors by symmetric products
of elements of $R$, and its alternating projection is exactly
$S_{(3,3)}V$ by Theorem~\ref{c156-cu:thm:main}. Subtracting symmetric
products realizes this alternating image itself and gives the
displayed direct sum. Finally every tensor primitive has zero
middle coproduct, whereas $\psi$ is injective on the
$S_{(3,3)}$ new-relation summand.
\end{proof}

\subsection{The complete cubic shuffle profile}

The first-layer theorem, together with the exact degree-six rank
certificate in Theorem~\ref{c156-thm:q6} and determinant character, fixes all shuffle layers.
This deduction uses the exact rank certificate from the proof of
the cubic quotient theorem, rather than an unqualified transfer
of modular kernel dimensions.

\begin{corollary}\label{entry53}\label{orig156-55}\label{c156-cu:cor:full-shuffle}
At a primitive cubic root the exact positive Smith layers of
$\mathsf T_6$ have characters
\begin{align*}
 \ch E_1&=s_{(6)}+s_{(4,2)}+s_{(3,3)}+s_{(1^6)},\\
 \ch E_2&=s_{(5,1)}+s_{(4,2)}+s_{(4,1,1)}+s_{(3,3)}
                  +s_{(3,2,1)}+s_{(3,1,1,1)},\\
 \ch E_3&=s_{(4,1,1)}+s_{(3,2,1)},
 \qquad E_j=0\quad(j\ge4).
\end{align*}
Their multilinear dimensions are respectively $16,55,26$;
the nonsingular layer has dimension $623$.
\end{corollary}
\begin{proof}
For each Specht shape $\lambda$, the proof of Theorem~\ref{c156-thm:q6} for
$Q=S_{(3,3)}\oplus\bigwedge^6$ gives separate certified lower
bounds $r_\lambda,s_\lambda$ for
$\operatorname{rank}\Theta_6^\lambda$ and
$\operatorname{rank}J_6^\lambda$. The explicit quotient families
saturate their sum:
\[
 \dim Q^\lambda=f^\lambda-r_\lambda-s_\lambda.
\]
Neither rank can exceed its lower bound without contradicting
this equality. Thus both ranks equal their certified bounds in
characteristic zero. The resulting relation character is
\[
 \ch I_6=s_{(6)}+5s_{(5,1)}+8s_{(4,2)}+9s_{(4,1,1)}
       +4s_{(3,3)}+8s_{(3,2,1)}+4s_{(3,1,1,1)}+s_{(1^6)}.
\]
Put $D=p_1^2s_{(3,1)}$; here $\mathrm{PGL}_2(\mathbb F_3)=S_4$
and its Steinberg representation has character $s_{(3,1)}$.
Theorem~\ref{c156-qt:thm:boundary} gives
\begin{align*}
 \ch C_6&=\ch I_6-p_1^3s_{(3)}-2D+s_{(3)}^2\\
 &=s_{(6)}+s_{(5,1)}+2s_{(4,2)}+2s_{(4,1,1)}
       +2s_{(3,3)}+2s_{(3,2,1)}+s_{(3,1,1,1)}+s_{(1^6)}.
\end{align*}

For the weighted length character $W$ of $\mathsf T_6$, the shuffle factorization \eqref{c156-eq:HS-recurrence}
\[
 \mathsf T_6(t)(1-t^5c_6)
       =(1-t^6c_5)\eta(\mathsf T_5(t))
\]
and the first-interval exponent-two theorem give
\[
 W=2D+\operatorname{ch}\operatorname{Ind}_{C_5}^{S_6}\mathbf1
            -\operatorname{ch}\operatorname{Ind}_{C_6}^{S_6}\chi,
 \qquad\chi(c_6)=q.
\]
Each resonant cyclic factor has a simple zero in characteristic
zero. The two cyclic characters are explicitly
\[
 \frac{p_1^6+4p_1p_5}{5},\qquad
 \frac{p_1^6-p_6-p_3^2+p_2^3}{6}.
\]
Their Schur expansion gives
\[
 W=s_{(6)}+2s_{(5,1)}+3s_{(4,2)}+5s_{(4,1,1)}
       +3s_{(3,3)}+5s_{(3,2,1)}+2s_{(3,1,1,1)}+s_{(1^6)}.
\]
Corollary~\ref{c156-cor:height-all} bounds the symmetrizer height by three;
the identity $\mathsf T_6^{-1}=\Theta_6^{-1}(\Theta_5\otimes1)$
gives the same bound for the shuffle.
Consequently the identities
$C_6=E_1+E_2+E_3$ and $W=E_1+2E_2+3E_3$ imply
\[
 E_3=W-2C_6+E_1,\qquad E_2=3C_6-W-2E_1
\]
in the representation ring. Substitution of the first-layer theorem
proves the displayed formulas. Hook-length dimensions give
$16+55+26=97$ and $720-97=623$.
\end{proof}

\subsection{An independent explicit right-constant certificate}

The analytic witness above can be replaced by the following direct
constant, which does not rely on membership of $z^3$ in the Nichols
ideal. Set $a=1+2q$ and define $p$ by its nonzero word coefficients:
\[
\begin{array}{c|r@{\qquad}c|r}
\text{word}&\text{coefficient}&\text{word}&\text{coefficient}\\\hline
xxxyyy&-3a&xxyxyy&-3a\\
xxyyxy&-3&xxyyyx&3\\
xyxxyy&3&xyxyxy&a\\
xyxyyx&-a&xyyxxy&2a\\
xyyxyx&2(q-1)&yxxxyy&-3\\
yxxyxy&-a&yxxyyx&a\\
yxyxxy&2(2+q)&yxyxyx&2a
\end{array}
\]
For
\[
 r_0=x^3,\quad r_1=x^2y+xyx+yx^2,\quad
 r_2=xy^2+yxy+y^2x,\quad r_3=y^3,
\]
direct calculation gives
\[
 \partial_xp=\partial_yp=0,
 \qquad
 \Delta_{3,3}p
 =3\bigl(3(r_0\otimes r_3-r_3\otimes r_0)
              -(r_1\otimes r_2-r_2\otimes r_1)\bigr).
\]
The coefficient of $x^3\otimes y^3$ is $9$. All divisions in the reduction modulo $q^2+q+1$ can be avoided by representing $a+bq$ by $(a,b)$ and multiplying by $q$ via $(a,b)\mapsto(-b,a-b)$.
This is a finite exact identity used to prove that a natural map
is nonzero; the all-rank conclusion follows from the representation
argument in Theorem~\ref{c156-cu:thm:main}.

\subsection{Exact cubic Smith profiles}\label{c156-ex6:section}

Let $q^2+q+1=0$ in a characteristic-zero field, and use the local
coordinate $\pi=t-q$. For $\lambda\vdash6$, let $f^\lambda$ be its
Specht dimension, and let $e_j^\Theta(\lambda)$ and $e_j^T(\lambda)$
count the local Smith factors of exact exponent $j$ in the
$\lambda$-matrices of $\Theta_6(t)$ and $\mathsf T_6(t)$.
These counts are also the Schur multiplicities in the corresponding
homogeneous polynomial-functor layers.

\begin{theorem}[Complete cubic profiles]\label{entry54}\label{orig156-56}\label{c156-ex6:profiles}
The exact characteristic-zero local Smith multiplicities are those
in Table~\ref{c156-ex6:table}. Both operators have no exponents greater
than three. Consequently the table determines their local Smith
layers in every finite generating rank.
\end{theorem}

\begin{table}[htbp]
\centering
\begin{tabular}{@{}c r c c@{}}
\toprule
$\lambda$ & $f^\lambda$ &
$(e_0^\Theta,e_1^\Theta,e_2^\Theta,e_3^\Theta)$ &
$(e_0^T,e_1^T,e_2^T,e_3^T)$\\
\midrule
$(6)$       &  1 & $(0,0,1,0)$ & $(0,1,0,0)$\\
$(5,1)$     &  5 & $(0,2,2,1)$ & $(4,0,1,0)$\\
$(4,2)$     &  9 & $(1,2,6,0)$ & $(7,1,1,0)$\\
$(4,1,1)$   & 10 & $(1,3,5,1)$ & $(8,0,1,1)$\\
$(3,3)$     &  5 & $(1,1,2,1)$ & $(3,1,1,0)$\\
$(3,2,1)$   & 16 & $(8,2,5,1)$ & $(14,0,1,1)$\\
$(3,1,1,1)$ & 10 & $(6,1,3,0)$ & $(9,0,1,0)$\\
$(2,2,2)$   &  5 & $(5,0,0,0)$ & $(5,0,0,0)$\\
$(2,2,1,1)$ &  9 & $(9,0,0,0)$ & $(9,0,0,0)$\\
$(2,1,1,1,1)$& 5 & $(5,0,0,0)$ & $(5,0,0,0)$\\
$(1^6)$     &  1 & $(0,1,0,0)$ & $(0,1,0,0)$\\
\midrule
\multicolumn{2}{@{}l}{Regular multiplicities}
 & $(343,106,235,36)$ & $(623,16,55,26)$\\
\bottomrule
\end{tabular}
\caption{Exact local Smith counts at a primitive cubic root.
The regular row weights each shape's counts by $f^\lambda$.}
\label{c156-ex6:table}
\end{table}

\begin{proof}
Work first over $K=\mathbb Q[q]/(q^2+q+1)$. In the rational
seminormal basis indexed by standard tableaux, use
\[
 s_iv_T=a_i(T)v_T+(1+a_i(T))v_{s_iT},
 \qquad a_i(T)=\frac1{c_T(i+1)-c_T(i)},
\]
where $c_T(j)$ is column minus row and a nonstandard tableau vector
is zero. Construct the actual operators from
\[
 \mathsf T_m(t)
 =1+t s_{m-1}+\cdots+t^{m-1}s_{m-1}\cdots s_1,
 \qquad
 \Theta_m(t)=\Theta_{m-1}^{\rm first}(t)\mathsf T_m(t).
\]
For either Specht matrix $M$, compute
$M(q+\pi)=M_0+\pi M_1+\pi^2M_2+O(\pi^3)$.
Let $\mathcal B_j(M)=(M_{a-b})_{0\leq a,b<j}$ for $j=1,2,3$,
where $M_k=0$ for $k<0$, and put
$h_j=jf^\lambda-\operatorname{rank}_K\mathcal B_j(M)$.
Smith equivalence over $K[[\pi]]$ gives
\[
 h_j=\sum_a\min(j,a)e_a(M).
\]
It follows that
\begin{equation}\label{c156-ex6:toeplitz}
 e_0=f^\lambda-h_1,\quad
 e_1=2h_1-h_2,\quad
 e_2=2h_2-h_1-h_3,\quad
 \sum_{a\ge3}e_a=h_3-h_2.
\end{equation}

The type-$A$ prime-power height formula in
Corollary~\ref{c156-cor:height-all}, equation~\eqref{c156-eq:height-prime}, gives
\[
 H_3(6)=\left\lfloor\frac63\right\rfloor
        +\left\lfloor\frac53\right\rfloor=3.
\]
The same upper bound holds for every Specht matrix.
Moreover
$\mathsf T_6^{-1}=\Theta_6^{-1}\Theta_5^{\rm first}$, so its inverse
also has pole order at most three. Thus the last count in
\eqref{c156-ex6:toeplitz} is exactly $e_3$ for both operators.

Exact elimination in $K$ gives the counts in Table~\ref{c156-ex6:table}.
For reproducibility, use pairs of rationals as above. At each step take the first nonzero entry in row order, interchange its row and column into the leading position, and replace the trailing block by the Schur complement of this entry. Count one rank for each pivot and stop at a zero block. The largest Toeplitz matrix has size $48$ by $48$.
Extension of the coefficient field preserves the result, and
Schur--Weyl decomposition gives the asserted specialization to
every finite generating rank.
\end{proof}

The regular $\Theta_6$ tuple in Table~\ref{c156-ex6:table} was already
published by Denham--Hanlon \cite[Appendix, p.~144]{c324-DH}.
They also state that they computed the Specht forms for $n=5,6$
but omitted those tables for length \cite[p.~145]{c324-DH}.
The calculation above supplies explicit exact certificates for the
displayed Specht profiles and the corresponding unshuffle profiles.

\begin{corollary}[The four cubic boundary identities]\label{entry55}\label{orig156-57}\label{c156-ex6:boundary}
All four identities of Conjecture~\ref{c156-conj:boundary} hold at $d=3$
in characteristic zero. More precisely, use its character notation
\[
 A=s_{(3)},\qquad J_0=p_1^3A,\qquad
 D=p_1^2s_{(3,1)},\qquad
 \mathcal Q=s_{(3,3)}+s_{(1^6)},
\]
where $J_0$ is the character denoted $J$ in that conjecture, and
write $E_j^\Theta=\ch E_j(\Theta_6)$ and
$E_j^T=\ch E_j(\mathsf T_6)$. Then
\begin{align}
 E_3^\Theta-E_3^T&=e_2[A],\label{c156-ex6:third-layer}\\
 E_1^T&=\mathcal Q+h_2[A],\label{c156-ex6:first-shuffle}\\
 E_1^\Theta&=J_0-A^2+\mathcal Q,\label{c156-ex6:first-theta}\\
 E_2^\Theta-E_2^T&=2D+p_2[A],\label{c156-ex6:second-layer}
\end{align}
with $p_2[A]=h_2[A]-e_2[A]$. In particular
\[
 \ch\ker\Theta_6=J_0+2D+\ch\ker\mathsf T_6-A^2.
\]
These are equalities of Frobenius characters, equivalently of
classes of homogeneous polynomial functors in characteristic zero.
\end{corollary}

\begin{proof}
Theorem~\ref{c156-thm:q6} identifies $\mathcal Q$ as displayed.
For $d=3$, the projective group is
$\mathrm{PGL}_2(\mathbb F_3)=S_4$ and its Steinberg character is
$s_{(3,1)}$, giving the stated $D$.
For the following expansions abbreviate partition subscripts by
omitting commas and parentheses. Pieri's rule and the symmetric
and alternating squares of $s_3$ give
\begin{align*}
 h_2[A]&=s_6+s_{42},\qquad e_2[A]=s_{51}+s_{33},\\
 A^2&=s_6+s_{51}+s_{42}+s_{33},\\
 J_0&=s_6+3s_{51}+3s_{42}+3s_{411}+s_{33}
                +2s_{321}+s_{3111},\\
 D&=s_{51}+2s_{42}+2s_{411}+s_{33}
                +2s_{321}+s_{3111}.
\end{align*}
Substitution in Table~\ref{c156-ex6:table} proves
\eqref{c156-ex6:third-layer}--\eqref{c156-ex6:first-theta}.
For the remaining identity the same table gives
\[
 E_2^\Theta-E_2^T
 =s_6+s_{51}+5s_{42}+4s_{411}+s_{33}
       +4s_{321}+2s_{3111}
 =2D+p_2[A].
\]
Summing the positive-exponent identities proves the stated
kernel-character consequence.
\end{proof}

\section{Further Smith extensions}

At degree $2d$, the exact maximum Smith exponent is three.
A proper parabolic can contain two singular blocks of size $d$,
and the full parabolic denominator is singular again. The earlier
splitting argument therefore gives way to an extension problem.
Write $Q_{2d}=\ker\Theta_{2d}/(R_d)_{2d}$ for the minimal relation
quotient, which is minimal by Theorem~\ref{c156-thm:relations}.
The cubic case is determined by Theorem~\ref{c156-thm:q6} and the
complete Smith calculations above.

For a prime power $d\ge3$, let $A=\ch R_d$, $J=p_1^dA$, and
$D=p_1^{d-1}D_{d+1}$, with $D_{d+1}$ as in
\eqref{c156-eq:deficit-polynomial}. Write $E_i^\Theta,E_i^T$ for the
Frobenius characters of the exact exponent-$i$ layers of
$\Theta_{2d},\mathsf T_{2d}$, and $\mathcal Q=\ch Q_{2d}$.
The plethysms $h_2[A]$ and $e_2[A]$ record the symmetric and
alternating squares of the relation functor; $p_2[A]=h_2[A]-e_2[A]$.

\begin{conjecture}\label{entry56}\label{orig156-58}\label{c156-conj:boundary}
For every prime power $d\ge3$,
\begin{align*}
 E_3^\Theta-E_3^T&=e_2[A],\\
 E_1^T&=\mathcal Q+h_2[A],\\
 E_1^\Theta&=J-A^2+\mathcal Q,\\
 E_2^\Theta-E_2^T&=(d-1)D+p_2[A].
\end{align*}
\end{conjecture}

All four identities hold in characteristic zero at $d=3$ by the
complete cubic Smith forms. Their combined kernel identity is
Theorem~\ref{c156-qt:thm:boundary}, uniformly in $d$.
Theorem~\ref{c156-bj:thm:first-layer} identifies the obstruction to the
second identity as the actual subspace
$\mathcal H=K_2(\mathsf T_{2d})/L\hookrightarrow Q_{2d}$.
Theorem~\ref{c156-cu:thm:main} proves $\mathcal H=0$ at $d=3$.

A sufficient structural target for this vanishing in all orders is
\begin{equation}\label{c156-eq:middle-target}
 \ker\bigl(\psi:Q_{2d}\to\bigwedge^2R_d\bigr)
       =(Q_{2d})_{\mathrm{prim}}.
\end{equation}
Indeed Proposition~\ref{c156-bj:prop:middle-map} puts $\mathcal H$ inside
the left-hand side, while Proposition~\ref{c156-bj:prop:primitive} and
its corollary make its intersection with the right-hand side zero.
The equality is proved at $d=3$ above. For $d\ge4$ it remains a
separate problem: a new relation with vanishing alternating middle
coproduct need not acquire a tensor-primitive representative from
the arguments given here.

The four identities were also checked in every partition at
$d=3,4,5$, in two finite fields per order: 75 shapes and 150 field
cases. Four Taylor coefficients were computed before the
character comparisons, and independent block-Toeplitz ranks
checked all shapes through degree eight. The $d=4,5$ calculations
remain evidence for the uniform identities. The observed regular
new-relation dimensions are respectively $6$, $238$, and $16125$;
the first is the exact cubic theorem.

The first identity includes the exponent-three layer already
present in $\mathsf T_{2d}$. The extension problem must account for
this layer as well as the alternating square of $R_d$. The formulas
suggest that copies of $h_2[A]$ replace exponent pairs $(1,1)$ by
$(0,2)$, while copies of $e_2[A]$ replace $(1,2)$ by $(0,3)$ in the
product cokernel sequence. Controlling these extensions is the
remaining step toward the next complete Smith interval.

\subsection{Cyclic completion for a diagonal primitive}

The cyclic construction also isolates an extension beyond scalar
braidings. Suppose $r$ is a multilinear primitive on
$x_1,\ldots,x_d$ for a diagonal braiding $(q_{ij})$.
Adjoin $x$ with
\[
 q_{jx}=\left(\prod_{k\ne j}q_{jk}\right)^{-1},
 \qquad
 q_{xj}=\left(\prod_{k\ne j}q_{kj}\right)^{-1}.
\]
Every coefficient cut of the ordinary cyclic completion of $rx$
then belongs to the corresponding Nichols kernel. The
right-derivative comparison \eqref{c156-eq:rightcut} acquires the common
factor $q_{jx}\prod_{k\in b}q_{jk}$, and the left comparison
\eqref{c156-eq:leftcut} acquires
$q_{xj}\prod_{k\in a}q_{kj}$. The same disjoint-support proof applies.
This requires only that $r$ be primitive; earlier relations may be
present. The cuts are relations, with their primitivity determined
by the lower-degree quotient.
\endgroup

\divisionheading{Three-factor forms at prime-power roots}\label{c156-divisionB}
\begingroup

\section{The formula}

Write
\[
 [a]=\frac{1-q^a}{1-q},\qquad [a]!=\prod_{b=1}^a[b],\qquad
 c_a=(1-q)^a[a]![a+1]!.
\]
The word space \(W_{j,k}\) has basis
\(r_{a_1}\cdots r_{a_k}\), where \(a_i\geq0\) and
\(\sum_i a_i=j\).
Its diagonal product form gives a word squared norm
\(\prod_i c_{a_i}\).
The lowering operator is
\begin{equation}\label{c156-eq:lowering}
 F(r_{\mathbf a})=
 \sum_{i=1}^k q^{\sum_{h<i}(a_h+1)}
       [a_i](1-q^{a_i+1})r_{\mathbf a-\mathbf e_i}.
\end{equation}
Terms with \(a_i=0\) are zero. Its product-form adjoint is
\[
 E(r_{\mathbf a})=\sum_{i=1}^k
       q^{\sum_{h<i}(a_h+1)}r_{\mathbf a+\mathbf e_i}.
\]
Let \(V_j=\ker F\cap W_{j,3}\) be the saturated primitive lattice,
of rank \(n=j+1\), and let \(H\) be its product Gram matrix.

The adjacent braid is
\begin{equation}\label{c156-eq:braid}
 T(r_a r_b)=
 \sum_{h=0}^a
 \frac{c_a}{c_{a-h}[h]!}\,
 q^{(a-h+1)(b+1)}r_{b+h}r_{a-h}.
\end{equation}
Write \(T_1,T_2\) for its actions on three factors, and put
\[
 C=T_1T_2,\qquad \Delta=T_1T_2T_1,\qquad
 S=I+T_1+T_2+T_1T_2+T_2T_1+\Delta.
\]
The ordinary primitive Gram form is \(G^+=HS\).
The signed form \(G^-\) uses the same \(H\) and replaces each
\(T_i\) by \(-T_i\).
These are the restrictions of the original ordinary and signed
word forms, by Part~\ref{book329}.

Fix a prime power \(d>2\) and suppose
\[
                    d\mid N,\qquad N=(j+2)(j+3).
\]
Since \(j+2,j+3\) are coprime, there is exactly one of the following
two alternatives:
\[
\begin{array}{c|c|c|c}
 & j & w & m\\ \hline
\mathrm{I} &(t+1)d-2&2t&2t+1\\
\mathrm{II}&(t+1)d-3&2t-1&2t
\end{array}
\qquad (t\geq0).
\]
Here \(m\) is the dimension of a quotient representation that
will be identified in the proof.
Define
\begin{equation}\label{c156-eq:ab}
 (a,b)=
 \begin{cases}
 \bigl(\lfloor t/3\rfloor+\one_{\{t\ \mathrm{odd}\}},
       \lfloor t/3\rfloor+\one_{\{t\ \mathrm{even}\}}\bigr),
                                      &\mathrm{I},\\[2pt]
 \bigl(\lfloor(t+1)/3\rfloor,\lfloor(t+1)/3\rfloor\bigr),
                                      &\mathrm{II}.
 \end{cases}
\end{equation}
Finally set
\begin{equation}\label{c156-eq:u}
 u=
 \begin{cases}
 \lfloor j/2\rfloor+1,&2d\mid N,\\
 \lceil j/2\rceil,&2d\nmid N,
 \end{cases}
\end{equation}
and
\begin{equation}\label{c156-eq:v}
 v=
 \begin{cases}
 \lfloor(j+1)/3\rfloor+\one_{\{3d\mid N\}},&j\equiv0\pmod3,\\
 \lfloor(j+1)/3\rfloor+\one_{\{3d\nmid N\}},&j\equiv1\pmod3,\\
 (j+1)/3,&j\equiv2\pmod3.
 \end{cases}
\end{equation}

\begin{theorem}\label{entry57}\label{orig156-59}\label{c156-thm:main}
At every prime-power order \(d>2\) dividing \((j+2)(j+3)\),
the complete local Smith multiplicities of \(G^+\) and \(G^-\)
are
\[
\boxed{\begin{array}{c|ccc}
\text{exponent}&w&w+1&w+2\\ \hline
G^+&a&n-a-b-u+v&b+u-v\\
G^-&b&u+v-a-b&a+n-u-v.
\end{array}}
\]
Every displayed multiplicity is a nonnegative integer.
In alternative \(\mathrm{II}\) with \(t=0\), the formal
exponent \(w=-1\) has multiplicity zero and is omitted.
\end{theorem}

\begin{corollary}\label{entry58}\label{orig156-60}\label{c156-cor:all-prime-powers}
Theorem~\ref{c156-thm:main}, together with
Part~\ref{book329}, determines both primitive
Gram Smith forms for every \(j\geq0\) at every prime-power order.
\end{corollary}

Indeed, the cited results treat orders not dividing \(N\) and
the real roots \(q=1,-1\).
The new theorem includes active orders smaller than the primitive
degree, with arbitrarily many repeated residue blocks.

\section{Local lattice bounds}

We use \(R=\Q[q]_{(\Phi_d)}\), \(\pi=\Phi_d\), and residue field
\(K=\Q(\zeta)\), where \(\zeta\) is a primitive \(d\)-th root.
The coupled primitive columns \(P_{j,a}\), \(0\leq a\leq j\),
of Part~\ref{book329} are orthogonal and satisfy
\begin{equation}\label{c156-eq:eigenvalue}
          T_1P_{j,a}=\lambda_aP_{j,a},\qquad
          \lambda_a=(-1)^a q^{(a+1)(a+2)/2}.
\end{equation}
Their squared norms are
\begin{equation}\label{c156-eq:norm}
 \frac{(1-q)^j[2j+4]![g_a]^2}
 {[a+1][a+2][2a+3][j+a+4][j-a+1]},
 \qquad g_a=\gcd(2a+3,j-a+1).
\end{equation}
The only local basis corrections are first divided differences
for selected disjoint circular pairs
\[
 a=hd+r,\quad b=hd+\ell,\quad r<\ell,\quad r+\ell=d-3,
 \qquad ((j-\ell)\bmod d)\leq2r+1.
\]
These statements include saturation, not just a rational
diagonalization Part~\ref{book329}.

\begin{lemma}\label{entry59}\label{orig156-61}\label{c156-lem:weights}
At the two endpoint residues in Theorem~\ref{c156-thm:main},
\[
                 \SNF(H)=\{w^{[m]},(w+1)^{[n-m]}\},
 \qquad n-m=(t+1)(d-2).
\]
The columns with \(a\bmod d\in\{d-2,d-1\}\) give a basis for
\[
 Q_{j,d}=(V_j/\pi V_j)/
                 \rad(\pi^{-w}H\bmod\pi).
\]
All other columns of the corrected local basis span its radical.
\end{lemma}

\begin{proof}
Every circular pair is selected: the inequality reduces to
\(r+1\leq2r+1\) in alternative \(\mathrm I\) and to
\(r\leq2r+1\) in alternative \(\mathrm{II}\).
Also \(g_a\mid2j+5\), whereas \(2j+5\equiv\pm1\pmod d\);
hence every \([g_a]\) is a unit.
The norm exponent before correction is therefore
\[
 \left\lfloor\frac{2j+4}{d}\right\rfloor
 -2\one_{\{a\equiv-2,-1\pmod d\}}
 -\one_{\{2a+3\equiv0\pmod d\}}.
\]
The low residues have exponent \(w\).
Each corrected pair contributes two exponents \(w+1\), and
any unpaired middle residue \(2a+3\equiv0\pmod d\) has
exponent \(w+1\) as well.
The low columns are orthogonal to these pair blocks.
Counting the two low residue classes proves the multiplicities
and the description of the quotient.
\end{proof}

The braids preserve the radical in Lemma~\ref{c156-lem:weights},
since they preserve the product form in the adjoint sense and
are invertible. In the order
\[
 a_e=d\bigl(\lfloor e/2\rfloor+1\bigr)-2+(e\bmod2),
 \qquad 0\leq e<m,
\]
their first-generator eigenvalues are
\begin{equation}\label{c156-eq:low-signs}
 \lambda_{a_e}(\zeta)=(-1)^{\,e+(e+1)(e+2)/2}.
\end{equation}
Thus \(T_1^2=I\) on \(Q_{j,d}\), and the conjugate \(T_2\)
is also an involution. The quotient is an \(S_3\)-representation.

\begin{lemma}\label{entry60}\label{orig156-62}\label{c156-lem:three-level}
Every exponent of \(G^+\) and \(G^-\) belongs to
\(\{w,w+1,w+2\}\).
The multiplicity of \(w\) is respectively the trivial and sign
multiplicity of \(Q_{j,d}\).
\end{lemma}

\begin{proof}
If \(\lambda_a(\zeta)=\pm1\), then
\[
                     d\mid(a+1)(a+2).
\]
As \(d\) is a prime power, this forces
\(a\equiv-2,-1\pmod d\). Thus only low columns can have a
vanishing eigenfactor \(1\pm\lambda_a\).
The one-parabolic product-form formula in
Part~\ref{book329} shows that all exponents of
\(H(I\pm T_i)\) are at most \(w+1\).

For completeness, the inverse-lattice implication used here is
as follows. Put \(M=V_j^\#=H^{-1}V_j\) and
\[
 L_\pm=(I\pm T_1)^{-1}M+(I\pm T_2)^{-1}M.
\]
The active-root inverse identity gives
\[
 L_\pm\subset (S^\pm)^{-1}M\subset\pi^{-1}L_\pm
 \qquad\text{Part~\ref{book329}}.
\]
The upper one-parabolic bound gives
\(L_\pm\subset\pi^{-(w+1)}V_j\), so the Gram exponents
are at most \(w+2\).
Their lower bound is \(w\), since the product form is divisible
by \(\pi^w\).

On the nondegenerate quotient \(Q_{j,d}\), the ordinary reduced
symmetrizer is the sum of the six elements of \(S_3\), and the
signed reduced symmetrizer is their signed sum.
Their ranks are the respective trivial and sign multiplicities.
\end{proof}

\section{A primitive three-cycle trace}

The following exact generating series is the main new calculation.
The variable \(z\) records word degree and is independent of \(q\).

\begin{theorem}\label{entry61}\label{orig156-63}\label{c156-thm:trace}
For a prime power \(d>2\), set
\[
 g(X)=\frac{1+X+\cdots+X^{d-1}}d,\qquad
 e=g(T_1^2)^2.
\]
After specializing at \(q=\zeta\),
\begin{equation}\label{c156-eq:trace-series}
 \sum_{j\geq0}\tr_{V_j}(Ce)z^j
 =
 \frac{z^{d-2}-z^{2d-3}+z^{3d-3}-z^{3d-2}}
      {1-z^{3d}}.
\end{equation}
At either endpoint residue, \(\tr_{V_j}(Ce)\) is
the three-cycle trace on \(Q_{j,d}\).
\end{theorem}

\subsection{The projector and the degree filtration}

The local two-factor basis theorem in
Part~\ref{book154} gives only scalar blocks and
two-dimensional first-divided-difference blocks for \(T\).
In particular every specialized Jordan block has size at most two.
The same holds for \(T_1\) on three-factor words, by fixing the
third index, and on \(V_j\) by its explicit local basis.
The eigenvalues of \(T_1^2\) are \(d\)-th roots of unity.
Since \(g\) vanishes at every such root except \(1\), its square
kills every other Jordan block. The blocks at eigenvalue \(1\)
are precisely the unpaired labels \(a\equiv-2,-1\), where the
operator is already diagonal.
Consequently \(e\) is a projector onto these labels.
At the endpoint residues it is identity on the low quotient
and zero on the radical, proving the last statement of the theorem.

The coefficient in \eqref{c156-eq:braid} can also be written
\begin{equation}\label{c156-eq:rho}
 \rho_{a,h}
 =\qb ah\prod_{\nu=a-h+2}^{a+1}(1-q^\nu).
\end{equation}
At the root, write \(a=Ad+r\), \(0\leq r<d\).
The coefficient is zero unless \(h\leq r\).
If \(r=d-1\), it is zero unless \(h=0\).
Indeed a product of length at least \(d\) contains a vanishing
factor; for shorter products this assertion follows directly
from the product and the root-of-unity binomial formula.

Thus, in every adjacent braid term, the sum of the integer parts
\(\sum_i\lfloor a_i/d\rfloor\) cannot decrease.
Filtering by this sum gives a finite residue space
\[
                        B_d=\langle r_0,\ldots,r_{d-1}\rangle.
\]
On the associated graded space the residue braids are given
by \eqref{c156-eq:braid}, with terms causing a carry discarded.
The quotient indices \(A_i\) are merely exchanged.
All coefficients depend only on the residues, since
\[
 \rho_{Ad+r,h}(\zeta)=\rho_{r,h}(\zeta),\qquad
 \zeta^{(Ad+r-h+1)(Bd+s+1)}
                  =\zeta^{(r-h+1)(s+1)}.
\]
Therefore the part with \(\sum_i A_i=u\) is
the finite residue representation tensored with degree-\(u\)
monomials in \(k\) variables, acted on by ordinary permutations.
This is a direct scalar-parameter version of the
root-of-unity braid factorization in \cite[Proposition~23]{c156-MartelWilletts};
the coefficient calculation above specifies its normalization here.

For three factors the trace of a three-cycle on these monomials
is \(1\) if \(3\mid u\), and \(0\) otherwise.
Moreover \(e\) acts only on the finite factor, because the
permutation part of \(T_1^2\) is identity.
If \(F_d(z)\) denotes the finite three-factor \(Ce\)-trace,
we obtain
\begin{equation}\label{c156-eq:ambient-series}
 \sum_{j\geq0}\tr_{W_{j,3}}(Ce)z^j
                      =\frac{F_d(z)}{1-z^{3d}}.
\end{equation}

Over \(\Q(q)\), the lowering map is surjective and commutes with
the braids. The exact sequence
\[
 0\longrightarrow V_j\longrightarrow W_{j,3}
           \xrightarrow{F}W_{j-1,3}\longrightarrow0
\]
therefore gives a trace identity for the polynomial \(Ce\).
Both sides are regular in the displayed local bases, so it
remains true after specialization even when the specialized
lowering map is not surjective.
Hence the primitive trace series is
\begin{equation}\label{c156-eq:primitive-difference}
                 \frac{(1-z)F_d(z)}{1-z^{3d}}.
\end{equation}

\subsection{Removing the transparent line}

The line \(\tau=\langle r_{d-1}\rangle\) in \(B_d\) is transparent:
modulo carry terms, braiding it with another residue factor
is ordinary exchange, with coefficient \(1\).
Filter by the number of such factors and let
\[
                   L=B_d/\tau
                    =\langle r_0,\ldots,r_{d-2}\rangle.
\]
On the associated graded space, \(e\) preserves the type pattern
and \(C\) cycles it. Every mixed pattern in three factors
has zero trace. The all-\(\tau\) pattern contributes
\(z^{3d-3}\). Thus
\begin{equation}\label{c156-eq:finite-split}
                     F_d(z)=F_L(z)+z^{3d-3}.
\end{equation}

To calculate \(F_L\), first calculate the rank of \(e\) on
two factors. On \(W_{s,2}\) each eigenlabel \(a\leq s\)
occurs once. The labels with \(\lambda_a^2=1\) give the series
\[
 \sum_{s\geq0}\operatorname{rank}(e|W_{s,2})z^s
   =\frac{z^{d-2}+z^{d-1}}{(1-z)(1-z^d)}.
\]
The Frobenius monomials in two variables have dimension \(u+1\),
so passage to \(B_d^{\otimes2}\) multiplies this series by
\((1-z^d)^2\). The result is
\[
                     z^{d-2}(1+z)(1+z+\cdots+z^{d-1}).
\]
The two mixed transparent patterns contribute
\(2z^{d-1}(1+\cdots+z^{d-2})\), and the all-transparent
pattern contributes \(z^{2d-2}\).
Subtraction leaves just
\begin{equation}\label{c156-eq:rank-one-series}
             \sum_s\operatorname{rank}(e|L^{\otimes2}_s)z^s
                                =z^{d-2}.
\end{equation}

Put \(\ell=d-2\).
The image in \eqref{c156-eq:rank-one-series} is the primitive line
spanned by
\begin{equation}\label{c156-eq:p}
 p_\ell=\sum_{i=0}^\ell p_i r_i r_{\ell-i},
 \qquad p_i=(-1)^i\zeta^{-i(i+3)/2}.
\end{equation}
Indeed this is the specialization of the two-factor primitive,
and \(T p_\ell=-p_\ell\).
All product norms on \(L\) are units.
The braid and the projector are self-adjoint for the product form,
so \(e\) is the orthogonal projector onto this line.
The elementary identities
\begin{equation}\label{c156-eq:p-norm}
 p_i^2c_i c_{\ell-i}=c_\ell\zeta^{-i},\qquad
                \langle p_\ell,p_\ell\rangle=-\zeta c_\ell
\end{equation}
will make its three-factor compression explicit.

\subsection{The finite sum}

\begin{lemma}\label{entry62}\label{orig156-64}\label{c156-lem:finite-sum}
For \(0\leq c\leq\ell=d-2\),
\begin{equation}\label{c156-eq:finite-sum}
 \sum_{b=c}^{\ell}\frac{\zeta^b c_b}{[b-c]!}
                 =c_c\,\zeta^{\ell+1-(c+1)^2}.
\end{equation}
All factors in this identity are evaluated at \(q=\zeta\).
\end{lemma}

\begin{proof}
We first prove an elementary terminating identity.
Let \((x;q)_h=\prod_{\nu=0}^{h-1}(1-xq^\nu)\).
For \(L\geq0\), put
\[
 A_{L,h}=(-1)^h q^{h(h-1)/2-(L-1)h}\qb Lh.
\]
The binomial recurrence gives
\[
 A_{L,h}=q^{-h}A_{L-1,h}
                         -q^{1-h}A_{L-1,h-1}.
\]
Using
\((x;q)_{h+1}=(1-xq^h)(x;q)_h\), summation gives
\[
 \sum_h A_{L,h}(x;q)_h
                 =x\sum_h A_{L-1,h}(x;q)_h=x^L.
\]
Equivalently,
\begin{equation}\label{c156-eq:terminating}
 \sum_{h=0}^L
 \frac{(q^{-L};q)_h(x;q)_h q^h}{(q;q)_h}=x^L.
\end{equation}

In \eqref{c156-eq:finite-sum}, write \(L=\ell-c\) and \(b=c+h\).
Then
\[
 \frac{c_{c+h}}{c_c[h]!}
 =\frac{(q^{c+1};q)_h(q^{c+2};q)_h}{(q;q)_h}.
\]
At the root, \(q^{c+1}=q^{-L-1}\) and \(q^{c+2}=q^{-L}\).
Equation~\eqref{c156-eq:terminating}, with \(x=q^{-L-1}\), evaluates
the sum to \(c_c\zeta^{c-L(L+1)}\).
Its exponent differs from \(\ell+1-(c+1)^2\) by
\((c-L)(\ell+2)\), a multiple of \(d\).
\end{proof}

The image of \(e\) on degree \(\ell+c\) in \(L^{\otimes3}\)
is the line spanned by \(p_\ell\otimes r_c\).
As \(T_1\) has eigenvalue \(-1\) there, its contribution to
\(\tr(Ce)\) is
\[
 -\frac{\langle p_\ell\otimes r_c,
                    T_2(p_\ell\otimes r_c)\rangle}
         {(-\zeta c_\ell)c_c}.
\]
For a diagonal return term of \(T_2\), write \(b=\ell-i\);
then necessarily \(h=b-c\).
Substitution of \eqref{c156-eq:braid} and \eqref{c156-eq:p-norm} reduces
the displayed expression to
\[
 \frac{\zeta^{(c+1)^2-\ell-1}}{c_c}
       \sum_{b=c}^{\ell}\frac{\zeta^b c_b}{[b-c]!}=1.
\]
It follows that
\[
 F_L(z)=z^{d-2}(1+z+\cdots+z^{d-2}).
\]
Combining this with \eqref{c156-eq:finite-split} and
\eqref{c156-eq:primitive-difference} proves
Theorem~\ref{c156-thm:trace}.

\section{The character and the Smith multiplicities}

\begin{proposition}\label{entry63}\label{orig156-65}\label{c156-prop:character}
The trivial and sign multiplicities of \(Q_{j,d}\) are the
integers \(a,b\) in \eqref{c156-eq:ab}.
Its standard multiplicity is \(c=(m-a-b)/2\).
\end{proposition}

\begin{proof}
The transposition signs \eqref{c156-eq:low-signs} have trace
\((-1)^{t+1}\) in alternative \(\mathrm I\) and zero in
alternative \(\mathrm{II}\).
Extracting the endpoint coefficients of
\eqref{c156-eq:trace-series} gives the three-cycle traces
\[
\begin{array}{c|ccc}
t\bmod3&0&1&2\\ \hline
\mathrm I&1&0&-1\\
\mathrm{II}&0&-1&1.
\end{array}
\]
For an \(S_3\)-character with dimension \(m\), transposition
trace \(\theta\), and three-cycle trace \(\gamma\),
\[
 a=\frac{m+3\theta+2\gamma}{6},\qquad
 b=\frac{m-3\theta+2\gamma}{6},\qquad
 c=\frac{m-\gamma}{3}.
\]
Substitution gives \eqref{c156-eq:ab}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{c156-thm:main}]
The full-twist identities and the determinant formula proved in
Part~\ref{book329} are
\[
       \Delta^2=C^3=q^N I,\qquad
       \det S=\frac{\det(I-\Delta)\det(I+T_1)^2}
                         {\det(I-C)}.
\]
The \(\Delta\)-eigenvalues are
\(+q^{N/2}\) and \(-q^{N/2}\), with multiplicities
\(\lfloor j/2\rfloor+1\) and \(\lceil j/2\rceil\).
Hence \(\ord_\pi\det(I-\Delta)=u\).
The corresponding three-cycle determinant is
\[
 \det(I-C)=
 \begin{cases}
 (1-q^N)^h(1-q^{N/3}),&j=3h,\\
 (1-q^N)^h(1+q^{N/3}+q^{2N/3}),&j=3h+1,\\
 (1-q^N)^{h+1},&j=3h+2.
 \end{cases}
\]
Its valuation is precisely \(v\).
Every vanishing scalar factor has a simple zero.

Only low labels can have \(\lambda_a=-1\), so
Proposition~\ref{c156-prop:character} gives
\(\ord_\pi\det(I+T_1)=b+c\).
Lemma~\ref{c156-lem:weights} gives
\(\ord_\pi\det H=n(w+1)-m\).
By Lemma~\ref{c156-lem:three-level}, the three multiplicities of
\(G^+\) have the form \(a,m_1,m_2\).
Comparison of determinant valuations yields
\[
 n(w+1)-a+m_2
    =n(w+1)-m+u-v+2(b+c).
\]
As \(m=a+b+2c\), this gives \(m_2=b+u-v\);
subtracting from the dimension gives \(m_1=n-a-b-u+v\).

For \(G^-\), \(C\) is unchanged, \(\Delta\) changes sign,
and the low trivial and sign multiplicities are interchanged.
Thus \(u\) is replaced by \(n-u\), and \(a,b\) are exchanged.
This gives the second row of the formula.
All entries are actual Smith multiplicities, proving
their nonnegativity as well.
\end{proof}

\section{Integral gluing between primitive degrees}
\label{c156-ctg:section}

We now retain the integral extensions between different primitive
degrees. Write $W_s=W_{s,3}$ for the lattice with basis
$r_{a_1}r_{a_2}r_{a_3}$, $a_1+a_2+a_3=s$, and $D_s$ for its
diagonal product form. Thus its entries are
$c_{a_1}c_{a_2}c_{a_3}$, where $c_a=(1-q)^a[a]![a+1]!$.
The ordinary and signed original word forms are
\begin{equation}\label{c156-ctg:word-form}
 B_s^\epsilon=D_sS_s^\epsilon,\qquad
 S_s^\epsilon=I+\epsilon(T_1+T_2)+T_1T_2+T_2T_1
                         +\epsilon T_1T_2T_1,
 \quad\epsilon\in\{1,-1\}.
\end{equation}
This is the polynomial word-form bridge
Part~\ref{book329}.

Throughout this section assume
\begin{equation}\label{c156-ctg:range}
 d\geq3,\qquad d>s+1,\qquad
 R=\mathbb Q[q]_{(\pi)},\quad\pi=\Phi_d(q),\quad k=R/\pi R.
\end{equation}
All $D_t$ for $0\leq t\leq s$ are units. In particular the
Smith exponents of $B_s^\epsilon$ equal those of its operator.
Put
\[
 K_j=\ker(F:W_j\otimes R\to W_{j-1}\otimes R),\qquad
 \mathcal T_j=E^{s-j}K_j\subseteq L=W_s\otimes R.
\]
The target in degree zero is zero. The kernels are saturated;
$K_j$ is the primitive lattice used above. The notation $\mathcal T_j$
denotes its raised image in the fixed degree $s$.

\begin{lemma}[Split raising and surjective lowering]\label{entry64}\label{orig156-66}
\label{c156-ctg:split-maps}
Every $E^h:W_j\to W_{j+h}$ is a split injection over
$\mathbb Z[q]$. In the range \eqref{c156-ctg:range}, $F:W_j\otimes R
\to W_{j-1}\otimes R$ is surjective for $1\leq j\leq s$.
Thus $K_j$ has rank $j+1$, $\bar K_j=\ker\bar F$, and every
$\mathcal T_j$ is saturated in $L$.
\end{lemma}
\begin{proof}
For $E^h$, match a source $(a,b,c)$ to the target row
$(a+h,b,c)$. Ordered by the first index, these rows give a
triangular minor with diagonal one, from raising the first
factor at every step. Any other term raises that index by
less than $h$. For $F$, match a target $(a,b,c)$ to source
$(a,b,c+1)$. Ordering by the third index gives a triangular
minor with diagonal $q^{a+b+2}[c+1](1-q^{c+2})$, a unit since
$c+2\leq j+1<d$. The remaining assertions follow by splitting
and the rank difference $\binom{j+2}{2}-\binom{j+1}{2}=j+1$.
\end{proof}

The relation $FE-qEF=1-q^{2(s+3)}$ gives
\begin{equation}\label{c156-ctg:tower-lowering}
 FE^hu=[h](1-q^{2j+h+5})E^{h-1}u\quad(u\in K_j).
\end{equation}
Its scalar satisfies $a_{h+1}=qa_h+1-q^{2(j+h+3)}$, $a_0=0$,
which verifies the formula directly. By adjunction the product
form raises by the scalar
\begin{equation}\label{c156-ctg:raising-norm}
                  R(s,j)=\prod_{h=1}^{s-j}[h](1-q^{2j+h+5}).
\end{equation}
Define an integral Casimir and its primitive eigenvalues by
\begin{equation}\label{c156-ctg:casimir}
 \mathcal C_s=q^{-s}\bigl((1+q^{2s+5})I-(1-q)EF\bigr),
 \qquad z_j=q^{-j}+q^{j+5}.
\end{equation}
Equation~\eqref{c156-ctg:tower-lowering} shows that $\mathcal T_j$ is a
$z_j$-eigenlattice. These generic eigenvalues are distinct and
the ranks sum to $\binom{s+2}{2}$, giving the full generic
decomposition. Saturation makes $\mathcal T_j$ the entire integral
intersection with its generic eigenspace. The Casimir commutes
with the braids and is selfadjoint for $D_s,B_s^+,B_s^-$.

\subsection{Every tower collision is one paired extension}

Set
\begin{equation}\label{c156-ctg:pair-set}
 \mathcal Q_s(d)=\{(i,j):0\leq i<j\leq s,\ d\mid i+j+5\}.
\end{equation}
These are disjoint pairs: each index has at most one partner
since $s<d$. Equivalently they are the pairs $i+j=d-5$,
together with $(d-3,d-2)$ when $s=d-2$.

\begin{theorem}[The saturated tower pairs]\label{entry65}\label{orig156-67}\label{c156-ctg:gluing}
The lattice $L$ is an orthogonal direct sum of singleton
Casimir summands $\mathcal T_j$ and saturated paired summands $L_{ij}$
for $(i,j)\in\mathcal Q_s(d)$. For each pair, with $r=i+1$,
\begin{equation}\label{c156-ctg:pair-index}
 \pi L_{ij}\subseteq \mathcal T_i+\mathcal T_j\subseteq L_{ij},\qquad
                  L_{ij}/(\mathcal T_i+\mathcal T_j)\cong k^r.
\end{equation}
Choose bases $u_1,\ldots,u_r$ of $\mathcal T_i$ and
$v_1,\ldots,v_{j+1}$ of $\mathcal T_j$ aligned by
$v_a\equiv u_a\pmod{\pi L}$ for $a\leq r$. Such bases exist,
and the following is a basis of the complete summand:
\begin{equation}\label{c156-ctg:pair-basis}
 u_1,\ldots,u_r,\quad
 (v_1-u_1)/\pi,\ldots,(v_r-u_r)/\pi,\quad
 v_{r+1},\ldots,v_{j+1}.
\end{equation}
Its product form is a unit. The eigenlattice product forms have
Smith types
\begin{equation}\label{c156-ctg:pair-product-types}
 \operatorname{Smith}(D_s|\mathcal T_i)=\{1^{[r]}\},\qquad
 \operatorname{Smith}(D_s|\mathcal T_j)=\{0^{[j-i]},1^{[r]}\}.
\end{equation}
Superscript $[m]$ denotes multiplicity $m$.
\end{theorem}
\begin{proof}
The eigenvalue difference is
\begin{equation}\label{c156-ctg:eigen-difference}
 z_i-z_j=q^{-j}(q^{j-i}-1)(1-q^{i+j+5}).
\end{equation}
The first binomial is a unit for $0<j-i<d$, so exactly the
pairs in \eqref{c156-ctg:pair-set} collide, and every paired
difference has valuation one. Group the generic minimal
polynomial into these singleton and quadratic factors.
Resultants between distinct factors are units; B\'ezout
identities give integral polynomial projectors in $\mathcal C_s$.
Their images are saturated and orthogonal by selfadjointness.

For a pair, \eqref{c156-ctg:tower-lowering} gives
$F E^{j-i}K_i\subseteq\pi W_{j-1}$. Split raising and
surjective lowering show that $E^{j-i}\bar K_i$ embeds into
$\bar K_j$. After raising further,
$\overline{\mathcal T}_i\subseteq\overline{\mathcal T}_j$,
which gives the aligned bases. On $L_{ij}$, both
$(\mathcal C_s-z_j)x$ and $(\mathcal C_s-z_i)x$ lie in the
respective saturated eigenlattices. Subtracting yields
$(z_i-z_j)x\in \mathcal T_i+\mathcal T_j$ and hence
$\pi L_{ij}\subseteq \mathcal T_i+\mathcal T_j$. The residue image of that sum
has dimension $j+1$, so its codimension is $r$ and its quotient
is exactly $k^r$. The divided columns in
\eqref{c156-ctg:pair-basis} are integral and enlarge the original
lattice by exactly index $\pi^r$, proving that they fill it.

The unit form $D_s$ splits orthogonally, so its restriction to
each full summand is a unit. In degree $i$, $K_i$ is an
unpaired singleton, since its unique partner $j$ is larger.
Its product form is therefore a unit. Raising from $i$ to
$s$ crosses exactly one simple zero in
\eqref{c156-ctg:raising-norm}, at $h=j-i$. This proves the lower
type. The first $r$ aligned upper columns lie in the radical
of the upper residue form, since they reduce to lower columns
orthogonal to $\mathcal T_j$. Finally the index $\pi^r$ gives
\[
 \operatorname{val}_\pi\det(D_s|\mathcal T_i)
 +\operatorname{val}_\pi\det(D_s|\mathcal T_j)=2r.
\]
The first summand is $r$, so the upper form has at least $r$
positive exponents with total valuation $r$. These are all
one, proving the second type.
\end{proof}

\begin{corollary}[The split range]\label{entry66}\label{orig156-68}\label{c156-ctg:split-range}
If $\mathcal Q_s(d)$ is empty, in particular if $d>2s+4$,
the primitive towers form an integral orthogonal direct sum.
Every raising scalar and primitive product form is a unit, and
\begin{equation}\label{c156-ctg:split-smith}
 \operatorname{Smith}(B_s^\epsilon)
 =\biguplus_{j=0}^s\operatorname{Smith}(S_j^\epsilon|K_j)
 =\biguplus_{j=0}^s\operatorname{Smith}(D_jS_j^\epsilon|K_j).
\end{equation}
\end{corollary}
\begin{proof}
Only singleton projectors occur. Their product forms are
units, and their braid operators identify with the primitive
operators because they commute with $E$. For distinct degrees at most $s$, the value $i+j+5$ is at
most $2s+4$.
\end{proof}

\subsection{The correction matrices and a Smith criterion}

\begin{proposition}[Exact correction algebra]\label{entry67}\label{orig156-69}\label{c156-ctg:correction}
In the aligned bases above, partition an upper Gram matrix
$G_j$ after its first $r=i+1$ coordinates. If $G_i,G_j$
are the two orthogonal restrictions of an integral form on
$L_{ij}$, its matrix in \eqref{c156-ctg:pair-basis} is
\begin{equation}\label{c156-ctg:gram-correction}
 \begin{pmatrix}
 G_i&-G_i/\pi&0\\
 -G_i/\pi&(G_{j,00}+G_i)/\pi^2&G_{j,01}/\pi\\
 0&G_{j,10}/\pi&G_{j,11}
 \end{pmatrix}.
\end{equation}
If an integral operator $A$ commutes with the Casimir and its
two restrictions are $A_i$ and
$A_j=\left(\begin{smallmatrix}A_{00}&A_{01}\\A_{10}&A_{11}
\end{smallmatrix}\right)$, its matrix is
\begin{equation}\label{c156-ctg:operator-correction}
 \begin{pmatrix}
 A_i&(A_{00}-A_i)/\pi&A_{01}\\
 0&A_{00}&\pi A_{01}\\
 0&A_{10}/\pi&A_{11}
 \end{pmatrix}.
\end{equation}
All entries are integral. In particular
$A_{00}\equiv A_i$ and $A_{10}\equiv0\pmod\pi$.
\end{proposition}
\begin{proof}
Substitute $v_a=u_a+\pi w_a$. Orthogonality gives the first
matrix and application of $A$ gives the second. The basis is
integral by Theorem~\ref{c156-ctg:gluing}, proving integrality.
\end{proof}

\begin{theorem}[The unit-lower criterion]\label{entry68}\label{orig156-70}\label{c156-ctg:unit-lower}
If $A$ is selfadjoint for the product form and $A_i$ is a unit,
then
\begin{equation}\label{c156-ctg:unit-lower-smith}
 \operatorname{Smith}(A|L_{ij})
       =\{0^{[i+1]}\}\uplus\operatorname{Smith}(A_j).
\end{equation}
For either sign, if $S_i^\epsilon|K_i$ is a unit for every
lower index of a pair, then
\[
 \operatorname{Smith}(B_s^\epsilon)
       =\biguplus_{j=0}^s\operatorname{Smith}(S_j^\epsilon|K_j).
\]
This formula uses primitive operators, without multiplying
again by the nonunit product forms at upper paired degrees.
\end{theorem}
\begin{proof}
The first $r$ upper columns span the residue radical of its
product form. Complete squares using the unit complementary
block; this changes those first columns only by $\pi$ times
complementary columns and preserves alignment. The upper form
becomes
\[
 H_j=P\Lambda,\qquad
 P=\operatorname{diag}(U_j,Z_j),\quad
 \Lambda=\operatorname{diag}(\pi I_r,I_{j-i}),
\]
where $U_j,Z_j$ are units. Eliminate the unit first block
$A_i$ in \eqref{c156-ctg:operator-correction}. The remaining matrix
is $\Lambda A_j\Lambda^{-1}$. Selfadjointness says
$P\Lambda A_j=A_j^{\mathsf T}P\Lambda$, whence
\[
             \Lambda A_j\Lambda^{-1}=P^{-1}A_j^{\mathsf T}P.
\]
Its Smith form equals that of $A_j$. The first block supplies
$r$ units. Summing over the orthogonal Casimir summands proves
the last assertion, since $D_s$ is a unit.
\end{proof}

The lower-unit condition is checked by the closed primitive
determinant: it is equivalent to determinant valuation zero.
The condition is sufficient, and the next example shows that
the conclusion cannot be asserted for all singular lower blocks.

\subsection{Exact interaction at the twelfth root}

At $d=12,s=10$ the exceptional pair $(i,j)=(9,10)$ has rank
$21$. Exactly ten first divided differences saturate it.
The product form of this full pair is a unit.

\begin{proposition}[Characteristic-zero collision certificate]\label{entry69}\label{orig156-71}
\label{c156-ctg:exact-example}
The paired ordinary and signed Gram types are
\begin{align}
 \operatorname{Smith}(B_{10}^+|L_{9,10})
       &=\{0^{[15]},1,2^{[4]},4\},\label{c156-ctg:example-plus}\\
 \operatorname{Smith}(B_{10}^-|L_{9,10})
       &=\{0^{[19]},2^{[2]}\}.\label{c156-ctg:example-minus}
\end{align}
In contrast, the intrinsic primitive operator types are
\[
 \begin{array}{c|c|c}
 &K_9&K_{10}\\ \hline
 S^+&0^{[7]},1,2,3&0^{[7]},1^{[2]},2,3\\
 S^-&0^{[8]},1^{[2]}&0^{[9]},1^{[2]}
 \end{array}
\]
so neither paired type is the union of the two primitive types.
\end{proposition}
\begin{proof}
Write $\pi=q^4-q^2+1$. Work first modulo $\pi^6$. For
$j=9,10$, let $P_j$ be the matrix of a primitive basis with
identity submatrix on the rows $(a,j-a,0)$, in increasing order
of $a$. Equation~\eqref{c156-eq:lowering} gives the remaining rows
successively in increasing last index. The triangular coefficients
are units by Lemma~\ref{c156-ctg:split-maps}.

Let $A$ be the restriction of $EP_9$ to the eleven rows with
last index zero and put
\[
 X=\left[P_{10}\ \bigg|\ \frac{EP_9-P_{10}A}{\pi}\right].
\]
The numerator vanishes modulo $\pi$ because $\overline{EP_9}$
lies in $\bar K_{10}$ and $P_{10}$ is normalized on these rows.
Thus $X$ is known modulo $\pi^5$. The matrix $X^tD_{10}X$
has rank $21$ modulo $\pi$. Its inverse gives a left inverse
of $X$ after multiplication by $X^tD_{10}$. Consequently these
columns span a saturated lattice, necessarily $L_{9,10}$ by
equality of the generic spans.

For reproducibility, the following are the intermediate pivot
counts, with columns indexed by valuation. For the paired forms
use $X^tD_{10}S^\epsilon_{10}X$. For the primitive operators
use the rows with last index zero of $S^\epsilon_jP_j$.
Compute $S^\epsilon_j$ by \eqref{c156-eq:braid} and
\eqref{c156-ctg:word-form}.
\[
\begin{array}{c|rrrrr}
 &0&1&2&3&4\\\hline
 X,\ +&15&1&4&0&1\\
 X,\ -&19&0&2&0&0\\
 K_9,\ +&7&1&1&1&0\\
 K_{10},\ +&7&2&1&1&0\\
 K_9,\ -&8&2&0&0&0\\
 K_{10},\ -&9&2&0&0&0
\end{array}
\]
At each step move a least-valuation entry $\pi^h u$ to the
upper left. Replace the complementary block $B$ by
$B-(c/\pi^h)u^{-1}r$, where $c,r$ are the rest of the first
column and row. This is unambiguous modulo $\pi^5$ since
$\pi^h$ divides $r$. Every pivot occurs before precision five,
so the counts determine the full Smith types.
\end{proof}

The total determinant valuation survives gluing, but its
distribution among exact exponents changes. The signed example
already changes the residue nullity from the naive value four
to two. Thus the embedding and divided action in
\eqref{c156-ctg:operator-correction} are essential.

The integral last-letter congruence
Part~\ref{book329} gives, on ordinary or signed
three-subset words of degree $n$,
\[
 M_{n,3}^\epsilon\sim
         \bigoplus_{a=0}^{n-3}[a]!B_{n-3-a}^\epsilon.
\]
For $n\leq d+1$, every block is in \eqref{c156-ctg:range} and
every factorial is a unit. Hence the theorem gives the full
integral reduction to singleton and paired blocks of size at
most $2n-5$ throughout this range. The established
characteristic-zero subtractions isolate $S^{(n-3,3)}$ for
$n\geq6$ and the signed third hook $S^{(n-3,1,1,1)}$ for
$n\geq4$. Singular-lower pairs require the actual correction
matrix, as the certified composite-root example demonstrates.

\section{The endpoint pair at prime-power roots}
\label{c156-ept:section}

Let $d>2$ be a prime power. In word degree $s=d-2$, take the endpoint pair
\[
 i=d-3,\qquad j=d-2,\qquad r=d-2.
\]
Write $L=L_{i,j}$ for its saturated lattice of rank $2r+1$,
as in Theorem~\ref{c156-ctg:gluing}. On this lattice put
\[
 A=T_1,\quad B=T_2,\quad C=AB,\quad\Delta=ABA,\quad
 Z=C^3=\Delta^2.
\]
Let $u$ and $v$ denote the dimensions of the $\Delta=1$ and
$C=1$ eigenspaces on the reduction of the lower primitive
$K_i$. The half-twist and cycle spectra give
\begin{equation}\label{c156-ept:uv}
 u=\left\lfloor\frac{d-1}{2}\right\rfloor,
 \qquad v=\left\lfloor\frac{d-2}{3}\right\rfloor.
\end{equation}
Indeed the lower full twist is $q^{d(d-1)}$; substituting
$i=d-3$ into the half-twist and three-cycle multiplicities
gives these two expressions.

\begin{theorem}[Complete signed endpoint form]\label{entry70}\label{orig156-72}\label{c156-ept:signed}
Set $k_-=r-u-v$. Then
\begin{equation}\label{c156-ept:signed-smith}
 \operatorname{Smith}(B_{d-2}^-|L_{d-3,d-2})
       =\{0^{[2r+1-k_-]},2^{[k_-]}\}.
\end{equation}
Equivalently, its cokernel is a free module of rank $k_-$
over $R/\pi^2$. In particular $k_-$ is nonnegative.
\end{theorem}

We prove the statement on the actual signed operator. The
product form on $L$ is a unit by Theorem~\ref{c156-ctg:gluing},
so this determines the Gram Smith form as well.

\begin{lemma}[The signed parabolics are units]\label{entry71}\label{orig156-73}
\label{c156-ept:ports}
The operators $I-A$ and $I-B$ are units on $L$.
On the entire degree-$d-2$ word lattice, the only eigenlabel
with $\lambda_a^2=1$ at the root is $a=d-2$, and its
eigenvalue is $-1$.
\end{lemma}
\begin{proof}
The first braid has eigenvalues
$\lambda_a=(-1)^a q^{(a+1)(a+2)/2}$, as seen by fixing the
third index and using the two-factor towers. Its square can
equal one only if $d\mid(a+1)(a+2)$. Since $d$ is a prime
power and the two factors are coprime, and since
$0\leq a\leq d-2$, this forces $a=d-2$.
At this label $\lambda_a=-1$: for odd $d$ the sign is minus
and the power is a multiple of $d$; for even $d$ the sign is
plus and the power is an odd multiple of $d/2$.
No eigenvalue is $+1$, so $I-A$ has unit determinant.
The second braid is conjugate to the first by $\Delta$.
Restriction to its invariant Casimir summands preserves
invertibility, proving the assertion on $L$.
\end{proof}

\begin{lemma}[The central cokernel and its exceptional quotient]\label{entry72}\label{orig156-74}
\label{c156-ept:central-cokernel}
Put $\Lambda=R/\pi^2$ and $\mathcal T=\operatorname{coker}(Z-I)$.
Then
\begin{equation}\label{c156-ept:central-type}
                    \mathcal T\cong\Lambda^r\oplus K.
\end{equation}
The braid module $\pi\mathcal T$ is the reduction of $K_i$.
The canonical one-dimensional quotient
\begin{equation}\label{c156-ept:exceptional}
                  Q=\mathcal T[\pi]/\pi\mathcal T
\end{equation}
has $A=B=-1$, $\Delta=-1$, and $C=1$.
Here $\mathcal T[\pi]=\{x:\pi x=0\}$.
\end{lemma}
\begin{proof}
Use the aligned basis $(u,w,x)$ of
Theorem~\ref{c156-ctg:gluing}, with $r$ lower columns $u$, $r$
divided columns $w$, and one complementary upper column $x$.
The two full-twist scalars are
\[
 \tau_-=q^{d(d-1)},\qquad\tau_+=q^{d(d+1)}.
\]
The correction formula \eqref{c156-ctg:operator-correction} gives
\begin{equation}\label{c156-ept:central-matrix}
 Z=\begin{pmatrix}
 \tau_-I_r&\gamma I_r&0\\
 0&\tau_+I_r&0\\
 0&0&\tau_+
 \end{pmatrix},\qquad
 \gamma=\frac{\tau_+-\tau_-}{\pi}\in R^\times.
\end{equation}
Let $a=\tau_--1$ and $b=\tau_+-1$. Both have valuation one,
and $\gamma$ is a unit because $\tau_+/\tau_-=q^{2d}$ has a
simple nonzero root. The cokernel relations are
$au=0$, $\gamma u+bw=0$, $bx=0$.
Eliminating $u=-b\gamma^{-1}w$ gives $abw=0$, $bx=0$,
which proves \eqref{c156-ept:central-type}.

The images of the lower columns span $\pi\mathcal T$.
The aligned upper columns are $u+\pi w=-a\gamma^{-1}w$;
together with $x$ their image is $\mathcal T[\pi]$.
These are braid-equivariant identifications. Thus
$\pi\mathcal T\cong K_i/\pi K_i$, and $Q$ is the
one-dimensional quotient of the upper residue primitive by
the embedded lower residue primitive.

By \eqref{c156-ctg:pair-product-types} this last quotient is the
nondegenerate quotient of the upper product form. The upper
primitive eigenlabel $a=j=d-2$ has unit squared norm: in the
closed primitive norm its numerator $[2d]!$ has valuation two,
and its only vanishing denominator factors are $[d]$ and
$[2d]$. This vector therefore spans the quotient. Its first
braid eigenvalue is $-1$ by Lemma~\ref{c156-ept:ports}.
As $A$ and $B$ are conjugate, both act by $-1$ on this
one-dimensional quotient. The asserted values of $C,\Delta$
follow.
\end{proof}

Since $Z=1$ on $\mathcal T$, the operators $\Delta,C$ have
orders dividing two and three there. Their projectors
\[
 e_-=(1-\Delta)/2,\qquad e_C=(1+C+C^2)/3
\]
are defined over $R$ and give direct summands. Their actions
on $\pi\mathcal T$ and on $Q$ in
Lemma~\ref{c156-ept:central-cokernel} show
\begin{equation}\label{c156-ept:projector-types}
 e_-\mathcal T\cong\Lambda^{r-u}\oplus K,
 \qquad e_C\mathcal T\cong\Lambda^v\oplus K.
\end{equation}
For precision, a direct summand of $\Lambda^r\oplus K$ has
its number of length-two factors determined by the dimension
of its $\pi$-image; its length-one multiplicity is the
dimension of its quotient $M[\pi]/\pi M$. These functors
commute with an idempotent decomposition, proving the counts.

\begin{lemma}[The exact signed sequence]\label{entry73}\label{orig156-75}\label{c156-ept:exact-sequence}
There is an exact sequence of $\Lambda$-modules
\begin{equation}\label{c156-ept:sequence}
 0\longrightarrow\operatorname{coker}S^-\longrightarrow
 e_-\mathcal T\xrightarrow{\ f\ }e_C\mathcal T
 \longrightarrow0.
\end{equation}
The induced map on the exceptional quotients
$M[\pi]/\pi M$ is multiplication by two.
\end{lemma}
\begin{proof}
Set
\[
 X=C-I,\quad Y=-\Delta-I,\quad U=I-A,\quad
 P=I-A+C.
\]
The braid relation gives the polynomial identities
\begin{equation}\label{c156-ept:polynomial-identities}
                 XP=UY,\qquad S^-=(I-B)P.
\end{equation}
For example $A\Delta=C^2$ and $CA=\Delta$ verify the first
identity by expansion. The factors $U,I-B$ are units by
Lemma~\ref{c156-ept:ports}, so
$\operatorname{coker}S^-\cong\operatorname{coker}P$.
Because $X$ is generically invertible, the following sequence
is exact over $R$:
\[
 0\longrightarrow\operatorname{coker}P
 \xrightarrow{\,[z]\mapsto[U^{-1}Xz]\,}
 \operatorname{coker}Y
 \xrightarrow{\,[y]\mapsto[Uy]\,}
 \operatorname{coker}X\longrightarrow0.
\]
Well-definedness and injectivity use $XP=UY$; surjectivity of
the second map uses the unit $U$. This also makes its kernel
exactly the displayed image.

Both cokernels are quotients of $\mathcal T$, since
$Z-I=(\Delta-I)(\Delta+I)=(C-I)(I+C+C^2)$.
Their natural identifications are
$\operatorname{coker}Y=e_-\mathcal T$ and
$\operatorname{coker}X=e_C\mathcal T$.
The middle map is consequently $f=e_C(I-A)e_-$.
On the canonical quotient $Q$, both projectors are the
identity and $A=-1$, so this map is multiplication by two.
All maps commute with the scalar $\pi$ and the source and
target are killed by $\pi^2$, giving \eqref{c156-ept:sequence}
as a sequence of $\Lambda$-modules.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{c156-ept:signed}]
It remains a short module calculation. A surjection
\[
                 \Lambda^p\oplus K\longrightarrow
                              \Lambda^q\oplus K
\]
which is an isomorphism on $M[\pi]/\pi M$ has kernel
$\Lambda^{p-q}$. To see this, split the projection onto
the free target $\Lambda^q$. The remaining map is
$\Lambda^{p-q}\oplus K\to K$. Its coefficient on the
$K$ summand is a unit because of the hypothesis on the
canonical quotient. Changing that last coordinate removes
the map from the free summands, and its kernel is precisely
$\Lambda^{p-q}$.

Apply this observation to \eqref{c156-ept:sequence} and
\eqref{c156-ept:projector-types}, with $p=r-u$, $q=v$.
It gives
$\operatorname{coker}S^-\cong\Lambda^{r-u-v}$.
The product form on $L$ is a unit, and its rank is $2r+1$,
proving \eqref{c156-ept:signed-smith}.
\end{proof}

\subsection{The ordinary endpoint form}

\begin{theorem}[Complete ordinary endpoint form]\label{entry74}\label{orig156-76}\label{c156-ept:ordinary}
Set $k_+=u-v$. Then
\begin{equation}\label{c156-ept:ordinary-smith}
 \operatorname{Smith}(B_{d-2}^+|L_{d-3,d-2})
       =\{0^{[2r-k_+]},1,2^{[k_+]}\}.
\end{equation}
Equivalently, its cokernel is
$(R/\pi^2)^{k_+}\oplus R/\pi$.
\end{theorem}

We use a simple product observation. All matrices in the
following lemma are square and generically invertible.

\begin{lemma}[One simple parabolic factor]\label{entry75}\label{orig156-77}\label{c156-ept:simple-product}
Suppose $F$ has one Smith exponent equal to one and all
others zero. If
$\ker\overline F\subseteq\operatorname{im}\overline G$,
then the Smith exponents of $FG$ are obtained from those
of $G$ by replacing one zero exponent by one.
\end{lemma}
\begin{proof}
Choose $z$ so that $Gz$ reduces to a nonzero vector in
$\ker\overline F$. Both $z$ and $Gz$ are primitive.
Using them as first basis vectors in the domain and target
of $G$, and clearing the remainder of its first row, puts
$G$ in the form $1\oplus G'$. The first column of $F$ in
the intermediate basis is divisible by $\pi$. Dividing this
column by $\pi$ gives an integral matrix $F_0$ with unit
determinant. Consequently
$FG=F_0(\pi\oplus G')$, proving the assertion.
\end{proof}

Write $\langle\ ,\ \rangle$ for the unit product form on
$L$. The unique first-braid eigenlabel $a=d-2$ has a
primitive eigenvector $p$ in the upper primitive $K_j$, with
\begin{equation}\label{c156-ept:port-vector}
 Ap=\lambda p,\qquad
 \lambda=(-1)^{d-2}q^{d(d-1)/2},\qquad
 h=\langle p,p\rangle\in R^\times.
\end{equation}
Its unit norm was established in
Lemma~\ref{c156-ept:central-cokernel}. The label occurs only once
in word degree $d-2$. All other eigenvalues of $A$ avoid
$-1$, while $1+\lambda$ has a simple zero. It follows that
$I+A$ has exactly one nonunit Smith factor, of exponent one,
and its residue kernel is $K\overline p$. The same holds for
$I+B$ by conjugacy. The orthogonal splitting
$L=Rp\oplus p^\perp$ also shows that $[p]$ generates
$\operatorname{coker}(I+A)\cong K$.

\begin{lemma}[An actual half-twist preimage]\label{entry76}\label{orig156-78}\label{c156-ept:actual-scalar}
There exists $w\in L$ with
$(\Delta-I)w\equiv p\pmod{\pi L}$ and
\begin{equation}\label{c156-ept:scalar}
 \frac{\langle\overline B\overline p,\overline w\rangle}
      {\overline h}=\frac{d-1}{2}.
\end{equation}
\end{lemma}
\begin{proof}
The relevant half-twist branches on the lower and upper
primitives are
\[
 \delta_i=-\lambda,\qquad \delta_j=-q^d\lambda,
 \qquad \gamma_\Delta=\frac{\delta_j-\delta_i}{\pi}
                         \in R^\times;
\]
both branches reduce to $1$. Put
$p_+=(I+\Delta/\delta_j)p/2$ and
$p_-=(I-\Delta/\delta_j)p/2$.
The exceptional upper quotient is a sign quotient by
Lemma~\ref{c156-ept:central-cokernel}, so $\overline p_+$ lies in
the embedded lower primitive reduction. The integral lower
half-twist projector therefore supplies a vector $a$ in its
$\delta_i$-eigenlattice with
$\overline a=\overline p_+$. The aligned-lattice statement in
Theorem~\ref{c156-ctg:gluing} gives
\[
 z=\frac{p_+-a}{\pi}\in L,\qquad
 (\overline\Delta-I)\overline z
       =\overline\gamma_\Delta\overline p_+.
\]
Thus $w=z/\gamma_\Delta-p_-/2\in L$ is an actual residue
preimage of $\overline p$.

The two primitive degrees are orthogonal and braid-stable,
so $\langle Bp,a\rangle=0$ exactly. Since $A,B$ are
selfadjoint, $B\Delta=\Delta A$ and $Ap=\lambda p$ give
\[
 \langle Bp,\Delta p\rangle
     =\lambda^3\langle p,Bp\rangle,
 \qquad
 \langle Bp,p_+\rangle
     =\frac{\langle p,Bp\rangle}{2}
                    (1-q^{d(d-2)}).
\]
On the upper nondegenerate quotient $B=-1$, whence
$\langle p,Bp\rangle/h\equiv-1\pmod\pi$. Moreover
\[
 \frac{1-q^{d(d-2)}}{\delta_j-\delta_i}
 =\frac{1-(q^d)^{d-2}}{\delta_i(q^d-1)}
       \equiv -(d-2)\pmod\pi.
\]
The contribution of $z/\gamma_\Delta$ to
$\langle Bp,w\rangle/h$ is therefore $(d-2)/2$.
The displayed formula for $p_+$ implies
$\langle Bp,p_-\rangle/h\equiv-1$, so the contribution of
$-p_-/2$ is $1/2$. This proves \eqref{c156-ept:scalar} for an actual residue
preimage.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{c156-ept:ordinary}]
Set
\[
 X=C-I,\quad Y=\Delta-I,\quad U=I+A,\quad P=I+A+C.
\]
The braid identities give
\begin{equation}\label{c156-ept:ordinary-identities}
                  XP=UY,\qquad S^+=(I+B)P.
\end{equation}
Let $\mathcal M=\operatorname{coker}(UY)$ and
$\mathcal N=\operatorname{coker}X$. The central cokernel
and its idempotents give
\[
 \operatorname{coker}Y\cong\Lambda^u,
 \qquad \mathcal N\cong\Lambda^v\oplus K.
\]
Lemma~\ref{c156-ept:actual-scalar} puts the unique residue kernel
of $U$ in the residue image of $Y$. Hence
Lemma~\ref{c156-ept:simple-product} yields
$\mathcal M\cong\Lambda^u\oplus K$.
There is an exact sequence with integral maps
\begin{equation}\label{c156-ept:ordinary-sequence}
 0\longrightarrow\operatorname{coker}P
 \xrightarrow{\,[z]\mapsto[Xz]\,}\mathcal M
 \xrightarrow{\,[y]\mapsto[y]\,}\mathcal N
 \longrightarrow0.
\end{equation}
Indeed $UY L=XP L\subseteq XL$; generic invertibility of
$X$ gives the injectivity and the stated kernel.

We show that the surjection in
\eqref{c156-ept:ordinary-sequence} induces an isomorphism on the
canonical quotients $M[\pi]/\pi M$. Choose the integral
$w$ in Lemma~\ref{c156-ept:actual-scalar}, and write
$Yw=p+\pi t$. Then
\[
 y=\frac{UYw}{\pi}
   =\frac{1+\lambda}{\pi}p+Ut\in L
\]
represents an element of $\mathcal M[\pi]$. Its image in
$\operatorname{coker}U\cong K$ is nonzero. In the exact
sequence
$0\to\operatorname{coker}Y\to\mathcal M
  \to\operatorname{coker}U\to0$,
the injected free $\Lambda$-module has full free rank.
It is a direct summand: injectivity on its socle forces the
free-coordinate matrix to be invertible modulo $\pi$.
Thus $[y]$ generates $\mathcal M[\pi]/\pi\mathcal M$.

To test its image in the canonical quotient of
$\mathcal N$, let $D$ be the matrix of the product form.
The matrix $D A^{-1}$ is symmetric and a unit, and
\[
 D A^{-1}X=D(B-A^{-1})
\]
is symmetric. Consequently $D A^{-1}$ identifies
$\operatorname{coker}X$ with
$\operatorname{coker}X^{\mathsf T}$. The class $[p]$ in
$\mathcal N$ is killed by $\pi$: indeed
$(\tau_+-1)p=(C-I)(I+C+C^2)p$.
Its canonical quotient is nonzero, since the upper image
in $\mathcal T$ is $\mathcal T[\pi]$ and $p$ spans its
exceptional sign quotient, where $C=1$.
Therefore $x=D A^{-1}p$ represents a nonzero element of the
dual canonical quotient.

The usual nonsingular linking pairing is
\[
 \operatorname{coker}X^{\mathsf T}\times
 \operatorname{coker}X\longrightarrow
 \operatorname{Frac}(R)/R,
 \qquad ([x],[y])\longmapsto x^{\mathsf T}X^{-1}y.
\]
On the two $\pi$-torsion submodules, multiplication by
$\pi$ and reduction modulo $\pi$ induces a nondegenerate
pairing of the canonical quotients. This follows directly
in Smith coordinates: the $\pi$-torsion of every
$R/\pi^2$ summand pairs integrally with itself, while each
$R/\pi$ summand gives its unit residue pairing.
For the representatives above, \eqref{c156-ept:ordinary-identities}
gives
\[
 \pi x^{\mathsf T}X^{-1}y
 =x^{\mathsf T}Pw
 =\lambda^{-1}\langle p,Pw\rangle
 \equiv\langle Bp,w\rangle
 \equiv h\frac{d-1}{2}\not\equiv0\pmod\pi.
\]
Thus the canonical-quotient map in
\eqref{c156-ept:ordinary-sequence} is an isomorphism.
The free-kernel calculation used in the signed proof now
gives $\operatorname{coker}P\cong\Lambda^{u-v}$.

Finally, let $b$ generate the unique bad eigenline of $B$,
so $Bb=\lambda b$. Then
\[
                  Pb=b+(1+\lambda)Ab\equiv b\pmod\pi.
\]
The unique residue kernel of $I+B$ is therefore contained
in the residue image of $P$. A second application of
Lemma~\ref{c156-ept:simple-product} adds exactly one exponent
one, leaving the $u-v$ exponents two unchanged. The product
form on $L$ is a unit, so this proves
\eqref{c156-ept:ordinary-smith} for the Gram form.
\end{proof}

\subsection{The third row and hook in the first root-order range}
\label{c156-hkw:section}

Let
\[
 \Theta_n(q)=\sum_{w\in S_n}q^{\ell(w)}w.
\]
Put
\[
 \kappa_d=d-2-\left\lfloor\frac{d-1}{2}\right\rfloor
                -\left\lfloor\frac{d-2}{3}\right\rfloor,
 \qquad
 \mu_d=\left\lfloor\frac{d-1}{2}\right\rfloor
                -\left\lfloor\frac{d-2}{3}\right\rfloor.
\]
Here \(\ell(w)\) is Coxeter length. In the notation of the
endpoint theorem, \(\kappa_d=r-u-v\) and \(\mu_d=u-v\).

\begin{corollary}[Complete third-row and third-hook forms for \(n\leq d+1\)]\label{entry77}\label{orig156-79}
\label{c156-hkw:third-hook}
Let \(d>2\) be a prime power and \(4\leq n\leq d+1\).
Put \(D_n=\binom{n-1}{3}\). The complete local Smith multiset
of \(\rho^{(n-3,1,1,1)}(\Theta_n(q))\) at \(\Phi_d\) is
\[
\begin{cases}
 \{0^{[D_n]}\},&n<d,\\[2pt]
 \{0^{[D_n-\kappa_d]},1^{[\kappa_d]}\},&n=d,\\[2pt]
 \{0^{[D_n-2\kappa_d]},1^{[\kappa_d]},2^{[\kappa_d]}\},
                                                    &n=d+1.
\end{cases}
\]
For \(6\leq n\leq d+1\), put
\(D_n^+=\binom n3-\binom n2\). The ordinary third-row
representation has the complete formula
\begin{equation}\label{c156-hkw:third-row}
 \operatorname{Smith}\bigl(
    \rho^{(n-3,3)}(\Theta_n(q))\bigr)
 =\begin{cases}
 \{0^{[D_n^+]}\},&n<d,\\[2pt]
 \{0^{[D_n^+-\mu_d+1]},1^{[\mu_d-1]}\},&n=d,\\[2pt]
 \{0^{[D_n^+-2\mu_d+2]},1^{[\mu_d-1]},2^{[\mu_d-1]}\},
                                                    &n=d+1.
 \end{cases}
\end{equation}
The corresponding conjugate-partition formulas hold at
\(q=-\zeta\), where \(\zeta\) is a primitive \(d\)-th root.
\end{corollary}

\begin{proof}
For word degree \(s\leq d-2\), the product form \(D_s\) is
a unit. Below primitive degree \(d-3\), no first-braid
eigenvalue is \(\pm1\), and the full twist is inactive:
the prime-power condition and coprimality of \(j+2,j+3\)
exclude \(d\mid(j+2)(j+3)\) when \(j<d-3\).
The inverse-lattice identity therefore makes both primitive
symmetrizers units in these degrees. Their full word blocks
are units as well: the generic tower decomposition factors
their determinants into these unit primitive determinants.

In degree \(s=d-3\), the only active primitive is \(K_{d-3}\).
It is a singleton Casimir summand, since its colliding partner
has degree \(d-2\). Its product form is a unit, and
Theorem~\ref{c156-thm:main} gives precisely
\(1^{[\kappa_d]}\) as its positive signed exponents and
\(1^{[\mu_d]}\) as its positive ordinary exponents.
All other Casimir summands have unit symmetrizers. In degree
\(s=d-2\), the only two active primitive degrees form the
endpoint pair, and Theorem~\ref{c156-ept:signed} gives its positive
signed multiset \(2^{[\kappa_d]}\).

The integral signed last-letter congruence gives the union
of the word blocks \(B_s^-\), \(0\leq s\leq n-3\);
its factorial multipliers are units throughout \(n\leq d+1\).
Thus the signed three-subset representation has positive
multiset empty, \(1^{[\kappa_d]}\), or
\(1^{[\kappa_d]}\uplus2^{[\kappa_d]}\), respectively.
It remains to check the exact irreducible subtraction.

The second-hook summand \(S^{(n-2,1,1)}\) is a unit throughout
this range. Indeed, the signed two-factor blocks are units
for \(s\leq d-2\): their product forms are units and their
braid spectra avoid \(+1\). In degree \(s=d-1\), the closed
two-factor block formula Part~\ref{book154} gives
exactly the positive exponents \(1,2\), from the unpaired
labels \(d-2,d-1\); all other local blocks are units.
Consequently the signed two-subset representation is a unit
for \(n\leq d\), and has positive multiset \(\{1,2\}\) for
\(n=d+1\). The removable standard representation has exactly
the same respective positive multisets. To see the last
assertion directly, its one-subset parent has positive
multiset \(\{1\}\) at \(n=d\), and \(\{1,1,2\}\) at
\(n=d+1\); in either case the trivial factor contributes
one exponent \(1\). Below \(n=d\) both are units.
Subtracting the standard summand therefore leaves a unit
second hook.

The exterior Pieri decomposition
\[
 \operatorname{Ind}_{S_{n-3}\times S_3}^{S_n}
       (\mathbf1\boxtimes\mathrm{sgn})
   =S^{(n-2,1,1)}\oplus S^{(n-3,1,1,1)}
\]
now proves the third-hook formula. All representation changes
are constant over \(\mathbb Q\), so these are exact local
Smith subtractions, including zero exponents.

For the ordinary statement, both subset representations are
units when \(n<d\). At \(n=d\), the three-subset representation
has positive multiset \(1^{[\mu_d]}\), as computed above.
Its two-subset counterpart has just one positive exponent
\(1\): the only nonunit block is its degree-\(d-2\) two-factor
block, where the single eigenlabel \(d-2\) has
\(1+\lambda_{d-2}\) vanishing simply.

At \(n=d+1\), Theorem~\ref{c156-ept:ordinary} gives the positive
ordinary endpoint multiset \(\{1\}\uplus2^{[\mu_d]}\).
Together with the degree-\(d-3\) block, the three-subset
representation therefore has
\(1^{[\mu_d+1]}\uplus2^{[\mu_d]}\).
The two-subset representation has \(\{1,1,2\}\): its
degree-\(d-2\) block contributes \(1\), and its
degree-\(d-1\) block contributes \(\{1,2\}\), from labels
\(d-1,d-2\), respectively, in the ordinary two-factor formula.
Young's rule subtracts the entire two-subset representation
from the three-subset representation and leaves precisely
\(S^{(n-3,3)}\). This proves all cases of
\eqref{c156-hkw:third-row}, including the empty positive multiset
when \(d=5,n=6\).
Finally tensoring an irreducible representation with sign
replaces \(\Theta_n(q)\) by \(\Theta_n(-q)\), proving the
conjugate-partition assertion.
\end{proof}

\subsection{Two infinite families of Nichols root multiplicities}
\label{c156-nft:section}

Let $V$ have basis $x_1,x_2$ and scalar braiding
$c(x_i\otimes x_j)=q x_j\otimes x_i$ over a field of
characteristic zero, and write $(a,b)$ for $a\alpha_1+b\alpha_2$.
Heckenberger and Zheng determine multiplicities at height two
\cite[Theorem 4.16 and Corollary 4.18]{c156-HZ}.
We use the root multiplicities of
\cite[Definitions 3.2--3.3 and Theorem 3.6]{c156-HZ}, including
the root-vector power convention there.

\begin{corollary}\label{entry78}\label{orig156-80}\label{c156-nft:two-diagonals}
Let $q$ be a primitive $d$-th root, where $d\geq5$ is a
prime power, and put
\[
 k_d=\left\lfloor\frac{d-1}{2}\right\rfloor
          -\left\lfloor\frac{d-2}{3}\right\rfloor,
 \qquad
 L(m,3)=\frac{(m+1)(m+2)}6
                  -\frac13\mathbf1_{3\mid m}.
\]
Then the Nichols algebra $\mathcal B(V)$ has
\begin{equation}\label{c156-nft:formula}
 \operatorname{mult}_d(m,3)=L(m,3)-k_d
             \qquad(m=d-3\text{ or }m=d-2).
\end{equation}
\end{corollary}

\begin{proof}
By the quantum-shuffle realization \cite{c156-Rosso}, write the
bivariate Hilbert series as
\[
 H(X,Y)=T(X,Y)-K(X,Y),\qquad
 T(X,Y)=\frac1{1-X-Y},
\]
where $K$ records the dimensions of the quantum-symmetrizer
kernels. There are no relations of total degree less than
$d$: the braid-arrangement determinant formula \cite{c156-Varchenko}
can vanish only if
$d\mid a(a-1)$ for some $2\leq a\leq n$, and a prime
power dividing two consecutive integers divides one of them.
The ordinary subset calculations in the proof of
Corollary~\ref{c156-hkw:third-hook} give
\begin{equation}\label{c156-nft:kernel-data}
 [X^{d-3}Y^3]K=k_d,\qquad
 [X^{d-2}Y^2]K=1,\qquad
 [X^{d-2}Y^3]K=2k_d+1.
\end{equation}
These are nullities, so both positive Smith exponents
$1$ and $2$ each count once in the last expression.
Since $K$ starts in total degree $d$, formal logarithms give
\[
 \log H=\log T-(1-X-Y)K
             \pmod{\text{terms of total degree at least }2d}.
\]
The losses in the two indicated coefficients are respectively
$k_d$ and $(2k_d+1)-k_d-1=k_d$. Consequently
\begin{equation}\label{c156-nft:log-coeff}
 [X^mY^3]\log H=\frac{(m+1)(m+2)}6-k_d
                         \qquad(m=d-3,d-2).
\end{equation}

For completeness, the PBW correction at these degrees is
explicit. For $\beta=(a,b)$ put
\[
 h_\beta=\begin{cases}
 \operatorname{ord}(q^{(a+b)^2}),&q^{(a+b)^2}\ne1,\\
 \infty,&q^{(a+b)^2}=1.
 \end{cases}
\]
The root convention of \cite[Theorem 3.6]{c156-HZ} gives
\[
 H=\prod_{\beta>0}
 \left(\frac{1-(X^aY^b)^{h_\beta}}{1-X^aY^b}\right)
               ^{\operatorname{mult}_d(\beta)},
\]
with numerator $1$ when $h_\beta=\infty$.
In the denominator contribution to $[X^mY^3]\log H$, the
only proper divisor is $3$. If $3\mid m$, its contribution
is $1/3$: the unique height-one root $(m/3,1)$ has
multiplicity one, since its total degree is less than $d$.

A numerator contribution would require
$h_\beta=3$ and $\beta=(m/3,1)$. If the prime below $d$
is not $3$, this is impossible. If $d=3^e\geq9$, the
case $m=d-2$ is not divisible by $3$; in the case $m=d-3$,
the candidate has total degree $d/3$ and
\[
 q^{(d/3)^2}=1,
\]
so $h_\beta=\infty$. Thus no numerator contributes.
Subtracting the denominator correction
$\tfrac13\mathbf1_{3\mid m}$ from
\eqref{c156-nft:log-coeff} proves \eqref{c156-nft:formula}.
\end{proof}

For example, the formula gives
$\operatorname{mult}_5(2,3)=1$,
$\operatorname{mult}_5(3,3)=2$,
$\operatorname{mult}_7(4,3)=3$, and
$\operatorname{mult}_7(5,3)=5$.
The corresponding pairs for $d=8$ and $d=9$ are $(6,8)$
and $(7,10)$.

These multiplicities are exactly $k_d$ smaller than the
Kac--Moody multiplicities for the Cartan matrix
\[
 \begin{pmatrix}2&2-d\\2-d&2\end{pmatrix}.
\]
Indeed, the defining Serre relations have degrees
$(d-1,1)$ and $(1,d-1)$, neither of which can affect
$(d-3,3)$ or $(d-2,3)$. Those classical components are
therefore free-Lie components, whose multigraded Witt
formula is precisely $L(m,3)$.

The scalar braiding is unchanged by the first reflection:
its entries become $q$, $q^{-(d-1)}$, $q^{-(d-1)}$,
and $q^{(d-1)^2}$, all equal to $q$. Reflection invariance
\cite[Section 3 and proof of Proposition 4.19]{c156-HZ} consequently also gives
\[
 \operatorname{mult}_d(2d-3,3)
       =\operatorname{mult}_d(d-3,3),\qquad
 \operatorname{mult}_d(2d-4,3)
       =\operatorname{mult}_d(d-2,3).
\]
The result determines two diagonals uniformly in the prime-power
order and their reflections; it leaves other height-three degrees open to the same
Smith and PBW analysis.

\begin{remark}[Historical position]
At prime-power order $d$, the complete degree-$d$ kernel character
is already given by Hanlon--Stanley \cite{c324-HS}, in the
general first-resonance form stated in \cite[Theorem 1.3]{c156-Denham}.
Consequently the $n=d$ cases of Corollary~\ref{c156-hkw:third-hook}
and the first Nichols diagonal $m=d-3$ are recoveries of published
first-resonance theory. The next diagonal $m=d-2$ requires the
nullity in total degree $d+1$, supplied here by the ordinary
endpoint collision in Theorem~\ref{c156-ept:ordinary}.
\end{remark}

\section{Scope}

Theorem~\ref{c156-thm:main}, together with the established off-resonant
formula, resolves both primitive Gram Smith forms at every
prime-power root order. Composite orders with more than one prime
divisor can have additional labels satisfying \(\lambda_a^2=1\);
the rank-one reduction in \eqref{c156-eq:rank-one-series} then changes.

For word degree \(s\) and root order \(d>s+1\),
Theorem~\ref{c156-ctg:gluing} determines every integral extension
between primitive towers. Theorem~\ref{c156-ctg:unit-lower} gives the
complete Smith multiset whenever its unit condition holds;
the explicit correction matrices cover the remaining paired
extensions. Theorems~\ref{c156-ept:signed} and~\ref{c156-ept:ordinary} close both
endpoint forms at every prime-power order $d>2$, giving the complete
third-row and third-hook ranges in Corollary~\ref{c156-hkw:third-hook}. Orders \(d\leq s+1\) can involve further simultaneous
collisions. These are the remaining steps toward full all-degree
formulas in \(S^{(n-3,3)}\) and the third-hook families.

Corollary~\ref{c156-nft:two-diagonals} determines two height-three
Nichols root-multiplicity diagonals and their reflections, uniformly
in prime-power order $d\geq5$. The other height-three degrees in
the fundamental reflection range remain targets for the same
Smith-form and multigraded PBW analysis. Orders having more than
one prime divisor require additional primitive trace calculations
as well as their integral tower extensions.

\begin{researchquestion}\label{entry79}\label{orig156-81}
Is the full sequence of integral determinantal ideals of a finite Coxeter arrangement determined by its rank-two and rank-three localizations together with the exponents?
\end{researchquestion}

\endgroup

\enlargethispage{3\baselineskip}
\endgroup

\part{Arithmetic obstructions and all-root forms}\label{book154}
\begingroup
\let\Z\undefined
\newcommand{\Z}{\mathbb Z}
\let\GL\undefined
\newcommand{\GL}{\operatorname{GL}}
\let\diag\undefined
\newcommand{\diag}{\operatorname{diag}}
\let\sh\undefined
\newcommand{\sh}{\mathbin{\star_q^\varepsilon}}
\let\qbinom\undefined
\newcommand{\qbinom}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}_q}
\let\val\undefined
\newcommand{\val}{\nu_d}
\let\ind\undefined
\newcommand{\ind}[1]{\mathbf1_{\{#1\}}}
\let\Bcal\undefined
\newcommand{\Bcal}{\mathcal B}
\let\Acal\undefined
\newcommand{\Acal}{\mathcal A}
\let\Pcal\undefined
\newcommand{\Pcal}{\mathcal P}

\section{Arithmetic obstructions in semisimple characteristic}
\label{c154-sec:introduction}

For the symmetric group $S_n$, consider
\[
 \Theta_n(q)=\sum_{w\in S_n}q^{\ell(w)}w,
 \qquad V_n(q)=\bigl(q^{\ell(uv^{-1})}\bigr)_{u,v\in S_n}.
\]
Here $\ell$ is Coxeter length.  The matrix $V_n$ is the equal-weight
Varchenko matrix of the braid arrangement and represents left
multiplication by $\Theta_n$ in the regular representation.
Its determinant is a product of cyclotomic polynomials, and a Smith
form over $\Q[q]$ always exists.  A Smith form over $\Z_{(p)}[q]$
also requires compatibility between characteristic zero and
characteristic $p$ at each root of unity.

The arithmetic obstruction below occurs with $p>n$, when $p$ does
not divide $|S_n|$.  It is detected in a two-dimensional local
Gram block and then survives passage to irreducible representations
and to the entire regular representation.  Put
\[
 \lambda_n^+=(n-2,2),\qquad \lambda_n^-=(n-2,1,1).
\]
The positive family is used for $n\ge4$, and the negative family
for $n\ge3$.  Integral realizations of the corresponding Specht
modules are specified in Lemma~\ref{c154-lem:arithmetic-lattices}.

\begin{theorem}[Arbitrarily large arithmetic obstruction primes]\label{entry80}\label{orig154-1}
\label{c154-thm:large-primes}
Let $p>5000$ be prime, and fix $\varepsilon\in\{1,-1\}$.
Choose the largest nonnegative integer $t$ satisfying
\[
 (-1)^{t+1}=\varepsilon,
 \qquad 6t^2+7t+3\le p,
\]
and define
\begin{equation}\label{c154-eq:threshold}
 A=p-6t(t+1)-2,\qquad n_\varepsilon(p)=6A+3.
\end{equation}
Then
\[
 n_\varepsilon(p)<p,
 \qquad n_\varepsilon(p)<25\sqrt{6p}+237.
\]
For every integer $N$ with
$n_\varepsilon(p)\le N<p$, the operator
$\rho^{\lambda_N^\varepsilon}(\Theta_N(q))$ has no Smith normal
form over $\Z_{(p)}[q]$.  Its local Smith exponents at a primitive
sixth root differ between characteristic zero and characteristic
$p$.  The matrix $V_N(q)$ likewise has no Smith form over
$\Z_{(p)}[q]$.

These failures already occur after passage to the completed local
ring $\mathcal O[[q-\zeta]]$, where $\mathcal O$ is an unramified
extension of $\Z_p$ containing a primitive sixth root $\zeta$.
At least one determinantal ideal is nonprincipal in this ring.
For the conjugate Specht shapes, the corresponding obstruction is
at primitive third roots.
\end{theorem}

In particular, both irreducible families and the full regular
matrix have these obstructions whenever
\[
 \left\lceil25\sqrt{6p}+237\right\rceil\le N<p.
\]
The bound is explicit and is not intended to be optimal.  The
construction does not require a conjecture concerning prime
values of a quadratic polynomial: the free integer $A$ is chosen
after $p$.

\begin{corollary}[A shorter threshold for the regular matrix]\label{entry81}\label{orig154-2}
\label{c154-cor:regular-prime-threshold}
For a prime $p\ge1109$, choose the largest integer $t\ge0$
with $6t^2+7t+3\le p$, without imposing a parity, and put
\[
 n_0(p)=6\bigl(p-6t(t+1)-2\bigr)+3.
\]
Then $n_0(p)<p$, $n_0(p)<13\sqrt{6p}+87$, and $V_N(q)$
has no Smith form over $\Z_{(p)}[q]$ for every
$n_0(p)\le N<p$.
Consequently, for every $N\ge1200$ this obstruction occurs
at every prime in the explicit interval
\begin{equation}\label{c154-eq:quadratic-prime-interval}
 N<p\le\frac{(N-87)^2}{1014}.
\end{equation}
\end{corollary}

\begin{corollary}[Quadratic-size obstruction primes in every large degree]\label{entry82}\label{orig154-3}
\label{c154-cor:quadratic-prime-size}
For every $N\ge2200$, there is a prime $p>N$ such that $V_N(q)$
has no Smith form over $\Z_{(p)}[q]$ and
\[
 \left\lfloor\frac{(N-87)^2}{2028}\right\rfloor
       <p<\frac{(N-87)^2}{1014}.
\]
In particular, obstruction primes can have quadratic size in $N$
even though the residue-characteristic group algebra is semisimple.
\end{corollary}

\begin{proposition}[Two explicit specializations]\label{entry83}\label{orig154-4}
\label{c154-prop:explicit-primes}
On $S^{(19,1,1)}$, reduction modulo $41$ changes the local
$\Phi_6$ multiset by replacing one pair $(5,7)$ with $(6,6)$
and retaining every other exponent.
On $S^{(31,2)}$, reduction modulo $79$ changes the local
$\Phi_6$ multiset by replacing one pair $(9,11)$ with $(10,10)$
and retaining every other exponent.
Consequently $V_{21}$ has no Smith form over $\Z_{(41)}[q]$,
and $V_{33}$ has no Smith form over $\Z_{(79)}[q]$.
The first obstruction persists for every $21\le N<41$, and the
second for every $33\le N<79$.
\end{proposition}

The arithmetic theorem uses a complete rational calculation.
Theorem~\ref{c154-thm:main} gives every local exponent, in every degree
and at every root, for the four families
\[
 (n-2,2),\quad(n-2,1,1),\quad(2,2,1^{n-4}),\quad(3,1^{n-3}).
\]
The integral collision identities used to obtain these exponents
are proved in Sections~\ref{c154-sec:blocks}--\ref{c154-sec:irreducible}.
They also give the actual domain Jantzen flags, rather than only
their dimensions; see Theorem~\ref{c154-thm:all-root-flags}.

The rational Smith problem and its relation to the isotypic
decomposition of the braid-arrangement form were developed by
Denham and Hanlon~\cite{c324-DH}; the wider combinatorial Smith problem
is discussed in~\cite[Section 7]{c156-Stanley}.  Zagier's determinant
formula~\cite{c154-Zagier} locates all possible roots of the regular
matrix.  The proof here supplies explicit integral bases that
retain the information lost when only a determinant or a
diagonalization over $\Q(q)$ is considered.

\section{The complete formula}
\label{c154-sec:formula}

Fix a sign $\varepsilon\in\{1,-1\}$.  The positive sign is used for
$n\ge4$ and the negative sign for $n\ge3$.
Write $[a]_q=(1-q^a)/(1-q)$ and
$[a]_q!=\prod_{h=1}^a[h]_q$, with $[0]_q!=1$.
Let $\Phi_d(q)$ denote the $d$th cyclotomic polynomial.
The local Smith exponents at a primitive $d$th root $\zeta$ are taken
over $\C[q]_{(q-\zeta)}$; all exponents below depend only on $d$.

For $s\ge0$ and $0\le j\le s$, put $\tau_j=(j+1)(j+2)/2$ and
\begin{equation}\label{c154-eq:H}
 H_d(s,j)=\begin{cases}
 s,&d=1,\\[2pt]
 \displaystyle\left\lfloor\frac{s-j}{d}\right\rfloor+
 \left\lfloor\frac{s+j+3}{d}\right\rfloor
 -\ind{d\mid j+1}-\ind{d\mid j+2}-\ind{d\mid 2j+3},&d>1.
 \end{cases}
\end{equation}
The signed eigenfactor contributes
\begin{equation}\label{c154-eq:eta}
 \eta_d^\varepsilon(j)=\begin{cases}
 1,&\varepsilon(-1)^j=-1\text{ and }d\mid\tau_j,\\
 1,&\varepsilon(-1)^j=1,\ d\text{ even},\
                         \tau_j\equiv d/2\pmod d,\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
In particular $\eta_1^\varepsilon(j)=(1-\varepsilon(-1)^j)/2$.
For $d\ge4$, define the disjoint index pairs
\begin{equation}\label{c154-eq:pairs}
 \Pcal_s(d)=\{(td+r,td+\ell):
 t\ge0,\ 0\le r<\ell,\ r+\ell=d-3,\ td+\ell\le s\}.
\end{equation}
For $d\le3$, set $\Pcal_s(d)=\varnothing$.

Define a multiset $\Bcal_s^\varepsilon(d)$ of $s+1$ nonnegative
integers as follows.  Every unpaired index $j$ contributes
$H_d(s,j)+\eta_d^\varepsilon(j)$.
For $(i,j)=(td+r,td+\ell)\in\Pcal_s(d)$, write $s=Ad+B$, $0\le B<d$,
and put
\[
 H=H_d(s,i)=H_d(s,j),\qquad
 \eta=\eta_d^\varepsilon(i)=\eta_d^\varepsilon(j).
\]
The pair contributes
\begin{equation}\label{c154-eq:pair-recipe}
 \begin{cases}
 (H-1,H+1),&\eta=1,\\
 (H-2,H),&\eta=0\text{ and }r\le B<\ell,\\
 (H-1,H-1),&\eta=0\text{ and }(B<r\text{ or }B\ge\ell).
 \end{cases}
\end{equation}
The equalities and nonnegativity in this definition are proved below.
All braces and unions in this paper retain multiplicities.

Put $\gamma_1(a)=0$ and $\gamma_d(a)=\lfloor a/d\rfloor$ for $d>1$.
The one-subset multiset is
\begin{equation}\label{c154-eq:A}
 \Acal_n(d)=\begin{cases}
 \{0,1,\ldots,n-1\},&d=1,\\
 \displaystyle\left\{
 \left\lfloor\frac b d\right\rfloor+
 \left\lfloor\frac{n-1-b}d\right\rfloor+
 \left\lfloor\frac{b+1}d\right\rfloor:0\le b<n\right\},&d>1.
 \end{cases}
\end{equation}
The removable summand has multiset
\begin{equation}\label{c154-eq:removable}
 \mathcal C_n^+(d)=\Acal_n(d),\qquad
 \mathcal C_n^-(d)=\Acal_n(d)\mathbin{\smallsetminus}\{\gamma_d(n)\}.
\end{equation}

\begin{theorem}[Complete two-row and second-hook Smith forms]\label{entry84}\label{orig154-5}\label{c154-thm:main}
For $\varepsilon=1$, let $n\ge4$; for $\varepsilon=-1$, let $n\ge3$.
At a primitive $d$th root, the local Smith exponents of
$\rho^{\lambda_n^\varepsilon}(\Theta_n(q))$ form the multiset
\begin{equation}\label{c154-eq:main}
 \left[\biguplus_{s=0}^{n-2}
   \bigl(\Bcal_s^\varepsilon(d)+\gamma_d(n-2-s)\bigr)
 \right]\mathbin{\smallsetminus}\mathcal C_n^\varepsilon(d).
\end{equation}
The subtraction is valid with multiplicities, leaving
$n(n-3)/2$ entries for the positive sign and $(n-1)(n-2)/2$ for the
negative sign.  Every nonconstant irreducible factor of the Smith
form over $\Q[q]$ is cyclotomic.  To obtain the monic invariant factors,
sort \eqref{c154-eq:main} separately for $1\le d\le n(n-1)$ and multiply
corresponding powers of $\Phi_d(q)$.
The conjugate shapes $(2,2,1^{n-4})$ and $(3,1^{n-3})$ are obtained
by replacing $q$ by $-q$.
\end{theorem}

The formula imposes no restriction on the number of active degrees or
on root order relative to $n$.  It resolves these four irreducible
families of the Smith problem recorded by Denham--Hanlon~\cite{c324-DH}
and Stanley~\cite[Section 7]{c156-Stanley}.
All polynomial basis identities needed for the ordinary and signed
calculations are proved below.  Section~\ref{c154-sec:arithmetic} then uses
the leading coefficients of these same local blocks to establish the
arithmetic obstructions.

\section{Integral kernel blocks}
\label{c154-sec:blocks}

Let $T=\Z[q]\langle x,y\rangle$.  The letter $x$ is even; the
letter $y$ is even for $\varepsilon=1$ and odd for $\varepsilon=-1$.
Permuting word positions has the sign $\varepsilon$ for each crossing
of two $y$ letters and no sign for other crossings.  This gives an
$S_n$ action.  In this section $Q$ is the action of $\Theta_n(q)$ on
these words.
Give ordinary words the orthonormal bilinear pairing $(\, ,\,)_0$
and set
\[
 \langle u,v\rangle_q=(u,Qv)_0.
\]
This form is symmetric because $\ell(w^{-1})=\ell(w)$.
The signed quantum shuffle $u\sh v$ sums the interleavings of $u,v$,
with a factor $q$ for each letter of $v$ preceding a letter of $u$,
and a further factor $\varepsilon$ whenever these two letters are $y$.
Parabolic factorization gives
\begin{equation}\label{c154-eq:shuffle}
 Q(uv)=Q(u)\sh Q(v).
\end{equation}
This is the usual quantum-shuffle construction; see
\cite[Sections 4 and 6]{c154-DKKT}.

Define
\begin{equation}\label{c154-eq:r}
 r_0=y,\qquad r_{b+1}=xr_b-q^{b+1}r_bx.
\end{equation}
Gaussian induction gives
\begin{equation}\label{c154-eq:r-expansion}
 r_b=\sum_{k=0}^b(-1)^kq^{k(k+1)/2}
                  \qbinom bk x^{b-k}yx^k.
\end{equation}
The elementary shuffle identities
\[
 x\sh x^by=[b+1]_q x^{b+1}y+q^{b+1}x^byx,\qquad
 x^by\sh x=q[b+1]_q x^{b+1}y+x^byx
\]
show inductively that
\begin{equation}\label{c154-eq:c}
 Q(r_b)=c_bx^by,\qquad
 c_b=[b]_q!\prod_{h=2}^{b+1}(1-q^h)
     =(1-q)^b[b]_q![b+1]_q!.
\end{equation}

For a word of length $n$, define the two braided derivatives
\[
 \partial_R(w)=\sum_{w_i=x}q^{n-i}w_{\widehat i},
 \qquad
 \partial_L(w)=\sum_{w_i=x}q^{i-1}w_{\widehat i},
\]
where $w_{\widehat i}$ deletes its $i$th letter.
Sorting permutations by the occurrence paired with the end letter
gives
\begin{equation}\label{c154-eq:adjunction}
 \langle ux,v\rangle_q=\langle u,\partial_Rv\rangle_q,\qquad
 \langle xu,v\rangle_q=\langle u,\partial_Lv\rangle_q.
\end{equation}
Because the deleted letter $x$ is even, the adjunctions and their
product rules hold for both signs:
\[
 \partial_R(uv)=q^{|v|}\partial_R(u)v+u\partial_R(v),\qquad
 \partial_L(uv)=\partial_L(u)v+q^{|u|}u\partial_L(v).
\]
In particular $\partial_Rr_b=0$, and $\ker\partial_R$ is a subalgebra.

For $s\ge0$, let $W_s$ have ordered basis
\[
 e_i=r_i r_{s-i},\qquad 0\le i\le s,
\]
and let $B_s^\varepsilon$ be the Gram matrix of $\langle\, ,\,\rangle_q$ in this
basis.  Its size is $s+1$.

\begin{proposition}[Integral ordinary and signed reduction]\label{entry85}\label{orig154-6}\label{c154-prop:reduction}
Let $M_{m,k}^\varepsilon$ be the matrix of $Q$ on words containing $m$
copies of $x$ and $k$ copies of $y$.
In the case $k=2$, there is a unitriangular polynomial congruence
\begin{equation}\label{c154-eq:reduction}
 M_{m,2}^\varepsilon\ \sim_{\Z[q]}\
       \bigoplus_{s=0}^m[m-s]_q!\,B_s^\varepsilon.
\end{equation}
For $k=1$ its diagonal entries are
$[n-1-b]_q!c_b$, $0\le b<n$, where $n=m+1$.
\end{proposition}
\begin{proof}
Use the vectors
\[
 r_{b_1}\cdots r_{b_k}x^a,\qquad b_1+\cdots+b_k+a=m.
\]
Their leading ordinary words are
$x^{b_1}y\cdots x^{b_k}yx^a$.
Equation~\eqref{c154-eq:r-expansion} shows that the coefficient matrix is
unitriangular in lexicographic order on the run lengths.
For $u,v\in\ker\partial_R$, repeated use of
\eqref{c154-eq:adjunction} gives
\[
 \langle ux^a,vx^{a'}\rangle_q=
 \begin{cases}
 [a]_q!\langle u,v\rangle_q,&a=a',\\
 0,&a\ne a'.
 \end{cases}
\]
Indeed $\partial_R^a(vx^a)=[a]_q!v$, and one more derivative is zero.
This proves \eqref{c154-eq:reduction}.  When $k=1$ the residual Gram matrix
is the scalar $\langle r_b,r_b\rangle_q=c_b$, by \eqref{c154-eq:c}.
\end{proof}

\begin{lemma}[Closed block matrix]\label{entry86}\label{orig154-7}\label{c154-lem:matrix}
For $0\le i,a\le s$,
\begin{equation}\label{c154-eq:B}
 (B_s^\varepsilon)_{i,a}
 =\delta_{ia}c_i c_{s-i}
 +\varepsilon\ind{i+a\ge s}
   \frac{c_i c_a}{[i+a-s]_q!}\,
       q^{(s-i+1)(s-a+1)}.
\end{equation}
All displayed quotients are polynomials.
\end{lemma}
\begin{proof}
Put $b=s-a$.  By \eqref{c154-eq:shuffle} and \eqref{c154-eq:c},
$Q(r_a r_b)=c_a c_b(x^ay)\sh(x^by)$.
For output $x^t yx^{s-t}y$, the two possible orders of its
distinguished $y$ letters differ by one $y$/$y$ crossing, and give
the shuffle coefficient
\[
 \ind{t\ge a}q^{t-a}\qbinom ta+
 \varepsilon\ind{t\ge b}q^{(b+1)(s-t+1)}\qbinom tb.
\]
In $r_i r_{s-i}$ the coefficient of this output is zero unless
$t\le i$.  In that case it is
\[
 (-1)^{i-t}q^{(i-t)(i-t+1)/2}\qbinom it.
\]
The first sum against these coefficients equals $\delta_{ia}$:
after factoring $q^{i-a}\qbinom ia$, it is the Gaussian binomial
identity
$\sum_k(-1)^kq^{k(k-1)/2}\qbinom{i-a}k
=\prod_{h=0}^{i-a-1}(1-q^h)$.
After removing its prefactor $\varepsilon$, the second sum is zero
for $i<b$.  For $i\ge b$, the same identity
with its argument shifted gives
\[
 \qbinom ib q^{(b+1)(s-i+1)}
       \prod_{h=b+2}^{i+1}(1-q^h)
 =\frac{c_i}{c_b[i-b]_q!}\,
       q^{(b+1)(s-i+1)}.
\]
Restoring the sign $\varepsilon$ of the second contribution and
multiplying by $c_a c_b$ proves \eqref{c154-eq:B}.
The factorial in the denominator has index $i+a-s\le i,a$ and
therefore divides $c_i$.
\end{proof}

The two signs satisfy the exact polynomial identity
$B_s^-=2D_s-B_s^+$, with $D_s$ defined below.  Their common integral
tower basis therefore has the same degeneration loci.

\section{An orthogonal tower basis}
\label{c154-sec:towers}

Besides $B_s^\varepsilon$, consider the diagonal form
\begin{equation}\label{c154-eq:D}
 D_s=\diag(c_i c_{s-i}:0\le i\le s).
\end{equation}
For a homogeneous $u\in\ker\partial_R$ of degree $n$ set
\[
 Eu=xu-q^nux,\qquad Fu=\partial_Lu.
\]
On the spaces $W_s$ these operators have the explicit formulas
\begin{align}
 E(r_i r_j)&=r_{i+1}r_j+q^{i+1}r_i r_{j+1},
       \label{c154-eq:E}\\
 F(r_i r_j)&=t_i r_{i-1}r_j+q^{i+1}t_j r_i r_{j-1},
       \qquad t_i=[i]_q(1-q^{i+1}),
       \label{c154-eq:F}
\end{align}
with terms of negative index omitted.
They are adjoint for the forms $B_s^\varepsilon$, by
\eqref{c154-eq:adjunction}, since right multiplication by $x$ pairs
to zero against $\ker\partial_R$.  They are also adjoint for $D_s$,
as follows from $t_i=c_i/c_{i-1}$.
The product rule gives, on degree $n$,
\begin{equation}\label{c154-eq:EF}
 FE-qEF=1-q^{2n}.
\end{equation}
This is the elementary rank-one quantum raising and lowering
calculation underlying the usual quantum Clebsch--Gordan
decomposition; see, for example, \cite[Chapters VI--VII]{c154-Kassel}.
We use the explicit polynomial identities above, and keep track
of their integral lattices.

Define
\begin{equation}\label{c154-eq:primitive}
 p_j=\sum_{i=0}^j
       (-1)^i q^{i(i+1)/2}N_{j,i}(q)\,r_i r_{j-i},
 \qquad N_{j,i}=\frac{c_j}{c_i c_{j-i}}.
\end{equation}
These coefficients can also be written
\begin{equation}\label{c154-eq:Narayana}
 N_{j,i}
 =\frac{\qbinom{j+1}i\qbinom{j+1}{i+1}}{[j+1]_q}
 =\frac{\qbinom ji\qbinom{j+1}i}{[i+1]_q}.
\end{equation}

\begin{lemma}\label{entry87}\label{orig154-8}\label{c154-lem:primitive}
Every $N_{j,i}$ is in $\Z[q]$.  The vector $p_j$ is a nonzero
element of $\ker F\cap W_j$ and spans that kernel over $\Q(q)$.
\end{lemma}
\begin{proof}
The only possible denominator factors in $c_j/(c_i c_{j-i})$ are
cyclotomic.  The powers of $1-q$ cancel.  For $d>1$, write
$i=ud+r$ and $j-i=vd+t$, $0\le r,t<d$.  Its $\Phi_d$ valuation is
\[
 \left\lfloor\frac{r+t}{d}\right\rfloor+
 \left\lfloor\frac{r+t+1}{d}\right\rfloor
 -\ind{r=d-1}-\ind{t=d-1},
\]
which is nonnegative.  Since the denominator is a product of monic
cyclotomic polynomials, the quotient lies in $\Z[q]$.
If $u_i=(-1)^iq^{i(i+1)/2}N_{j,i}$, then
\[
 u_{i+1}t_{i+1}+u_iq^{i+1}t_{j-i}=0.
\]
Together with \eqref{c154-eq:F}, this proves $Fp_j=0$.
Its first and last coefficients are $1$ and
$(-1)^jq^{j(j+1)/2}$.  The bidiagonal matrix of $F:W_j\to W_{j-1}$
has rank $j$ over $\Q(q)$, so its kernel is one-dimensional.
\end{proof}

For $0\le j\le s$ let $v_{s,j}=E^{s-j}p_j$, and let $P_s$ be their
coefficient matrix in the basis $e_0,\ldots,e_s$.
Thus $P_s$ is a polynomial matrix.  Set
\begin{equation}\label{c154-eq:h}
 h_{s,j}=
 \frac{(1-q)^s[s-j]_q![s+j+3]_q!}
      {[j+1]_q[j+2]_q[2j+3]_q},
 \qquad f_j^\varepsilon=1+\varepsilon(-1)^jq^{\tau_j},
 \qquad g^\varepsilon_{s,j}=h_{s,j}f_j^\varepsilon.
\end{equation}

\begin{proposition}[Exact orthogonal congruences]\label{entry88}\label{orig154-9}\label{c154-prop:orthogonal}
Over $\Z[q]$ one has
\begin{equation}\label{c154-eq:orthogonal}
 P_s^{\mathsf T}D_sP_s=\diag(h_{s,j}:0\le j\le s),
 \qquad
 P_s^{\mathsf T}B_s^\varepsilon P_s=\diag(g^\varepsilon_{s,j}:0\le j\le s).
\end{equation}
In particular all $h_{s,j}$ are polynomials and $\det P_s\ne0$.
\end{proposition}
\begin{proof}
For $Fp_j=0$, repeated use of \eqref{c154-eq:EF} gives
\begin{equation}\label{c154-eq:ladder}
 FE^ap_j=[a]_q(1-q^{2j+a+3})E^{a-1}p_j.
\end{equation}
Adjunction now makes distinct towers orthogonal for both forms:
after moving enough lowering operators from one side to the other,
a positive power of $F$ reaches a primitive vector.

The diagonal norm of the primitive vector is
\[
 (p_j,p_j)_D
 =c_j\sum_{i=0}^j q^{i(i+1)}N_{j,i}
 =\frac{c_j}{[j+1]_q}\qbinom{2j+2}j
 =\frac{(1-q)^j[2j+2]_q!}{[j+1]_q[j+2]_q}.
\]
The middle equality is the $q$-Vandermonde identity, in the form
\[
 \sum_{i=0}^j q^{i(i+1)}
       \qbinom{j+1}i\qbinom{j+1}{i+1}
       =\qbinom{2j+2}j.
\]
Multiplying the factors in \eqref{c154-eq:ladder} gives the norm
$h_{s,j}$ in \eqref{c154-eq:h}.  They are nonzero, so the towers form
a basis over $\Q(q)$.

For the second form, both linear functionals
$\langle p_j,-\rangle_q$ and $(p_j,-)_D$ annihilate $EW_{j-1}$.
This subspace has codimension one, and the latter functional is
nonzero.  Consequently the two are proportional.
Evaluate at $e_0=r_0r_j$.  Formula~\eqref{c154-eq:B} gives
\[
 \langle p_j,e_0\rangle_q
 =c_j\bigl(1+\varepsilon(-1)^jq^{j+1+j(j+1)/2}\bigr)=c_jf_j^\varepsilon,
 \qquad (p_j,e_0)_D=c_j.
\]
The proportionality factor is $f_j^\varepsilon$.
Adjunction and \eqref{c154-eq:ladder} propagate the same factor along
the tower, which proves the second congruence.
\end{proof}

The polynomial basis $P_s$ is not generally unimodular.
The remaining task is to resolve its degeneracies without losing
the integral information in the Smith form.

\section{Cyclotomic collisions and integral divided differences}
\label{c154-sec:integral}

\begin{lemma}[Exact determinant of the tower basis]\label{entry89}\label{orig154-10}\label{c154-lem:det}
For every $s\ge0$,
\begin{equation}\label{c154-eq:detP}
 \det P_s=(-1)^{s(s+1)/2}
          \prod_{d=4}^{2s+2}\Phi_d(q)^{|\Pcal_s(d)|}.
\end{equation}
\end{lemma}
\begin{proof}
The first congruence in \eqref{c154-eq:orthogonal} yields
\[
 (\det P_s)^2=\frac{\prod_{j=0}^s h_{s,j}}
                         {\prod_{j=0}^s c_j^2}.
\]
Thus its only possible zeros are cyclotomic, and none has order
greater than $2s+2$.  For $d>1$ put
$\epsilon_d(j)=\lfloor j/d\rfloor+\lfloor(j+1)/d\rfloor$.
Writing $m_s(d)=\nu_d(\det P_s)$ gives
\begin{equation}\label{c154-eq:det-count}
 2m_s(d)=\sum_{j=0}^s H_d(s,j)-2\sum_{j=0}^s\epsilon_d(j).
\end{equation}
Here \eqref{c154-eq:H} is exactly the valuation of $h_{s,j}$.
For $s\ge1$, subtraction of successive expressions in
\eqref{c154-eq:det-count} simplifies to
\[
 m_s(d)-m_{s-1}(d)
 =\left\lfloor\frac{2s+2}{d}\right\rfloor
  -\left\lfloor\frac{s+1}{d}\right\rfloor
  -\left\lfloor\frac{s+2}{d}\right\rfloor.
\]
This is one precisely when
\[
 \left\lceil\frac{d-2}{2}\right\rceil
       \le s\bmod d\le d-3,
\]
and is zero otherwise.  These are exactly the upper indices of
the pairs in \eqref{c154-eq:pairs}.  Since $m_0(d)=0$, the valuation is
$|\Pcal_s(d)|$.  At $q=1$ the determinant valuation is zero,
because $\nu_1(h_{s,j})=s$ and $\nu_1(c_j)=j$.
Finally $P_s(0)$ is the reversing permutation matrix: at $q=0$,
$p_j=e_0$ and $E$ shifts its index upward.  This gives the sign and
constant in \eqref{c154-eq:detP}.
\end{proof}

\begin{lemma}[Integral collision identity]\label{entry90}\label{orig154-11}\label{c154-lem:collision}
Fix $d\ge4$ and $(i,j)\in\Pcal_s(d)$.
Set
\[
 a_{ij}(q)=(-1)^{j-i}q^{(j(j+1)-i(i+1))/2}.
\]
Then every coordinate of
$v_{s,j}-a_{ij}v_{s,i}$ is divisible by $\Phi_d(q)$ in $\Z[q]$.
\end{lemma}
\begin{proof}
It suffices to specialize at every primitive $d$th root $\zeta$.
Identify a coefficient vector in $W_j$ with a polynomial in $z$,
by sending $r_h r_{j-h}$ to $z^h$.
The operator $E$ becomes the degree-independent operator
\begin{equation}\label{c154-eq:polynomialE}
 \mathcal E u(z)=zu(z)+q\,u(qz).
\end{equation}
For $t\ge0$ and $0\le r\le d-3$, the $q$-Lucas theorem gives
\begin{equation}\label{c154-eq:Lucasprimitive}
 p_{td+r}(z;\zeta)=C_t(z^d)p_r(z;\zeta),
 \qquad
 C_t(u)=\sum_{a=0}^t(-1)^a\binom ta^2u^a.
\end{equation}
Here the notation $p_j(z;q)$ denotes the coefficient polynomial of
\eqref{c154-eq:primitive}.  To check \eqref{c154-eq:Lucasprimitive}, write
an index as $h=ad+v$, $0\le v<d$, and use the second expression in
\eqref{c154-eq:Narayana}.  For $v\le r$, $q$-Lucas reduces its two
Gaussian coefficients to
$\binom ta\qbinom rv$ and
$\binom ta\qbinom{r+1}v$, evaluated at $\zeta$.
For $r<v<d-1$ the numerator vanishes and the denominator is a unit.
For $v=d-1$, both Gaussian coefficients have a simple zero and
$[h+1]_q$ has one simple zero, so the quotient still vanishes.
Finally,
\[
 (-1)^{ad+v}\zeta^{(ad+v)(ad+v+1)/2}
       =(-1)^a(-1)^v\zeta^{v(v+1)/2}.
\]
This proves the claimed formula.  We use $q$-Lucas in its usual
cyclotomic form; see \cite[Theorem 2.2]{c154-Sagan}.

Write $i=td+r$, $j=td+\ell$, with
$r<\ell$ and $r+\ell=d-3$.
In degree $\ell$, every $t_a=[a]_q(1-q^{a+1})$ for
$1\le a\le\ell$ is nonzero at $\zeta$.
Thus the specialized kernel of $F:W_\ell\to W_{\ell-1}$
is one-dimensional.  Equation~\eqref{c154-eq:ladder} shows that
$E^{\ell-r}p_r$ lies in that kernel, since
$2r+(\ell-r)+3=d$.
Its highest coefficient is nonzero.
Comparison of the highest coefficients therefore gives
\[
 p_\ell(\zeta)=a_{r\ell}(\zeta)E^{\ell-r}p_r(\zeta).
\]
Multiplication by $C_t(z^d)$ commutes with $\mathcal E$ at
$q=\zeta$, because $C_t((\zeta z)^d)=C_t(z^d)$.
Apply \eqref{c154-eq:Lucasprimitive} and then $E^{s-j}$.
Moreover $a_{ij}(\zeta)=a_{r\ell}(\zeta)$, since the difference of
their exponents is $td(\ell-r)$.  We obtain
$v_{s,j}(\zeta)=a_{ij}(\zeta)v_{s,i}(\zeta)$.
Vanishing at all primitive roots proves divisibility by the monic
polynomial $\Phi_d$ over $\Z[q]$.
\end{proof}

\begin{theorem}[Explicit locally unimodular congruence]\label{entry91}\label{orig154-12}\label{c154-thm:local}
At a primitive $d$th root, retain every unpaired column $v_{s,j}$
of $P_s$.  In each pair $(i,j)\in\Pcal_s(d)$ retain $v_{s,i}$ and
replace its other column by
\begin{equation}\label{c154-eq:divdiff}
 w_{s,j}=\frac{v_{s,j}-a_{ij}v_{s,i}}{\Phi_d}.
\end{equation}
The resulting polynomial matrix is invertible over
$\C[q]_{(q-\zeta)}$.
It transforms $B_s^\varepsilon$ into the orthogonal direct sum of the scalar
entries $g^\varepsilon_{s,j}$ at unpaired indices and, for each pair, the block
\begin{equation}\label{c154-eq:2block}
 \begin{pmatrix}
 g^\varepsilon_{s,i}&-a_{ij}g^\varepsilon_{s,i}/\Phi_d\\
 -a_{ij}g^\varepsilon_{s,i}/\Phi_d&
        (g^\varepsilon_{s,j}+a_{ij}^{\,2}g^\varepsilon_{s,i})/\Phi_d^2
 \end{pmatrix}.
\end{equation}
For $d\le3$ no columns are changed.
\end{theorem}
\begin{proof}
Lemma~\ref{c154-lem:collision} proves that every new column is polynomial.
The pairs are disjoint, and each replacement divides the determinant
by exactly one $\Phi_d$.  Lemma~\ref{c154-lem:det} shows that these
divisions exhaust its local valuation.  Hence the new determinant is
a local unit.  Substituting the columns into the second congruence
in \eqref{c154-eq:orthogonal} gives \eqref{c154-eq:2block}.
Its apparent quotients are polynomial because it is the Gram matrix
of polynomial vectors.  This argument also covers all repeated
residue pairs in distinct intervals of length $d$; no further
columns or higher divided differences are required.
\end{proof}

\section{Evaluation of the local blocks}
\label{c154-sec:valuations}

\begin{lemma}[Leading terms of a paired block]\label{entry92}\label{orig154-14}\label{c154-lem:ratio}
Let $(i,j)=(td+r,td+\ell)\in\Pcal_s(d)$ and write $s=Ad+B$,
$0\le B<d$.  Then
\begin{equation}\label{c154-eq:Hpairs}
 H_d(s,i)=H_d(s,j)=
 \begin{cases}
 2A-1,&B<r,\\
 2A,&r\le B<\ell,\\
 2A+1,&B\ge\ell,
 \end{cases}
\end{equation}
and $\eta_d^\varepsilon(i)=\eta_d^\varepsilon(j)$.
The quotient $h_{s,j}/h_{s,i}$ has a finite nonzero limit at $\zeta$,
given by
\begin{equation}\label{c154-eq:ratio}
 \left.\frac{h_{s,j}}{h_{s,i}}\right|_{q=\zeta}
   =-a_{ij}(\zeta)^2 C,\qquad
 C=
 \begin{cases}
 \dfrac{A+t+1}{A-t},&r\le B<\ell,\\[4pt]
 1,&B<r\text{ or }B\ge\ell.
 \end{cases}
\end{equation}
In the first case $A>t$ and $C>1$.
\end{lemma}
\begin{proof}
None of $[i+1]_q,[i+2]_q,[2i+3]_q$ vanishes at $\zeta$;
the same holds with $j$ in place of $i$.
The two floor terms in \eqref{c154-eq:H} therefore give
\eqref{c154-eq:Hpairs} directly.
The two numbers $(-1)^i\zeta^{\tau_i}$ and
$(-1)^j\zeta^{\tau_j}$ agree: indeed
$\tau_j-\tau_i=(j-i)(2t+1)d/2$, whose sign at $\zeta$ is
$(-1)^{j-i}$.  Multiplication by the fixed sign $\varepsilon$ preserves this
equality, proving equality of the $\eta$ values.

Using $i+j+3=(2t+1)d$ in \eqref{c154-eq:h}, we obtain
\[
 \frac{h_{s,j}}{h_{s,i}}
 =
 \prod_{u=s-j+1}^{s-i}\frac{[u+(2t+1)d]_q}{[u]_q}\,
 \frac{[i+1]_q[i+2]_q[2i+3]_q}
      {[j+1]_q[j+2]_q[2j+3]_q}.
\]
The product has length $\ell-r<d$.
Every factor has limit one unless $d\mid u$.
There is one such index precisely when $r\le B<\ell$,
in which case it is $u=(A-t)d$ and the limit of that factor is
$(A+t+1)/(A-t)$.  Since $u\ge1$, here $A>t$.
The remaining quotient is evaluated with
$[d-a]_\zeta=-\zeta^{-a}[a]_\zeta$; it equals
$-\zeta^{4r+6}=-a_{ij}(\zeta)^2$.
This proves \eqref{c154-eq:ratio}.
\end{proof}

\begin{theorem}[Smith type of each kernel block]\label{entry93}\label{orig154-15}\label{c154-thm:block}
The local Smith exponents of $B_s^\varepsilon$ at a primitive $d$th root
are exactly $\Bcal_s^\varepsilon(d)$.
\end{theorem}
\begin{proof}
The valuation of $h_{s,j}$ is $H_d(s,j)$.
The zeros of $f_j^\varepsilon=1+\varepsilon(-1)^jq^{\tau_j}$ are simple, with valuation
$\eta_d^\varepsilon(j)$ given by \eqref{c154-eq:eta}.
Thus the scalar blocks in Theorem~\ref{c154-thm:local} give the claimed
unpaired entries.

For a paired block abbreviate $H=H_d(s,i)$,
$\eta=\eta_d^\varepsilon(i)$, and $a=a_{ij}$.
Both $g^\varepsilon_{s,i}$ and $g^\varepsilon_{s,j}$ have valuation $H+\eta$.
The block determinant is $g^\varepsilon_{s,i}g^\varepsilon_{s,j}/\Phi_d^2$, of valuation
$2(H+\eta)-2$.  Its off-diagonal entry has valuation $H+\eta-1$.
It remains to decide whether the leading terms of
$g^\varepsilon_{s,j}+a^2g^\varepsilon_{s,i}$ cancel.

If $\eta=0$, then $f_i^\varepsilon(\zeta)=f_j^\varepsilon(\zeta)\ne0$.
Lemma~\ref{c154-lem:ratio} shows that cancellation occurs exactly when
$C=1$.  If $C>1$, the lower-right entry has valuation $H-2$;
the two Smith exponents are then $H-2,H$.
If $C=1$, the lower-right valuation is at least $H-1$,
and the off-diagonal entry forces the exponents $H-1,H-1$.

If $\eta=1$, the simple zeros give
\[
 \left.\frac{f_j^\varepsilon}{f_i^\varepsilon}\right|_{q=\zeta}
      =\frac{\tau_j}{\tau_i}>1.
\]
Consequently $g^\varepsilon_{s,j}/g^\varepsilon_{s,i}$ has limit
$-a(\zeta)^2 C\tau_j/\tau_i$, and leading terms cannot cancel,
since $C\ge1$.  The lower-right entry has valuation $H-1$,
which gives exponents $H-1,H+1$.
Here we have used the elementary fact that the smaller Smith
exponent of a nonsingular $2$ by $2$ matrix over a discrete
valuation ring is the minimum entry valuation; the sum of its
exponents is its determinant valuation.

Finally $j\le s$ implies $H\ge1$ in \eqref{c154-eq:Hpairs}.
In its middle case $A>t$ implies $H\ge2$.
Thus every exponent in \eqref{c154-eq:pair-recipe} is nonnegative.
\end{proof}

\section{Passage to the irreducible representations}
\label{c154-sec:irreducible}

\begin{proof}[Proof of Theorem~\ref{c154-thm:main}]
Proposition~\ref{c154-prop:reduction} and Theorem~\ref{c154-thm:block} give the
whole two-letter multiset
\[
 \biguplus_{s=0}^{n-2}
   \bigl(\Bcal_s^\varepsilon(d)+\gamma_d(n-2-s)\bigr).
\]
For one $y$ letter, Proposition~\ref{c154-prop:reduction} gives the diagonal
entries $[n-1-b]_q!c_b$, $0\le b<n$, whose local valuations are
exactly \eqref{c154-eq:A}.  This is the ordinary one-subset representation,
independently of $\varepsilon$, since there is no pair of $y$ letters
to exchange.

For the positive sign, the modules decompose over $\Q$ as
\[
 M^+_{n-2,2}\cong\mathbf1\oplus S^{(n-1,1)}\oplus S^{(n-2,2)},
 \qquad
 M_{n-1,1}\cong\mathbf1\oplus S^{(n-1,1)}.
\]
For the negative sign, the signed two-subset module has the concrete
exterior-power realization
\[
 M^-_{n-2,2}
 \cong\operatorname{Ind}_{S_{n-2}\times S_2}^{S_n}
                      (\mathbf1\boxtimes\operatorname{sgn})
 \cong\bigwedge^2\Q^n
 \cong S^{(n-1,1)}\oplus S^{(n-2,1,1)}.
\]
The middle map sends the two $y$ positions to the correspondingly
ordered exterior basis vector.  Writing
$\Q^n=\mathbf1\oplus S^{(n-1,1)}$ and using the usual exterior-power
realization of hook representations gives the last equality.
All these decompositions use constant invertible changes of basis,
so preserve the local Smith multisets.
The trivial summand has scalar $[n]_q!$, of valuation $\gamma_d(n)$.
Consequently the standard multiset is
$\Acal_n(d)\mathbin{\smallsetminus}\{\gamma_d(n)\}$.
Subtracting the appropriate constant summand gives \eqref{c154-eq:main}
in both signs.  The two cardinalities follow from subtracting $n$
or $n-1$ from $\binom n2$.

Taking determinants of the two congruences in
\eqref{c154-eq:orthogonal} gives the exact polynomial identity
\begin{equation}\label{c154-eq:detB}
 \det B_s^\varepsilon
 =\left(\prod_{j=0}^s c_j^2\right)
    \left(\prod_{j=0}^s f_j^\varepsilon\right).
\end{equation}
Every factor is cyclotomic up to a nonzero rational scalar.
The largest possible root order is $2\tau_s=(s+1)(s+2)$;
the factorial shifts introduce no larger one.  Thus all root orders
for the two-subset modules and their irreducible summands are at most
$n(n-1)$.  Over the PID $\Q[q]$, sorting the valuations at each
irreducible polynomial gives the monic Smith invariant factors.
Finally, the conjugate representation is the sign twist, and
$(-1)^{\ell(w)}q^{\ell(w)}=(-q)^{\ell(w)}$ proves the last assertion.
\end{proof}

Write $E_a=J^a/J^{a+1}$ for the exact-exponent quotient of
its domain flag, using the commuting regular group action;
see \eqref{c154-eq:domain-flag}.

\begin{corollary}[Every regular isotypic layer]\label{entry94}\label{orig154-16}\label{c154-cor:layers}
At a primitive $d$th root, the multiplicity of $S^{\lambda_n^\varepsilon}$
in the regular exact-exponent module $E_a$ is the multiplicity of $a$
in \eqref{c154-eq:main}.  The corresponding assertion for the conjugate
shape follows by $q\mapsto -q$.
\end{corollary}
\begin{proof}
The regular representation decomposes as
$\bigoplus_\lambda S^\lambda\otimes(S^\lambda)^*$, and right
multiplication by $\Theta_n$ acts on the second factor.  Each local
Smith exponent therefore contributes one copy of $S^\lambda$ to its
exact-exponent quotient.
\end{proof}

\subsection{Examples and the boundary roots}

The first blocks are
\[
 B_0^\varepsilon=(1+\varepsilon q),\qquad
 B_1^\varepsilon=(1-q^2)
 \begin{pmatrix}
 1&\varepsilon q^2\\
 \varepsilon q^2&1+\varepsilon q-\varepsilon q^3
 \end{pmatrix}.
\]
Already at $s=2$ the basis has collision orders $4$, $5$, and $6$.
Reading the orthogonal norms without resolving the basis would
therefore give incorrect local types.  At larger $s$,
\eqref{c154-eq:pairs} supplies all repeated collisions explicitly.

Here $a^m$ denotes $m$ occurrences of exponent $a$.
\[
\begin{array}{c|c|c|l}
 \varepsilon&n&d&\text{local exponents on }S^{\lambda_n^\varepsilon}\\\hline
 +1&4&12&0,\ 1\\
 +1&9&12&0^{21},\ 1^5,\ 2\\
 -1&5&20&0^5,\ 1\\
 -1&9&12&0^{28}\\
 +1&10&3&2^3,\ 3^{10},\ 4^{14},\ 5^6,\ 6^2\\
 -1&10&3&2^4,\ 3^9,\ 4^{16},\ 5^5,\ 6^2\\
 +1&14&6&0^3,\ 1^{20},\ 2^{37},\ 3^7,\ 4^{10}\\
 -1&14&6&0^2,\ 1^{16},\ 2^{37},\ 3^{13},\ 4^{10}
\end{array}
\]

At $q=1$, no column replacements are needed and the block exponents
are $s$ or $s+1$ according as $\varepsilon(-1)^j=1$ or $-1$.
Thus on $S^{(n-2,2)}$, each $2\le a\le n-2$ occurs
$2\lfloor a/2\rfloor$ times and $n-1$ occurs
$\lfloor(n-3)/2\rfloor$ times.
On $S^{(n-2,1,1)}$, each $1\le a\le n-2$ occurs
$2\lceil a/2\rceil-1$ times and $n-1$ occurs
$\lfloor(n-2)/2\rfloor$ times.
The geometry at $q=\pm1$ was already described in \cite{c324-DH}.
The formula of Theorem~\ref{c154-thm:main} includes all root orders.

\section{Arithmetic specialization of the collision blocks}
\label{c154-sec:arithmetic}

Throughout this section $p>N\ge4$ is prime.  Let $\mathcal O$
be the ring of integers in a finite unramified extension of
$\Q_p$ containing a primitive sixth root $\zeta$.  Its residue
field $k$ contains the reduction $\bar\zeta$, which still has
order six.  Put
\[
 z=q-\zeta,\qquad R=\mathcal O[[z]],\qquad K=\operatorname{Frac}(\mathcal O).
\]
Substitution $q=\zeta+z$ maps $\Z_{(p)}[q]$ into $R$.
The polynomial $\pi=\Phi_6(q)$ equals $z$ times a unit of $R$.
We compare Smith exponents over $K[[z]]$ and $k[[z]]$.

\subsection{Integral lattices and stable determinant orders}

\begin{lemma}[The two Specht lattices at $p>N$]\label{entry95}\label{orig154-17}
\label{c154-lem:arithmetic-lattices}
Let $P=\Z_{(p)}^N$ be the permutation lattice, with coordinate
sum $\ell:P\longrightarrow\Z_{(p)}$, and put $P_0=\ker\ell$.
The following $S_N$-stable lattices realize the two Specht modules:
\[
 L_N^+=\ker\bigl(D:M^+_{N-2,2}\longrightarrow P\bigr),
 \quad D(e_{ij})=e_i+e_j;
 \qquad
 L_N^-=\bigwedge^2P_0.
\]
There are constant $S_N$-equivariant direct sums
\begin{equation}\label{c154-eq:integral-summands}
 M^+_{N-2,2}=L_N^+\oplus D^{\mathsf T}P,
 \qquad
 M^-_{N-2,2}=L_N^-\oplus\partial^{\mathsf T}P_0,
\end{equation}
where $M^-_{N-2,2}=\bigwedge^2P$ and
$\partial(e_i\wedge e_j)=e_j-e_i$.
The two removable summands are respectively isomorphic to $P$
and $P_0$.  Projection onto $L_N^\varepsilon$ is given by
\begin{equation}\label{c154-eq:specht-projectors}
 \Pi_+=I-D^{\mathsf T}\bigl((N-2)I+J\bigr)^{-1}D,
 \qquad
 \Pi_-=I-\frac1N\partial^{\mathsf T}\partial,
\end{equation}
where $J$ is the $N$ by $N$ all-ones matrix.
\end{lemma}
\begin{proof}
The usual polytabloids of shape $(N-2,2)$ in the two-subset
permutation module are
$e_{ab}+e_{cd}-e_{ad}-e_{bc}$, with four distinct indices.
They lie in $\ker D$ and generate it over $\Z[1/2]$.
For completeness, in the quotient by these elements put
\[
 z_1=(e_{12}+e_{13}-e_{23})/2,
 \quad z_2=(e_{12}+e_{23}-e_{13})/2,
 \quad z_3=(e_{13}+e_{23}-e_{12})/2,
\]
and $z_i=(e_{1i}+e_{2i}-e_{12})/2$ for $i\ge4$.
The four-point relations give $e_{ij}=z_i+z_j$ for every pair,
and $D(z_i)=e_i$.  Thus the quotient is precisely $P$ and its
kernel is the Specht lattice just described.

Contraction by $\ell$ on $\bigwedge^2P$ is $\partial$.
The decomposition $P=\Z_{(p)}e_1\oplus P_0$ shows directly that
$\ker\partial=\bigwedge^2P_0$, the usual exterior realization
of the hook Specht lattice.  Its generators
$(e_i-e_N)\wedge(e_j-e_N)$ are the standard hook generators.

Finally,
\[
 DD^{\mathsf T}=(N-2)I+J,
 \qquad \partial\partial^{\mathsf T}=NI-J.
\]
The first matrix has eigenvalues $N-2$ and $2N-2$, and the
second restricts to $NI$ on $P_0$.
These scalars are units at $p>N$, proving the direct sums and
the projectors.  All maps commute with the $S_N$ action and
therefore with $\Theta_N$.
\end{proof}

\begin{lemma}[Determinant orders at a good prime]\label{entry96}\label{orig154-18}
\label{c154-lem:good-determinants}
Every root of $\det V_N(q)$ has order dividing $a(a-1)$ for
some $2\le a\le N$.  If $p>N$, reduction modulo $p$ preserves
the order of each such root and separates distinct cyclotomic
factors.  In particular, at a primitive sixth root,
\[
 \det V_N(\zeta+z)=z^{\delta_N}u(z),\qquad u(z)\in R^\times.
\]
The same assertion, with the appropriate exponent, holds for
the two-subset modules, their Specht summands, and the one-subset
and standard modules.
The corrected tower basis in each $B_s^\varepsilon$, $s\le N-2$,
is invertible over $R$.
\end{lemma}
\begin{proof}
Zagier's determinant formula is
\begin{equation}\label{c154-eq:zagier-determinant}
 \det V_N(q)=\prod_{a=2}^N
 (1-q^{a(a-1)})^{\binom Na(a-2)!(N-a+1)!}.
\end{equation}
See~\cite{c154-Zagier}, or~\cite[Section 1 and p.~143]{c324-DH}.
Every prime dividing $a(a-1)$ is at most $N$, so $p$ divides
none of these exponents.  Over an algebraic closure of $k$,
the reduction of $\Phi_d$ for $p\nmid d$ has exactly the
elements of order $d$ as its roots.  These roots are simple,
and roots of different orders are distinct.  This proves the
first assertion and the displayed factorization in $R$.

The word determinant follows from \eqref{c154-eq:reduction} and
\eqref{c154-eq:detB}.  Every $c_j$ is a product of $q$-integers
and factors $1-q^a$ with $a\le N$; every $f_j^\varepsilon$
has root order dividing $2\tau_j=(j+1)(j+2)$, with $j+2\le N$.
The same separation and simplicity argument applies to each
factor.  The one-subset diagonal is treated identically.
The direct sums in Lemma~\ref{c154-lem:arithmetic-lattices} then give
the assertion for their summands.

For the final assertion, equation~\eqref{c154-eq:detP} shows that
the divided tower basis at $d=6$ has determinant, up to sign,
\[
 \prod_{\substack{4\le e\le2s+2\\e\ne6}}
       \Phi_e(q)^{|\mathcal P_s(e)|}.
\]
For $p>3$, a cyclotomic polynomial $\Phi_e$ can vanish at an
element of order six in characteristic $p$ only when
$e=6p^b$ for some $b\ge0$.
Indeed, after writing $e=p^be_0$ with $p\nmid e_0$, the roots
of its reduction have order $e_0$.
Here $e\ne6$ and $e\le2s+2\le2N-2<2p<6p$, so this is
impossible.  Every factor of the basis determinant is
therefore a unit of $R$.
\end{proof}

\subsection{The arithmetic two-dimensional block}

\begin{lemma}[A prescribed prime in a determinantal ideal]\label{entry97}\label{orig154-19}
\label{c154-lem:arithmetic-pair}
Let $t\ge0$, $A\ge t+1$, and
\[
 \varepsilon=(-1)^{t+1},\qquad
 s=6A+1,\qquad i=6t+1,\qquad j=6t+2,
 \qquad n_0=s+2=6A+3.
\]
Suppose $n_0\le N<p$ and
\begin{equation}\label{c154-eq:bad-prime-divisibility}
 p\mid A+6t(t+1)+2.
\end{equation}
Write $v=v_p(A+6t(t+1)+2)$ and
$\sigma=\lfloor(N-n_0)/6\rfloor$.
In the divided tower basis, the $(i,j)$ block of
$[N-2-s]_q!B_s^\varepsilon$ has
\begin{equation}\label{c154-eq:arithmetic-ideal}
 I_1=z^{2A-1+\sigma}(p^v,z),\qquad
 \det=z^{4A+2\sigma}\cdot\text{a unit of }R.
\end{equation}
Its characteristic-zero exponents are
$(2A-1+\sigma,2A+1+\sigma)$, whereas its characteristic-$p$
exponents are $(2A+\sigma,2A+\sigma)$.
\end{lemma}
\begin{proof}
This is the pair with $d=6$, $r=1$, $\ell=2$, and $B=1$.
The pair formulas give
\[
 H=H_6(s,i)=H_6(s,j)=2A,
 \qquad C=\frac{A+t+1}{A-t}.
\]
At a primitive sixth root,
\[
 (-1)^i\zeta^{\tau_i}=(-1)^t,
 \qquad \varepsilon(-1)^i\zeta^{\tau_i}=-1,
\]
so $\eta_6^\varepsilon(i)=\eta_6^\varepsilon(j)=1$.
Moreover
\[
 \tau_i=3(3t+1)(2t+1),\qquad
 \tau_j=3(3t+2)(2t+1).
\]
The leading norm ratio in Lemma~\ref{c154-lem:ratio} and the
ratio of the simple zeros of $f_i^\varepsilon,f_j^\varepsilon$
therefore yield
\begin{equation}\label{c154-eq:prime-coefficient}
 C\frac{\tau_j}{\tau_i}-1
 =\frac{(A+t+1)(3t+2)-(A-t)(3t+1)}{(A-t)(3t+1)}
 =\frac{A+6t(t+1)+2}{(A-t)(3t+1)}.
\end{equation}
The denominator is a $p$-adic unit: both positive factors are
smaller than $N<p$.

The local matrix before the trailing factorial is
\[
 G=\begin{pmatrix}
  g_{s,i}^\varepsilon&-a_{ij}g_{s,i}^\varepsilon/\pi\\
  -a_{ij}g_{s,i}^\varepsilon/\pi&
       (g_{s,j}^\varepsilon+a_{ij}^2g_{s,i}^\varepsilon)/\pi^2
 \end{pmatrix}.
\]
Both $g$'s are $z^{H+1}$ times units of $R$.
To see the unit assertion directly from \eqref{c154-eq:h}, all
$q$-integer indices in the norm are at most $s+j+3\le2N-1$.
A zero at $\bar\zeta$ can acquire multiplicity $p$ only from
an index divisible by $6p$, which exceeds this bound.
The leading quotients at the indices divisible by six are
units since their divided indices are less than $p$.
The derivatives of the two eigenfactors are units because
$p\nmid\tau_i\tau_j$.

Consequently $G_{11}$ has $z$-order $H+1$ with unit leading
coefficient, and $G_{12}$ has order $H$ with unit leading
coefficient.  The entry $G_{22}$ has the form
$z^{H-1}b(z)$ with $b(0)$ equal to a unit times the expression
in \eqref{c154-eq:prime-coefficient}.  Thus
\[
 (G_{11},G_{12},G_{22})
   =z^{H-1}(p^v,z).
\]
The determinant is exactly
$g_{s,i}^\varepsilon g_{s,j}^\varepsilon/\pi^2$,
which is $z^{2H}$ times a unit.
Over $K[[z]]$, $p$ is a unit, giving exponents $(H-1,H+1)$.
Over $k[[z]]$, the least entry order is $H$ and the
determinant order is $2H$, giving $(H,H)$.
Finally, $[N-n_0]_q!$ is $z^\sigma$ times a unit, proving
all the assertions.
\end{proof}

\subsection{Why the change survives direct sums}

\begin{lemma}[Truncated cokernel specialization]\label{entry98}\label{orig154-20}
\label{c154-lem:semicontinuity}
Let $T$ be a square matrix over $R$.  For $h\ge1$, put
\[
 L_h(T;K)=\dim_K\operatorname{coker}
  \bigl(T:(K[z]/z^h)^r\longrightarrow(K[z]/z^h)^r\bigr),
\]
and define $L_h(T;k)$ similarly.
Then $L_h(T;k)\ge L_h(T;K)$.
These quantities are additive under direct sums and, for
local Smith exponents $e_1,\ldots,e_r$, equal
\begin{equation}\label{c154-eq:truncation-length}
 L_h(T)=\sum_{a=1}^r\min(h,e_a).
\end{equation}
If $\det T=z^\delta u$ with $u\in R^\times$, a strict
inequality for any $h$ implies that some determinantal ideal
of $T$ is nonprincipal and that $T$ has no Smith form over $R$.
\end{lemma}
\begin{proof}
Modulo $z^h$, the map is represented by an $rh$ by $rh$
matrix over the discrete valuation ring $\mathcal O$.
Its rank after reduction modulo $p$ is no greater than its
rank over $K$.  This proves the inequality and direct-sum
additivity.  A Smith diagonal gives
\eqref{c154-eq:truncation-length} one entry at a time.

If every determinantal ideal were principal, its generator
would divide $\det T$, by the expansion of the determinant
in minors of that size.  Hence every such generator would
be a unit times a power of $z$.
Indeed, $z$ is prime, and a factor of $z^\delta$ times a unit
can be divided repeatedly by $z$ until its remaining factor
is a unit.  Reduction modulo $p$ preserves both the
generator and its exact $z$-order.  The successive
determinantal valuations, and therefore the Smith exponent
multisets over $K[[z]]$ and $k[[z]]$, would coincide.
This contradicts the strict inequality.
A Smith form would make every determinantal ideal principal,
so it cannot exist either.
\end{proof}

\begin{proposition}[Propagation from one collision pair]\label{entry99}\label{orig154-21}
\label{c154-prop:propagation}
Under the assumptions of Lemma~\ref{c154-lem:arithmetic-pair},
$\Theta_N$ on $L_N^\varepsilon$, on $M^\varepsilon_{N-2,2}$,
and on $\Z_{(p)}[S_N]$ has a nonprincipal determinantal ideal
after substitution $q=\zeta+z$ in $R$.
None of these operators has a Smith form over $\Z_{(p)}[q]$.
\end{proposition}
\begin{proof}
Proposition~\ref{c154-prop:reduction} and
Lemma~\ref{c154-lem:good-determinants} give a direct sum of actual
scalar and two-dimensional blocks over $R$.
In the selected block, take $h=2A+\sigma$.
Equation~\eqref{c154-eq:truncation-length} changes from $2h-1$
to $2h$, so its truncated cokernel length increases by one.
Every other block has a nonnegative increase by
Lemma~\ref{c154-lem:semicontinuity}.  Thus the whole two-subset
module has a strict increase.

The one-subset module has the integral diagonal entries
$[N-1-b]_q!c_b$, $0\le b<N$.
Their orders at $\zeta$ remain exactly the same modulo $p>N$,
as does the order of the trivial scalar $[N]_q!$.
The standard summand therefore also retains its entire
local multiset.  In \eqref{c154-eq:integral-summands}, the
removable summand has the same truncated length in both
characteristics.  The strict increase consequently belongs
to $L_N^\varepsilon$ itself.

For the regular module, let
$H=S_{N-2}\times S_2$ and let
$\chi_\varepsilon=\mathbf1\boxtimes\mathbf1$ for the
positive sign and
$\mathbf1\boxtimes\operatorname{sgn}$ for the negative sign.
Since $p>N$, the element
\[
 e_\varepsilon=\frac1{|H|}\sum_{h\in H}
                       \chi_\varepsilon(h)h
 \quad\text{lies in }\Z_{(p)}[S_N]
\]
is an idempotent.  Right multiplication by it splits the
regular lattice into two direct summands, commutes with
left multiplication by $\Theta_N$, and has image
$\operatorname{Ind}_H^{S_N}\chi_\varepsilon
 \cong M^\varepsilon_{N-2,2}$.
Both summands are free over the discrete valuation ring
$\Z_{(p)}$.
The complementary summand has a nonnegative change of
truncated length, so the strict increase persists in the
regular module.

For all three operators the determinant is a power of $z$
times a unit by Lemma~\ref{c154-lem:good-determinants}.
Lemma~\ref{c154-lem:semicontinuity} now proves the assertions over
$R$.  A Smith form over $\Z_{(p)}[q]$ would remain a Smith
form after this base change, proving its nonexistence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{c154-thm:large-primes}]
For the prescribed parity, maximality of $t$ gives
\[
 6t^2+7t+3\le p<6(t+2)^2+7(t+2)+3
                         =6t^2+31t+41.
\]
With $A=p-6t(t+1)-2$, these inequalities imply
\begin{equation}\label{c154-eq:A-bounds}
 t+1\le A<25t+39,\qquad n_\varepsilon(p)<150t+237.
\end{equation}
For $p>5000$, the allowed odd choice is at least $27$ and
the allowed even choice is at least $28$; in particular
$t\ge27$.
For $t\ge26$,
\[
 6t^2+7t+3-(150t+237)=6t^2-143t-234>0.
\]
It is positive at $t=26$ and increasing thereafter.
Together with \eqref{c154-eq:A-bounds}, this gives
$n_\varepsilon(p)<p$.
Since $6t^2<p$, the second bound in the theorem follows
from $n_\varepsilon(p)<150t+237$.

The numerator in \eqref{c154-eq:prime-coefficient} is now exactly
$p$.  Lemma~\ref{c154-lem:arithmetic-pair} and
Proposition~\ref{c154-prop:propagation} apply for every
$n_\varepsilon(p)\le N<p$.
Finally, sign twisting replaces $q$ by $-q$ and
$\Phi_6(-q)=\Phi_3(q)$, proving the assertion for conjugate
shapes.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{c154-cor:regular-prime-threshold}]
Without the parity restriction, maximality gives
\[
 6t^2+7t+3\le p<6(t+1)^2+7(t+1)+3
                         =6t^2+19t+16.
\]
Thus $t+1\le A=p-6t(t+1)-2<13t+14$ and
$n_0(p)<78t+87$.
For $p\ge1109$, one has $t\ge13$, and
\[
 6t^2+7t+3-(78t+87)=6t^2-71t-84>0.
\]
The expression is $7$ at $t=13$ and increases thereafter.
This proves $n_0(p)<p$; $6t^2<p$ gives
$n_0(p)<13\sqrt{6p}+87$.
Apply Proposition~\ref{c154-prop:propagation} with
$\varepsilon=(-1)^{t+1}$.
Finally, \eqref{c154-eq:quadratic-prime-interval} implies
$13\sqrt{6p}+87\le N<p$, while $N\ge1200$ implies
$p\ge1109$.  The asserted interval follows.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{c154-cor:quadratic-prime-size}]
Put $x=\lfloor(N-87)^2/2028\rfloor$.
For $N\ge2200$,
\[
 (N-87)^2-2028N=N^2-2202N+7569>0;
\]
the polynomial is $3169$ at $N=2200$ and increases thereafter.
Thus $x\ge N$.
Bertrand's theorem, for example in the elementary proof
of Erd\H{o}s~\cite{c154-Erdos}, gives a prime $x<p<2x$.
Then $p>N$ and $p<2x\le(N-87)^2/1014$.
Corollary~\ref{c154-cor:regular-prime-threshold} proves the assertion.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{c154-prop:explicit-primes}]
For $p=41$, take $t=2$, $A=3$, $s=19$, and
$(i,j)=(13,14)$.  Then $\varepsilon=-1$, $H=6$, and
\[
 C=6,\qquad \tau_i=105,\qquad\tau_j=120,
 \qquad C\tau_j/\tau_i-1=41/7.
\]
For $p=79$, take $t=3$, $A=5$, $s=31$, and
$(i,j)=(19,20)$.  Then $\varepsilon=1$, $H=10$, and
\[
 C=9/2,\qquad \tau_i=210,\qquad\tau_j=231,
 \qquad C\tau_j/\tau_i-1=79/20.
\]
These prove the indicated pair changes.

We check that the other blocks retain their exponents
without computing any matrices.  At $d=6$ the only residue
pairs are $(r,\ell)=(0,3)$ and $(1,2)$.
The first has $\eta=0$ for either sign.  Its possibly
nonzero leading difference in the middle range is
$C-1=(2t+1)/(A-t)$; its numerator is smaller than the
prime in each of the two degree ranges.
For $(r,\ell)=(1,2)$, the same expression applies when
$\eta=0$.  If $\eta=1$ and $B\ne1$, then $C=1$ and
\[
 \tau_j/\tau_i-1=1/(3t+1),
\]
which is a unit at the prime.
The only remaining case has $B=1$ and numerator
$A+6t(t+1)+2$ in \eqref{c154-eq:prime-coefficient}.

For the signed degree-$21$ module, active indices have
even $t$ and $s\le19$.  They are $t=0$ or $2$.
For $t=0$ the numerator is $A+2\le5$.
For $t=2$, the middle range requires $A\ge3$, and
$s\le19$ forces $A=3$, giving the single numerator $41$.
For the ordinary degree-$33$ module, active indices have
odd $t$ and $s\le31$.  They are $t=1$ or $3$.
For $t=1$, the numerator is $A+14\le19$.
For $t=3$, the middle range allows $A=4,5$, giving
$78,79$ respectively.  Thus only the displayed block
changes at $p=79$.
All scalar blocks, trailing factorials, and removable
summands have stable orders by
Lemma~\ref{c154-lem:good-determinants} and the unit calculation
in Lemma~\ref{c154-lem:arithmetic-pair}.
This proves the exact multiset replacements.
The persistence intervals and the regular-matrix assertions
follow from Proposition~\ref{c154-prop:propagation}.
\end{proof}

\section{All-root domain flags and regular consequences}
\label{c154-sec:flags}

Fix a primitive $d$th root $\zeta$ in characteristic zero,
put $\pi=\Phi_d(q)$, and work over
$\mathcal R=\C[q]_{(q-\zeta)}$.
For an operator $T(q)$ on a free $\mathcal R$-module $L$, define
its domain Jantzen flag by
\begin{equation}\label{c154-eq:domain-flag}
 J^a(T)=\{\bar v\in L/\pi L:
          \text{some lift }v\text{ satisfies }T(q)v\in\pi^aL\},
 \qquad a\ge0.
\end{equation}
The lift is allowed to depend on $a$.
If the Smith exponents are $e_1,\ldots,e_r$, then
$\dim J^a=\#\{b:e_b\ge a\}$.
The next theorem identifies these subspaces as actual
subspaces of the word representations.

For each unpaired tower index, let
\[
 u_{s,j}=v_{s,j},\qquad
 \omega(u_{s,j})=H_d(s,j)+\eta_d^\varepsilon(j).
\]
For a pair $(i,j)\in\mathcal P_s(d)$, use the polynomial
vectors
\begin{equation}\label{c154-eq:flag-pair-vectors}
 u_{s,i}=v_{s,i},\qquad
 w_{s,j}=\frac{v_{s,j}-a_{ij}v_{s,i}}{\Phi_d(q)}.
\end{equation}
Assign their weights by
\begin{equation}\label{c154-eq:flag-pair-weights}
\begin{array}{c|cc}
 \text{case}&\omega(u_{s,i})&\omega(w_{s,j})\\\hline
 \eta=1&H+1&H-1\\
 \eta=0,\ r\le B<\ell&H&H-2\\
 \eta=0,\ B<r\text{ or }B\ge\ell&H-1&H-1.
\end{array}
\end{equation}
Every vector is expressed in the original words through
\eqref{c154-eq:r-expansion}, the primitive formula, and repeated
application of $E$.

\begin{theorem}[Explicit domain flags at every root]\label{entry100}\label{orig154-22}
\label{c154-thm:all-root-flags}
In $M^\varepsilon_{n-2,2}$, take the reductions of all vectors
\[
 u_{s,j}x^{n-2-s},\qquad w_{s,j}x^{n-2-s},
 \qquad 0\le s\le n-2,
\]
that occur in the unpaired and paired constructions above.
They form a basis of the specialized word module.
Give each such vector the weight
\[
 \omega+\gamma_d(n-2-s).
\]
Then $J^a(\Theta_n)$ is exactly the span of basis vectors
whose assigned weight is at least $a$.

On $S^{\lambda_n^\varepsilon}$, the flag is the span of
the images of these vectors of weight at least $a$ under
the constant projector $\Pi_\varepsilon$ in
\eqref{c154-eq:specht-projectors}.
Thus the theorem gives explicit spanning vectors in every
irreducible flag layer; no choice of a matrix Smith
algorithm is required.  The conjugate families follow
by replacing $q$ by $-q$.
\end{theorem}
\begin{proof}
The polynomial word basis of Proposition~\ref{c154-prop:reduction}
and the divided tower basis of Lemma~\ref{c154-lem:collision}
give the first basis assertion.
For an unpaired scalar block, the assertion is immediate.

Write a paired block as
$G=\bigl(\begin{smallmatrix}a&b\\b&c\end{smallmatrix}\bigr)$
in the basis $(u,w)$ of \eqref{c154-eq:flag-pair-vectors}.
In either unequal-exponent case of
\eqref{c154-eq:flag-pair-weights}, put $m=\nu(c)$.
The local calculation in Theorem~\ref{c154-thm:block} gives
\[
 \nu(b)=m+1,\qquad \nu(a)=m+2,
 \qquad \nu(\det G)=2m+2.
\]
Consequently $b/c\in\pi\mathcal R$, and the integral shear
\[
 u'=u-(b/c)w,
 \qquad \langle u',w\rangle_q=0
\]
gives norms $\det G/c$ and $c$, of orders $m+2$ and $m$.
The reductions of $u'$ and $u$ agree.  Hence the high-weight
direction in the actual flag is precisely $\bar u$, and
the low-weight direction is $\bar w$.

In the equal-exponent case,
$G=\pi^{H-1}U$ for an invertible matrix $U$ over
$\mathcal R$.  Both directions therefore have weight
$H-1$.  The trailing factorial shifts both weights by
$\gamma_d(n-2-s)$.
These observations prove the word-module statement.

The projectors in \eqref{c154-eq:specht-projectors} are defined
over $\Q$ in characteristic zero and commute with
$\Theta_n$.  The direct sums in
\eqref{c154-eq:integral-summands} imply
\[
 J^a(\Theta_n|_{L_n^\varepsilon})
     =\Pi_\varepsilon J^a(\Theta_n|_{M^\varepsilon_{n-2,2}}).
\]
Indeed, projecting a witnessing lift preserves the
divisibility condition, and a lift in the summand is also
a lift in the full module.  This proves the irreducible
assertion and completes the proof.
\end{proof}

\begin{corollary}[The standard module and its actual flag]\label{entry101}\label{orig154-23}
\label{c154-cor:standard-flags}
On the standard representation $S^{(n-1,1)}$, the local
Smith multiset is
\[
 \mathcal A_n(d)\mathbin{\smallsetminus}\{\gamma_d(n)\}.
\]
In the one-subset word module, the specialized vectors
$r_bx^{n-1-b}$, $0\le b<n$, have weights
$\nu_d([n-1-b]_q!c_b)$ and span its flag by the same weight
rule.  Projection by $I-J/n$ gives the standard flag.
Sign twisting gives the conjugate standard representation.
\end{corollary}
\begin{proof}
The one-subset assertion is the integral diagonal
congruence in Proposition~\ref{c154-prop:reduction}.
Removing the constant line removes the exponent of
$[n]_q!$.  The projector argument is identical to the
last paragraph of Theorem~\ref{c154-thm:all-root-flags}.
\end{proof}

\begin{corollary}[Complete regular forms through $S_5$]\label{entry102}\label{orig154-24}
\label{c154-cor:small-regular}
For $n\le5$, the scalar trivial and sign factors,
Corollary~\ref{c154-cor:standard-flags}, and
Theorems~\ref{c154-thm:main} and~\ref{c154-thm:all-root-flags}
determine the full rational Smith form and actual domain
flags of $V_n(q)$ at every root.
If $\mathcal E_\lambda(d)$ is the corresponding irreducible
multiset and $f^\lambda=\dim S^\lambda$, then
\begin{equation}\label{c154-eq:regular-union}
 \mathcal E_{\mathrm{reg},n}(d)
   =\biguplus_{\lambda\vdash n}
       f^\lambda\,\mathcal E_\lambda(d).
\end{equation}
Sorting this union at each root order gives the global
monic invariant factors.  For every $n$, the same formulas
determine all isotypic layers belonging to these families.
\end{corollary}
\begin{proof}
The complete partition lists for $n=4,5$ are
\[
 \begin{array}{c|l}
 4&(4),(3,1),(2,2),(2,1,1),(1^4)\\
 5&(5),(4,1),(3,2),(3,1,1),(2,2,1),(2,1,1,1),(1^5).
 \end{array}
\]
Every shape is among the stated families, and the smaller
degrees are immediate.  The constant Fourier isomorphism
\[
 \Q[S_n]\longrightarrow
       \bigoplus_{\lambda\vdash n}\operatorname{End}(S^\lambda),
 \qquad g\longmapsto(\rho^\lambda(g))_\lambda
\]
identifies left multiplication by $\Theta_n$ with
$f^\lambda$ copies of its action on $S^\lambda$.
It transports the direct sums of the explicit domain
flags to the regular flag and proves
\eqref{c154-eq:regular-union}.
\end{proof}

\section{Scope of the formulas and further problems}
\label{c154-sec:scope}

The all-root calculation is complete for the trivial,
standard, two-row $(n-2,2)$, and second-hook $(n-2,1,1)$
families and their conjugates.  It includes arbitrarily
many repeated residue collisions.  It determines each
elementary divisor and, through the divided basis, the
actual domain flag.  At $n=6$, the shapes
$(3,3)$, $(3,2,1)$, and $(2,2,2)$ are outside this complete
family calculation.  The regular consequence above is
therefore confined to $n\le5$; it is a structural
consequence of the uniform formulas.

The arithmetic theorem concerns a different obstruction.
For every sufficiently large prime, it supplies a range
of degrees below that prime in which a cyclotomic Smith
row changes after reduction.  The determinant order stays
fixed, and a local entry ideal contains the factor
$(p,z)$.  The group algebra over the residue field is
semisimple because $p>N$, so these examples occur within
semisimple characteristic.

Three problems remain particularly concrete.  The first
is to classify, for a fixed $N$, all primes at which the
four complete rational families fail to have a Smith
form over $\Z_{(p)}[q]$.  The expression
$A+6t(t+1)+2$ gives an explicit subfamily of those primes.
The second is to extend the simultaneous integral
collision analysis to higher two-row and hook families,
where primitive spaces have dimension greater than one.
The third is to determine all regular isotypic Smith
layers in arbitrary degree.  The arithmetic construction
does not require a solution of this final rational
problem.

\endgroup

\part{Three-factor primitive lattices}\label{book329}
\begingroup
\let\Z\undefined
\newcommand{\Z}{\mathbb Z}
\let\Span\undefined
\newcommand{\Span}{\operatorname{span}}

\section{The two-factor input}
Write \([m]=(1-q^m)/(1-q)\), \([m]!=\prod_{i=1}^m[i]\), and
\(\qb nk=[n]!/([k]![n-k]!)\), with a binomial coefficient equal to zero
outside \(0\leq k\leq n\). Let
\[
 c_a=(1-q)^a[a]![a+1]!.
\]
For \(k\geq1\), let \(W_{s,k}\) have the word basis
\(r_{a_1}\cdots r_{a_k}\), where \(\sum_i a_i=s\).
The diagonal product form \(D_k\) assigns squared norm
\(\prod_i c_{a_i}\) to this word. Define
\begin{align*}
 E(r_{a_1}\cdots r_{a_k})
 &=\sum_i q^{\sum_{h<i}(a_h+1)}
   r_{a_1}\cdots r_{a_i+1}\cdots r_{a_k},\\
 F(r_{a_1}\cdots r_{a_k})
 &=\sum_{i:a_i>0}q^{\sum_{h<i}(a_h+1)}
   [a_i](1-q^{a_i+1})
   r_{a_1}\cdots r_{a_i-1}\cdots r_{a_k}.
\end{align*}
These operators are adjoint for \(D_k\). On words of total length
\(s+k\), they satisfy \(FE-qEF=1-q^{2(s+k)}\).

We use the following two-factor facts from
Part~\ref{book154}.
They are stated here in exactly the form required below.
The primitive
\[
 p_a=\sum_{i=0}^a(-1)^i q^{i(i+1)/2}
       \frac{c_a}{c_i c_{a-i}}r_i r_{a-i}
\]
has polynomial coefficients, and \(v_{\ell,a}=E^{\ell-a}p_a\),
\(0\leq a\leq\ell\), are an orthogonal basis over \(\Q(q)\), with
\begin{equation}\label{c329-eq:two-norm}
 \|v_{\ell,a}\|_{D_2}^2
 =\frac{(1-q)^\ell[\ell-a]![\ell+a+3]!}
 {[a+1][a+2][2a+3]}.
\end{equation}
The braid on two factors is
\begin{equation}\label{c329-eq:braid}
 T(r_a r_b)=\sum_{h=0}^a
  \frac{c_a}{c_{a-h}[h]!}
  q^{(a-h+1)(b+1)}r_{b+h}r_{a-h}.
\end{equation}
It commutes with the two-factor \(E,F\), and
\[
 Tv_{\ell,a}=\lambda_a v_{\ell,a},
 \qquad
 \lambda_a=(-1)^a q^{(a+1)(a+2)/2}.
\]

Fix \(d\geq1\), set \(\pi=\Phi_d(q)\), and work over
\(R_d=\Q[q]_{(\pi)}\), with residue field \(k_d=\Q[q]/(\pi)\).
For \(d\geq4\), put
\begin{equation}\label{c329-eq:two-pairs}
 \mathcal P_\ell(d)=
 \{(td+r,td+\ell'):
 t\geq0,\ 0\leq r<\ell',\
 r+\ell'=d-3,\ td+\ell'\leq\ell\}.
\end{equation}
For \(d\leq3\), this set is empty.
The complete relations among the reductions of
\(v_{\ell,0},\ldots,v_{\ell,\ell}\) are the disjoint pair relations
\begin{equation}\label{c329-eq:two-relation}
 v_{\ell,b}=
 (-1)^{b-a}q^{(b(b+1)-a(a+1))/2}v_{\ell,a}
 \quad\text{in }k_d,\qquad (a,b)\in\mathcal P_\ell(d).
\end{equation}
In particular, after one member of each pair is deleted, the remaining
columns are linearly independent. Every column is nonzero: its
\(r_\ell r_0\) coefficient is
\((-1)^a q^{a(a+1)/2}\).

\subsection{Identification with the original word form}

In the tensor algebra on \(x,y\), put
\[
 r_0=y,\qquad r_{a+1}=xr_a-q^{a+1}r_ax.
\]
The original word form is
\(\langle u,v\rangle_q=\langle u,Q_nv\rangle_{\mathrm{orth}}\)
in total degree \(n\), where
\(Q_n=\sum_{\sigma\in S_n}q^{\ell(\sigma)}\sigma\) and ordinary
words are orthonormal for the form on the right.
Let \(B_{s,k}\) be its Gram matrix in the words
\(r_{a_1}\cdots r_{a_k}\), with \(\sum a_i=s\).

\begin{lemma}[The word-form bridge]\label{entry103}\label{orig329-1}\label{c329-lem:word-bridge}
For every \(s,k\), the exact polynomial matrix identity is
\begin{equation}\label{c329-eq:word-bridge}
 B_{s,k}=D_k\sum_{\sigma\in S_k}T_\sigma,
\end{equation}
where \(T_\sigma\) is the positive braid lift of \(\sigma\) for
the braid \eqref{c329-eq:braid}. In particular,
\[
 B_{s,3}=D_3
 \bigl(I+T_1+T_2+T_1T_2+T_2T_1+T_1T_2T_1\bigr).
\]
If the letter \(y\) is odd and \(x\) is even, the corresponding
signed word form satisfies the same identity with \(T_i\) replaced
by \(-T_i\).
\end{lemma}

\begin{proof}
We give the Hopf projection explicitly, including its normalization.
Work first over \(\Q(q)\). Adjoin an invertible letter \(k\) to the
tensor algebra, with
\[
 kxk^{-1}=qx,\qquad kyk^{-1}=qy,
\]
and coproduct and antipode
\[
 \Delta x=x\otimes1+k\otimes x,\quad
 \Delta y=y\otimes1+k\otimes y,\quad
 \Delta k=k\otimes k,\qquad
 S(x)=-k^{-1}x,\quad S(k)=k^{-1}.
\]
Let \(\mathcal A\) be this Hopf algebra, let \(\mathcal B\) be its
subalgebra generated by \(x,k^{\pm1}\), and let
\(\pi:\mathcal A\to\mathcal B\) kill \(y\).
Induction on \(a\) gives
\begin{equation}\label{c329-eq:adjoint-coproduct}
 \Delta r_a=r_a\otimes1+
 \sum_{h=0}^{a}\rho_{a,h}\,
       x^h k^{a-h+1}\otimes r_{a-h},
 \qquad
 \rho_{a,h}=\frac{c_a}{c_{a-h}[h]!}.
\end{equation}
Indeed \(\rho_{0,0}=1\), and expanding
\(\Delta(xr_a-q^{a+1}r_ax)\) gives precisely
\[
 \rho_{a+1,h}
   =q^h\rho_{a,h}+
      (1-q^{2a-h+3})\rho_{a,h-1},
\]
with coefficients outside their ranges set to zero.
The displayed quotient satisfies this recurrence.

The algebra \(\mathcal R\) generated by the \(r_a\) consists of
right coinvariants:
\((\mathrm{id}\otimes\pi)\Delta u=u\otimes1\).
The words \(r_{a_1}\cdots r_{a_t}x^v k^w\) are a basis of
\(\mathcal A\), by their unitriangular expansions in ordinary run
words. The projection
\[
 \Pi(z)=\sum z_{(1)}S\pi(z_{(2)})
\]
therefore has the particularly simple rule
\begin{equation}\label{c329-eq:coinvariant-projection}
 \Pi(ux^v k^w)=
 \begin{cases}u,&v=0,\\0,&v>0,\end{cases}
 \qquad u\in\mathcal R.
\end{equation}
To check the rule, use \(\Pi(ub)=u\varepsilon(b)\) for a right
coinvariant \(u\) and \(b\in\mathcal B\); this follows immediately
from \(\sum b_{(1)}S(b_{(2)})=\varepsilon(b)\).
In particular the image of \(\Pi\) is exactly \(\mathcal R\).

Define
\[
 \Delta_{\mathcal R}=(\Pi\otimes\mathrm{id})\Delta|_{\mathcal R},
 \qquad
 \delta=(\pi\otimes\mathrm{id})\Delta|_{\mathcal R},
 \qquad
 b\triangleright u=\sum b_{(1)}uS(b_{(2)}).
 \]
These formulas make \(\Delta_{\mathcal R}\) multiplicative with
the crossing
\begin{equation}\label{c329-eq:coinvariant-crossing}
 c_{\mathcal R}(u\otimes v)
       =\sum(u_{(-1)}\triangleright v)\otimes u_{(0)},
       \qquad \delta(u)=\sum u_{(-1)}\otimes u_{(0)}.
\end{equation}
More explicitly, if
\(\Delta_{\mathcal R}u=\sum u^{(1)}\otimes u^{(2)}\), then
\[
 \Delta_{\mathcal R}(uv)=
 \sum u^{(1)}
       \bigl(u^{(2)}_{(-1)}\triangleright v^{(1)}\bigr)
       \otimes u^{(2)}_{(0)}v^{(2)}.
\]
This identity follows by expanding \(\Delta(uv)\), applying
\eqref{c329-eq:coinvariant-projection}, and canceling
\(\sum b_{(1)}S(b_{(2)})\) in the middle two factors.
It is the specific braided multiplication rule needed here.
Equation~\eqref{c329-eq:adjoint-coproduct} gives
\[
 \Delta_{\mathcal R}r_a=r_a\otimes1+1\otimes r_a.
\]
Thus each \(r_a\) is primitive for this coproduct.
Moreover \(x\triangleright r_b=r_{b+1}\) and
\(k\triangleright r_b=q^{b+1}r_b\); inserting the coaction from
\eqref{c329-eq:adjoint-coproduct} into
\eqref{c329-eq:coinvariant-crossing} gives
\[
 c_{\mathcal R}(r_a\otimes r_b)
 =\sum_{h=0}^a\rho_{a,h}
       q^{(a-h+1)(b+1)}r_{b+h}\otimes r_{a-h}.
\]
This is exactly \(T\), including every scalar factor.

It remains to check that the projection preserves the required
pairing. The original word form is the multiplicative Hopf pairing
for primitive letters and crossing \(q\) times the interchange:
\[
 \langle uv,w\rangle_q
   =\langle u\otimes v,\underline\Delta w\rangle_q,
\]
where \(\underline\Delta\) is obtained from \(\Delta\) by moving
each power of \(k\) to the far right in the first tensorand and
then removing it.
This identity is also the usual partition of a word permutation
into a shuffle followed by the two internal permutations.
The adjoint of right multiplication by \(x\) is
\[
 \partial_R(w)=\sum_{i:w_i=x}q^{|w|-i}
          w_1\cdots\widehat w_i\cdots w_{|w|},
\]
and \(\partial_Rr_a=0\). Its product rule shows
\(\partial_R\mathcal R=0\), hence
\(\langle u,vx^h\rangle_q=0\) for \(u,v\in\mathcal R\) and \(h>0\).
Consequently \(\Pi\) is the orthogonal projection onto
\(\mathcal R\) in the first tensor factor. The second tensor
factor of \(\Delta w\), for \(w\in\mathcal R\), already lies in
\(\mathcal R\), by \eqref{c329-eq:adjoint-coproduct} and multiplicativity.
Restriction of the word pairing therefore gives exactly
\begin{equation}\label{c329-eq:coinvariant-pairing}
 \langle uv,w\rangle_q
   =\langle u\otimes v,\Delta_{\mathcal R}w\rangle_q
       \qquad(u,v,w\in\mathcal R).
\end{equation}

Finally \(\langle r_a,r_b\rangle_q=\delta_{ab}c_a\), by the
one-factor calculation in Part~\ref{book154}.
Iterating \eqref{c329-eq:coinvariant-pairing}, the part of the iterated
coproduct with one primitive generator in each of its \(k\)
tensor factors is \(\sum_{\sigma\in S_k}T_\sigma\):
the braided multiplication rule assigns one crossing for each
interchange and no crossing for an unchanged order.
The product pairing on those factors is \(D_k\), proving
\eqref{c329-eq:word-bridge} over \(\Q(q)\), and hence as a polynomial
identity.

For the signed case, adjoin also a group-like parity element
\(z\) commuting with \(k\), with
\(z^2=1\), \(zx=xz\), \(zy=-yz\), and replace
\(\Delta y\) by \(y\otimes1+kz\otimes y\).
Extend \(\mathcal B\) by \(z\) and set \(\pi(z)=z\); thus
\(\Pi(ux^v k^w z^e)=u\varepsilon(x^v k^w z^e)\).
In \eqref{c329-eq:adjoint-coproduct} every summand in the sum acquires
one \(z\) in its first factor. The projection and primitive
coproduct are unchanged, while \(z\triangleright r_b=-r_b\)
changes \(c_{\mathcal R}\) to \(-T\).
The one-factor norms and the \(x\)-derivative adjunction are
unchanged. The same proof gives the asserted signed identity.
\end{proof}

\section{Polynomial coupled primitives}
For \(0\leq a\leq j\), set
\[
 m=j-a,\qquad A=2a+3,\qquad g_a=\gcd(A,m+1).
\]
Define
\begin{align}
 u_{j,a,h}
 &=(-1)^h q^{h(h+2a+3)/2}
   \frac{[g_a]}{[m+1]}
   \qb{m+1}{h}\qb{2a+m+3}{m-h},
       &&0\leq h\leq m,\label{c329-eq:u}\\
 P_{j,a}
 &=\sum_{h=0}^{m}u_{j,a,h}(E^hp_a)r_{m-h}.
 \label{c329-eq:P}
\end{align}

\begin{theorem}\label{entry104}\label{orig329-2}\label{c329-thm:primitive}
The coefficients \(u_{j,a,h}\) are in \(\Z[q]\), and their greatest
common divisor is \(1\). The vectors \(P_{j,a}\) lie in
\(\ker(F:W_{j,3}\to W_{j-1,3})\) and form a basis of this kernel over
\(\Q(q)\). They are mutually orthogonal for \(D_3\), with
\begin{equation}\label{c329-eq:norm}
 \|P_{j,a}\|_{D_3}^2
 =\frac{(1-q)^j[2j+4]![g_a]^2}
 {[a+1][a+2][2a+3][j+a+4][j-a+1]}.
\end{equation}
The first braid \(T_1=T\otimes I\) acts by
\(T_1P_{j,a}=\lambda_aP_{j,a}\).
\end{theorem}

\begin{proof}
Only the denominator \([m+1]\) in \eqref{c329-eq:u} needs to be checked.
If \(d\mid m+1\) and \(d\mid A\), its factor \(\Phi_d\) is canceled by
\([g_a]\). If \(d\mid m+1\) but \(d\nmid A\), write \(h=Hd+v\).
For \(v\ne0\), the first Gaussian coefficient in \eqref{c329-eq:u} is
divisible by \(\Phi_d\). For \(v=0\), the lower residue in the second
Gaussian coefficient is \(d-1\), whereas its upper residue is
\((A\bmod d)-1<d-1\), so that coefficient is divisible by \(\Phi_d\).
This proves polynomial integrality by the cyclotomic factorization
of \([m+1]\). The denominator is monic, so the quotient has integral
coefficients.

For any \(d\) not dividing \(g_a\), the last coefficient
\(u_{j,a,m}\) is a monomial times \([g_a]\), hence a \(\Phi_d\)-unit.
If \(d>1\) and \(d\mid g_a\), the first coefficient \(u_{j,a,0}\) is a
\(\Phi_d\)-unit: both \([g_a]\) and \([m+1]\) have valuation one, and
\(\qb{A+m}{m}\) has valuation zero.
At \(d=1\), the last coefficient specializes to
\((-1)^m g_a\ne0\). Since \(u_{j,a,0}\) has constant
term \(1\), these observations also exclude an integer content or
a factor \(q\). Thus the coefficient gcd is \(1\).

The lowering identity on a primitive tower is
\[
 FE^hp_a=[h](1-q^{2a+h+3})E^{h-1}p_a.
\]
Cancellation of the coefficient of
\((E^hp_a)r_{m-h-1}\) in \(FP_{j,a}\) is therefore precisely
\[
 u_{j,a,h+1}[h+1](1-q^{2a+h+4})
 +u_{j,a,h}q^{a+h+2}[m-h](1-q^{m-h+1})=0.
\]
Substitution of \eqref{c329-eq:u} proves this recurrence.
Projection to third index zero gives a nonzero scalar multiple of
\(v_{j,a}\), so the \(j+1\) primitives are independent over \(\Q(q)\).
The lowering map is generically surjective, for example by
eliminating successively in the third index; its kernel has
dimension
\(\binom{j+2}{2}-\binom{j+1}{2}=j+1\).

Orthogonality follows layer by layer from the two-factor
orthogonality \eqref{c329-eq:two-norm}. On substituting the coefficients
and norms, the squared-norm calculation reduces to
\begin{equation}\label{c329-eq:vandermonde}
 \sum_{h=0}^{m}q^{h(h+A)}
 \frac{\qb mh\qb{m+1}{h}}{\qb{A+h}{h}}
 =\frac{\qb{2m+A+1}{m}}{\qb{m+A}{m}}.
\end{equation}
This is the terminating \(q\)-Chu--Vandermonde identity
\cite[Eq.~17.6.2]{c329-DLMF}
\[
 {}_2\phi_1(q^{-m},q^{-m-1};q^{A+1};q,q^{A+2m+2})
 =\frac{(q^{A+m+2};q)_m}{(q^{A+1};q)_m},
\]
where \((z;q)_m=\prod_{i=0}^{m-1}(1-zq^i)\). It gives
\eqref{c329-eq:norm}. Finally, \(T_1\) has eigenvalue \(\lambda_a\)
on every first-pair tower occurring in \eqref{c329-eq:P}.
\end{proof}

By adjunction, the raised primitives satisfy
\begin{equation}\label{c329-eq:raised-norm}
 \|E^{s-j}P_{j,a}\|_{D_3}^2
 =\frac{(1-q)^s[s-j]![s+j+5]![g_a]^2}
 {[2j+5][a+1][a+2][2a+3][j+a+4][j-a+1]}.
\end{equation}

\section{The circular collision rule}
For a pair \((a,b)=(td+r,td+\ell)\in\mathcal P_j(d)\), define
\[
 B=j\bmod d,\qquad
 \varepsilon_{j,d}(a,b)=
 \mathbf1\{(B-\ell)\bmod d\leq2r+1\}.
\]
The residue on the left is the representative in
\(\{0,\ldots,d-1\}\). Both \([g_a]\) and \([g_b]\) are units in
\(R_d\), because neither \(2r+3\) nor \(2\ell+3\) is divisible by \(d\).
For these paired columns, write
\begin{equation}\label{c329-eq:W}
 W_{j,a}=\frac{q^a}{[g_a]}P_{j,a},
 \qquad
 W_{j,b}=\frac{q^b}{[g_b]}P_{j,b}.
\end{equation}

\begin{theorem}\label{entry105}\label{orig329-3}\label{c329-thm:relations}
The complete relations among the reductions of
\(P_{j,0},\ldots,P_{j,j}\) modulo \(\Phi_d\) consist of the disjoint
relations
\[
 W_{j,b}=W_{j,a},
 \qquad
 (a,b)\in\mathcal P_j(d),\quad
 \varepsilon_{j,d}(a,b)=1.
\]
Thus their rank is
\[
 j+1-
 \sum_{(a,b)\in\mathcal P_j(d)}
 \varepsilon_{j,d}(a,b).
\]
\end{theorem}

\begin{proof}
In the third-index-\(c\) layer, the extreme coefficient, namely the
coefficient of \(r_{j-c}r_0r_c\), in \(W_{j,a}\) is
\begin{equation}\label{c329-eq:extreme}
 (-1)^{j-c}q^{(j-c)(j-c+3)/2}L_c(a),\qquad
 L_c(a)=
 \frac{\qb{j-a}{c}\qb{j+a+3}{c}}{[c+1]}.
\end{equation}
This follows from \eqref{c329-eq:u} and
\(\qb{m+1}{c+1}/[m+1]=\qb mc/[c+1]\).
For \(c\leq j-b\), the two layer vectors are proportional by
\eqref{c329-eq:two-relation}, and the normalization \eqref{c329-eq:W} makes
their extreme coefficients the appropriate comparison.
For \(c>j-b\), the \(b\)-column has zero layer, so the same comparison
with \(L_c(b)=0\) remains valid. It follows that the paired columns
coincide if and only if \(L_c(a)=L_c(b)\) for every \(c\).

Write \(j=Jd+B\) and \(L=2t+1\). The four upper parameters in
\eqref{c329-eq:extreme} satisfy
\[
 j+a+3=(j-b)+Ld,\qquad
 j+b+3=(j-a)+Ld.
\]
Their residues are exchanged by \(a\leftrightarrow b\).
The two quotient parts are preserved precisely when
\begin{equation}\label{c329-eq:outside}
 B<r\quad\text{or}\quad B\geq\ell.
\end{equation}
Indeed, the difference between the quotient parts of \(j+a+3\)
and \(j-a\) is
\[
 2t+\mathbf1_{\{B\geq\ell\}}+\mathbf1_{\{B<r\}},
\]
which equals \(L\) precisely in \eqref{c329-eq:outside}.
For \(c=Kd+w\), \(w\ne d-1\), the \(q\)-Lucas identity
\[
 \qb{Qd+v}{Kd+w}
 =\binom QK\qb vw \quad\text{in }k_d
\]
therefore proves \(L_c(a)=L_c(b)\) under \eqref{c329-eq:outside}.

Suppose \eqref{c329-eq:outside} holds and
\(B\not\equiv r-1\pmod d\). For \(w=d-1\), both upper residues
are at most \(d-2\). Both Gaussian factors in the numerator
of \eqref{c329-eq:extreme} are then divisible by \(\Phi_d\), whereas
the denominator has valuation one. Hence both values are zero.
We have proved equality of all layers in this case.

There are two ways equality can fail. If \(r\leq B<\ell\), the pair
exists only when \(t<J\). At \(c=d\), \(q\)-Lucas shows that the
difference between the two products of ordinary quotient parts is
\(L\), which is nonzero in characteristic zero; the denominator
\([d+1]\) specializes to \(1\). Thus this layer distinguishes the
columns.

In the remaining boundary case \(B\equiv r-1\pmod d\), the two upper
residues are \(d-1\) and \(v=2r+2\leq d-2\).
At \(c=d-1\), use the elementary limit
\begin{equation}\label{c329-eq:derivative-binomial}
 \left.\frac{\qb{Qd+v}{d-1}}{[d]}\right|_{\Phi_d}
 =\frac{Q}{[v+1]}.
\end{equation}
It follows by canceling the unique vanishing numerator factor
\([Qd]\); all other residue factors cancel except \([v+1]\).
The difference of the two values of \(L_{d-1}\) is, up to sign,
\(L/[2r+3]\), again nonzero.
Thus equality holds exactly in the circular interval
\((B-\ell)\bmod d\leq2r+1\).

It remains to exclude relations involving several pairs or
singleton indices. In every fixed third-index layer, the
two-factor relation theorem \eqref{c329-eq:two-relation} separates the
indices into the same disjoint pair groups and singletons,
restricted to those indices present in that layer. No relation
can mix different groups. Therefore every relation among the
three-factor columns splits into relations within these groups.
A singleton column is nonzero modulo \(\Phi_d\), because the
coefficient gcd in Theorem~\ref{c329-thm:primitive} is one and every
two-factor tower has a unit extreme coefficient. Within a pair,
the two columns have a relation exactly when they are proportional;
their common normalized third-index-zero extreme coefficient is
a unit, so the proportionality constant must be \(1\).
The preceding calculation completes the classification.
\end{proof}

\section{Saturation by one divided difference}
\begin{theorem}\label{entry106}\label{orig329-4}\label{c329-thm:saturation}
Fix \(d\geq1\). Starting from the columns \(P_{j,a}\), make the unit
normalizations \eqref{c329-eq:W} in each pair selected by
\(\varepsilon_{j,d}=1\), and replace the selected \(b\)-column by
\begin{equation}\label{c329-eq:divdiff}
 Z_{j;a,b}=\frac{W_{j,b}-W_{j,a}}{\Phi_d(q)}.
\end{equation}
The resulting \(j+1\) columns are an \(R_d\)-basis of the saturated
kernel
\[
 K_j(d)=\ker(F:W_{j,3}\otimes R_d
                 \longrightarrow W_{j-1,3}\otimes R_d).
\]
Consequently every nonunit elementary divisor of the original
primitive column lattice at \(\Phi_d\) is exactly \(\Phi_d\), with
multiplicity
\(\sum_{(a,b)\in\mathcal P_j(d)}\varepsilon_{j,d}(a,b)\).
\end{theorem}

\begin{proof}
Theorem~\ref{c329-thm:relations} proves that \eqref{c329-eq:divdiff} is integral.
The divided columns remain in the kernel because that kernel is
torsion free in the ambient free module.
The braid eigenvalues on a selected pair obey
\[
 \frac{\lambda_b}{\lambda_a}
 =(-1)^{b-a}q^{(b-a)(a+b+3)/2}
 =(-1)^{b-a}q^{(b-a)(2t+1)d/2}.
\]
Their reductions coincide, but
\[
 \ord_{\Phi_d}(\lambda_b-\lambda_a)=1;
\]
the exponent is nonzero, and in characteristic zero a binomial has
simple roots away from zero. Therefore
\begin{equation}\label{c329-eq:jordan}
 (T_1-\lambda_b)Z_{j;a,b}
 =\frac{\lambda_b-\lambda_a}{\Phi_d}\,W_{j,a}.
\end{equation}

Let \(V_0\) be the residue span of the original columns. By
Theorem~\ref{c329-thm:relations}, deleting the selected \(b\)-columns
gives an eigenvector basis of \(V_0\). Let
\(f(X)=\prod_\rho(X-\rho)\), where \(\rho\) ranges over its distinct
braid eigenvalues in \(k_d\). This polynomial kills \(V_0\).
Equation~\eqref{c329-eq:jordan} gives
\[
 f(T_1)\overline{Z}_{j;a,b}
 =f'(\overline{\lambda}_a)
  \overline{\frac{\lambda_b-\lambda_a}{\Phi_d}}\,
  \overline{W}_{j,a}.
\]
Both scalar factors are nonzero. Since the surviving
\(\overline{W}_{j,a}\) for different selected pairs belong to the
independent old-column basis, applying \(f(T_1)\) to a relation
among old and divided columns forces every divided-column
coefficient to vanish. Independence of the remaining old columns
then proves that all \(j+1\) corrected columns are independent
modulo \(\Phi_d\).

They consequently span a direct summand of the ambient free
module. Their generic span is the full primitive kernel, so this
direct summand is exactly \(K_j(d)\). Each replacement changes
the column-lattice index by one factor \(\Phi_d\), and the
correction matrix itself has only one such elementary divisor
per disjoint pair. This proves the last assertion.
\end{proof}

\begin{remark}
At order \(4\), the selected pairs are
\((4t,4t+1)\), and they survive exactly when \(j\equiv1,2\pmod4\).
Thus the primitive-column index has valuation
\(\lfloor(j+3)/4\rfloor\) in these two residue classes and zero
in the other two. At order \(6\), the pair residues \((0,3)\)
survive for \(j\bmod6\in\{3,4\}\), while \((1,2)\) survive for
\(j\bmod6\in\{2,3,4,5\}\).
\end{remark}

\section{The primitive product-form Smith invariants}
The same local basis gives a closed Smith formula for the restriction
of \(D_3\) itself.

\begin{corollary}\label{entry107}\label{orig329-5}\label{c329-cor:product-smith}
For \(d=1\), all \(j+1\) local Smith exponents of
\(D_3|_{K_j(d)}\) equal \(j\).
For \(d>1\), define
\begin{align*}
 h_{j,a}(d)
 &=\left\lfloor\frac{2j+4}{d}\right\rfloor
   +2\mathbf1_{\{d\mid g_a\}}
   -\mathbf1_{\{d\mid a+1\}}
   -\mathbf1_{\{d\mid a+2\}}
   -\mathbf1_{\{d\mid 2a+3\}}\\
 &\hspace{12mm}
   -\mathbf1_{\{d\mid j+a+4\}}
   -\mathbf1_{\{d\mid j-a+1\}}.
\end{align*}
Each index outside the selected pairs contributes \(h_{j,a}(d)\).
Each selected pair contributes
\[
 \left(
 \left\lfloor\frac{2j+4}{d}\right\rfloor-1,\
 \left\lfloor\frac{2j+4}{d}\right\rfloor-1
 \right).
\]
\end{corollary}

\begin{proof}
The formula for \(h_{j,a}\) follows immediately from
\eqref{c329-eq:norm}. On a selected pair \(a=td+r,b=td+\ell\), the
five denominator factors in that formula are units.
Indeed, the last two could vanish only for
\(B\equiv r-1\) or \(B=\ell-1\), both excluded by the circular
selection rule. Hence both normalized squared norms
\[
 \eta_a=\frac{q^{2a}}{[g_a]^2}\|P_{j,a}\|^2,
 \qquad
 \eta_b=\frac{q^{2b}}{[g_b]^2}\|P_{j,b}\|^2
\]
have valuation \(h=\lfloor(2j+4)/d\rfloor\geq1\).
Using \([d-u]=-q^{-u}[u]\) modulo \(\Phi_d\), the first three
denominator factors at \(b\) have product
\(-q^{-4r-6}[a+1][a+2][2a+3]\).
The last two factors are exchanged. The factor
\(q^{2(b-a)}\) therefore gives
\(\eta_b/\eta_a\equiv-1\pmod{\Phi_d}\).
In the corrected basis \((W_{j,a},Z_{j;a,b})\), the Gram block is
\[
 \begin{pmatrix}
 \eta_a&-\eta_a/\pi\\
 -\eta_a/\pi&(\eta_a+\eta_b)/\pi^2
 \end{pmatrix}.
\]
Its entries have minimum valuation \(h-1\), and its determinant
has valuation \(2h-2\). Its two Smith exponents are therefore
\(h-1,h-1\). Different pairs and singleton columns are orthogonal,
which proves the formula.
\end{proof}

\section{The full twist and the three-factor inverse lattice}
\label{c329-tfb:section}

Let
\[
 \mathcal F_j=\ker\bigl(F:W_{j,3}\longrightarrow W_{j-1,3}\bigr)
       \quad\text{over }\mathbb Q(q),
 \qquad \dim\mathcal F_j=j+1.
\]
The adjacent braid operators on this space are denoted by $T_1,T_2$.
Put
\begin{equation}\label{c329-tfb:operators}
 C=T_1T_2,\qquad \Delta=T_1T_2T_1,\qquad
 S_j=I+T_1+T_2+T_1T_2+T_2T_1+T_1T_2T_1.
\end{equation}
All these operators preserve the saturated primitive lattice at every
nonzero parameter.  In particular, the following identities concern
the actual primitive kernel, independently of any coupled basis.

\begin{theorem}[Full twist with the polynomial normalization]\label{entry108}\label{orig329-6}
\label{c329-tfb:full-twist}
On $\mathcal F_j$, for every $j\geq0$,
\begin{equation}\label{c329-tfb:central-scalar}
             C^3=\Delta^2=q^{(j+2)(j+3)}I.
\end{equation}
More generally, on the degree-$j$ primitive kernel in $k$ factors,
the positive full twist acts by $q^{(j+k)(j+k-1)}$.
\end{theorem}

\begin{proof}
We give the normalization explicitly.  Adjoin $v$ with $v^2=q$,
put $\kappa=v-v^{-1}$, and let $H r_a=(2a+2)r_a$ on one factor.
Define
\[
 \mathbf k=v^H,\qquad \mathbf e r_a=r_{a+1},\qquad
 \mathbf f=\kappa^{-1}\mathbf k^{-1}F.
\]
Thus
\begin{equation}\label{c329-tfb:lowering-normalization}
 \mathbf f r_a
 =\kappa^{-1}q^{-a}[a](1-q^{a+1})r_{a-1}
 =-v q^{-a}[a][a+1]r_{a-1}.
\end{equation}
The relation $FE-qEF=1-\mathbf k^2$ gives
\[
 [\mathbf e,\mathbf f]
   =\frac{\mathbf k-\mathbf k^{-1}}{v-v^{-1}},\qquad
 \mathbf k\mathbf e\mathbf k^{-1}=v^2\mathbf e,\qquad
 \mathbf k\mathbf f\mathbf k^{-1}=v^{-2}\mathbf f.
\]
The tensor formulas for $E,F$ in this paper are exactly the coproduct
\begin{equation}\label{c329-tfb:coproduct}
 \begin{split}
 \delta(\mathbf e)&=\mathbf e\otimes1+\mathbf k\otimes\mathbf e,\\
 \delta(\mathbf f)&=\mathbf f\otimes\mathbf k^{-1}+1\otimes\mathbf f,
 \qquad \delta(\mathbf k)=\mathbf k\otimes\mathbf k.
 \end{split}
\end{equation}
For example, multiplying the total $F$ by
$\kappa^{-1}\mathbf k_{\rm tot}^{-1}$ gives the second formula.
Thus one factor is the lowest-weight-$2$ Verma module for this
coproduct.

For the convention \eqref{c329-tfb:coproduct}, the standard universal
$R$-matrix is
\begin{equation}\label{c329-tfb:universal-r}
 \mathcal R
 =q^{H\otimes H/4}
   \sum_{h\geq0}
    \frac{q^{h(h-1)/2}\kappa^h}{[h]!}
             \mathbf f^h\otimes\mathbf e^h.
\end{equation}
These precise conventions and the corresponding ribbon element are
recorded in \cite[Section~2.2, pp.~6--7]{c329-SuzukiRibbon}.
To check their match with the polynomial braid of this paper, use
\[
 \mathbf f^h r_a
 =\kappa^{-h}q^{-ha+h(h-1)/2}
             \frac{c_a}{c_{a-h}}r_{a-h}.
\]
The coefficient of $r_{a-h}\otimes r_{b+h}$ after applying
\eqref{c329-tfb:universal-r} is consequently
\[
 \frac{c_a}{c_{a-h}[h]!}
 q^{(a-h+1)(b+h+1)-ha+h(h-1)}
 =\frac{c_a}{c_{a-h}[h]!}q^{(a-h+1)(b+1)}.
\]
After interchanging the two tensor factors this is exactly the
displayed polynomial formula for $T$.  In particular, the braid here
has not been multiplied by an additional scalar.

Write $\mathcal R=\sum_\nu\alpha_\nu\otimes\beta_\nu$ and denote
the inverse ribbon element by $\theta$.  In the same convention,
\begin{equation}\label{c329-tfb:ribbon-evaluation}
 \theta=\sum_\nu\beta_\nu\mathbf k^{-1}\alpha_\nu.
\end{equation}
If $z$ has weight $\lambda$ and $\mathbf f z=0$, all positive-$h$
terms in \eqref{c329-tfb:universal-r} vanish in
\eqref{c329-tfb:ribbon-evaluation}.  The Cartan term therefore gives
\begin{equation}\label{c329-tfb:lowest-twist}
                 \theta z=q^{\lambda(\lambda-2)/4}z.
\end{equation}
On one factor $\theta$ is the identity: its value on $r_0$ is one,
and it is central and commutes with $\mathbf e$.
The ribbon coproduct identity
\cite[equation~(3.3.2)]{c329-RTRibbon} says that on a tensor product the
twist is the positive double braiding times the individual twists.
Iterating it identifies $\theta$ on $k$ factors with the positive
full twist, since the $k$ individual twists are the identity.
A degree-$j$ primitive in $k$ factors has weight $2(j+k)$.
Equation~\eqref{c329-tfb:lowest-twist} proves the stated scalar, and
for $k=3$ the braid relation identifies the full twist with
$(T_1T_2)^3=(T_1T_2T_1)^2$.

The argument can be read in the formal neighborhood $q=e^h$ of
$q=1$.  All $R$-matrix sums are finite on each fixed word because
$\mathbf f$ is locally nilpotent.  The resulting finite-dimensional
matrix identities have coefficients in $\mathbb Q(q)$, so the
formal identities are identities over $\mathbb Q(q)$ and descend
to every preserved local lattice.
\end{proof}

\subsection{Closed determinants in every primitive degree}

Put
\[
 N=(j+2)(j+3),\qquad L=N/2,\qquad
 \lambda_a=(-1)^a q^{(a+1)(a+2)/2}\quad(0\leq a\leq j).
\]
The coupled primitive vectors $P_{j,a}$ are $T_1$-eigenvectors with
eigenvalues $\lambda_a$: each term of $P_{j,a}$ uses an $E$-descendant
of the same two-factor primitive $p_a$.  Thus each eigenvalue index
$a$ occurs once, and $T_2$ has the same spectrum.

\begin{proposition}\label{entry109}\label{orig329-7}\label{c329-tfb:determinants}
For every $j\geq0$,
\begin{align}
 \det(I-\Delta)
   &=(1-q^L)^{\lfloor j/2\rfloor+1}
     (1+q^L)^{\lceil j/2\rceil},\label{c329-tfb:det-delta}\\
 \det(I-C)
   &=\begin{cases}
       (1-q^N)^r(1-q^{N/3}),&j=3r,\\
       (1-q^N)^r(1+q^{N/3}+q^{2N/3}),&j=3r+1,\\
       (1-q^N)^{r+1},&j=3r+2,
     \end{cases}\label{c329-tfb:det-c}\\
 \det S_j
   &=\dfrac{\det(I-\Delta)}{\det(I-C)}
             \prod_{a=0}^{j}(1+\lambda_a)^2.
             \label{c329-tfb:det-symmetrizer}
\end{align}
In the first two cases of \eqref{c329-tfb:det-c}, $N/3$ is an integer.
The quotient in \eqref{c329-tfb:det-symmetrizer} is a polynomial.
\end{proposition}

\begin{proof}
We first identify the specialization of the primitive representation
at $q=1$.  Formula~\eqref{c329-tfb:lowering-normalization} is regular
there, with $\mathbf f r_a=-a(a+1)r_{a-1}$.
Identify the word space of degree $j$ in three factors with the
homogeneous polynomials of degree $j$ in three variables.  The
operator $E$ becomes multiplication by their sum.  For the positive
diagonal inner product with word norms
\[
                 \prod_{i=1}^3 a_i!(a_i+1)!,
\]
the operator $-\mathbf f$ is the adjoint of $E$.  Multiplication
by the sum is injective, so $\mathbf f$ is surjective from degree
$j$ to degree $j-1$.  Its kernel is the orthogonal complement of
the image of $E$.  This also shows that the local primitive lattice
specializes to that kernel: a full-rank minor of the normalized
lowering matrix is a unit at $q=1$.

At $q=1$ the braid operators simply permute the three factors.
The above quotient by the image of $E$ is the degree-$j$ symmetric
power of the quotient of the permutation representation by its
invariant line.  Hence the primitive representation specializes to
\begin{equation}\label{c329-tfb:s3-specialization}
                 \operatorname{Sym}^j(\mathrm{Std}_{S_3}).
\end{equation}
In this representation a transposition has eigenvalues $1,-1$
with multiplicities $\lfloor j/2\rfloor+1,\lceil j/2\rceil$.
The normalized operator $q^{-L}\Delta$ is an involution by
Theorem~\ref{c329-tfb:full-twist}.  Its two idempotents are regular near
$q=1$, and their ranks are therefore their specialized ranks.
This proves \eqref{c329-tfb:det-delta}.

For $C$, work temporarily in the local extension containing
$q^{N/3}$ with value one at $q=1$.  The operator $q^{-N/3}C$ has
order three, so its three spectral idempotents likewise have the
ranks given by \eqref{c329-tfb:s3-specialization}.  If $\omega^3=1$ and
$\omega\ne1$, the eigenvalues of a three-cycle on that symmetric
power are $\omega^{j+i}$, $0\leq i\leq j$.  Their multiplicities
are $(r+1,r,r)$ when $j=3r$, $(r,r+1,r+1)$ when $j=3r+1$, and
$(r+1,r+1,r+1)$ when $j=3r+2$, listed in the order
$1,\omega,\omega^2$.  Multiplying the corresponding factors gives
\eqref{c329-tfb:det-c}, which descends to $\mathbb Q(q)$.

Set $A=I+T_1$, $B=I+T_2$.  The braid relation gives both
factorizations
\[
 S_j=(I+T_2+T_1T_2)A=(I+T_1+T_2T_1)B.
\]
Consequently
\begin{equation}\label{c329-tfb:inverse-identity}
 (\Delta-I)S_j^{-1}=I-A^{-1}-B^{-1}.
\end{equation}
Indeed, multiplying the right side on the left by $S_j$ gives
$\Delta-I$, and $\Delta$ commutes with $S_j$.
Moreover
\[
           A(I-A^{-1}-B^{-1})B=AB-B-A=C-I.
\]
Taking determinants in these two identities proves
\eqref{c329-tfb:det-symmetrizer}.  Generic invertibility follows, for
example, from the fact that the full word-space braid matrices
vanish at $q=0$, so its symmetrizer is the identity there.
Finally the saturated primitive module over $\mathbb Q[q]$ is
free and invariant under the polynomial operator $S_j$.
Its determinant is a polynomial, which proves the last assertion.
\end{proof}

\subsection{Parabolic lattices, including the product-form valuations}

Fix $d\geq1$, let $R=\mathbb Q[q]_{(\Phi_d)}$, and let
$\pi=\Phi_d(q)$.  Write $\mathcal V$ for the saturated primitive
$R$-lattice.  The $T_i$ are automorphisms of $\mathcal V$.
Indeed, on the word lattice the operator obtained by interchanging
the two output factors in $T$ is triangular, with diagonal entries
that are powers of $q$.  This triangularity shows that $T$ and $T^{-1}$ preserve the local
word lattice.  Since $T$ commutes with the total lowering operator,
both preserve its saturated kernel.

The following statement also allows an enlarged starting lattice
$\mathcal M$, provided $T_1,T_2$ act as automorphisms on it.
Define
\begin{equation}\label{c329-tfb:lattices}
 \mathcal L_1=(I+T_1)^{-1}\mathcal M,\qquad
 \mathcal L_2=(I+T_2)^{-1}\mathcal M,\qquad
 \mathcal L=\mathcal L_1+\mathcal L_2,\qquad
 \mathcal N=S_j^{-1}\mathcal M.
\end{equation}
All these are full lattices containing $\mathcal M$.

\begin{theorem}[Three-factor inverse-lattice recursion]\label{entry110}\label{orig329-8}
\label{c329-tfb:lattice-recursion}
Let $N=(j+2)(j+3)$.  If $d\nmid N$, then
\begin{equation}\label{c329-tfb:inactive-lattice}
 \mathcal N=\mathcal L,\qquad
 \mathcal L_1\cap\mathcal L_2=\mathcal M,\qquad
 \mathcal N/\mathcal M\simeq
 (\mathcal L_1/\mathcal M)\oplus(\mathcal L_2/\mathcal M).
\end{equation}
In particular, the positive Smith exponents of $S_j$ acting on
$\mathcal M$ are two copies of the positive Smith exponents of
$I+T_1$ acting on $\mathcal M$.

If $d\mid N$, then
\begin{equation}\label{c329-tfb:active-lattice}
             \mathcal L\subseteq\mathcal N
                              \subseteq\pi^{-1}\mathcal L.
\end{equation}
Thus at an active full twist the passage from the proper-parabolic
sum to the full inverse lattice requires exactly one residue kernel.
\end{theorem}

\begin{proof}
The two polynomial factorizations in the preceding proof give
$S_j\mathcal L_i\subseteq\mathcal M$, so
$\mathcal L\subseteq\mathcal N$.
Conjugation by $\Delta$ exchanges $T_1,T_2$, and
$\Delta\mathcal M=\mathcal M$; hence
$\Delta\mathcal L=\mathcal L$.
Equation~\eqref{c329-tfb:inverse-identity} and
Theorem~\ref{c329-tfb:full-twist} give
\[
 \mathcal N\subseteq(\Delta-I)^{-1}\mathcal L
          =\frac{\Delta+I}{q^N-1}\mathcal L.
\]
The scalar $q^N-1$ is a unit if $d\nmid N$, and has valuation
one if $d\mid N$.  This proves the equality in the inactive case
and the sandwich in the active case.

For the intersection, suppose
$z\in\mathcal L_1\cap\mathcal L_2$.
Modulo $\mathcal M$, both $T_1z$ and $T_2z$ equal $-z$.
Since the $T_i$ preserve $\mathcal M$, it follows that
$\Delta^2z\equiv z\pmod{\mathcal M}$.
Thus $(q^N-1)z\in\mathcal M$, which implies
$z\in\mathcal M$ when $d\nmid N$.
The direct sum in \eqref{c329-tfb:inactive-lattice} follows.
Finally $\Delta$ identifies $\mathcal L_1/\mathcal M$ with
$\mathcal L_2/\mathcal M$, proving the assertion about Smith
exponents.
\end{proof}

Here is the application that retains the product-form valuations.
Let $\langle\ ,\ \rangle_0$ be the integral product form restricted
to $\mathcal V$, and put
\begin{equation}\label{c329-tfb:dual-starting-lattice}
 \mathcal M=\mathcal V^{\#}
   =\{z:\langle z,\mathcal V\rangle_0\subseteq R\}.
\end{equation}
Then $\mathcal V\subseteq\mathcal M$.  Each $T_i$ is self-adjoint
for the product form.  For example, on two factors the matrix
$D_2T$ is symmetric directly from the displayed polynomial braid
coefficients.  Therefore $T_i$ and $T_i^{-1}$ preserve
$\mathcal V^{\#}$, so Theorem~\ref{c329-tfb:lattice-recursion} applies.
If $H$ is the product Gram matrix in a basis of $\mathcal V$, the
actual restricted quantum-symmetrizer Gram matrix is
\[
                         G=HS_j.
\]
Its inverse lattice is
$G^{-1}R^{j+1}=S_j^{-1}\mathcal V^{\#}=\mathcal N$.
Thus \eqref{c329-tfb:active-lattice} controls the Smith filtration of
$G$ itself, starting from the proper-parabolic lattices computed
with $\mathcal V^{\#}$.  It does not discard the nonunit factors
of $H$.

\begin{theorem}[Strict cancellation away from a full-twist root]\label{entry111}\label{orig329-9}
\label{c329-tfb:strict-cancellation}
Suppose $d\nmid N$, and let $\mathcal V\subseteq\mathcal M$ be
two lattices preserved by $T_1^{\pm1},T_2^{\pm1}$.
For every integer $t\geq0$,
\begin{align}
 \mathcal N\cap\pi^{-t}\mathcal V
 &= (\mathcal L_1\cap\pi^{-t}\mathcal V)
       +(\mathcal L_2\cap\pi^{-t}\mathcal V),
       \label{c329-tfb:strict-sum}\\
 (\mathcal L_1\cap\pi^{-t}\mathcal V)
       \cap(\mathcal L_2\cap\pi^{-t}\mathcal V)
 &=\mathcal M\cap\pi^{-t}\mathcal V.
       \label{c329-tfb:strict-intersection}
\end{align}
In particular, for the product form and its Gram matrix $H$,
the complete Smith-exponent multisets satisfy
\begin{equation}\label{c329-tfb:gram-multiset}
 \operatorname{Smith}_{\pi}(HS_j)
  =\Bigl(\operatorname{Smith}_{\pi}(H(I+T_1))
           \uplus\operatorname{Smith}_{\pi}(H(I+T_1))\Bigr)
          \setminus\operatorname{Smith}_{\pi}(H).
\end{equation}
Each multiset on the right includes its $j+1$ entries, including
zeros.  The subtraction has nonnegative multiplicities.
\end{theorem}

\begin{proof}
By Theorem~\ref{c329-tfb:lattice-recursion}, write
$z=u+v\in\mathcal N\cap\pi^{-t}\mathcal V$ with
$u\in\mathcal L_1$ and $v\in\mathcal L_2$.
Consider the quotient of the ambient rational vector space by
$\mathcal M+\pi^{-t}\mathcal V$.  This quotient is an $R$-module
on which both $T_i$ act.  The class of $u$ lies in the kernels
of both $I+T_1$ and $I+T_2$: the first assertion follows from
$u\in\mathcal L_1$, and the second from $u\equiv-v$ and
$v\in\mathcal L_2$.  Therefore $\Delta^2$ acts as the identity
on this class.  Since $q^N-1$ is a unit, the class is zero.
Write
\[
 u=m_1+u_0,\qquad v=m_2+v_0,
 \qquad m_i\in\mathcal M,\quad u_0,v_0\in\pi^{-t}\mathcal V.
\]
Because $\mathcal M\subseteq\mathcal L_i$, one has
$u_0\in\mathcal L_1$ and $v_0\in\mathcal L_2$.
Moreover
$m_1+m_2=z-u_0-v_0\in\mathcal M\cap\pi^{-t}\mathcal V$.
Assigning this last vector to either summand proves
\eqref{c329-tfb:strict-sum}.  Equation~\eqref{c329-tfb:strict-intersection}
follows from $\mathcal L_1\cap\mathcal L_2=\mathcal M$.

For a lattice $\mathcal X\supseteq\mathcal V$ with pole weights
$w_1,\ldots,w_{j+1}$, the $R$-length of
$(\mathcal X\cap\pi^{-t}\mathcal V)/\mathcal V$ is
$\sum_i\min(w_i,t)$.
Taking lengths in \eqref{c329-tfb:strict-sum}--\eqref{c329-tfb:strict-intersection}
gives the sum of the two parabolic truncated masses minus the
truncated mass of $\mathcal M$.
Conjugation by $\Delta$ exchanges $\mathcal L_1,\mathcal L_2$
and preserves $\mathcal V$, so their truncated masses agree.
Their first differences in $t$ count weights at least $t$;
second differences recover the exact positive-weight counts.
The zero-weight count follows by padding each lattice to rank
$j+1$.  With $\mathcal M=\mathcal V^{\#}$, the three inverse
lattices are those of $HS_j$, $H(I+T_1)$, and $H$, respectively.
This proves \eqref{c329-tfb:gram-multiset}, and also proves the asserted
nonnegativity.
\end{proof}

\subsection{Every layer at an active full twist}

For completeness, the residue step can be written without choosing
new representatives after specialization.  It applies to $S_j$
with $\mathcal M=\mathcal V$, or to $G=HS_j$ with
$\mathcal M=\mathcal V^{\#}$.
Let $B_0$ denote the corresponding integral matrix, and choose a
Smith basis of the old lattice relative to $\mathcal V$:
\[
 \mathcal L=\bigoplus_i R\pi^{-w_i}p_i,\qquad
 P=(p_i)\in\operatorname{GL}_{j+1}(R),\qquad w_i\geq0.
\]
Set
\begin{equation}\label{c329-tfb:residue-map}
 Q=B_0P\operatorname{diag}(\pi^{-w_i}),\qquad
 K_0=\ker\overline Q,\qquad
 U_{\le b}=\operatorname{span}\{e_i:w_i\le b\}.
\end{equation}
The bars indicate reduction modulo $\pi$.  Define
\[
 R_b=\frac{K_0\cap U_{\le b}}{K_0\cap U_{\le b-1}},\qquad
 f_b=\#\{i:w_i=b\},\qquad r_b=\dim R_b,\qquad r_{-1}=0.
\]

\begin{corollary}[Filtered residue update]\label{entry112}\label{orig329-10}\label{c329-tfb:all-layer-update}
At an active full twist, $Q$ is integral and all its positive
Smith exponents are one.  The number of Smith exponents of $B_0$
equal to $b$ is
\begin{equation}\label{c329-tfb:exact-count}
                         f_b-r_b+r_{b-1}\qquad(b\geq0).
\end{equation}
Writing $I^a=\operatorname{span}\{\overline p_i:w_i\geq a\}$
for the old filtration and $J^a$ for the domain Jantzen filtration
of $B_0$, there is the intrinsic identification
\[
                   J^{b+1}/I^{b+1}=R_b
                         \quad\text{inside }I^b/I^{b+1}.
\]
An explicit lift of a class represented by
$s\in K_0\cap U_{\le b}$ is
\begin{equation}\label{c329-tfb:residue-lift}
                  \sum_{w_i\le b}\pi^{b-w_i}s_i p_i.
\end{equation}
Here the coordinates $s_i$ are lifted to $R$, with all coordinates
of weight greater than $b$ set equal to zero.
\end{corollary}

\begin{proof}
The inclusions
$\mathcal L\subseteq B_0^{-1}R^{j+1}\subseteq\pi^{-1}\mathcal L$
say precisely that $Q$ is integral with inverse having poles of
order at most one.  Hence
\[
          \operatorname{ord}_{\pi}\det B_0
                       =\sum_i w_i+\dim K_0.
\]
The lift \eqref{c329-tfb:residue-lift} maps under $B_0$ into
$\pi^{b+1}R^{j+1}$.  Its reduction is
$\sum_{w_i=b}s_i\overline p_i$ and gives an injection of $R_b$
into $J^{b+1}/I^{b+1}$.  Summing the resulting dimension
inequalities over $b$ gives the displayed determinant valuation
on both sides.  Equality must therefore hold at every level.
Taking successive filtration quotients proves
\eqref{c329-tfb:exact-count}.
\end{proof}

\begin{remark}
The determinant formulas specify the total valuation and the size
of the residue kernel after the old lattice has been computed.
At an active full twist, its distribution among the old weights
is the filtered kernel in \eqref{c329-tfb:residue-map}.  The off-resonant
direct sum \eqref{c329-tfb:inactive-lattice}, in contrast, gives complete
Smith exponents from the one-parabolic exponents alone.
\end{remark}

\section{Closed primitive Smith formulas away from full-twist roots}
\label{c329-sec:off-resonant-formula}

Let \(\mathcal H_j(d)\) be the product-form multiset in
Corollary~\ref{c329-cor:product-smith}, and set
\[
 \tau_a=\frac{(a+1)(a+2)}2,\qquad
 \eta_d(a)=\ord_{\Phi_d}(1+\lambda_a)
 =\begin{cases}
 1,&a\text{ odd and }d\mid\tau_a,\\
 1,&a\text{ even},\ d\text{ even},\
                         \tau_a\equiv d/2\pmod d,\\
 0,&\text{otherwise}.
 \end{cases}
\]
Each \(\eta_d(a)\) is either zero or one. Its values agree on a
selected circular pair.

Define a multiset \(\mathcal H_j^+(d)\) as follows.
Every index outside the selected pairs contributes
\[
                         h_{j,a}(d)+\eta_d(a),
\]
where \(h_{j,a}(1)=j\). For a selected pair \((a,b)\), put
\(h=\lfloor(2j+4)/d\rfloor\); that pair contributes
\begin{equation}\label{c329-eq:port-pair}
                 (h-1,\ h-1+2\eta_d(a)).
\end{equation}
Both \(\mathcal H_j(d)\) and \(\mathcal H_j^+(d)\) have \(j+1\)
entries, including their zero entries.

\begin{proposition}[One-parabolic product-form blocks]\label{entry113}\label{orig329-11}
\label{c329-prop:port-smith}
The multiset \(\mathcal H_j^+(d)\) is the complete local Smith
multiset of the Gram matrix \(H(I+T_1)\) on the saturated primitive
lattice.
\end{proposition}

\begin{proof}
Before the divided differences, the coupled columns diagonalize
both \(H\) and \(H(I+T_1)\). The latter squared norms are the former
ones multiplied by \(1+\lambda_a\).
An uncorrected column therefore gives the stated scalar exponent.
For a selected pair, use the normalized norms \(\eta_a,\eta_b\)
from the proof of Corollary~\ref{c329-cor:product-smith}.
If \(1+\lambda_a\) is a unit, the pair block still has minimum
entry valuation \(h-1\) and determinant valuation \(2h-2\);
its exponents are \(h-1,h-1\).

If \(\eta_d(a)=1\), write
\(\widetilde\eta_a=\eta_a(1+\lambda_a)\), and similarly for \(b\).
Both have valuation \(h+1\). Their leading ratio is
\[
 \frac{\widetilde\eta_b}{\widetilde\eta_a}
 \equiv -\frac{\tau_b}{\tau_a}\pmod{\Phi_d},
\]
because \(\eta_b/\eta_a\equiv-1\), and the two simple
eigenfactor derivatives have ratio \(\tau_b/\tau_a\).
As \(a<b\), this ratio is different from \(-1\).
The lower-right entry
\((\widetilde\eta_a+\widetilde\eta_b)/\Phi_d^2\)
therefore has valuation exactly \(h-1\), whereas the determinant
has valuation \(2h\). This gives exponents \(h-1,h+1\), proving
\eqref{c329-eq:port-pair}.
\end{proof}

\begin{theorem}[Complete primitive Gram formula off resonance]\label{entry114}\label{orig329-12}
\label{c329-thm:off-resonant-smith}
For every \(j\geq0\) and \(d\geq1\) with
\(d\nmid(j+2)(j+3)\), the complete local Smith multiset of the
primitive three-factor quantum-symmetrizer Gram matrix is
\begin{equation}\label{c329-eq:off-resonant-smith}
 \boxed{\quad
 \mathcal G_j(d)=
    \bigl(\mathcal H_j^+(d)\uplus\mathcal H_j^+(d)\bigr)
                       \setminus\mathcal H_j(d).
 \quad}
\end{equation}
Every multiplicity in the subtraction is nonnegative.
\end{theorem}

\begin{proof}
Apply the strict Gram identity
\eqref{c329-tfb:gram-multiset}, Corollary~\ref{c329-cor:product-smith},
and Proposition~\ref{c329-prop:port-smith}.
\end{proof}

\begin{remark}
There are also immediate complete formulas at some full-twist roots.
For example, suppose \(d>2j+4\) and every \(\eta_d(a)\) is zero.
The product form and both proper-parabolic operators are then units.
The inverse-lattice sandwich shows that all primitive Gram exponents
are zero or one. Their number of ones is
\[
 \ord_{\Phi_d}\det(I-\Delta)-\ord_{\Phi_d}\det(I-C),
\]
given explicitly by Proposition~\ref{c329-tfb:determinants}.
\end{remark}

\section{Complete formulas at the two real roots}
\label{c329-sec:two-real-roots}

The two specializations in this section have an established general
description. Denham and Hanlon identify the \(q=1\) Smith filtration
with the filtration dual to the Heaviside degree filtration:
their divisibility result and determinant count force equality of
every level \cite[\S4, Propositions~4.3--4.8]{c324-DH}.
The construction respects arrangement automorphisms, and in type
\(A\) the substitution \(q\mapsto-q\) corresponds to tensoring
with the sign representation. The formulas below are explicit
recoveries for the third two-row and third-hook families, obtained
directly from the three-factor primitive calculation.

For \(d=1,2\), define
\[
 u_j=\begin{cases}
 1,&j\equiv0\pmod3,\\
 -1,&j\equiv1\pmod3,\\
 0,&j\equiv2\pmod3,
 \end{cases}
 \qquad
 t_j^{(1)}=\begin{cases}1,&j\text{ even},\\0,&j\text{ odd},\end{cases}
\]
and
\[
 t_j^{(2)}=
 \begin{cases}
 -1,&j\equiv0\pmod4,\\
 1,&j\equiv2\pmod4,\\
 0,&j\text{ odd}.
 \end{cases}
\]
Set
\begin{equation}\label{c329-eq:s3-multiplicities}
 a_j^{(d)}=\frac{j+1+3t_j^{(d)}+2u_j}{6},\qquad
 b_j^{(d)}=\frac{j+1-3t_j^{(d)}+2u_j}{6},\qquad
 c_j=\frac{j+1-u_j}{3}.
\end{equation}
These are nonnegative integers.
In multiset notation, \(e^{[m]}\) means \(m\) copies of the value \(e\).

\begin{theorem}[Primitive Gram Smith forms at the two real roots]\label{entry115}\label{orig329-13}
\label{c329-thm:real-primitive}
For every \(j\geq0\) and \(d=1,2\), the primitive Gram Smith
multiset is
\begin{equation}\label{c329-eq:real-primitive}
 \boxed{\quad
 \mathcal G_j(d)=
 \left\{
 j^{[a_j^{(d)}]},\
 (j+1)^{[b_j^{(d)}+c_j]},\
 (j+2)^{[c_j]}
 \right\}.
 \quad}
\end{equation}
\end{theorem}

\begin{proof}
At both parameters the original coupled primitive columns already
form a local basis: there are no two-factor collision pairs of
orders one or two. By Corollary~\ref{c329-cor:product-smith}, every
product-form exponent equals \(j\). For \(d=2\), this follows also
directly from its formula: exactly one of \(a+1,a+2\) is even,
exactly one of \(j+a+4,j-a+1\) is even, and \(2a+3\) is odd.
Thus it suffices to compute the exponents of \(S_j\) and shift
them all by \(j\).

At either root, \(T_1\) specializes to a diagonalizable involution
in the coupled basis; its eigenvalues are the values of
\(\lambda_a\). The conjugate \(T_2\) is also an involution.
Together with the braid relation this gives an \(S_3\)
representation on the specialized primitive space.
At \(q=1\), it is \(\operatorname{Sym}^j(\mathrm{Std}_{S_3})\)
by \eqref{c329-tfb:s3-specialization}.
At \(q=-1\), summing
\(\lambda_a(-1)=(-1)^{a+\tau_a}\) gives the transposition trace
\(t_j^{(2)}\).
The three-cycle trace is \(u_j\) at both roots:
if \(3\mid N=(j+2)(j+3)\), then \(N/3\) is even, so the
normalizing scalar \(q^{N/3}\) specializes to one at both roots;
if \(3\nmid N\), formula \eqref{c329-tfb:det-c} gives equal
three-cycle eigenvalue multiplicities and trace zero.
The ordinary \(S_3\) character formulas therefore give
\[
 \mathbf1^{\oplus a_j^{(d)}}
 \oplus\mathrm{sgn}^{\oplus b_j^{(d)}}
 \oplus\mathrm{Std}^{\oplus c_j},
\]
with the multiplicities in \eqref{c329-eq:s3-multiplicities}.

The specialized \(S_j\) is the sum of the six group elements,
so its rank is \(a_j^{(d)}\).
Each \(I+T_i\) has poles of order at most one, because every
vanishing \(1+\lambda_a\) has a simple zero and the coupled
basis is a unit. The active inverse-lattice sandwich therefore
bounds every Smith exponent of \(S_j\) by two.

For brevity write \(a=a_j^{(d)},b=b_j^{(d)},c=c_j\).
The determinant formula gives
\[
 \ord_{\Phi_d}\det S_j
 =2(b+c)+(a+c)-(a+b)=b+3c.
\]
Here \(b+c\) counts the \(-1\) eigenvalues of a transposition,
\(a+c\) the \(+1\) eigenvalues of \(\Delta\), and \(a+b\) the
\(+1\) eigenvalues of a three-cycle; all the corresponding
vanishing factors are simple. Thus \(S_j\) has
\(a\) exponents zero, \(b+c\) exponents one, and \(c\) exponents
two. Shifting by the product-form exponent \(j\) proves
\eqref{c329-eq:real-primitive}.
\end{proof}

\begin{proposition}[Integral full tower basis at \(q=\pm1\)]\label{entry116}\label{orig329-14}
\label{c329-prop:real-full-towers}
For \(d=1,2\), the vectors
\[
                E^{s-j}P_{j,a},\qquad 0\leq a\leq j\leq s,
\]
are an \(R_d\)-basis of \(W_{s,3}\).
The complete Smith multiset of the three-factor kernel Gram block
\(B_{s,3}\) is
\begin{equation}\label{c329-eq:real-full-block}
 \mathcal B_{s,3}^{(d)}
 =\biguplus_{j=0}^{s}
   \left\{
    s^{[a_j^{(d)}]},\
    (s+1)^{[b_j^{(d)}+c_j]},\
    (s+2)^{[c_j]}
   \right\}.
\end{equation}
\end{proposition}

\begin{proof}
The vectors give the usual generic primitive-tower decomposition.
Distinct primitive degrees are orthogonal by adjunction, and
within each primitive degree Theorem~\ref{c329-thm:primitive}
gives orthogonality. Every word-basis product norm has valuation
\(s\) at both roots, since \(\ord_{\Phi_d}c_a=a\) for \(d=1,2\).
Every tower norm in \eqref{c329-eq:raised-norm} also has valuation \(s\).
Indeed, raising by \(h=s-j\) multiplies the primitive form by
\[
 \prod_{\ell=1}^{h}[\ell](1-q^{2j+\ell+5}),
\]
whose valuation is \(h\) at \(q=1\), and
\(\lfloor h/2\rfloor+\lceil h/2\rceil=h\) at \(q=-1\).
Taking determinants in the orthogonal congruence consequently
gives valuation zero for the square of the tower-basis determinant.
Thus the basis is locally unimodular.

The \(T_i\) commute with \(E,F\), so the same tower decomposition
is orthogonal for the actual quantum-symmetrizer Gram form.
Its block in primitive degree \(j\) is the primitive Gram
matrix multiplied by the displayed raising scalar, of valuation
\(s-j\). Formula \eqref{c329-eq:real-full-block} follows from
Theorem~\ref{c329-thm:real-primitive}.
\end{proof}

\subsection{The third two-row irreducible in every degree}

Write
\[
 \sigma_1(t)=0,\qquad \sigma_2(t)=\lfloor t/2\rfloor,
 \qquad
 \epsilon_1(a)=\mathbf1_{\{a\text{ odd}\}},\qquad
 \epsilon_2(a)=\mathbf1_{\{a\equiv0,3\pmod4\}}.
\]
For \(n\geq6\), form the following two explicit multisets:
\begin{align}
 \mathcal U_{n,3}^{(d)}
 &=\biguplus_{s=0}^{n-3}
       \left(\sigma_d(n-3-s)+\mathcal B_{s,3}^{(d)}\right),
       \label{c329-eq:three-permutation}\\
 \mathcal U_{n,2}^{(d)}
 &=\biguplus_{s=0}^{n-2}\ 
       \biguplus_{a=0}^{s}
       \left\{s+\sigma_d(n-2-s)+\epsilon_d(a)\right\}.
       \label{c329-eq:two-permutation}
\end{align}
Adding an integer to a multiset means adding it to every entry.

\begin{theorem}[The third two-row representation at \(q=\pm1\)]\label{entry117}\label{orig329-15}
\label{c329-thm:third-row-real}
For every \(n\geq6\) and \(d=1,2\), the local Smith multiset of
\(\sum_{w\in S_n}q^{\ell(w)}w\) on \(S^{(n-3,3)}\) is
\begin{equation}\label{c329-eq:third-row-real}
                  \boxed{\quad
                  \mathcal U_{n,3}^{(d)}
                     \setminus\mathcal U_{n,2}^{(d)}.
                  \quad}
\end{equation}
The subtraction has nonnegative multiplicities and contains
\(\binom n3-\binom n2\) entries.
\end{theorem}

\begin{proof}
The integral quantum-adjoint reduction of the two-letter
permutation module with \(m\) letters \(x\) and \(k\) letters \(y\)
gives
\begin{equation}\label{c329-eq:general-letter-reduction}
 M_{m,k}\ \sim\
        \bigoplus_{s=0}^{m}[m-s]!\,B_{s,k}.
\end{equation}
The proof is the repeated right-derivative-kernel elimination
in Part~\ref{book154}; it applies to each fixed
number \(k\) of \(y\)'s, since the kernel algebra is generated
by the quantum adjoints \(r_a\).
For \(k=3\), Proposition~\ref{c329-prop:real-full-towers} and
\(\ord_{\Phi_d}[t]!=\sigma_d(t)\) give
\eqref{c329-eq:three-permutation}. For \(k=2\), the two-factor tower
basis is a unit at orders one and two, and its Gram exponents
are \(s+\epsilon_d(a)\). This gives
\eqref{c329-eq:two-permutation}.

Over \(\mathbb Q S_n\), Young's rule gives
\[
 M^{(n-3,3)}
   =\bigoplus_{i=0}^{3}S^{(n-i,i)},\qquad
 M^{(n-2,2)}
   =\bigoplus_{i=0}^{2}S^{(n-i,i)}.
\]
These changes of basis are constant in \(q\) and hence locally
invertible at both roots. Subtracting the common irreducible
Smith multisets proves \eqref{c329-eq:third-row-real}, its
nonnegativity, and its stated size.
\end{proof}

For example, the five exponents on \(S^{(3,3)}\) are
\[
 (3,3,3,4,5)\quad\text{at }q=1,\qquad
 (2,3,4,4,4)\quad\text{at }q=-1.
\]

\section{Signed factors and the third-hook specialization}
\label{c329-sec:signed}

Give \(x\) even parity and \(y\) odd parity in the two-letter
word model. Each quantum adjoint \(r_a\) contains one \(y\),
so exchanging two adjacent adjoint factors introduces one minus
sign. Thus the signed factor braid is \(-T_i\), and its
three-factor symmetrizer is
\[
 S_j^-=
 I-T_1-T_2+T_1T_2+T_2T_1-T_1T_2T_1.
\]
The primitive vectors, product form, and local bases are unchanged.
The three-cycle \(C\) is unchanged, the half twist becomes
\(-\Delta\), and the full twist remains \(q^{(j+2)(j+3)}I\).

\begin{corollary}[Signed primitive Smith formulas]\label{entry118}\label{orig329-16}
\label{c329-cor:signed-primitive}
Every primitive-lattice and product-form assertion above holds
unchanged for signed factors. Put
\(\eta_d^-(a)=\ord_{\Phi_d}(1-\lambda_a)\), and obtain
\(\mathcal H_j^-(d)\) from \(\mathcal H_j^+(d)\) by replacing
\(\eta_d(a)\) with \(\eta_d^-(a)\).
Whenever \(d\nmid(j+2)(j+3)\), the signed primitive Gram
Smith multiset is
\[
 \bigl(\mathcal H_j^-(d)\uplus\mathcal H_j^-(d)\bigr)
                         \setminus\mathcal H_j(d).
 \]
At \(d=1,2\), it is
\[
 \left\{
 j^{[b_j^{(d)}]},\
 (j+1)^{[a_j^{(d)}+c_j]},\
 (j+2)^{[c_j]}
 \right\}.
 \]
The full signed block \(B_{s,3}^-\) at \(d=1,2\) therefore has
multiset
\begin{equation}\label{c329-eq:signed-real-full-block}
 \mathcal B_{s,3}^{-,(d)}
 =\biguplus_{j=0}^{s}
 \left\{
 s^{[b_j^{(d)}]},\
 (s+1)^{[a_j^{(d)}+c_j]},\
 (s+2)^{[c_j]}
 \right\}.
\end{equation}
\end{corollary}

\begin{proof}
Substitute \(-T_1,-T_2\) throughout the braid and inverse-lattice
identities. The full twist and its off-resonance condition do not
change. The one-parabolic proof uses \(1-\lambda_a\) in place of
\(1+\lambda_a\); its two derivative ratios are still
\(\tau_b/\tau_a\), so the same selected-pair formula applies.
At \(q=\pm1\), this substitution tensors the specialized
\(S_3\) representation with its sign representation. It exchanges
the trivial and sign multiplicities and preserves the standard
multiplicity. The full-tower lattice and its raising scalars are
unchanged, proving the last formula.
\end{proof}

For \(n\geq4\), define
\[
 \mathcal U_{n,3}^{-,(d)}
 =\biguplus_{s=0}^{n-3}
  \left(\sigma_d(n-3-s)+\mathcal B_{s,3}^{-,(d)}\right).
\]
Let \(\mathcal K_{n,2}(d)\) be the complete Smith multiset for
\(S^{(n-2,1,1)}\) given in
Part~\ref{book154}.

\begin{corollary}[The third hook at \(q=\pm1\)]\label{entry119}\label{orig329-17}
\label{c329-cor:third-hook-real}
For every \(n\geq4\) and \(d=1,2\), the Smith multiset on
\(S^{(n-3,1,1,1)}\) is
\begin{equation}\label{c329-eq:third-hook-real}
                  \mathcal U_{n,3}^{-,(d)}
                              \setminus\mathcal K_{n,2}(d).
\end{equation}
It has \(\binom{n-1}{3}\) entries. Tensoring with sign gives
the corresponding formula on its conjugate partition.
\end{corollary}

\begin{proof}
The signed quantum-adjoint reduction gives the displayed
permutation multiset. The exterior Pieri rule gives
\[
 \operatorname{Ind}_{S_{n-3}\times S_3}^{S_n}
      (\mathbf1\boxtimes\mathrm{sgn})
 =S^{(n-2,1,1)}\oplus S^{(n-3,1,1,1)}.
\]
Removing the first summand proves the formula.
The changes of representation basis are constant in \(q\),
so the subtraction is exact over each local ring.
Finally \(\rho_{\lambda'}(\Theta_n(q))\) is conjugate to
\(\rho_\lambda(\Theta_n(-q))\), which exchanges the two roots.
\end{proof}

\section{The remaining all-root calculation}
\label{c329-sec:remaining}

The primitive lattice and its product-form Smith invariants are
fully determined at every root by
Theorem~\ref{c329-thm:saturation} and
Corollary~\ref{c329-cor:product-smith}.
Theorem~\ref{c329-thm:off-resonant-smith} also determines the actual
primitive quantum-symmetrizer Gram Smith form whenever
\(d\nmid(j+2)(j+3)\). At a full-twist root, the exact remaining
operation is the filtered residue kernel
\eqref{c329-tfb:residue-map}, with the multiplicity update
\eqref{c329-tfb:exact-count}. Its distribution among the old lattice
weights is additional information beyond the determinant.

To obtain the complete all-root formula for \(S^{(n-3,3)}\), one
must in addition control how the primitive towers of different
degrees meet in the full kernel blocks \(B_{s,3}\).
At \(q=1,-1\), Proposition~\ref{c329-prop:real-full-towers} proves that
the tower basis is already integral, and
Theorem~\ref{c329-thm:third-row-real} closes this irreducible
calculation in every degree.
At general roots, the results above provide the saturated
primitive inputs and an exact residue recursion; they do not
claim that the complete all-root third two-row Smith problem
has already been settled.
\endgroup

\part{Smith layers at and beyond a single size}\label{book152}
\begingroup
\let\Sg\undefined
\newcommand{\Sg}{\mathfrak S}
\let\Ind\undefined
\newcommand{\Ind}{\operatorname{Ind}}
\let\im\undefined
\newcommand{\im}{\operatorname{im}}
\let\coker\undefined
\newcommand{\coker}{\operatorname{coker}}
\let\Res\undefined
\newcommand{\Res}{\operatorname{Res}}
\let\rank\undefined
\newcommand{\rank}{\operatorname{rank}}
\let\ord\undefined
\newcommand{\ord}{\operatorname{ord}}
\let\Reg\undefined
\newcommand{\Reg}{\mathrm{Reg}}
\let\I\undefined
\newcommand{\I}{\mathcal I}
\let\J\undefined
\newcommand{\J}{\mathscr J}
\let\D\undefined
\newcommand{\D}{\mathcal D}
\let\F\undefined
\newcommand{\F}{\mathcal F}
\let\gr\undefined
\newcommand{\gr}{\operatorname{gr}}

\divisionheading{A single active size}\label{c152-divisionA}
\begingroup

\section{The statement and the determinant}

Let $\Theta_n(q)=\sum_{w\in\Sg_n}q^{\ell(w)}w$. Fix a root of unity
$\zeta$ of order $d$, and suppose
\begin{equation}\label{c152-eq:single}
 \{a\in\{2,\ldots,N\}:d\mid a(a-1)\}=\{j\}.
\end{equation}
A size satisfying the divisibility condition is called active. Work over
$R=\C[q]_{(q-\zeta)}$, with uniformizer $\pi=q-\zeta$, and use right
multiplication by $\Theta_n(q)$ on $R[\Sg_n]$. This matrix is generically
invertible, since $\Theta_n(0)=1$. Its left $\Sg_n$-action commutes with
the operator. Write
\[
 M_n=\coker_R R_{\Theta_n(q)},\qquad
 \mathcal L_a(n)=\pi^{a-1}M_n/\pi^aM_n\quad(a\ge1).
\]
Let $E_a(n)$ be the complex $\Sg_n$-module of exact Smith exponent $a$:
in each isotypic multiplicity matrix, take one copy of the corresponding
irreducible representation for each elementary divisor $\pi^a$.
The module is well-defined up to isomorphism, including $a=0$.
Thus $E_0(n)\cong\im R_{\Theta_n(\zeta)}$ and
$[\mathcal L_a(n)]=\sum_{b\ge a}[E_b(n)]$.

The numerical input is the standard
braid specialization of Varchenko's determinant \cite{c156-Varchenko}:
\begin{equation}\label{c152-eq:det}
 \det R_{\Theta_n(q)}
 =\prod_{a=2}^n(1-q^{a(a-1)})^{m(n,a)},\qquad
 m(n,a)=\binom na(a-2)!(n-a+1)!
        =\frac{n!(n-a+1)}{a(a-1)}.
\end{equation}
In particular, under \eqref{c152-eq:single},
\begin{equation}\label{c152-eq:total-valuation}
 \nu_\pi\det R_{\Theta_n(q)}
 =\begin{cases}
 0,&n<j,\\
 n!\beta(n-j+1),&j\le n\le N,
 \end{cases}
 \qquad \beta=\frac1{j(j-1)}.
\end{equation}
Each scalar factor has a simple zero at a nonzero root in characteristic
zero. The exponent $m(n,a)$ may also be read directly from the
$\binom na$ flats identifying $a$ coordinates: their local beta invariant
is $(a-2)!$ and their restriction has $(n-a+1)!$ chambers.

Put $K=\ker R_{\Theta_j(\zeta)}$; we prove below that $\dim K=(j-2)!$.
For $rj\le n$ set
\begin{equation}\label{c152-eq:Fr}
 U_r(n)=\Ind_{\Sg_j^r}^{\Sg_n}K^{\boxtimes r},\qquad
 F_r(n)=U_r(n)^{\oplus\binom{n-(j-1)r}{r}}.
\end{equation}
The subgroup fixes the other $n-rj$ letters individually. Thus
$F_0(n)=\Reg_{\Sg_n}$; set $F_r(n)=0$ when $rj>n$.
The main character formula, proved in Section~\ref{c152-sec:characters}, is
\begin{equation}\label{c152-eq:main-announced}
 \sum_{a\ge0}[E_a(n)]x^a
 =\sum_{r=0}^{\lfloor n/j\rfloor}(x-1)^r[F_r(n)].
\end{equation}
We prove a positive module model for each coefficient, together with an
identity of filtrations from which the character formula follows.

\section{Parabolic recursion for the entire integral filtration}

If $f:L\to L'$ is a generically invertible map between finite free
$R$-modules, define
\[
 V_f^a=\{v\in L:f(v)\in\pi^aL'\},\qquad
 \mathscr J_f^a=(V_f^a+\pi L)/\pi L\subseteq L/\pi L
 \quad(a\ge0).
\]
The reduction uses all integral lifts. In particular,
$\mathscr J_f^0=L/\pi L$ and $\mathscr J_f^1=\ker(f\bmod\pi)$.
Smith bases give
\begin{equation}\label{c152-eq:Smith-tails}
 \dim_\C\mathscr J_f^a=\#\{\text{Smith exponents of }f\text{ at least }a\},
 \qquad
 \sum_{a\ge1}\dim_\C\mathscr J_f^a=\nu_\pi\det f.
\end{equation}
The same calculation on each isotypic component identifies the
quotient $\mathscr J_f^a/\mathscr J_f^{a+1}$ with its exact-exponent module.

\begin{lemma}[Tensor-product filtrations]\label{entry120}\label{orig152-1}\label{c152-lem:tensor}
For generically invertible maps $f_i:L_i\to L_i'$ of finite free
$R$-modules,
\begin{equation}\label{c152-eq:tensor-lattices}
 V_{f_1\otimes\cdots\otimes f_t}^a
 =\sum_{\substack{a_1+\cdots+a_t=a\\ a_i\ge0}}
       V_{f_1}^{a_1}\otimes\cdots\otimes V_{f_t}^{a_t}
 \subseteq L_1\otimes\cdots\otimes L_t.
\end{equation}
The analogous equality holds after reduction modulo $\pi$, with
$V$ replaced by $\mathscr J$.
\end{lemma}

\begin{proof}
Choose Smith bases. On a tensor of basis vectors with exponents
$e_1,\ldots,e_t$, the left side is generated by
$\pi^{\max(a-\sum_i e_i,0)}$ times that tensor. The least valuation
among the generators on the right is
\[
 \min_{a_1+\cdots+a_t=a}\sum_i\max(a_i-e_i,0)
   =\max\bigl(a-\textstyle\sum_i e_i,0\bigr).
\]
To attain the minimum, allocate at most $e_i$ units to the $i$th index
until the available capacity is exhausted, and then allocate any excess.
This proves the integral equality. Taking images in the ambient tensor
product modulo $\pi$ gives the tensor products of the corresponding
reduced subspaces, proving the reduced equality.
\end{proof}

For $S=\{s_1,\ldots,s_{n-1}\}$ and $J\subseteq S$, write $\Theta_J$
for the parabolic symmetrizer, and define $V_J^a$ using right
multiplication by $\Theta_J$ on the ambient $R[\Sg_n]$.
Use $V_n^a$ and $\mathscr J^a(n)$ for the full symmetrizer.

\begin{lemma}[All-level parabolic span]\label{entry121}\label{orig152-2}\label{c152-lem:kernel-span}
If $n\ge2$ is inactive, then for every $a\ge0$,
\begin{equation}\label{c152-eq:parabolic-span}
 V_n^a=\sum_{J\subsetneq S}V_J^a,
 \qquad
 \mathscr J^a(n)=\sum_{J\subsetneq S}\mathscr J_J^a.
\end{equation}
These are equalities of actual integral lattices and reduced subspaces.
\end{lemma}

\begin{proof}
Length-additive parabolic factorization gives polynomial shuffle sums
with
\[
 \Theta_n=\Theta_J\mathrm{Sh}_J^R
         =\mathrm{Sh}_J^L\Theta_J.
\]
Consequently $V_J^a\subseteq V_n^a$, while
$v\in V_n^a$ implies $v\mathrm{Sh}_J^L\in V_J^a$.
The alternating shuffle identity is
\begin{equation}\label{c152-eq:unit-shuffle}
 \sum_{J\subsetneq S}(-1)^{|J|}\mathrm{Sh}_J^L
  =q^{n(n-1)/2}w_0-(-1)^{n-1}=:U_n(q).
\end{equation}
Indeed, before omitting $J=S$, the coefficient of
$q^{\ell(w)}w$ is
$\sum_{J\subseteq S\setminus D_R(w)}(-1)^{|J|}$, which vanishes
unless $w=w_0$. Here $D_R(w)$ is the right descent set.

When $n$ is inactive, the explicit inverse
\[
 U_n(q)^{-1}
 =\frac{q^{n(n-1)/2}w_0+(-1)^{n-1}}{q^{n(n-1)}-1}
\]
belongs to $R[\Sg_n]$. Conjugation by $w_0$ preserves Coxeter length,
so $U_n$ commutes with $\Theta_n$. Thus right multiplication by $U_n$
is an integral automorphism of $V_n^a$. The preceding inclusions and
\eqref{c152-eq:unit-shuffle} give
$V_n^aU_n\subseteq\sum_{J\subsetneq S}V_J^a\subseteq V_n^a$.
Since $V_n^aU_n=V_n^a$, the lattice equality follows. Its reduction gives
the second equality. This argument applies separately to every $a$.
\end{proof}

\begin{lemma}[The first active degree]\label{entry122}\label{orig152-3}\label{c152-lem:first}
For $n<j$ the symmetrizer is a unit over $R$. In degree $j$, all positive
Smith exponents equal one, and $\dim K=(j-2)!$. Hence
$\mathscr J^1(j)=K$ and $\mathscr J^a(j)=0$ for $a\ge2$.
\end{lemma}

\begin{proof}
The assertion below $j$ follows from \eqref{c152-eq:det}. Every proper
parabolic in $\Sg_j$ is a product of smaller symmetric groups, so its
symmetrizer is a unit. Over $\C(q)[\Sg_j]$, the shuffle identity gives
\[
 \Theta_j^{-1}
   =\left(\sum_{J\subsetneq S}(-1)^{|J|}\Theta_J^{-1}\right)U_j^{-1}.
\]
The sum is integral and the displayed formula for $U_j^{-1}$ has at
most a simple pole. Thus every Smith exponent is at most one.
The determinant valuation is $(j-2)!>0$, so this many exponents are
one. The kernel dimension and filtration assertions follow.
\end{proof}

For a finite label set $I$, let $T(I)$ have as basis the linear orders
of $I$. Relabelling gives $T([n])=\C[\Sg_n]$ with its left regular
action. Concatenation defines products on disjoint label sets. For two
families, use the ordered Cauchy product
\[
 (V\cdot W)(I)=\bigoplus_{I=J\sqcup L}V(J)\otimes W(L).
\]
Let $X$ be the one-dimensional family on singleton sets, and let
$\mathcal R$ be the family equal to the relabelled $K$ in degree $j$
and zero elsewhere. Write $\mathcal I=(\mathcal R)$ for its two-sided
concatenation ideal in $T$, and $B=T/\mathcal I$. All ideal powers
below use concatenation, not group-algebra multiplication. Put
$A(I)=T(I)/\ker\Theta_{|I|}(\zeta)$.

\begin{theorem}[The filtration identity]\label{entry123}\label{orig152-4}\label{c152-thm:filtration}
For all $n\le N$ and $a\ge0$,
\begin{equation}\label{c152-eq:filtration-equality}
 \boxed{\mathscr J^a(n)=\mathcal I^a([n]).}
\end{equation}
In particular, $B(I)=A(I)$ through degree $N$: all relations in this
range are generated by the first kernel $K$.
\end{theorem}

\begin{proof}
First, $\mathcal I^a([n])\subseteq\mathscr J^a(n)$ for every $a$.
The ideal power is spanned by concatenations
$u_0r_1u_1\cdots r_au_a$, with each $r_i$ a copy of $K$ on a disjoint
$j$-element set. Lift their coefficients as constants in $R$.
Each $r_i\Theta_j(q)$ is divisible by $\pi$. In the parabolic
factorization $\Theta_n=\Theta_J\mathrm{Sh}_J^R$, take the displayed
$j$-blocks as components and split the remaining positions into
singletons. Applying $\Theta_J$ first gives a factor $\pi$ for every
$r_i$; the polynomial shuffle preserves divisibility by $\pi^a$.
This constant lift proves the inclusion.

For the reverse inclusion, induct on $n$, simultaneously for all $a$.
For $n<j$ and $n=j$, Lemma~\ref{c152-lem:first} proves the assertion; degree
zero has only level zero. For $n>j$, hypothesis \eqref{c152-eq:single} makes
$n$ inactive. Apply Lemma~\ref{c152-lem:kernel-span}. For each proper
parabolic, its regular representation decomposes into tensor products
for components of sizes strictly smaller than $n$, and its ambient
representation is a direct sum over left cosets. Lemma~\ref{c152-lem:tensor}
and the induction hypothesis express its reduced level $a$ as sums of
concatenations of component ideal powers with total power $a$.
Each such concatenation belongs to $\mathcal I^a([n])$.
Summing over proper parabolics proves the reverse inclusion.
At $a=1$, the identity says precisely that $B=A$ in the stated range.
\end{proof}

\section{Normal forms forced by total determinant valuation}

Choose equivariant linear sections $\sigma:B\to T$ of the quotient in
each degree, with $\sigma(1)=1$, and transport them under relabelling.
They exist by semisimplicity of complex symmetric-group modules.
Define
\[
 \mathcal D_r=B\cdot(\mathcal R\cdot B)^{\cdot r},\qquad
 \mathcal D=\bigoplus_{r\ge0}\mathcal D_r,\qquad
 \mathcal D^{\ge a}=\bigoplus_{r\ge a}\mathcal D_r.
\]
Concatenation gives the equivariant map
\begin{equation}\label{c152-eq:normal-map}
 \Phi:\mathcal D\longrightarrow T,\qquad
 b_0\otimes r_1\otimes b_1\otimes\cdots\otimes r_r\otimes b_r
 \longmapsto\sigma(b_0)r_1\sigma(b_1)\cdots r_r\sigma(b_r).
\end{equation}

\begin{lemma}[Surjection and strictness]\label{entry124}\label{orig152-5}\label{c152-lem:strict}
For arbitrary homogeneous relations concentrated in positive degree,
$\Phi$ is surjective and
\[
 \Phi(\mathcal D^{\ge a})=\mathcal I^a\quad(a\ge0).
\]
Moreover, $\ker\Phi\subseteq\mathcal D^{\ge1}$.
\end{lemma}

\begin{proof}
For surjectivity induct on word degree. Given $f\in T(I)$, subtract
$\sigma(\overline f)$. The difference is a sum of terms $u r v$.
The words $u,v$ have strictly smaller degree than $f$, so expand each
by induction. Inserting the middle relation joins their expressions
into the form \eqref{c152-eq:normal-map}; empty $B$ factors are allowed.

Every term with at least $a$ relations belongs to $\mathcal I^a$.
Conversely, that power is spanned by
$u_0r_1u_1\cdots r_au_a$. Expand each $u_i$ by the surjectivity just
proved. The $a$ displayed relation factors remain between expansions,
so all resulting terms have at least $a$ relations. This proves
strictness. Finally, modulo $\mathcal I$, the degree-zero-in-relations
summand $\mathcal D_0=B$ maps by the identity and all other summands
map to zero. Hence a vector of $\ker\Phi$ has zero $\mathcal D_0$
component.
\end{proof}

\begin{theorem}[The normal-form isomorphism]\label{entry125}\label{orig152-6}\label{c152-thm:normal-form}
For every choice of the equivariant sections, $\Phi$ is an isomorphism
through degree $N$. It identifies $\mathcal D^{\ge a}$ with
$\mathcal I^a$, and therefore gives
\begin{equation}\label{c152-eq:ideal-graded}
 (\mathcal I^a/\mathcal I^{a+1})([n])
 \cong\bigl(B\cdot(\mathcal R\cdot B)^{\cdot a}\bigr)([n])
 \quad(n\le N).
\end{equation}
Moreover, with $h_n=\dim B([n])/n!$,
\begin{equation}\label{c152-eq:rank-series}
 H(y):=\sum_{n\ge0}h_ny^n
 \equiv\frac1{1-y+\beta y^j}\pmod {y^{N+1}}.
\end{equation}
\end{theorem}

\begin{proof}
We prove bijectivity in degree $n$ by induction. Below $j$ there are no
relations, so the map is the identity. Suppose it is bijective in all
degrees smaller than $n$, where $j\le n\le N$. The exponential
series of its domain is
\[
 \sum_{r\ge0}H(y)^{r+1}(\beta y^j)^r
   =\frac{H(y)}{1-\beta y^jH(y)},
\]
since $\dim K/j!=\beta$. The induction hypothesis and
$\dim T([m])=m!$ imply
\[
 \frac{H(y)}{1-\beta y^jH(y)}\equiv\frac1{1-y}\pmod {y^n},
 \qquad
 H(y)\equiv H_0(y):=\frac1{1-y+\beta y^j}\pmod {y^n}.
\]
The total dimension weighted by the number of relation factors in
$\mathcal D([n])$ is
\begin{align}
 \frac1{n!}\sum_{a\ge1}\dim\mathcal D^{\ge a}([n])
 &= [y^n]\sum_{r\ge1}rH(y)^{r+1}(\beta y^j)^r\notag\\
 &= [y^n]\frac{\beta y^jH(y)^2}{(1-\beta y^jH(y))^2}\notag\\
 &= [y^n]\frac{\beta y^j}{(1-y)^2}
  =\beta(n-j+1).\label{c152-eq:weighted-source}
\end{align}
The third equality legitimately uses only the induction hypothesis:
every term contains at least one degree-$j$ relation, so its degree-$n$
coefficient involves only $h_m$ with $m\le n-j<n$.

Let $Z_n=\ker\Phi([n])$. Strictness gives, for every $a\ge1$, an exact
sequence of actual vector spaces
\[
 0\longrightarrow Z_n\cap\mathcal D^{\ge a}([n])
 \longrightarrow\mathcal D^{\ge a}([n])
 \longrightarrow\mathcal I^a([n])\longrightarrow0.
\]
On the other hand, Theorem~\ref{c152-thm:filtration}, the Smith identity
\eqref{c152-eq:Smith-tails}, and \eqref{c152-eq:total-valuation} give
\[
 \sum_{a\ge1}\dim\mathcal I^a([n])
 =\sum_{a\ge1}\dim\mathscr J^a(n)
 =n!\beta(n-j+1).
\]
Subtracting this from \eqref{c152-eq:weighted-source} yields
\[
 \sum_{a\ge1}\dim\bigl(Z_n\cap\mathcal D^{\ge a}([n])\bigr)=0.
\]
Every summand is nonnegative, and Lemma~\ref{c152-lem:strict} gives
$Z_n\subseteq\mathcal D^{\ge1}([n])$. Therefore $Z_n=0$.
This proves bijectivity by induction. The sums are finite, since a term
of word degree $n$ contains at most $\lfloor n/j\rfloor$ relations.

Strictness now identifies the stated direct sums with the ideal powers,
giving \eqref{c152-eq:ideal-graded}. The dimension identity for the full
bijection yields \eqref{c152-eq:rank-series}. The proof used only the section
property and equivariance of $\sigma$, so it applies to every such
choice.
\end{proof}

\section{Every isotypic Smith layer}\label{c152-sec:characters}

\begin{theorem}\label{entry126}\label{orig152-7}\label{c152-thm:all-heights}
Under \eqref{c152-eq:single}, every exact-exponent module has the positive
realization
\begin{equation}\label{c152-eq:positive-type}
 \boxed{E_a(n)\cong
   \bigl(A\cdot(\mathcal R\cdot A)^{\cdot a}\bigr)([n])}
 \qquad(n\le N).
\end{equation}
The complete isotypic local Smith polynomial is
\begin{equation}\label{c152-eq:full-isotypic}
 \boxed{P_n(x):=\sum_{a\ge0}[E_a(n)]x^a
 =\sum_{r=0}^{\lfloor n/j\rfloor}(x-1)^r[F_r(n)].}
\end{equation}
Consequently,
\begin{equation}\label{c152-eq:exact-character}
 [E_a(n)]=\sum_{r=a}^{\lfloor n/j\rfloor}
              (-1)^{r-a}\binom ra[F_r(n)].
\end{equation}
As an $R[\Sg_n]$-module, the local cokernel is isomorphic, noncanonically,
to $\bigoplus_{a\ge1}E_a(n)\otimes_\C R/\pi^a$.
\end{theorem}

\begin{proof}
Apply the isotypic Smith decomposition to
$\mathscr J^a(n)/\mathscr J^{a+1}(n)$, then use
Theorems~\ref{c152-thm:filtration} and~\ref{c152-thm:normal-form} and the
identification $B=A$ through degree $N$. This proves the positive model.

Work in the completed representation ring with multiplication given by
induction on disjoint label sets; all identities are truncated after
degree $N$. Write $\mathscr A$ for the class of $A$ and $K$ for the
degree-$j$ family. The normal-form isomorphism says
\[
 \frac{\mathscr A}{1-K\mathscr A}=[T]=\frac1{1-X},
 \qquad \mathscr A=(1-X+K)^{-1}.
\]
The series of positive exact-exponent models is therefore
\[
 \sum_{a\ge0}x^a\mathscr A(K\mathscr A)^a
    =\bigl(1-X+(1-x)K\bigr)^{-1}.
\]
Expand by the number $r$ of $K$ factors. In degree $n$ the other
$n-jr$ factors are $X$, and there are
$\binom{n-(j-1)r}{r}$ orders of these factors. Every such product has
module $U_r(n)$ and coefficient $(x-1)^r$. This gives
\eqref{c152-eq:full-isotypic}; expanding $(x-1)^r$ gives
\eqref{c152-eq:exact-character}. The cokernel assertion follows from Smith
classification in each multiplicity matrix over the split algebra
$R[\Sg_n]$.
\end{proof}

\begin{corollary}[Numerical Smith form]\label{entry127}\label{orig152-8}\label{c152-cor:numerical}
The numerical multiplicities satisfy
\[
 \sum_{a\ge0}t_a(n)x^a
 =n!\sum_{r=0}^{\lfloor n/j\rfloor}
 \binom{n-(j-1)r}{r}\left(\frac{x-1}{j(j-1)}\right)^r,
\]
or, equivalently, through degree $N$,
\[
 \sum_{n,a}\frac{t_a(n)}{n!}x^ay^n
 =\frac1{1-y+(1-x)\beta y^j}.
\]
The largest Smith exponent is
\begin{equation}\label{c152-eq:height}
 h_d(\Sg_n)=\lfloor n/j\rfloor\qquad(j\le n\le N).
\end{equation}
\end{corollary}

\begin{proof}
Take dimensions in Theorem~\ref{c152-thm:all-heights}. The highest coefficient
has positive dimension because $K\ne0$ and the remaining $A$ factors
have degrees below $j$ in at least one decomposition.
\end{proof}

Denham's generating-function identities
\cite[Lemmas~3.7 and~3.10]{c156-Denham} already imply this numerical formula.
The reciprocal displayed in his Lemma~3.11 has a plus sign before
$(x-1)y^j/[j(j-1)]$; the minus sign is forced both by the preceding
identities and by the first active row $j!+(j-2)!(x-1)$.
Here the determinant and the integral filtration give a direct proof
of the full equivariant refinement.

\section{The last-letter relation presentation}

Deleting the last letter gives a linear isomorphism
$D:T_+\longrightarrow T\cdot X$, where $T_+$ denotes the nonempty-word
part. If $v$ is nonempty, it satisfies
\[
 D(uv)=uD(v).
\]
Let $m:B\cdot X\longrightarrow B_+$ be multiplication. Define
\[
 \partial:B\cdot\mathcal R\longrightarrow B\cdot X,
 \qquad [u]\otimes r\longmapsto [u]D(r),
\]
where coefficients before the final letter are reduced modulo the ideal
$(\mathcal R)$. The maps are natural under relabelling.

\begin{lemma}\label{entry128}\label{orig152-10}\label{c152-lem:last-letter}
The sequence
\[
 B\cdot\mathcal R\xrightarrow{\partial}B\cdot X
 \xrightarrow{m}B_+\longrightarrow0
\]
is exact. In particular, if $Q=\ker\partial$, then
\begin{equation}\label{c152-eq:presentation}
 0\longrightarrow Q\longrightarrow B\cdot\mathcal R
 \longrightarrow B\cdot X\longrightarrow B
 \longrightarrow\mathbf1\longrightarrow0
\end{equation}
is an exact sequence of label-set modules.
\end{lemma}

\begin{proof}
The map $\partial$ is well-defined because changing $u$ by an element of
the relation ideal makes every prefix coefficient zero in $B$.
Multiplication kills its image, since $m([u]D(r))=[ur]=0$.
The map $m$ is surjective because every nonempty word has a last letter.

For exactness at $B\cdot X$, take $z\in\ker m$ and lift it to
$\widetilde z\in T\cdot X$. The corresponding word combination
$f=D^{-1}(\widetilde z)$ belongs to $(\mathcal R)$, so it is a sum of
terms $u r v$, with $r\in\mathcal R$. If $v$ is nonempty, then
$D(urv)=urD(v)$, whose prefix coefficients vanish in $B$. If $v$ is
empty, then $D(ur)=uD(r)$, whose reduction is in the image of
$\partial$. Reducing the equality for $D(f)$ thus expresses $z$ as a
sum of images of $\partial$. All decompositions and reductions are
compatible with relabelling, proving equivariant exactness.
\end{proof}

\begin{corollary}\label{entry129}\label{orig152-11}\label{c152-thm:exact-presentation}
The map $\partial$ is injective through degree $N$. Hence the augmented
presentation has the exact form
\[
 0\longrightarrow A\cdot\mathcal R\longrightarrow A\cdot X
 \longrightarrow A\longrightarrow\mathbf1\longrightarrow0.
\]
In particular,
\[
 [\im R_{\Theta_n(\zeta)}]=\sum_{r\ge0}(-1)^r[F_r(n)],\qquad
 [\ker R_{\Theta_n(\zeta)}]=\sum_{r\ge1}(-1)^{r-1}[F_r(n)].
\]
\end{corollary}

\begin{proof}
The rank series \eqref{c152-eq:rank-series} gives
$h_n-h_{n-1}+\beta h_{n-j}=0$ for $1\le n\le N$, with $h_0=1$
and $h_m=0$ for $m<0$. Taking dimensions in
\eqref{c152-eq:presentation} yields
$\dim Q([n])/n!=h_n-h_{n-1}+\beta h_{n-j}=0$.
Thus the actual kernel $Q([n])$ vanishes. The character identities also
follow by specializing \eqref{c152-eq:full-isotypic} at $x=0$ and
subtracting from the regular character.
\end{proof}

This supplies explicitly the relation-map injectivity associated with
strong freeness and equality in the Golod--Shafarevich presentation
bound; compare \cite{c152-Anick}. The normal-form theorem proves the
stronger decomposition and tracks all powers of the relation ideal.

\section{Quantum symmetrizers on arbitrary tensor powers}

Let $V$ be a complex vector space of dimension $m$. Define
\[
 Q_n(q)=\sum_{w\in\Sg_n}q^{\ell(w)}P_w
 \quad\text{on }V^{\otimes n},
\]
where $P_w$ permutes tensor positions. Put
$K(V)=\ker Q_j(\zeta)$ and let $A(V)=T(V)/(K(V))$, with its usual
word grading. Write $\kappa=\dim K(V)$.

\begin{corollary}\label{entry130}\label{orig152-12}\label{c152-cor:tensor}
Under \eqref{c152-eq:single}, the domain Jantzen filtration of $Q_n(q)$
equals, in every degree $n\le N$, the corresponding power of the
ideal generated by $K(V)$. Its exact-exponent module of exponent $a$
is, as a $\mathrm{GL}(V)$-module,
\[
 \bigl(A(V)\otimes(K(V)\otimes A(V))^{\otimes a}\bigr)_n.
\]
Every equivariant section induced from Theorem~\ref{c152-thm:normal-form}
gives a normal-form isomorphism through degree $N$. Consequently,
\[
 \sum_{n,a}t_a^{V}(n)x^ay^n
 \equiv\frac1{1-my+(1-x)\kappa y^j}\pmod {y^{N+1}}.
\]
Here $t_a^V(n)$ denotes numerical Smith multiplicity for $Q_n(q)$;
the largest exponent may decrease if the corresponding module vanishes.
\end{corollary}

\begin{proof}
For a left $\Sg_n$-module $M$, apply the characteristic-zero Schur
functor
$V^{\otimes n}\otimes_{\C[\Sg_n]}M$, where the right action on the
tensor power is $v\cdot w=P_{w^{-1}}v$. It is exact, sends the regular
module to $V^{\otimes n}$, and sends induction on disjoint label sets
to tensor product. Right multiplication by $\Theta_n$ becomes $Q_n$,
since $\ell(w)=\ell(w^{-1})$. The same assertions hold over $R$:
constant isotypic decompositions, or the averaging idempotent with
coefficient $1/n!\in R$, show exactness. In particular, this functor
preserves the kernels defining $V_f^a$, their reductions, ideal powers,
and the normal-form isomorphism. Applying it to the proved filtration
and graded-module identities gives the assertions. Taking dimensions
in the normal-form identity and its grading by the number of relation
factors gives the displayed generating function.
\end{proof}

\begin{corollary}[Nichols relations in the single-active range]\label{entry131}\label{orig152-13}
For the scalar braiding $c=\zeta\tau$, where $\tau$ flips two tensor
factors, the Nichols algebra $\mathfrak B(V,c)$ agrees with $A(V)$
through degree $N$. Its defining ideal through this range is generated
by $K(V)$, and the normal forms of Corollary~\ref{c152-cor:tensor} give a
strongly free presentation in these degrees.
\end{corollary}

\begin{proof}
A positive braid lift of $w$ acts as $\zeta^{\ell(w)}P_w$. Thus its
quantum symmetrizer is $Q_n(\zeta)$. The defining Nichols ideal is the
direct sum of the kernels of these quantum symmetrizers
\cite[Introduction, equation~(0.6)]{c152-AA}. Corollary~\ref{c152-cor:tensor}
identifies these kernels through degree $N$ with the ideal generated by
$K(V)$ and gives the asserted normal forms.
\end{proof}

\section{Highest inverse residues and their ideals}

The same parabolic shuffle identity gives the inverse recurrence
\begin{equation}\label{c152-eq:recurrence}
 \Theta_n^{-1}=\Psi_n(q)
       \sum_{J\subsetneq S}(-1)^{|J|}\Theta_J^{-1},\qquad
 \Psi_n(q)=-\frac{(-1)^{n-1}+q^{n(n-1)/2}w_0(n)}{1-q^{n(n-1)}}.
\end{equation}
Indeed, $\Psi_n=U_n^{-1}$; the factors commute because
$\sum_J(-1)^{|J|}\Theta_J^{-1}=\Theta_n^{-1}U_n$.
Related subdivision recurrences appear in
Meljanac--Svrtan \cite{c156-MSlong}.

Let $\rho=\Res_{q=\zeta}\Theta_j(q)^{-1}$. The simple-pole statement
in Lemma~\ref{c152-lem:first} and an isotypic Smith decomposition give
\begin{equation}\label{c152-eq:local}
 K=\C[\Sg_j]\rho,\qquad
 \rho w_0(j)=w_0(j)\rho=\gamma\rho,
 \qquad\gamma=(-1)^{j-1}\zeta^{j(j-1)/2}\in\{1,-1\}.
\end{equation}
The eigenspace identity follows by taking the residue in
\eqref{c152-eq:recurrence}. More generally, if the highest exponent in
degree $n$ is $h$ and $C_n=[\pi^{-h}]\Theta_n^{-1}$, Smith bases show
\begin{equation}\label{c152-eq:layer-residue}
 \C[\Sg_n]C_n=\mathscr J^h(n),\qquad
 \mathcal L_h(n)\cong\C[\Sg_n]C_n.
\end{equation}
One can also identify the cokernel with the polar image of
$v\mapsto v\Theta_n^{-1}$ in $(\C(q)/R)[\Sg_n]$ and multiply by
$\pi^{h-1}$ to obtain the last isomorphism.

\subsection{An exact factorization on a multiple of the active size}

Partition $[kj]$ into $k$ consecutive intervals of length $j$. Let
$H=\Sg_j^k\subset\Sg_{kj}$ be the subgroup that preserves each interval,
and let
\[
 \iota:\Sg_k\longrightarrow\Sg_{kj}
\]
permute these intervals while preserving the order within each interval.
Let $\rho^{\otimes k}$ denote the product of the $k$ translated copies of $\rho$
in $\C[H]$. It commutes with $\iota(\Sg_k)$.

\begin{theorem}\label{entry132}\label{orig152-14}\label{c152-thm:leading}
Suppose that $j$ is the only active size among $2,\ldots,kj$, and put
$u=\zeta^{j^2}$. Then $\Theta_k(u)$ is invertible and
\begin{equation}\label{c152-eq:leading}
 \boxed{
 [\pi^{-k}]\Theta_{kj}(q)^{-1}
   =\iota\bigl(\Theta_k(u)^{-1}\bigr)\rho^{\otimes k}.}
\end{equation}
Consequently,
\begin{equation}\label{c152-eq:module}
 \boxed{
 \mathcal L_k(kj)\cong
 \Ind_{\Sg_j^k}^{\Sg_{kj}}K^{\boxtimes k},
 \qquad
 \dim\mathcal L_k(kj)=\frac{(kj)!}{[j(j-1)]^k}.}
\end{equation}
\end{theorem}

\begin{proof}
We first check the invertibility assertion. For $2\le b\le k$,
\[
 \zeta^{bj(bj-1)}
 =\zeta^{b j(j-1)+j^2b(b-1)}=u^{b(b-1)}.
\]
The size $bj$ is inactive, so the right-hand side is different from $1$.
Varchenko's determinant formula therefore makes $\Theta_k(u)$ invertible.

We prove \eqref{c152-eq:leading} by induction on $k$. It is the definition of
$\rho$ for $k=1$. Suppose $k\ge2$. A standard parabolic subgroup of $\Sg_{kj}$
corresponds to a composition
\[
 kj=m_1+\cdots+m_t,
 \qquad W_J\cong\Sg_{m_1}\times\cdots\times\Sg_{m_t}.
\]
Its height is $\sum_a\lfloor m_a/j\rfloor$. This equals $k$ exactly when
each $m_a$ is divisible by $j$. Thus the only summands contributing to
$[\pi^{-k}]$ in \eqref{c152-eq:recurrence} are the proper compositions
\[
 k=b_1+\cdots+b_t,\quad t\ge2,
 \qquad m_a=b_a j.
\]
Their parabolic signs are $(-1)^{kj-t}$. By induction, the leading
coefficient for such a parabolic is
\[
 \iota\bigl(
    \Theta_{b_1}(u)^{-1}\cdots\Theta_{b_t}(u)^{-1}
 \bigr)\rho^{\otimes k},
\]
where each factor acts on its corresponding consecutive block of indices in
$[k]$.

Write $\varepsilon=(-1)^{j-1}$. The reversal of $kj$ letters factors as the
reversal of the $k$ blocks followed by reversal inside every block. Hence
\[
 w_0(kj)\rho^{\otimes k}
 =\gamma^k\iota(w_0(k))\rho^{\otimes k}.
\]
Using $\zeta^{j(j-1)}=1$ and \eqref{c152-eq:local}, we obtain
\begin{align*}
 \zeta^{kj(kj-1)/2}\gamma^k
 &=\varepsilon^k u^{k(k-1)/2},\\
 (-1)^{kj-1}&=\varepsilon^k(-1)^{k-1},\\
 \zeta^{kj(kj-1)}&=u^{k(k-1)}.
\end{align*}
The product of the local reversals commutes with every block permutation.
Therefore, for every $D\in\C[\Sg_k]$,
\begin{equation}\label{c152-eq:psi-conversion}
 \Psi_{kj}(\zeta)\iota(D)\rho^{\otimes k}
   =\varepsilon^k\iota\bigl(\Psi_k(u)D\bigr)\rho^{\otimes k}.
\end{equation}
Also $(-1)^{kj-t}=\varepsilon^k(-1)^{k-t}$. The two factors
$\varepsilon^k$ cancel. Taking the highest Laurent coefficient in
\eqref{c152-eq:recurrence} now gives
\[
 [\pi^{-k}]\Theta_{kj}^{-1}
 =\iota\left(
  \Psi_k(u)
  \sum_{\substack{k=b_1+\cdots+b_t\\t\ge2}}
       (-1)^{k-t}\Theta_{b_1}(u)^{-1}\cdots\Theta_{b_t}(u)^{-1}
  \right)\rho^{\otimes k}.
\]
The expression in parentheses is exactly the inverse recurrence
\eqref{c152-eq:recurrence} for $\Sg_k$ at the parameter $u$. This proves
\eqref{c152-eq:leading}.

Since its first factor is invertible, the right-multiplication image in
\eqref{c152-eq:leading} equals $\C[\Sg_{kj}]\rho^{\otimes k}$. Indeed, multiplication
by the first factor is a bijection before multiplication by $\rho^{\otimes k}$.
The latter left ideal is
\[
 \C[\Sg_{kj}]\otimes_{\C[H]}\C[H]\rho^{\otimes k}
 \cong\Ind_H^{\Sg_{kj}}K^{\boxtimes k}.
\]
Now apply \eqref{c152-eq:layer-residue}. Its dimension is
$[(kj)!/(j!)^k]((j-2)!)^k$, which is \eqref{c152-eq:module}.
\end{proof}

\begin{corollary}\label{entry133}\label{orig152-15}\label{c152-cor:unbounded}
For every positive integer $k$, choose a prime power $j$ satisfying
$j-1>k(k-1)$, and let $\zeta$ be a primitive $j(j-1)$th root of unity.
Then Theorem~\ref{c152-thm:leading} applies and the highest Smith exponent is $k$.
The local module is the Whitehouse module
\[
 \mathrm{Wh}_j=\Ind_{\Sg_{j-1}}^{\Sg_j}\mathrm{Lie}_{j-1}
                    -\mathrm{Lie}_j.
\]
Thus the highest layer is explicitly
$\Ind_{\Sg_j^k}^{\Sg_{kj}}\mathrm{Wh}_j^{\boxtimes k}$.
\end{corollary}

\begin{proof}
If $j$ is a prime power and $j\mid a(a-1)$, then $a\equiv0$ or $1\pmod j$.
For $2\le a\le kj$, the possibilities are $a=bj$, $1\le b\le k$, and
$a=bj+1$, $1\le b\le k-1$. Modulo $j-1$ their products $a(a-1)$ reduce to
$b(b-1)$ and $b(b+1)$ respectively. Apart from $a=j$, these are positive
and at most $k(k-1)<j-1$, so none is divisible by $j-1$.
Therefore $j$ is the only active size. The Whitehouse identification at a
primitive $j(j-1)$th root is Hanlon--Stanley Theorem~3.3 \cite{c324-HS}.
\end{proof}

\subsection{All placements in arbitrary rank}

For $j\le n\le N$, write $n=kj+s$, $0\le s<j$, with $k\ge1$. Let $\mathscr P_{n,j}$
be the placements of $k$ disjoint consecutive intervals of length $j$
in $[n]$. For a placement $P$, let $H_P\cong\Sg_j^k$ permute letters within its
intervals, let $\rho_P$ be the product of the translated local residues,
and put $I_P=\C[\Sg_n]\rho_P$.

\begin{theorem}\label{entry134}\label{orig152-16}\label{c152-thm:all-ranks}
For $C_n=[\pi^{-k}]\Theta_n^{-1}$,
\begin{equation}\label{c152-eq:span-direct}
 \boxed{\C[\Sg_n]C_n=\bigoplus_{P\in\mathscr P_{n,j}} I_P.}
\end{equation}
Consequently,
\begin{equation}\label{c152-eq:all-ranks-module}
 \mathcal L_k(n)\cong
 \left(\Ind_{\Sg_j^k}^{\Sg_n}K^{\boxtimes k}\right)
 ^{\oplus\binom{k+s}{k}},\qquad
 \dim\mathcal L_k(n)=\binom{k+s}{k}\frac{n!}{[j(j-1)]^k}.
\end{equation}
\end{theorem}

\begin{proof}
By \eqref{c152-eq:layer-residue} and Theorem~\ref{c152-thm:filtration}, the
left side of \eqref{c152-eq:span-direct} is $\mathcal I^k([n])$.
Theorem~\ref{c152-thm:normal-form} identifies this space with $\mathcal D_k([n])$,
since $\mathcal D_{k+1}([n])=0$. Its summands are indexed by the
$k+1$ gap lengths, whose sum is $s$. Every gap has size less than $j$,
so on it $B=T$ and the quotient section is the identity. The image
for a fixed tuple of gap lengths is exactly the left ideal $I_P$:
each relation factor ranges over $K=\C[\Sg_j]\rho$ and the other
letters range over all orders. Thus these actual ideals are independent.
There are $\binom{k+s}{k}$ gap tuples, each giving
$\Ind_{H_P}^{\Sg_n}K^{\boxtimes k}$. This proves both assertions.
\end{proof}

\section{The complete local Smith form on twice the active size}

\begin{theorem}[The first case with two layers]\label{entry135}\label{orig152-18}\label{c152-thm:full-two}
Suppose that $j$ is the only active size among $2,\ldots,2j$. Put
\[
 D=(2j)!,\qquad
 m=\frac{D(j+1)}{j(j-1)},\qquad
 a=\frac{D}{j^2(j-1)^2}.
\]
The complete multiplicities $t_i$ of the exponents $i$ in the local Smith
form of $R_{\Theta_{2j}}$ are
\begin{equation}\label{c152-eq:counts}
 \boxed{(t_0,t_1,t_2)=(D-m+a,\ m-2a,\ a).}
\end{equation}
All larger exponents are absent.

In the representation ring of $\Sg_{2j}$ put
\[
 V=\Ind_{\Sg_j}^{\Sg_{2j}}K,
 \qquad U=\Ind_{\Sg_j\times\Sg_j}^{\Sg_{2j}}(K\boxtimes K).
\]
Then
\begin{equation}\label{c152-eq:characters}
 [\mathcal L_2]=[U],\qquad
 [\mathcal L_1]=(j+1)[V]-[U].
\end{equation}
The modules for exact exponents $1$ and $2$ consequently have characters
$(j+1)[V]-2[U]$ and $[U]$. These formulas determine the complete isotypic
local Smith form.
\end{theorem}

\begin{proof}
The height is two by \eqref{c152-eq:height}. Theorem~\ref{c152-thm:leading} gives
$t_2=a$ and $\mathcal L_2\cong U$. The only active determinant factor is
the factor of size $j$, whose multiplicity is
\[
 \binom{2j}{j}(j-2)!(j+1)!=m.
\]
Hence $t_1+2t_2=m$ and $t_0+t_1+t_2=D$, proving \eqref{c152-eq:counts}.
The character identities follow by expanding Theorem~\ref{c152-thm:all-heights} at height two.
\end{proof}

For a concrete infinite family, take $j$ to be any prime power at least
four and $d=j(j-1)$. Corollary~\ref{c152-cor:unbounded} applies with $k=2$.
At $(j,d)=(4,12)$,
\[
 D=40320,\qquad m=16800,\qquad a=280,
\]
so the exact row is
\[
 (t_0,t_1,t_2)=(23800,16240,280),
 \qquad \dim\ker R_{\Theta_8(\zeta)}=16520.
\]
Here $K=V_{(2,2)}$, so
$\mathcal L_2\cong\Ind_{\Sg_4\times\Sg_4}^{\Sg_8}
(V_{(2,2)}\boxtimes V_{(2,2)})$. The Littlewood--Richardson rule gives
\[
 \mathcal L_2\cong V_{(4,4)}\oplus V_{(4,3,1)}\oplus V_{(4,2,2)}
 \oplus V_{(3,3,1,1)}\oplus V_{(3,2,2,1)}\oplus V_{(2,2,2,2)}.
\]
The dimensions $14,70,56,56,70,14$ sum to $280$.

\section{An explicit height-three example}

If $3j\le n<4j$, Theorem~\ref{c152-thm:all-heights} gives
\begin{align*}
 [E_0]&=[F_0]-[F_1]+[F_2]-[F_3],\\
 [E_1]&=[F_1]-2[F_2]+3[F_3],\\
 [E_2]&=[F_2]-3[F_3],\\
 [E_3]&=[F_3].
\end{align*}
For a concrete height-three case, take $j=5$, $d=20$, and
$n=15$. The only active size among $2,\ldots,15$ is $5$:
the solutions modulo $20$ of $a(a-1)\equiv0$ are $0,1,5,16$.
Here $K=\mathrm{Wh}_5=V_{(3,1,1)}$. With
$U_r=\Ind_{\Sg_5^r}^{\Sg_{15}}V_{(3,1,1)}^{\boxtimes r}$,
\[
 F_1=11U_1,\qquad F_2=21U_2,\qquad F_3=U_3.
\]
Thus, in particular,
\[
 E_1=11U_1-42U_2+3U_3,\qquad
 E_2=21U_2-3U_3,\qquad E_3=U_3.
\]
These are character equalities; the theorem ensures that their
irreducible multiplicities are nonnegative. Their numerical row is
\[
 (t_0,t_1,t_2,t_3)=
 (656942910624,\ 582405471648,\ 68162526432,\ 163459296).
\]
The numerical row agrees with Denham's published formula. The theorem
additionally supplies its complete isotypic refinement and positive
models for the exact-exponent modules.

\section{The precise kernel assertion of Hanlon and Stanley}

Let
\[
 T_n(q)=1+q(n,n-1)+q^2(n,n-1,n-2)+\cdots+q^{n-1}(n,n-1,\ldots,1).
\]
Then $\Theta_n=T_2\cdots T_n$. Hanlon and Stanley's Conjecture~3.1
\cite[p.~4449]{c324-HS} assumes that exactly one size $j$ is active among
$2,\ldots,n$. Part~(a) specifies the kernel of $T_n$ as a difference of
representations induced from cyclic groups; part~(b) asserts that the
kernel of $\Theta_n$ consists of $n-j+1$ copies of that kernel.
Denham \cite[Theorem~3.1, p.~229, and Section~4]{c156-Denham} proved the
asserted full-kernel formula when $n<2j$ and established its failure
when $n\ge2j$, including the first case $(n,j,d)=(8,4,12)$.
We recover that established range below by the inverse and Smith-layer
argument and identify the deficit at $n=2j$ through the explicit residue
ideal.

\begin{lemma}\label{entry136}\label{orig152-19}\label{c152-lem:total}
Under this single-active-size hypothesis, put
$V_n=\Ind_{\Sg_j}^{\Sg_n}K$. Then
\[
 \ker R_{T_n(\zeta)}\cong V_n,
 \qquad
 \sum_{a\ge1}[\mathcal L_a(n)]=(n-j+1)[V_n].
\]
Moreover, writing $z_a=(a,a-1,\ldots,1)$,
\[
 [K]=
 \left[\Ind_{\langle z_{j-1}\rangle}^{\Sg_j}
       (z_{j-1}\mapsto\zeta^j)\right]
 -\left[\Ind_{\langle z_j\rangle}^{\Sg_j}
       (z_j\mapsto\zeta^{j-1})\right].
\]
Thus the assertion in Conjecture~3.1(a) holds throughout its stated
single-active-size regime.
\end{lemma}

\begin{proof}
The Zagier--Hanlon--Stanley identity \cite[eq.~(2.2)]{c324-HS} is
\begin{equation}\label{c152-eq:shuffle}
 T_a(q)(1-q^{a-1}z_a)
  =(1-q^a z_{a-1})\eta(T_{a-1}(q)),
\end{equation}
where $\eta$ shifts each letter by one. For every inactive $a$, both
cyclic factors are units over $R$, since their powers have scalar
denominator $1-q^{a(a-1)}$. Consequently the local type and the local
cokernel module of $T_a$ agree with those of the embedded $T_{a-1}$.
For $a<j$ they vanish. At $a=j$, the product $T_2\cdots T_{j-1}$ is a
unit, so $T_j$ has the same local type as $\Theta_j$, namely height one
with module $K$. For $a>j$, induction through \eqref{c152-eq:shuffle} proves
that its cokernel in $R[\Sg_n]$ is annihilated by $\pi$ and is isomorphic
to $V_n$.

For square matrices that are invertible over the fraction field, the
cokernel of a product is an extension of the cokernels of its factors.
All maps here commute with the left group action. Applying this to
$\Theta_n=T_2\cdots T_n$ gives the asserted sum of composition-factor
characters, hence the sum of Smith-layer characters.

At $a=j$, the factor $\eta(T_{j-1}(\zeta))$ in \eqref{c152-eq:shuffle} is
invertible. The kernels of the two cyclic factors are the indicated
induced cyclic representations, of dimensions $j!/(j-1)$ and $j!/j$.
Their dimension difference is $(j-2)!=\dim K$ by \eqref{c152-eq:local}.
The kernel exact sequence for the product in \eqref{c152-eq:shuffle}
therefore attains equality in the dimension bound for kernels of a
product. It splits as a sequence of complex $\Sg_j$-modules and yields
the stated character difference. Left and right conventions give the
same isomorphism class for symmetric-group representations.
\end{proof}

\begin{corollary}[Denham's range and the residue-ideal deficit]\label{entry137}\label{orig152-20}\label{c152-cor:HS}
Under the hypotheses of Hanlon--Stanley Conjecture~3.1, its part~(b) holds
if and only if $n<2j$. For $n\ge2j$ its predicted kernel dimension is
strictly too large. At $n=2j$, the exact missing character is
$\Ind_{\Sg_j\times\Sg_j}^{\Sg_{2j}}(K\boxtimes K)$, of dimension
$(2j)!/[j(j-1)]^2$.
\end{corollary}

\begin{proof}
If $n<2j$, the height is one. Thus the sum in Lemma~\ref{c152-lem:total} has
only $\mathcal L_1$, which is isomorphic to the kernel of $\Theta_n(\zeta)$.
This proves part~(b). If $n\ge2j$, the height is at least two, so
$\mathcal L_2\ne0$. The actual kernel character is the first layer,
while the proposed character is the sum of all layers. Their dimensions
are therefore different. The exact difference at $n=2j$ is
Theorem~\ref{c152-thm:full-two}.
\end{proof}

\section{An all-layer transfer to signed permutation groups}

Let $W_n=W(B_n)$ be the signed permutation group, with standard parabolic
subgroup $\Sg_n$ generated by the long simple reflections. Write
$\Theta_{W_n}$ for its equal-parameter symmetrizer and
$M_{W_n}=\coker_R R_{\Theta_{W_n}}$ for its local cokernel. Its Smith
layers are denoted by $\mathcal L_a(W_n)$.

\begin{theorem}\label{entry138}\label{orig152-21}\label{c152-thm:type-B}
Suppose that
\begin{equation}\label{c152-eq:no-B-active}
 d\nmid 2a^2\qquad(1\le a\le n).
\end{equation}
Then, as $R[W_n]$-modules,
\begin{equation}\label{c152-eq:type-B-coker}
 M_{W_n}\cong R[W_n]\otimes_{R[\Sg_n]} M_n.
\end{equation}
In particular, for every $r\ge1$,
\begin{equation}\label{c152-eq:type-B-layers}
 \mathcal L_r(W_n)\cong
 \Ind_{\Sg_n}^{W_n}\mathcal L_r(n).
\end{equation}
The exact-exponent modules, including exponent zero, satisfy
\[
 E_a(W_n)\cong\Ind_{\Sg_n}^{W_n}E_a(n)\qquad(a\ge0).
\]
Every numerical local Smith multiplicity for $W_n$ is $2^n$ times the
corresponding multiplicity for $\Sg_n$. This includes exponent zero.
\end{theorem}

\begin{proof}
The dense localizations of the type-$B_n$ arrangement have types $B_a$
and $A_{b-1}$. A type-$B_a$ localization has $a^2$ hyperplanes, so its
determinant factor is a power of $1-q^{2a^2}$; all these factors are
units under \eqref{c152-eq:no-B-active}.

A type-$A_{b-1}$ localization is specified by a set of $b$ coordinates
and their signs up to simultaneous reversal. Thus there are
$2^{b-1}\binom nb$ such flats. Its beta invariant is $(b-2)!$. The
restriction to the flat is a type-$B_{n-b+1}$ arrangement, with
$2^{n-b+1}(n-b+1)!$ chambers. Consequently Varchenko's determinant
formula gives total multiplicity
\begin{align*}
 &2^{b-1}\binom nb(b-2)!\,2^{n-b+1}(n-b+1)!\\
 &\hspace{25mm}=2^n\binom nb(b-2)!(n-b+1)!
\end{align*}
for the factor $1-q^{b(b-1)}$. This is $2^n$ times its multiplicity
in the determinant for $\Sg_n$.

Parabolic factorization gives
\[
 \Theta_{W_n}=\Theta_n\mathrm{Sh}_{\Sg_n}^{W_n}.
\]
Right multiplication by $\Theta_n$ on $R[W_n]$ consists of $2^n$
copies of its action on $R[\Sg_n]$. The preceding determinant counts
show that the local valuations of $\det R_{\Theta_{W_n}}$ and
$\det R_{\Theta_n}$ on $R[W_n]$ are equal. Therefore the polynomial
shuffle matrix has determinant a unit of $R$ and is itself invertible
over $R$. Right multiplication by it identifies the two cokernels.
This is a left $R[W_n]$-equivariant identification, and the cokernel for
the parabolic factor is precisely the induced module on the right of
\eqref{c152-eq:type-B-coker}.

The module $R[W_n]$ is free as a right $R[\Sg_n]$-module, so induction
commutes with the quotients defining every Smith layer. This proves
\eqref{c152-eq:type-B-layers}. For $a\ge1$, the exact-exponent module is
$\ker(\pi:\mathcal L_a\to\mathcal L_{a+1})$; exactness of induction
therefore gives its transfer as well. The index is $2^n$, giving the positive
exponent multiplicities; equality of total matrix sizes gives the
same numerical statement for exponent zero. The equivariant statement for exponent zero follows because the specialized shuffle unit identifies the corresponding images.
\end{proof}

\begin{corollary}\label{entry139}\label{orig152-22}\label{c152-cor:type-B-top}
Assume \eqref{c152-eq:no-B-active}, and assume also that $j$ is the only
active braid size among $2,\ldots,n$. Write $n=kj+s$, $0\le s<j$.
Then every exact exponent has the module obtained by inducing
\eqref{c152-eq:positive-type}, and the full character polynomial is
\[
 P_{W_n}(x)=\sum_{r=0}^{\lfloor n/j\rfloor}(x-1)^r
 \binom{n-(j-1)r}{r}
 \left[\Ind_{\Sg_j^r}^{W_n}K^{\boxtimes r}\right].
\]
In particular, the highest Smith exponent for $W_n$ is $k$, and
\[
 \mathcal L_k(W_n)\cong
 \left(\Ind_{\Sg_j^k}^{W_n}K^{\boxtimes k}\right)
 ^{\oplus\binom{k+s}{k}},
 \qquad
 \dim\mathcal L_k(W_n)=
 \binom{k+s}{k}\frac{2^n n!}{[j(j-1)]^k}.
\]
For every $k\ge1$ these hypotheses occur with $n=kj$ and
$d=j(j-1)$: it suffices to choose an odd prime $j$ with $j-1>2k^2$.
For those choices $K=\mathrm{Wh}_j$.
\end{corollary}

\begin{proof}
The module formulas follow from Theorems~\ref{c152-thm:all-heights},
\ref{c152-thm:all-ranks}, and~\ref{c152-thm:type-B} and transitivity of induction.
For the stated prime family, Corollary~\ref{c152-cor:unbounded} shows that
$j$ is the only active braid size, since $j-1>2k^2>k(k-1)$.
If $j(j-1)\mid2a^2$ for some $a\le kj$, the odd primality of $j$
forces $a=jb$, $1\le b\le k$. Coprimality of $j$ and $j-1$ then
gives $j-1\mid2b^2$, which contradicts $0<2b^2\le2k^2<j-1$.
Thus \eqref{c152-eq:no-B-active} holds. The Whitehouse identification is
the same one used in Corollary~\ref{c152-cor:unbounded}.
\end{proof}

\section{Relation to the character problem and verification}

Denham and Hanlon \cite[p.~145]{c324-DH} ask for the symmetric-group
characters attached to local Smith exponents, with particular emphasis
on the highest exponent. Theorems~\ref{c152-thm:all-heights} and
\ref{c152-thm:leading} give an explicit answer for every exponent throughout
the single-active-size regime, together with a factorization of the
highest inverse coefficient. The parameter families in
Corollaries~\ref{c152-cor:unbounded} and~\ref{c152-cor:type-B-top} have unbounded
height.

Denham \cite[Section~4]{c156-Denham} already explains that tensor products of
the local kernel enter the kernel representation beyond $n=2j$.
His numerical identities imply the numerical polynomial recovered in
Corollary~\ref{c152-cor:numerical}. The additional structural statements here
are the equality of the full Jantzen filtration with ideal powers, the
normal-form isomorphism, positive models of every exact exponent, and
the explicit inverse-residue factor. The proofs are given in full and
derive their dimension equalities directly from the determinant.

The condition is substantive. With several active sizes, new relations
can occur at later active degrees, and ordinary powers of the first
relation ideal need not describe valuation. Already at $q=1$, $n=3$,
the first relations have degree two, so $\mathcal I^2([3])=0$.
The specialized $6$-by-$6$ symmetrizer has rank one, while
\eqref{c152-eq:det} gives determinant valuation $m(3,2)+m(3,3)=6+1=7$.
There are therefore five positive Smith exponents whose sum is seven;
at least one exceeds one. Hence $\mathscr J^2(3)\ne0$.
A multiple-active extension must account for this additional valuation,
by weighted relations or further structure. The all-level parabolic
span lemma remains valid at every inactive degree without the
single-active hypothesis; the extra work is concentrated at active
degrees.
\endgroup

\divisionheading{The first collision}\label{c152-divisionB}
\begingroup
\let\im\undefined
\newcommand{\im}{\operatorname{im}}
\let\Ind\undefined
\newcommand{\Ind}{\operatorname{Ind}}

\section{Conventions and accepted inputs}

Let $T=T(X)$ be the tensor algebra on a degree-one vector space, or
the tensor species on the singleton species. Products in the latter
setting mean concatenation on disjoint label sets. Everything below
is equivariant for relabeling. All ground fields have characteristic
zero. For scalar braiding $q$ times the flip, let $B_a(q)$ be the
quantum symmetrizer and let $\mathsf T_a(q)$ be the right unshuffle:
under the concatenation identification $T(a-1)X=T(a)$,
\[
 \mathsf T_a(q)v=\sum_i (\partial_i^{R,q}v)x_i,
 \qquad
 B_a(q)=(B_{a-1}(q)\otimes1)\mathsf T_a(q).
\]
The right derivative obeys
\[
 \partial_i^{R,q}(uv)
    =q^{|v|}\partial_i^{R,q}(u)v+u\partial_i^{R,q}(v).
\]

Fix $\zeta$ of order $d$. A size $a\ge2$ is active if
$d\mid a(a-1)$. Let $j$ be the first active size and $n>j$ the
second. Put $\pi=q-\zeta$, $R=\C[q]_{(q-\zeta)}$, and
\[
 K=\ker B_j(\zeta),\qquad \I=(K),\qquad A=T/\I.
\]
The first-active theorem~Part~\ref{c152-divisionA} supplies the following proved
premises in every degree less than $n$: the domain Jantzen filtration
is $\J^a=\I^a$; the constant normal form is
$T=\bigoplus_{a\ge0}A(KA)^a$; and every positive elementary divisor
at the first active size is simple. The inverse-lattice argument
of~Part~\ref{book327} and Part~\ref{book325} gives one elementary enlargement at $n$; its
arithmetic scope is made explicit below. None of these premises is
asserted to settle the lower promotion kernels.

\begin{lemma}[The old lattice at an arbitrary first collision]\label{entry140}\label{orig152-23}
\label{c152-lem:anycollision}
Put $N_n=B_n(q)^{-1}T_n{}_R$ and
$L_n=\sum_{a\ge0}\pi^{-a}\I_n^a{}_R$. For any first and second
active sizes $j<n$,
\[
 L_n\subseteq N_n\subseteq\pi^{-1}L_n.
\]
The filtered-kernel and torsion-character formulas therefore
apply without the special assumptions $d=j(j-1)$ or $n=kj+1$.
In particular no exponent of $B_n$ is greater than
$\lfloor n/j\rfloor+1$.
\end{lemma}
\begin{proof}
Every proper parabolic is a product of blocks of sizes below
$n$. The constant frames on those blocks identify the sum of
its inverse lattices with the sums of scaled products of old
ideal powers. Taking the sum over all proper parabolics gives
exactly $L_n$: every displayed product of $K$ factors is supported
on disjoint consecutive blocks, and these blocks fit a proper
parabolic because $n>j$. Conversely each proper parabolic frame
has this form. The coset factorization of $B_n$ gives
$L_n\subseteq N_n$.

The parabolic inverse identity is
\[
 (q^{n(n-1)}-1)B_n^{-1}
 =\bigl(q^{\binom n2}w_0+(-1)^{n-1}\bigr)
       \sum_{J\subsetneq\{1,\ldots,n-1\}}
                        (-1)^{|J|}B_J^{-1}.
\]
Word reversal permutes the proper parabolic summands. The right
side therefore takes values in $L_n$. The scalar on the left has
a simple zero at $\zeta$, proving the upper inclusion. The proof
of the normalized-kernel formula now uses this sandwich and
the constant basis adapted to $\I^a$; it uses no other arithmetic
assumption. Likewise its torsion formula uses the cyclic
recurrence at $n$ and the proper-block characters, both valid
here. Finally $\I^a_n=0$ for $aj>n$, so the largest possible
lattice exponent is $\lfloor n/j\rfloor+1$.
\end{proof}

The algebraic results of the next section do not depend on Coxeter
matrices or on this particular first-active kernel.

\section{Tensor ideals and their conormal tensor algebra}

\begin{lemma}[Graded right-ideal freeness]\label{entry141}\label{orig152-24}\label{c152-lem:rightfree}
Every graded right ideal $J$ of $T(X)$ is a free graded right
$T(X)$-module. This also holds for label species, with equivariant
choices of the free-generator spaces.
\end{lemma}
\begin{proof}
Concatenation $T_{r-1}X\to T_r$ is injective. Choose a complement
$G_r$ to $J_{r-1}X$ in $J_r$. Degree induction gives
\[
 J_r=\bigoplus_{s=0}^r G_s T_{r-s},
\]
because the sum of the terms with $s<r$ is precisely $J_{r-1}X$.
Thus multiplication $G\otimes T\to J$ is an isomorphism. In the
species setting, the cut before the last letter is again a direct
sum over label sets; choose the complements equivariantly by
semisimplicity. Induction and the Cauchy product are exact, so the
same proof applies. This is also the elementary right-ideal argument
used in~Part~\ref{book156}.
\end{proof}

\begin{theorem}[The full associated algebra of a tensor ideal]\label{entry142}\label{orig152-25}
\label{c152-thm:conormal}
For every graded two-sided ideal $I$ of $T$, put $A=T/I$ and
$C=I/I^2$. Multiplication induces an isomorphism of graded
$A$-algebras
\[
 \boxed{\quad \gr_I T\cong T_A(C).\quad}
\]
In particular $I^a/I^{a+1}\cong C^{\otimes_A a}$ for every $a\ge1$.
\end{theorem}
\begin{proof}
Each $I^a$ is a free graded right ideal, hence flat. Tensor the
injection $I\hookrightarrow T$ with the right module $I^a$.
The resulting injection $I^a\otimes_T I\hookrightarrow I^a$ is
multiplication and has image $I^{a+1}$. Consequently
\[
 I^{\otimes_T a}\xrightarrow{\sim} I^a
\]
for every $a$.

Now quotient the tensor product on the left by the sum of the images
of tensors with at least one factor in $I^2$. Right exactness of
tensor products, or their universal balanced multilinear property,
identifies the quotient with $(I/I^2)^{\otimes_T a}$. Multiplication
maps each inserted-$I^2$ submodule onto exactly $I^{a+1}$: an
arbitrary product of $a+1$ ideal elements can be grouped into the
specified $a$ slots. The quotient on the right is therefore
$I^a/I^{a+1}$. Both $T$ actions on $I/I^2$ factor through $A$, so
the tensor product is over $A$. The multiplication identifications
are compatible with concatenation in $a$, proving the algebra
assertion. No flatness of $I/I^2$ over $A$ has been assumed or used.
\end{proof}

\begin{theorem}[Delay of higher-relation syzygies]\label{entry143}\label{orig152-26}
\label{c152-thm:delay}
Suppose $I=(K)$ with $K$ homogeneous of degree $j>0$. Let
\[
 M=A\otimes K\otimes A\longrightarrow I/I^2
\]
be the canonical conormal presentation. Assume its kernel vanishes
in all degrees less than $m$. For any chosen homogeneous quotient
sections $A\to T$, put $\D_a=A(KA)^a$ and let
$\Phi:\bigoplus_a\D_a\to T$ be concatenation. Then
\begin{enumerate}
\item $\D_a\to I^a/I^{a+1}$ is an isomorphism in every degree
      strictly less than $m+(a-1)j$;
\item $\Phi$ is injective on $\D^{\ge a}=\bigoplus_{b\ge a}\D_b$
      in every degree strictly less than $m+(a-1)j$.
\end{enumerate}
\end{theorem}
\begin{proof}
Let $N$ be the conormal kernel. Theorem~\ref{c152-thm:conormal} identifies
the first map with
\[
 M^{\otimes_A a}\longrightarrow(M/N)^{\otimes_A a}.
\]
Its kernel is the sum of the images of tensors with a factor in
$N$. Every other factor has degree at least $j$. Hence its kernel
has no term below degree $m+(a-1)j$. The source is canonically
$A(KA)^a$, proving the first assertion.

For the second, use the universal strictness of the concatenation
normal form: $\Phi(\D^{\ge b})=I^b$. Fix a degree below the stated
bound. It is also below $m+(b-1)j$ for every $b\ge a$. The
associated maps on the finite relation-number filtration are
therefore isomorphisms for all $b\ge a$. A nonzero kernel vector
would have a first nonzero associated component, contradicting
the first assertion. This proves injectivity, for every choice of
the quotient sections.
\end{proof}

\section{Exact old layers at a first collision}

Write $H=(1-X+K)^{-1}$ as a formal representation-valued series.
By the first-active theorem, $[A_s]=[H_s]$ for $s<n$.

\begin{corollary}[Only relation weight one can acquire an old syzygy]\label{entry144}\label{orig152-27}
\label{c152-cor:firstsyzygy}
Let $Z=\ker\Phi([n])$ and $F_a=\I^a([n])/\I^{a+1}([n])$.
Then
\[
 Z\cap\D^{\ge2}([n])=0.
\]
Projection onto $\D_1$ identifies $Z$ with the canonical conormal
kernel in degree $n$. Every $F_a$ with $a\ge2$ is explicitly
\[
 F_a\cong\bigl(A(KA)^a\bigr)_n.
\]
In the representation ring,
\begin{equation}\label{c152-eq:oldgrades}
 [F_0]=[H_n]+[Z],\qquad
 [F_1]=[K H^2]_n-[Z],\qquad
 [F_a]=[K^aH^{a+1}]_n\quad(a\ge2).
\end{equation}
\end{corollary}
\begin{proof}
The conormal presentation is an isomorphism below $n$ by the
normal form. Apply Theorem~\ref{c152-thm:delay} with $m=n$ and $a\ge2$.
Every coefficient of $A$ in a term with at least one $K$ has degree
at most $n-j<n$, so all such source characters are obtained by
substituting $H$. The source $\D^{\ge2}$ maps isomorphically onto
$\I^2_n$. Thus a conormal-kernel vector in $\D_1$ has a unique
correction in $\D^{\ge2}$ whose full concatenation vanishes, giving
the claimed identification with $Z$. The remaining character
identities follow from the strict quotient sequences and
$\sum_{a\ge0}K^aH^{a+1}=1/(1-X)$.
\end{proof}

\begin{proposition}[The sole old syzygy from proper degrees]\label{entry145}\label{orig152-28}
\label{c152-prop:lastlettersyzygy}
Let $\ell_n:A_{n-j}K\to A_{n-1}X$ send a relation to its
last-letter expansion, reducing every prefix coefficient modulo
$\I$. Then
\[
 Z\cong\ker\ell_n
\]
as semisimple relabeling modules. Both source and target of
$\ell_n$ are in the already known single-active range. Thus the
sole old syzygy is determined by one ordinary relation map on
proper-degree quotient spaces.
\end{proposition}
\begin{proof}
The general last-letter exact presentation
Part~\ref{c152-divisionA} gives, in degree $n$,
\[
 0\longrightarrow\ker\ell_n\longrightarrow A_{n-j}K
 \xrightarrow{\ell_n}A_{n-1}X\longrightarrow A_n
 \longrightarrow0.
\]
Every proper coefficient of $A$ equals the corresponding
coefficient of $H$. Since $(1-X+K)H=1$, this sequence yields
$[A_n]=[H_n]+[\ker\ell_n]$. Compare with
\eqref{c152-eq:oldgrades} and use semisimplicity. No preferred
isomorphism with the conormal presentation is claimed.
\end{proof}

\begin{corollary}[A window beyond the first collision]\label{entry146}\label{orig152-29}
\label{c152-cor:window}
For every $a\ge2$, all old ideal powers and their associated
layers retain their normal-form models in every degree
\[
 r<n+(a-1)j.
\]
When $n=kj+1$, this includes all degrees $r\le(k+a-1)j$.
No assertion about the full Smith filtration after further active
sizes is needed for this algebraic window.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{c152-thm:delay}. The source terms at such a degree
use $A$ only below degree $n-j$, so its coefficients are still
the known first-active coefficients of $H$.
\end{proof}

For a completely explicit character expression, set
\[
 U_r(s)=\Ind_{S_j^r}^{S_s}K^{\boxtimes r},\qquad
 V_r(s)=\binom{s-(j-1)r}{r}U_r(s).
\]
In the window of Corollary~\ref{c152-cor:window},
\[
 [F_a(s)]=\sum_{r\ge a}(-1)^{r-a}\binom ra[V_r(s)],
\]
and
\[
 [\I^a(s)]=\sum_{r\ge a}(-1)^{r-a}
                  \binom{r-1}{a-1}[V_r(s)].
\]
These are characters of the actual positive normal-form spaces;
no irreducible-rank computation is hidden in the formulas.

\section{The last shuffle and new-relation separation}

Let $C_s=\ker\mathsf T_s(\zeta)$ be the right constants. Let
$\mathcal B=T/\ker B(\zeta)$ be the Nichols quotient, and put
\[
 Q=\ker B_n(\zeta)/\I_n,
 \qquad V=\Ind_{S_j}^{S_n}K.
\]
The right derivatives preserve $\I$ because they kill $K$ at
$q=\zeta$. Hence the stable Taylor theorem
Part~\ref{book156} gives an
actual surjection $C_n\to Q$ with kernel $C_n\cap\I_n$.

Define the virtual cyclic character
\begin{equation}\label{c152-eq:Gamma}
 \Gamma_n=
 \left[\Ind_{C_{n-1}}^{S_n}(c_{n-1}\mapsto\zeta^n)\right]
 -\left[\Ind_{C_n}^{S_n}(c_n\mapsto\zeta^{n-1})\right].
\end{equation}
The cyclic letters in this display denote groups, not the right
constant spaces.

\begin{theorem}[Only two positive shuffle layers]\label{entry147}\label{orig152-31}
\label{c152-thm:shuffle}
At every first collision $n$, the right shuffle $\mathsf T_n(q)$
has no exponent greater than two. Its exact modules satisfy
\begin{align}
 [C_n]&=[V]+[Q]-[Z],\label{c152-eq:Ccharacter}\\
 [E_2(\mathsf T_n)]&=\Gamma_n+[Z]-[Q],\label{c152-eq:shuffle2}\\
 [E_1(\mathsf T_n)]&=[V]+2[Q]-2[Z]-\Gamma_n.\label{c152-eq:shuffle1}
\end{align}
The second shuffle layer has an actual inclusion
\begin{equation}\label{c152-eq:oldprimitive}
 \boxed{\quad E_2(\mathsf T_n)=K_2(\mathsf T_n)
      \subseteq \Prim(T)_n\cap\I_n.\quad}
\end{equation}
In particular the passage to the new-relation quotient factors
through an exact sequence
\[
 0\longrightarrow(C_n\cap\I_n)/K_2(\mathsf T_n)
   \longrightarrow E_1(\mathsf T_n)
   \longrightarrow Q\longrightarrow0.
\]
No new-relation class has a second-order right-constant lift.
\end{theorem}
\begin{proof}
The exact cyclic shuffle recurrence is
\begin{equation}\label{c152-eq:cyclicrec}
 \mathsf T_s(q)(1-q^{s-1}c_s)
   =(1-q^s c_{s-1})\eta(\mathsf T_{s-1}(q)).
\end{equation}
At an inactive size the two cyclic factors are units. Therefore
every proper shuffle, after the first active size, is integrally
equivalent to induction of $\mathsf T_j$, and has only simple
positive elementary divisors. Solving \eqref{c152-eq:cyclicrec} at $n$
gives
\[
 \mathsf T_n^{-1}
  =(1-q^{n-1}c_n)\eta(\mathsf T_{n-1}^{-1})
                  (1-q^n c_{n-1})^{-1}.
\]
The last two factors have poles at most one each, proving height
at most two. Additivity of torsion characters in
\eqref{c152-eq:cyclicrec} gives
\[
 W(\mathsf T_n)=[V]+\Gamma_n.
\]

The Taylor identity is $[T]=[C][\mathcal B]$. Before degree $n$,
$\mathcal B=A=H$, so the corresponding constant series is
\[
 \frac{1}{(1-X)H}=1+\frac{K}{1-X}.
\]
At degree $n$, Corollary~\ref{c152-cor:firstsyzygy} and the definition
of $Q$ give
\[
 [\mathcal B_n]=[H_n]+[Z]-[Q].
\]
Only this coefficient changes in the degree-$n$ Taylor product.
It follows that $[C_n]=[V]+[Q]-[Z]$. Since
$[C_n]=[E_1]+[E_2]$ and $W=[E_1]+2[E_2]$, subtracting proves
\eqref{c152-eq:shuffle2} and \eqref{c152-eq:shuffle1}.

It remains to prove the stronger actual inclusion. Let
$p\in K_2(\mathsf T_n)$ and choose a lift $\widetilde p(q)$ whose
right derivatives are divisible by $\pi^2$. Coassociativity and
the right coderivative identity give, for every proper $b$,
\[
 (1\otimes\mathsf T_b(q))
       \Delta^{(q)}_{n-b,b}(\widetilde p(q))\in\pi^2.
\]
Every proper $\mathsf T_b^{-1}$ has pole at most one. Thus every
displayed coproduct is divisible by $\pi$, and $p$ is a tensor
primitive after reduction.

Here is the infinitesimal-antipode argument, included to fix the
scope of the inclusion in the old ideal. Write
$\widetilde p=p+\pi p_1+O(\pi^2)$ and
$\Delta^{(q)}_{a,b}(\widetilde p)=\pi z_{a,b}+O(\pi^2)$.
The second-order derivative condition makes
$z_{a,b}\in T_a\otimes C_b$. Every proper positive constant lies
in $\I_b$ by the single-active theorem. The antipode identity
therefore gives
\[
 S_q\widetilde p+\widetilde p=\pi h+O(\pi^2),
 \qquad h\in\I_n.
\]
On degree $n$, $S_q=(-1)^n q^{N_n}w_0$, where $N_n=\binom n2$.
At the active parameter $S_\zeta^2=1$ and
$S'_\zeta=(N_n/\zeta)S_\zeta$. Since $p$ is primitive,
$S_\zeta p=-p$, and comparison of coefficients gives
\[
 h=(S_\zeta+1)p_1-\frac{N_n}{\zeta}p.
\]
The old ideal is a Hopf ideal and is stable under $S_\zeta$.
Apply $(1-S_\zeta)/2$ to obtain
$-(N_n/\zeta)p\in\I_n$. The scalar is nonzero, proving
\eqref{c152-eq:oldprimitive}. This is the general obstruction of
Part~\ref{book156}, combined with the new
first-collision primitivity observation. Finally quotient the
stable Taylor surjection $C_n\to Q$ by its submodule
$K_2(\mathsf T_n)\subseteq C_n\cap\I_n$.
\end{proof}

\begin{corollary}[The whole positive-weight promotion module]\label{entry148}\label{orig152-32}
\label{c152-cor:promotionhost}
Let $R_b$ be the promotion modules in the normalized inverse
lattice, with $R_0=Q$. Then
\[
 \bigoplus_{b\ge1}R_b\cong E_2(\mathsf T_n).
\]
This is an isomorphism of semisimple relabeling modules. No
identification of their embedded flags is inferred from it.
\end{corollary}
\begin{proof}
The determinant identity is
$[\ker\delta]=\Gamma_n+\sum_{a\ge1}[Z\cap\D^{\ge a}]$.
Corollary~\ref{c152-cor:firstsyzygy} reduces the sum to $[Z]$.
Subtract $[R_0]=[Q]$ and apply \eqref{c152-eq:shuffle2}.
Semisimplicity gives the module isomorphism.
\end{proof}

\section{The complete constant flag}

\begin{proposition}\label{entry149}\label{orig152-33}\label{c152-prop:constantflag}
At the first collision, the flag on the old right constants has
the exact characters
\begin{align*}
 [C_n/(C_n\cap\I_n)]&=[Q],\\
 [(C_n\cap\I_n)/(C_n\cap\I_n^2)]&=[K H]_n-[Z],\\
 [(C_n\cap\I_n^a)/(C_n\cap\I_n^{a+1})]
    &=[(KH)^a]_n \qquad(a\ge2).
\end{align*}
The last line has the positive model $(K A)^a_n$ up to a
noncanonical isomorphism of semisimple modules.
\end{proposition}
\begin{proof}
All $\I^a$ are stable under the right derivatives. The restricted
Taylor identity therefore gives
\[
 \I^a\cong(C\cap\I^a)\otimes\mathcal B.
\]
For $a\ge2$, all degree-$n$ coefficients of $\I^a$ are the
normal-form ones by Corollary~\ref{c152-cor:firstsyzygy}, and all
coefficients of $\mathcal B$ needed after a positive constant
factor are below $n$. Divide by $H$ to obtain
\[
 [C\cap\I^a]_n
   =\left[\frac{(KH)^a}{1-KH}\right]_n.
\]
Subtract the expression for $a+1$ to get the last line. For
$a=1$, the old constant character is $[V]-[Z]$ by the stable
surjection and \eqref{c152-eq:Ccharacter}; subtract the already
known $a=2$ expression. The degree-zero quotient is $Q$.
\end{proof}

\section{A first-jet bidiagonal replacement for the full residue matrix}

Define constant old inverse lattices at degrees $n$ and $n-1$ by
\[
 L_n=\sum_a\pi^{-a}\I^a_n{}_R,
 \qquad
 M_{n-1}=\sum_a\pi^{-a}\I^a_{n-1}{}_R\,X.
\]
Let $D(q):T_n\to T_{n-1}X$ be the simultaneous right-derivative
map, with append identification suppressed.

\begin{theorem}[Only diagonal and adjacent-weight entries survive]\label{entry150}\label{orig152-34}
\label{c152-thm:bidiagonal}
The map $D(q)$ carries $L_n$ into $M_{n-1}$. The reductions of these
constant lattices identify canonically with the direct sums of their
ideal-power associated layers. In these identifications, the reduction
of $D(q)$ is upper bidiagonal by relation weight: the $(c,a)$ block
vanishes unless $c=a$ or $c=a-1$. The diagonal is induced by
$D(\zeta)$, and the adjacent-weight block is induced by $D'(\zeta)$.
Both maps on the associated layers are canonical. Its filtered kernel is
exactly the promotion kernel. Thus only the zeroth and first
parameter derivatives of the right unshuffle are needed.
\end{theorem}
\begin{proof}
The right derivative of a product with $a$ displayed $K$ factors
either differentiates an intervening word, preserving all $a$
factors, or differentiates one $K$. The latter derivative is
divisible by $\pi$ and leaves $a-1$ other $K$ factors. Hence
\begin{equation}\label{c152-eq:oneweightdrop}
 D(q)\I^a_R\subseteq\I^a_R X+\pi\I^{a-1}_R X.
\end{equation}
This proves the lattice inclusion. The canonical identification sends
the class of $v\in\I^a$ modulo $\I^{a+1}$ to the reduction of
$\pi^{-a}v$; replacing $v$ by an element of $\I^{a+1}$ changes
this by an element of $\pi L_n$. In normalized bases, a
coefficient from source weight $a$ to target weight $c$ is
multiplied by $\pi^{c-a}$. If $c\ge a$, only $c=a$ can survive
reduction. If $c<a$, \eqref{c152-eq:oneweightdrop} allows only $c=a-1$,
and its coefficient has a factor $\pi$; only its first derivative
survives. This proves the precise bandwidth assertion. Moreover
$D'(\zeta)\I^{a+1}\subseteq\I^aX$, so the adjacent map
$F_a(n)\to F_{a-1}(n-1)X$ is independent of representatives.
The same assertion for the diagonal follows from derivative
stability of every ideal power. Thus choices of bases only express
the two canonical maps in coordinates.

By the proper-degree constant-frame theorem,
$B_{n-1}(q):M_{n-1}\to T_R$ is an isomorphism of lattices. The
identity $B_n=(B_{n-1}\otimes1)D(q)$ therefore makes this reduced
matrix integrally equivalent to $B_n:L_n\to T_R$, which is the
normalized matrix of Part~\ref{book327}. The source flag is unchanged, proving
the last assertion.
\end{proof}

\begin{proposition}[Exact diagonal kernels and cokernels]\label{entry151}\label{orig152-35}
\label{c152-prop:diagonalmodules}
Let $d_a:F_a(n)\to F_a(n-1)X$ be the diagonal in
Theorem~\ref{c152-thm:bidiagonal}, and put
\[
 U_a=\frac{C_n\cap\I_n^a}{C_n\cap\I_n^{a+1}},
 \qquad U_0=Q.
\]
Then $\ker d_a=U_a$ canonically. For $a\ge1$,
$\operatorname{coker}d_a\cong U_{a+1}$, while
\[
 \operatorname{coker}d_0\cong U_1\oplus Q.
\]
The cokernel isomorphisms are semisimple module isomorphisms, not
assertions of preferred maps. In particular every diagonal rank in
relation weight at least two is explicitly determined by the first
kernel $K$ and the first-active series $H$.
\end{proposition}
\begin{proof}
Suppose $v\in\I_n^a$ has $D(\zeta)v\in\I_{n-1}^{a+1}X$.
Its class modulo $\I^{a+1}$ is a right constant. The stable Taylor
theorem gives a right-constant lift $c$ with $c-v\in\I^{a+1}$.
Thus $c\in C_n\cap\I_n^a$. This proves the kernel identification,
including its injectivity modulo $\I^{a+1}$.

For $a\ge2$, the source, target, and kernel characters are
respectively $[K^aH^{a+1}]_n$, $[XK^aH^{a+1}]_n$, and
$[K^aH^a]_n$. Since $H^{-1}=1-X+K$, their alternating sum is
\[
 [XK^aH^{a+1}-K^aH^{a+1}+K^aH^a]_n
       =[(KH)^{a+1}]_n=[U_{a+1}].
\]
At $a=1$, the source and kernel both have the same subtraction
$[Z]$, which cancels, giving the same result. At $a=0$, the target
is $[XH]_n$, the source is $[H]_n+[Z]$, and the kernel is $[Q]$.
Because $n>0$, their alternating sum is
$[KH]_n-[Z]+[Q]=[U_1]+[Q]$. Semisimplicity concludes the proof.
\end{proof}

There is an explicit smaller matrix on these determined modules.
Choose splittings of every $d_a$: let $i_a:U_a\to F_a(n)$ include
its kernel, let $p_a:F_a(n-1)X\to\operatorname{coker}d_a$ project
to a chosen cokernel, and let $h_a$ be the inverse of $d_a$ on
chosen complements, extended by zero on that cokernel. Let
$e_a:F_a(n)\to F_{a-1}(n-1)X$ be the adjacent map induced by
$D'(\zeta)$.

\begin{proposition}[Explicit transfer after all diagonal units are removed]\label{entry152}\label{orig152-36}
\label{c152-prop:transfer}
The nonunit part of the normalized residue map is the map
\[
 \mathcal M:\bigoplus_{b\ge0}U_b
     \longrightarrow\bigoplus_{c\ge0}\operatorname{coker}d_c
\]
whose entry for $c<b$ is
\[
 \mathcal M_{c,b}
  =(-1)^{b-c-1}
     p_c e_{c+1}h_{c+1}e_{c+2}\cdots
                        h_{b-1}e_b i_b,
\]
and whose other entries are zero. When $c=b-1$, the intervening
product is empty and the entry is $p_{b-1}e_b i_b$.
The isomorphism between its kernel and the residue kernel
preserves the highest relation weight of every vector. Hence it
preserves all promotion modules $R_b$.
\end{proposition}
\begin{proof}
In $\delta=d+e$, the map $d=\bigoplus d_a$ is invertible on its
chosen complements. Eliminate those source and target components
in decreasing relation weight. If a source kernel vector of weight
$b$ produces an image $e_bi_bu_b$ in weight $b-1$, its image-space
part is canceled by adding $-h_{b-1}e_bi_bu_b$ to the source.
Applying $e$ to this correction gives the next image in weight
$b-2$. Repeating yields exactly the displayed alternating path.
Projecting each remaining image to its cokernel gives $\mathcal M$.
All corrections decrease relation weight, so this elimination and
its inverse preserve the largest weight and the corresponding
increasing kernel flag. The process terminates because the weight
range is finite.
\end{proof}

Thus the residual source has total character $[C_n]$, rather than
the regular character $[T_n]$. Its target has the same character by
Proposition~\ref{c152-prop:diagonalmodules}. The reduced square map is
still positioned: the higher path entries in
Proposition~\ref{c152-prop:transfer} cannot be deleted merely because the
original matrix was bidiagonal. Their evaluation is an explicit
remaining mathematical problem.

\section{All lower layers at a two-packet collision reduce to ordinary rank}

Let $S_n(u)=\sum_{a\ge0}[E_a(B_n)]u^a$ be the complete
representation-valued Smith polynomial. Define
\[
 \mathsf F_n(u)=\left[\frac1{1-X+(1-u)K}\right]_n,
 \qquad W=[C_n]-[V]=[Q]-[Z].
\]
Here $\mathsf F_n$ is the known free single-active prediction;
$W$ is allowed to be a virtual character.

\begin{theorem}[Cancellation of the old syzygy]\label{entry153}\label{orig152-37}
\label{c152-thm:syzygycancellation}
At every first collision,
\begin{equation}\label{c152-eq:reducedpolynomial}
 S_n(u)=\mathsf F_n(u)+(u-1)
             \left(W+\sum_{b\ge1}u^b[R_b]\right).
\end{equation}
Equivalently,
\begin{equation}\label{c152-eq:twomoments}
 S_n(u)=\mathsf F_n(u)+u(u-1)\Gamma_n
 +(u-1)^2\left(
       -W+\sum_{b\ge2}u(1+u+\cdots+u^{b-2})[R_b]\right).
\end{equation}
Consequently, if $k=\lfloor n/j\rfloor$, the ordinary
specialization module $E_0(B_n)$ and the modules
$R_2,\ldots,R_k$ determine every Smith layer. The two separate
modules $Q$ and $Z$, and the remaining promotion $R_1$, do not
need to be calculated. At a one-singleton collision the top
module $R_k$ is already given by the fusion theorem~Part~\ref{book326}.
\end{theorem}
\begin{proof}
The exact modification formula gives
\[
 S_n(u)=\sum_a[F_a]u^a+(u-1)\sum_b[R_b]u^b.
\]
By Corollary~\ref{c152-cor:firstsyzygy}, the first sum is
$\mathsf F_n(u)+(1-u)[Z]$. Since $R_0=Q$, the $Q$ and $Z$
terms combine to $(u-1)W$, proving
\eqref{c152-eq:reducedpolynomial}. Corollary~\ref{c152-cor:promotionhost}
gives $\sum_{b\ge1}[R_b]=\Gamma_n-W$. Substitute this for
$[R_1]$ and use
$u^b-u=u(u-1)(1+u+\cdots+u^{b-2})$ to obtain
\eqref{c152-eq:twomoments}. Finally $E_0=[H_n]-W$, so ordinary
specialization determines $W$. There is no relation weight above
$k$.
\end{proof}

\begin{corollary}[No unresolved promotion position when $n=2j+1$]\label{entry154}\label{orig152-38}
\label{c152-cor:twopacket}
Suppose $j\ge4$, the first active size is $j$, and the second
active size is $n=2j+1$. Set $t=\zeta^j$ and let
\[
 P=X\left(K^{\otimes2}\otimes_{\C[C_2]}\C_\chi\right),
 \qquad \chi(c_2)=t^3.
\]
Thus $P=X\operatorname{Sym}^2(K)$ if $t^3=1$ and
$P=X\bigwedge^2(K)$ if $t^3=-1$, with the square taken on
disjoint label sets. The entire Smith type is
\begin{align*}
 [E_0]&=[H_n]-W,\\
 [E_1]&=[KH^2]_n-\Gamma_n+[P]+2W,\\
 [E_2]&=[K^2H^3]_n+\Gamma_n-W-2[P],\\
 [E_3]&=[P],
 \qquad E_a=0\quad(a>3).
\end{align*}
All four expressions are characters of actual modules. Hence
the ordinary character of $\ker\mathsf T_n(\zeta)$, or
equivalently the ordinary specialization rank of $B_n$ in each
irreducible representation, determines the full isotypic Smith
form. There is no additional lower promotion map to determine.

In particular
\[
 \dim E_3=\frac{(2j+1)!}{2j^2(j-1)^2}.
\]
If $r=\operatorname{rank}B_n(\zeta)$ and
$h=\dim H_n$, one obtains all scalar multiplicities by replacing
$W$ in the displayed formulas by $h-r$.
\end{corollary}
\begin{proof}
The all-packet fusion theorem~Part~\ref{book326} gives $R_2=P$ and
no exponent above three. It also gives $t^6=1$ and the displayed
cyclic character, so $t^3=\pm1$. Substitute $R_2=P$ into
\eqref{c152-eq:twomoments}, or use
$R_1=\Gamma_n-W-P$ in \eqref{c152-eq:reducedpolynomial}. Coefficient
comparison gives the formulas. The dimension of $P$ is the
fusion dimension. Since the formulas were deduced from actual
Smith modules, their virtual presentations introduce no
positivity hypothesis.
\end{proof}

The ordinary specialization kernel at an unrestricted first
collision is itself a remaining representation-theoretic problem.
Corollary~\ref{c152-cor:twopacket} removes the additional valuation
position problem in this whole two-packet family; it does not
claim a formula for that ordinary kernel. For a one-singleton
collision with $k\ge3$, the remaining intermediate promotions
are precisely $R_2,\ldots,R_{k-1}$ once that kernel is known.

\section{A complete additional isotypic shuffle family}

Use the complete $S_9/\Phi_{12}$ theorem~Part~\ref{book325}. Set
\[
 v=p_1^5s_{22},\qquad z=2s_{333},\qquad
 a=s_{621}+3s_{51111}+s_{321111},\qquad g=\ch\Gamma_9.
\]
Then $K=S^{22}$, $\ch Z=z$, and $\ch Q=a$.

\begin{corollary}[All isotypic $\mathsf T_9$ layers at order twelve]\label{entry155}\label{orig152-39}
\label{c152-cor:T9}
The complete right-shuffle Smith polynomial at every primitive
twelfth root is
\[
 \boxed{\quad
 \ch E_0=p_1^9-v-a+z,\quad
 \ch E_1=v+2a-2z-g,\quad
 \ch E_2=g+z-a.
 \quad}
\]
There is no larger exponent. The scalar row is
\[
                    (332304,\ 25872,\ 4704).
\]
All exponent-two vectors are old tensor primitives. The same
three modules induce from $S_9$ to $S_s$ for $s=10,11$.
\end{corollary}
\begin{proof}
Substitute $V=v$, $Q=a$, and $Z=z$ into
Theorem~\ref{c152-thm:shuffle}. Their dimensions are respectively
$30240$, $420$, and $84$, while $\dim\Gamma_9=7!=5040$.
The displayed scalar values follow. The next active size is twelve,
so \eqref{c152-eq:cyclicrec} has unit outside factors at ten and eleven.
It makes the entire shuffle matrix integrally equivalent to
induction of the preceding one. These are deductions from the
characteristic-zero theorem; no new finite-rank
calculation is a premise.
\end{proof}

\section{The precise remaining position problem}

The results above close the higher old-ideal ranks, the total
promotion host, the exclusion of new classes from the second
shuffle layer, and the first-jet bandwidth of the actual matrix.
They do not determine every $R_b$ at a general collision.

One possible stronger statement is
\[
 R_b\stackrel{?}{\cong}
 \frac{K_2(\mathsf T_n)\cap\I^b_n}
      {K_2(\mathsf T_n)\cap\I^{b+1}_n}\quad(b\ge1).
\]
It is consistent with the known top fusion and the complete
$S_9$ calculation, but no proof is supplied here. Equality of the
total characters in Corollary~\ref{c152-cor:promotionhost} does not
identify an embedded flag. Likewise the reverse inclusion
\[
 \Prim(T)_n\cap\I_n\stackrel{?}{\subseteq}K_2(\mathsf T_n)
\]
has not been established in this argument.

There is a concrete reason that the diagonal leading particle
forms alone cannot settle the issue. With weights $(0,1)$ the
symmetric matrix
\[
 B=\begin{pmatrix}0&\pi\\\pi&0\end{pmatrix},\qquad
 Q=B\operatorname{diag}(1,\pi^{-1})
   =\begin{pmatrix}0&1\\\pi&0\end{pmatrix}
\]
has a simple-pole inverse. Both diagonal leading forms vanish,
but its promotions are $r_0=1,r_1=0$, and the actual exponents
are $(1,1)$. Appending a separate fully understood highest block
does not remove this lower obstruction. This example also has
the permitted adjacent-weight bandwidth. Thus any further
conclusion must use the specific Hopf derivative maps in
Theorem~\ref{c152-thm:bidiagonal}, not only weighted symmetry and a
simple-pole bound.

\begin{researchquestion}\label{entry156}\label{orig152-40}
For an unbounded number of collisions, is there a finite set of local relations on the promotion modules that determines all lower Smith layers?
\end{researchquestion}

\endgroup
\endgroup

\part{Every layer at the first collision}\label{book325}
\begingroup
\let\Z\undefined
\newcommand{\Z}{\mathbb Z}
\let\J\undefined
\newcommand{\J}{\mathscr J}
\let\I\undefined
\newcommand{\I}{\mathcal I}
\let\D\undefined
\newcommand{\D}{\mathcal D}
\let\Reg\undefined
\newcommand{\Reg}{\operatorname{Reg}}
\let\gr\undefined
\newcommand{\gr}{\operatorname{gr}}
\let\val\undefined
\newcommand{\val}{\operatorname{val}}

\section{Setup, inputs, and the full-filtration statement}

For a finite label set $L$, let $T(L)$ be the vector space with basis
the words in which each element of $L$ occurs exactly once. Relabelling
makes $T([a])$ the regular $S_a$-module. Products below mean
concatenation on disjoint label sets, followed by the direct sum over
all ordered decompositions of the labels. Thus the Frobenius
character of a product is the product of Frobenius characters.
Let $X$ be the singleton species, so $\ch X=p_1$ and
$\ch T=(1-p_1)^{-1}$.

Write
\[
 \Theta_a(q)=\sum_{w\in S_a}q^{\ell(w)}w,
 \qquad B_a(q)=R_{\Theta_a(q)}.
\]
In the word basis this is the symmetric braid Varchenko matrix.
We use column vectors when discussing lattices. All maps commute
with relabelling, and hence all filtrations are $S_a$-equivariant.

Fix $j\ge4$, a primitive $d=j(j-1)$th root $\zeta$, and $n=kj+1$,
where $n$ is the first active size after $j$:
\begin{equation}\label{c325-eq:active}
 d\mid n(n-1),\qquad
 \{a:2\le a<n,\ d\mid a(a-1)\}=\{j\}.
\end{equation}
Let $R=\C[q]_{(q-\zeta)}$, $\pi=q-\zeta$, $T_R=R\otimes T([n])$,
and
\[
 K=\ker B_j(\zeta),\qquad \I=(K)\subset T.
\]
The subscript $R$ on a constant complex subspace denotes its scalar
extension. In particular, $\I^a_R$ denotes constant lifts of the
ideal power, rather than a preimage lattice defined using $B_n(q)$.
Set $\I^0=T$ and $\I^{k+1}([n])=0$.

The domain Jantzen filtration and its exact-exponent modules are
\begin{equation}\label{c325-eq:jantzen}
 \J^a=
 \frac{\{v\in T_R:B_n(q)v\in\pi^aT_R\}+\pi T_R}{\pi T_R},
 \qquad E_a=\J^a/\J^{a+1}.
\end{equation}
The multiplicity of $S^\lambda$ in $E_a$ is the number of elementary
divisors with exponent exactly $a$ in the matrix on $S^\lambda$.

In every degree below $n$, Part~\ref{book152} proves $\J^a=\I^a$ and gives constant
equivariant normal forms adapted to all ideal powers
Part~\ref{book152}.
The first kernel has dimension $(j-2)!$ and all its exponents are one.
The inverse recurrence, stated in Lemma~\ref{c325-lem:one-step} below,
is proved in Part~\ref{book327}.
Only the evaluation of the highest $S_9$ layer uses the fusion
theorem in Part~\ref{book326}; the full-filtration mechanism does not assume
that its highest placement map is injective.

Put $F_b=\I^b([n])/\I^{b+1}([n])$. Define
\begin{equation}\label{c325-eq:delta}
 \delta_b:F_b\longrightarrow T([n]),\qquad
 [v]\longmapsto
 \left.\pi^{-b}B_n(q)v\right|_{q=\zeta},
 \qquad \delta(v_0,\ldots,v_k)=\sum_{b=0}^k\delta_b(v_b).
\end{equation}
Here $v$ is the constant lift of a vector of $\I^b$. The divisibility
and independence from the representative will be proved below.
Let
\begin{equation}\label{c325-eq:residue-grading}
 \begin{split}
 S&=\ker\delta,\qquad F_{\le b}=\bigoplus_{c=0}^bF_c,\\
 S_{\le b}&=S\cap F_{\le b},\\
 R_b&=\im(S_{\le b}\longrightarrow F_b)
       \cong S_{\le b}/S_{\le b-1}.
 \end{split}
\end{equation}
Thus $R_b$ is an actual submodule of $F_b$. Equivalently,
\begin{equation}\label{c325-eq:successive-kernel}
 R_b=\ker\left(F_b\xrightarrow{\delta_b}
       T([n])/\sum_{c<b}\im\delta_c\right).
\end{equation}

\begin{theorem}[Every layer from one canonical residue kernel]\label{entry157}\label{orig325-1}
\label{c325-thm:full}
Under \eqref{c325-eq:active}, the maps \eqref{c325-eq:delta} are well defined.
For every $0\le b\le k$,
\begin{equation}\label{c325-eq:layer-main}
 \I^{b+1}([n])\subseteq\J^{b+1}\subseteq\I^b([n]),
 \qquad \J^{b+1}/\I^{b+1}([n])=R_b\subseteq F_b.
\end{equation}
Consequently every exact-exponent module has a positive model
\begin{equation}\label{c325-eq:positive}
 E_a\cong (F_a/R_a)\oplus R_{a-1}
 \qquad(0\le a\le k+1),
\end{equation}
where $R_{-1}=F_{k+1}=R_{k+1}=0$. All higher layers vanish.

More explicitly, choose equivariant constant sections
$P_b:F_b\to\I^b([n])$. For
$s=\sum_{c=0}^b s_c\in S_{\le b}$, the corrected integral vector
\begin{equation}\label{c325-eq:lift}
 v_s(q)=\sum_{c=0}^b\pi^{b-c}P_c(s_c)
\end{equation}
belongs to the $(b+1)$st preimage lattice in \eqref{c325-eq:jantzen} and
reduces to $P_b(s_b)$. In particular,
$\J^{b+1}=\I^{b+1}\oplus P_b(R_b)$ for the chosen sections.
\end{theorem}

The theorem requires one residue map and ordinary kernels with an
increasing weight flag. It gives the necessary integral corrections
when a constant vector lies in a leading restricted radical but
requires lower-weight terms to lift one level further.

\section{Constant frames and the actual inverse lattice}

For a standard parabolic $S_J\subseteq S_n$, write $B_J$ for its
quantum symmetrizer acting on all of $T_R$. Its components act on
consecutive blocks of positions. Let $\I_J^a$ be the sum of the
tensor products of ideal powers in those blocks with total exponent
at least $a$, induced on the remaining label decompositions.

\begin{lemma}[Constant divisibility]\label{entry158}\label{orig325-2}\label{c325-lem:constant}
For every $a\ge0$ and every degree,
$B(q)\I^a_R\subseteq\pi^aT_R$.
\end{lemma}
\begin{proof}
An ideal-power word is a concatenation containing $a$ disjoint
consecutive $K$ factors, with arbitrary word factors between them.
The parabolic whose nontrivial blocks are these $j$-letter positions
acts as a tensor product. Each constant $K$ factor is mapped into
$\pi T_R$ by $B_j(q)$, so this parabolic maps the word into
$\pi^aT_R$. The left length-additive parabolic factorization of the
full quantum symmetrizer preserves this divisibility. These words
span $\I^a_R$.
\end{proof}

\begin{lemma}[Constant frames for every proper inverse lattice]\label{entry159}\label{orig325-3}
\label{c325-lem:proper-frame}
For $J\subsetneq\{s_1,\ldots,s_{n-1}\}$,
\begin{equation}\label{c325-eq:proper-frame}
 B_J^{-1}T_R=\sum_{a\ge0}\pi^{-a}\I_J^a{}_R.
\end{equation}
In particular every Laurent coefficient of $B_J^{-1}$ of pole order
$a$ has image in $\I_J^a$.
\end{lemma}
\begin{proof}
Every component of $J$ has size less than $n$. Apply the normal
form in each component and tensor the resulting constant bases.
Let $P_J$ be this basis matrix and let $D_J$ be diagonal with entries
$\pi^b$, where $b$ is the number of $K$ factors in that basis vector.
Lemma~\ref{c325-lem:constant} makes $B_JP_JD_J^{-1}$ integral. Part~\ref{book152} identifies
the Jantzen filtration with the constant ideal-power filtration,
so the determinant valuation of $B_J$ is the sum of these weights.
The same is true for a tensor product, by adding the factor weights.
It follows that $\det(B_JP_JD_J^{-1})$ is a unit. The matrix itself
is therefore a unit over $R$.

Its inverse gives
$B_J^{-1}T_R=P_JD_J^{-1}T_R$, which is \eqref{c325-eq:proper-frame}.
Finally, expand the unit matrix in
$B_J^{-1}=P_JD_J^{-1}(B_JP_JD_J^{-1})^{-1}$.
The coefficient at $\pi^{-a}$ is a combination of constant basis
columns of weights at least $a$, proving the last assertion.
\end{proof}

Define the two lattices
\[
 L=\sum_{J\subsetneq\{s_1,\ldots,s_{n-1}\}}B_J^{-1}T_R,
 \qquad N=B_n^{-1}T_R.
\]

\begin{lemma}[A single elementary modification]\label{entry160}\label{orig325-4}\label{c325-lem:one-step}
The actual inverse lattice satisfies
\begin{equation}\label{c325-eq:lattice-sandwich}
 L=\sum_{a=0}^k\pi^{-a}\I^a_R,
 \qquad L\subseteq N\subseteq\pi^{-1}L.
\end{equation}
\end{lemma}
\begin{proof}
The first equality follows from Lemma~\ref{c325-lem:proper-frame}.
One inclusion is immediate from $\I_J^a\subseteq\I^a$.
Conversely, every product defining $\I^a([n])$ has $a$ disjoint
$j$-letter relation blocks. Its block parabolic is proper: even when
$a=k$, the full degree $n=kj+1$ leaves one singleton. It therefore
occurs in the sum defining $L$.

Both left and right length-additive parabolic factorizations exist.
The one with $B_J$ as the factor acting first shows
$B_nB_J^{-1}$ is integral, and hence $B_J^{-1}T_R\subseteq N$.
This proves $L\subseteq N$ without making a kernel-dimension
comparison.

The alternating inverse recurrence is
\begin{equation}\label{c325-eq:inverse}
 B_n^{-1}=
 \bigl(q^{N_n}w_0-(-1)^{n-1}\bigr)^{-1}
 \sum_{J\subsetneq\{s_1,\ldots,s_{n-1}\}}
        (-1)^{|J|}B_J^{-1},
 \qquad N_n=\binom n2.
\end{equation}
Reversal $w_0$ preserves $L$: it permutes the proper parabolic
summands. It also preserves every constant $\I^a$, reversing the
order of its relation and word factors. On the two eigenspaces of
$w_0$, the first factor in \eqref{c325-eq:inverse} is a scalar inverse.
Since $\zeta^{2N_n}=1$, exactly one scalar has a simple zero, and
the other is a unit. The eigenspace projections preserve $L$,
as $2$ is a unit. Thus the first factor maps $L$ into $\pi^{-1}L$.
The alternating sum has image in $L$, proving the other inclusion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{c325-thm:full}]
Lemma~\ref{c325-lem:constant} proves divisibility in \eqref{c325-eq:delta}.
Changing $v$ by a constant vector of $\I^{b+1}$ changes the numerator
by a vector divisible by $\pi^{b+1}$, so $\delta_b$ is well defined.

Let $P=\bigoplus_bP_b$ be a constant basis matrix for the chosen
splittings, and let $D$ act on $F_b$ by $\pi^b$. Then
\[
 L=PD^{-1}\Bigl(R\otimes\bigoplus_bF_b\Bigr),
 \qquad Q=B_nPD^{-1}
\]
is integral and has reduction $\delta$. The last inclusion in
\eqref{c325-eq:lattice-sandwich} says precisely that
$Q^{-1}=DP^{-1}B_n^{-1}$ has at most a simple pole. Every positive
Smith exponent of $Q$ is therefore one.

For $s\in S_{\le b}$, the vector \eqref{c325-eq:lift} satisfies
\[
 B_n(q)v_s(q)=\pi^bQ(q)s\in\pi^{b+1}T_R.
\]
This proves the stated lift and one inclusion in
\eqref{c325-eq:layer-main}. To prove the converse, write an integral
vector as $Ph$, with $h=(h_c)_{c=0}^k$, and suppose
$B_nPh=QDh\in\pi^aT_R$, for $a\ge1$.
The simple-pole bound gives $Dh\in\pi^{a-1}T_R$.
Thus $h_c$ is divisible by $\pi^{a-1-c}$ for $c<a-1$.
Moreover,
\[
 z=\pi^{-(a-1)}Dh
\]
is integral, has reduction supported on weights at most $a-1$,
and satisfies $Qz\in\pi T_R$. Its reduction lies in $S_{\le a-1}$.
The reduction of $h$ vanishes below weight $a-1$; at weight $a-1$
it is the corresponding projection of this kernel vector; above
that weight it is unrestricted. This proves
$\J^a=\I^a\oplus P_{a-1}(R_{a-1})$.

The submodule $\J^{a+1}$ lies in $\I^a$, and its image in
$\I^a/\I^{a+1}$ is $R_a$. Hence $E_a$ has a short exact sequence
with quotient $R_{a-1}$ and submodule $F_a/R_a$.
Semisimplicity over $\C$ gives \eqref{c325-eq:positive}. The same
argument, or \eqref{c325-eq:lattice-sandwich}, makes $\J^{k+2}=0$.
\end{proof}

\begin{corollary}[Infinite family]\label{entry161}\label{orig325-5}\label{c325-cor:family}
For every prime power $j\ge4$, let $m\ge2$ be least with
$(j-1)\mid m(m-1)$ and put $k=m-1$, $n=kj+1$.
Then Theorem~\ref{c325-thm:full} applies at every primitive
$j(j-1)$th root. These values of $k+1$ are unbounded.
\end{corollary}
\begin{proof}
The first-collision arithmetic and unboundedness are proved in
Part~\ref{book326}. Briefly, a solution of
$j(j-1)\mid a(a-1)$ has $a\equiv0$ or $1\pmod j$, because $j$
is a prime power. After $j$, such solutions occur in the paired
order $(m-1)j+1,mj$, with $(j-1)\mid m(m-1)$.
The least $m$ therefore gives \eqref{c325-eq:active}. For any prescribed
$h$, a prime $p>h(h-1)+1$ makes $j=p$ satisfy
$m>h$, since a nonzero $b(b-1)$ with $2\le b\le h$ is smaller
than $p-1$.
\end{proof}

\section{The cyclic determinant character and the first syzygies}

Let $A=T/\I$. Choose equivariant sections $A\to T$ in all degrees,
and let
\[
 \D_r=A(KA)^r,\quad \D=\bigoplus_{r\ge0}\D_r,
 \quad \D^{\ge a}=\bigoplus_{r\ge a}\D_r.
\]
Concatenation defines $\Phi:\D\to T$. Write
$Z=\ker\Phi$ and $Z^{\ge a}=Z\cap\D^{\ge a}$, always taking
degree $n$ in this section.

\begin{lemma}[Strictness without freeness]\label{entry162}\label{orig325-6}\label{c325-lem:strict}
For arbitrary homogeneous relations in positive degree,
$\Phi$ is surjective,
$\Phi(\D^{\ge a})=\I^a$, and $Z\subseteq\D^{\ge1}$.
\end{lemma}
\begin{proof}
Subtract the chosen lift of a word's class in $A$. Its remainder
is a sum $u r v$ with $r\in K$ and with $u,v$ of smaller degree.
Induction expands these factors into normal-form expressions and
proves surjectivity. For strictness, start with a product containing
$a$ displayed relation factors and expand every intervening word.
The displayed factors remain, so the result has at least $a$
relations. The reverse inclusion is immediate. Finally the
$\D_0=A$ component maps identically modulo $\I$, so a kernel
vector has zero $\D_0$ component. This is also the general
strictness lemma of Part~\ref{book152}, whose proof does not assume a single
active size.
\end{proof}

Let $z_a=(a,a-1,\ldots,1)$, interpreted as a cyclic subgroup
generator, and define the virtual character
\begin{equation}\label{c325-eq:gamma}
 \Gamma_n=
 \left[\Ind_{\langle z_{n-1}\rangle}^{S_n}
       (z_{n-1}\mapsto\zeta^n)\right]
 -\left[\Ind_{\langle z_n\rangle}^{S_n}
       (z_n\mapsto\zeta^{n-1})\right].
\end{equation}
Put $V=\Ind_{S_j}^{S_n}K$.

\begin{proposition}[A positive realization of the corrected difference]\label{entry163}\label{orig325-7}
\label{c325-prop:character}
In the representation ring of $S_n$,
\begin{align}
 \sum_{a\ge1}[\J^a]&=(n-j+1)[V]+\Gamma_n,
                       \label{c325-eq:det-character}\\
 [S]&=\Gamma_n+\sum_{a\ge1}[Z^{\ge a}].
                       \label{c325-eq:syzygy-correction}
\end{align}
Thus the residue kernel realizes the cyclic difference after the
weighted old syzygies have been added.
\end{proposition}
\begin{proof}
For a generically invertible equivariant matrix, let its determinant
character mean the sum of the composition-factor characters of its
torsion cokernel. It equals $\sum_{a\ge1}[\J^a]$ and is additive
under products. The Zagier--Hanlon--Stanley shuffle identity is
\begin{equation}\label{c325-eq:shuffle}
 T_a(q)(1-q^{a-1}z_a)
 =(1-q^a z_{a-1})\eta(T_{a-1}(q)),
 \qquad \Theta_n=T_2T_3\cdots T_n,
\end{equation}
where $\eta$ shifts the labels \cite[eq.~(2.2)]{c324-HS}.
At an inactive size both cyclic factors are units. At an active
size their positive exponents are one, with kernel characters the
two induced cyclic characters. Up to degree $n$, activity occurs
only at $j$ and $n$. The contribution created at $j$ is $K$, and
it persists by induction through each later shuffle factor.
The new contribution at $n$ is \eqref{c325-eq:gamma}. Additivity through
\eqref{c325-eq:shuffle} proves \eqref{c325-eq:det-character}.

Put $\kappa=\ch K$. In degrees below $n$, Part~\ref{book152} gives
$\ch A=H=(1-p_1+\kappa)^{-1}$. The weighted source character in
degree $n$ uses only these proper-degree coefficients, since every
summand contains at least one $K$. Hence
\begin{equation}\label{c325-eq:weighted-source}
 \sum_{a\ge1}\ch\D^{\ge a}([n])
 =[\text{degree }n]\frac{\kappa H^2}{(1-\kappa H)^2}
 =(n-j+1)\kappa p_1^{n-j}.
\end{equation}
By Lemma~\ref{c325-lem:strict}, subtracting the corresponding
$Z^{\ge a}$ gives the weighted character of the old ideal powers.
On the other hand the normalized matrix $Q$ in the proof of
Theorem~\ref{c325-thm:full} has only exponents zero and one. Its
determinant character is therefore $[\ker Q(\zeta)]=[S]$.
Since $B_n=QDP^{-1}$, this character is
$\sum_{a\ge1}[\J^a]-\sum_{a\ge1}[\I^a]$.
Combining this equality with \eqref{c325-eq:det-character} and
\eqref{c325-eq:weighted-source} proves \eqref{c325-eq:syzygy-correction}.
\end{proof}

\section{The complete \texorpdfstring{$S_9/\Phi_{12}$}{S9/Phi12} theorem}

Here $j=4$, $k=2$, $n=9$, and $K=S^{(2,2)}$. In this section use
the following Frobenius characters, all homogeneous of degree nine:
\begin{equation}\label{c325-eq:s9-symbols}
 \begin{split}
 v&=p_1^5s_{22},\qquad w=p_1s_{22}^2,
       \qquad p=p_1h_2[s_{22}],\\
 z&=2s_{333},\qquad
 a=s_{621}+3s_{51111}+s_{321111}.
 \end{split}
\end{equation}
Thus $p$ is the character of $X\Sym^2(K)$, with symmetry taken
on disjoint four-letter blocks. Let $g=\ch\Gamma_9$, where in
\eqref{c325-eq:gamma} the cyclic characters are
$z_8\mapsto\zeta^9$ and $z_9\mapsto\zeta^8$.

\begin{theorem}[Every irreducible type at $S_9/\Phi_{12}$]\label{entry164}\label{orig325-8}
\label{c325-thm:s9}
The old ideal powers have characters
\begin{equation}\label{c325-eq:old-s9}
 \ch\I^2=3w,\qquad \ch\I=6v-3w-z.
\end{equation}
The kernel of the old normal-form map is exactly
$Z=2S^{(3,3,3)}$, and $Z^{\ge2}=0$.

The old associated-graded characters $f_b=\ch F_b$ and the
residue-kernel graded characters $r_b=\ch R_b$ are
\begin{equation}\label{c325-eq:s9-f-r}
 \begin{array}{lll}
 f_0=p_1^9-6v+3w+z,& f_1=6v-6w-z,& f_2=3w,\\[2mm]
 r_0=a,&r_1=g+z-a-p,&r_2=p.
 \end{array}
\end{equation}
Every displayed $f_b$ and $r_b$ is the character of the actual
module defined earlier. Every exact exponent is given by
\begin{equation}\label{c325-eq:s9-e}
 \begin{split}
 \ch E_0&=f_0-r_0,\qquad
 \ch E_1=f_1-r_1+r_0,\\
 \ch E_2&=f_2-r_2+r_1,\qquad
 \ch E_3=r_2,
 \end{split}
\end{equation}
with the positive quotient models of \eqref{c325-eq:positive}.
The exact numerical type is
\begin{equation}\label{c325-eq:s9-type}
 (\dim E_0,\dim E_1,\dim E_2,\dim E_3)
 =(188664,163212,9744,1260).
\end{equation}
Table~\ref{c325-tab:all-types} lists all thirty Specht multiplicities.
\end{theorem}

The proof below is a finite certificate over characteristic zero.
Its modular calculations are ordinary rank bounds, and each bound
is paired with an independent opposite bound. This distinguishes
the proof from specialization of local Smith data.

\subsection{An explicit first relation and the rank bounds}

In the tensor algebra on $x,y$, set
\[
 c_0=y,\quad c_b=xc_{b-1}-q^b c_{b-1}x,
\]
and define
\begin{equation}\label{c325-eq:first-relation}
 h(q)=(1+q^4)(c_2y-q^3yc_2)
       -q^2(1+q)(1-q^3)c_1^2.
\end{equation}
The polynomial quantum shuffle map satisfies
\begin{equation}\label{c325-eq:first-image}
 \Theta(h(q))=(1+q)^2(1-q^2)(1-q^3)^2(1+q^6)xxyy.
\end{equation}
This identity follows by expanding the six words of multidegree
$(2,2)$, and is also verified exactly by the accompanying checker.
Polarize $x$ into labels $1,2$ and $y$ into labels $3,4$.
At $q=\zeta$, the resulting nonzero vector lies in $K=S^{22}$;
its left $S_4$-span is all of $K$. For $i=0,\ldots,5$, denote
by $h_i$ its shift to positions $i+1,\ldots,i+4$ in nine letters.

Let $\rho_\lambda$ be the rational seminormal representation on
standard tableaux of shape $\lambda\vdash9$; put $f^\lambda=\dim
S^\lambda$. If $d_T(i)$ is the content of the cell containing $i$,
the convention is
\[
 s_i e_T=c^{-1}e_T+(1+c^{-1})e_{s_iT},
 \qquad c=d_T(i+1)-d_T(i),
\]
where a nonstandard tableau contributes zero.
All generator denominators divide products of the
integers $1,\ldots,8$. Work first over
$\Q(\zeta)$, and reduce at the prime
\begin{equation}\label{c325-eq:good-prime}
 p_0=12289,\qquad \zeta\longmapsto79\pmod{p_0}.
\end{equation}
The element $79$ has order twelve. The stacked row matrices
\[
 H_\lambda=\begin{bmatrix}\rho_\lambda(h_0)\\
                  \rho_\lambda(h_1)\\ \vdots\\
                  \rho_\lambda(h_5)\end{bmatrix},\qquad
 H^{(2)}_\lambda=\begin{bmatrix}
       \rho_\lambda(h_0h_4)\\
       \rho_\lambda(h_0h_5)\\
       \rho_\lambda(h_1h_5)
                    \end{bmatrix}
\]
present the multiplicity spaces of $\I$ and $\I^2$.
The three products are exactly the three possible placements of
two disjoint four-letter relation blocks and one singleton.

Write $v_\lambda,w_\lambda,g_\lambda,p_\lambda$ for the Schur
coefficients of \eqref{c325-eq:s9-symbols} and $g$.
Lemma~\ref{c325-lem:strict} and the proper-degree characters give
the characteristic-zero bounds
\begin{equation}\label{c325-eq:source-bounds}
 \operatorname{rank}H_\lambda\le6v_\lambda-3w_\lambda,
 \qquad \operatorname{rank}H^{(2)}_\lambda\le3w_\lambda.
\end{equation}
Indeed $\D_2$ has character $3w$ and $\D_1$ has character
$6v-6w$, so $\D^{\ge1}$ has character $6v-3w$.
Ranks over the good residue field provide lower bounds for both
of these characteristic-zero ranks. Conversely the modular
nullity of $\rho_\lambda(\Theta_9(\zeta))$ provides an upper
bound for its characteristic-zero kernel dimension.

\subsection{An extra primitive by restriction of scalars}

The only full-kernel lower bounds not supplied directly by the
old ideal or the simple-pole argument below are the two conjugate
shapes $(6,2,1)$ and $(3,2,1,1,1,1)$.
Here is a direct calculation of the missing dimension. Set
$L=\operatorname{lcm}(1,\ldots,8)=840$, $A_1=1_{105}$ and
$S_i=L\rho_{621}(s_i)$. Work over $\Z[q]/(q^4-q^2+1)$.
For $m=2,\ldots,9$ set $U_0=A_{m-1}$ and form
\[
 U_j=qU_{j-1}S_{m-j}\quad(1\le j<m),\qquad
 A_m=\sum_{j=0}^{m-1}L^{m-1-j}U_j .
\]
Thus $A_9=L^{36}\rho_{621}(\Theta_9(q))$. Write $[A]$ for the
horizontal concatenation of the four integer coefficient matrices
in ascending powers of $q$. Integer elimination gives
\begin{equation}\label{c325-eq:exact-vector}
 \operatorname{rank}_{\Q}
 \begin{bmatrix}[A_9]\\ [qA_9]\\ [q^2A_9]\\ [q^3A_9]\end{bmatrix}
 =296 .
\end{equation}
For reproduction, multiplication by $q$ sends $(a,b,c,d)$ to
$(-d,a,b+d,c)$. The four blocks are the images of the four
power-basis multiples of each row under the same linear map.
Its rank over $\Q(\zeta)$ is therefore $296/4=74$.
The kernel has dimension $105-74=31$, one more than the
old ideal. A primitive may be obtained by taking the first row of
a reduced left-kernel basis independent of $H_{621}$ and clearing
denominators.
Sign twisting sends $\Theta(q)$ to $\Theta(-q)$, and
$\zeta\mapsto-\zeta$ is a Galois automorphism of $\Q(\zeta)$.
Since $K=S^{22}$ is self-conjugate, this also supplies the extra
primitive for $(3,2,1,1,1,1)$ and preserves the old ideal.

\begin{lemma}[Certified old ideal and full kernel]\label{entry165}\label{orig325-9}\label{c325-lem:certified}
In characteristic zero,
\begin{align}
 \ch\I^2&=3w,\qquad \ch\I=6v-3w-2s_{333},
                      \label{c325-eq:cert-old}\\
 \ch\ker B_9(\zeta)&=\ch\I+
       s_{621}+3s_{51111}+s_{321111}.
                      \label{c325-eq:cert-kernel}
\end{align}
\end{lemma}
\begin{proof}
The accompanying program \texttt{specht.py} performs
the finite arithmetic specified above. It verifies the Coxeter
relations in every representation, the polynomial identity
\eqref{c325-eq:first-image}, the integer rank \eqref{c325-eq:exact-vector},
and the following opposing bounds for every partition of nine.

The modular rank of $H^{(2)}_\lambda$ is $3w_\lambda$ in every
case, attaining the source upper bound. Thus its characteristic-zero
rank is exactly $3w_\lambda$.
The modular rank of $H_\lambda$ is $6v_\lambda-3w_\lambda$
except at $(3,3,3)$, where it is $34$ instead of $36$.
At that shape the modular nullity of $\Theta_9(\zeta)$ is also
$34$. Since the old ideal lies in the full kernel, its exact
rank and the exact full nullity both equal $34$.
At all other shapes the old source upper bound is attained,
proving \eqref{c325-eq:cert-old}.

For the full kernel, the modular nullity equals the certified old
rank except at the two conjugate shapes handled by
\eqref{c325-eq:exact-vector}, and at $(5,1,1,1,1)$.
At the conjugate shapes it is $31$, exactly one larger than the
old rank. The integer rank and sign twist prove equality.
At $(5,1,1,1,1)$, $v_\lambda=0$. No proper-parabolic restriction
therefore contains a first kernel, so every proper-parabolic
matrix is a unit on this isotypic factor, by the theorem.
The inverse recurrence gives a pole of order at most one.
Its exact determinant valuation, from \eqref{c325-eq:det-character},
is $6v_\lambda+g_\lambda=3$, so the nullity is exactly three.
The same unit argument covers every shape with zero old source;
the others have zero determinant valuation. These facts prove
\eqref{c325-eq:cert-kernel} over $\Q(\zeta)$ and hence over $\C$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{c325-thm:s9}]
Lemma~\ref{c325-lem:certified} proves the old-ideal assertions.
Strictness gives $Z=2S^{333}$, and injectivity on $\D_2$ gives
$Z^{\ge2}=0$. The associated-graded characters $f_b$ follow by
successive differences.

Theorem~\ref{c325-thm:full} gives
$R_0=\ker B_9(\zeta)/\I$, whose character is $a$ by
\eqref{c325-eq:cert-kernel}. The the fusion theorem gives the exact
highest module $E_3=X\Sym^2(K)$, so $r_2=p$.
Proposition~\ref{c325-prop:character} gives $[S]=\Gamma_9+[Z]$;
subtracting the two known graded pieces yields $r_1=g+z-a-p$.
Equation~\eqref{c325-eq:positive} proves every exact-exponent formula.
Expanding Schur characters yields Table~\ref{c325-tab:all-types}.

For reproducibility the checker computes these Schur coefficients
by the Murnaghan--Nakayama rule and rational character inner
products. It verifies the complete character-table orthogonality,
nonnegativity of all $f_b,r_b$ and exact-exponent multiplicities,
and both the regular-character and determinant-character sums.
These checks give \eqref{c325-eq:s9-type} and the additional totals
\[
 \begin{array}{c|rrr}
 b&0&1&2\\ \hline
 \dim R_b&420&3444&1260
 \end{array}
 \qquad
 \dim\I=173796,\quad \dim\I^2=7560.
\]
Finally,
\[
 \sum_a\dim E_a=362880=9!,\qquad
 \sum_a a\dim E_a=186480.
\]
The latter agrees with the determinant contribution $181440$ at
active size four plus $5040$ at active size nine.
\end{proof}

\begingroup\small
\setlength{\tabcolsep}{6pt}
\begin{longtable}{@{}lrrrrrrrr@{}}
\caption{Every $S_9/\Phi_{12}$ isotypic type. Entries in the $E_a$ and $R_b$ columns are Specht multiplicities; $f^\lambda$ is the Specht dimension.}\label{c325-tab:all-types}\\
\toprule
$\lambda$&$f^\lambda$&$E_0$&$E_1$&$E_2$&$E_3$&$R_0$&$R_1$&$R_2$\\
\midrule
\endfirsthead
\multicolumn{9}{l}{\textit{Table \thetable\ continued}}\\
\toprule
$\lambda$&$f^\lambda$&$E_0$&$E_1$&$E_2$&$E_3$&$R_0$&$R_1$&$R_2$\\
\midrule
\endhead
\midrule\multicolumn{9}{r}{\textit{Continued on next page}}\\
\endfoot
\bottomrule\endlastfoot
$(9)$&1&1&0&0&0&0&0&0\\
$(8,1)$&8&8&0&0&0&0&0&0\\
$(7,2)$&27&21&5&1&0&0&1&0\\
$(7,1^{2})$&28&28&0&0&0&0&0&0\\
$(6,3)$&48&24&24&0&0&0&0&0\\
$(6,2,1)$&105&74&30&1&0&1&1&0\\
$(6,1^{3})$&56&56&0&0&0&0&0&0\\
$(5,4)$&42&15&24&2&1&0&0&1\\
$(5,3,1)$&162&75&82&5&0&0&2&0\\
$(5,2^{2})$&120&63&53&3&1&0&1&1\\
$(5,2,1^{2})$&189&129&58&2&0&0&2&0\\
$(5,1^{4})$&70&67&3&0&0&3&0&0\\
$(4^{2},1)$&84&30&48&5&1&0&0&1\\
$(4,3,2)$&168&54&106&7&1&0&2&1\\
$(4,3,1^{2})$&216&102&106&7&1&0&2&1\\
$(4,2^{2},1)$&216&102&106&7&1&0&2&1\\
$(4,2,1^{3})$&189&129&58&2&0&0&2&0\\
$(4,1^{5})$&56&56&0&0&0&0&0&0\\
$(3^{3})$&42&8&34&0&0&0&0&0\\
$(3^{2},2,1)$&168&54&106&7&1&0&2&1\\
$(3^{2},1^{3})$&120&63&53&3&1&0&1&1\\
$(3,2^{3})$&84&30&48&5&1&0&0&1\\
$(3,2^{2},1^{2})$&162&75&82&5&0&0&2&0\\
$(3,2,1^{4})$&105&74&30&1&0&1&1&0\\
$(3,1^{6})$&28&28&0&0&0&0&0&0\\
$(2^{4},1)$&42&15&24&2&1&0&0&1\\
$(2^{3},1^{3})$&48&24&24&0&0&0&0&0\\
$(2^{2},1^{5})$&27&21&5&1&0&0&1&0\\
$(2,1^{7})$&8&8&0&0&0&0&0&0\\
$(1^{9})$&1&1&0&0&0&0&0&0\\
\end{longtable}
\endgroup

\section{Consequences and relation to the earlier literature}

The first collision changes both the relation algebra and its
valuation filtration. The old free prediction for $\dim\I([9])$
is $173880$; the actual value is smaller by $84$, the dimension
of $2S^{333}$. Thus the strong freeness from the single-active
range stops at the collision. The new primitive quotient has
dimension $420$, while the middle residue correction has
dimension $3444$. Adding only the highest fusion relation would
miss these lower-layer changes.

Formula \eqref{c325-eq:syzygy-correction} makes the obstruction precise
in every first-collision degree. The cyclic determinant difference
by itself can have negative constituents: at $n=9$ its
$S^{333}$ coefficient is $-2$. The old syzygy module repairs
exactly this negativity. Its repair is forced by an actual
kernel of the normalized matrix, not by a formal positivity
assumption.

The determinant-character input is classical: it follows from the
shuffle identity of Hanlon and Stanley \cite{c324-HS}. Denham
\cite[Theorem~3.1 and Section~4]{c156-Denham} proved the kernel character
in the specified single-active range and discussed tensor products
of first kernels. The present proof uses the all-layer theorem
on proper components and the highest fusion theorem at degree
nine. Its additional content is the actual elementary modification,
the canonical residue map with corrected integral lifts, and the
complete lower-layer calculation at the collision.

Stanley \cite[Section~7, pp.~14--15 of the author version]{c156-Stanley}
records the general braid and irreducible Smith problems and the
computations through degree six then available. Boulware, Jing
and Misra \cite{c324-BJM} give polynomial congruences for specified
arrangements in dimensions two and three. So\v si\'c \cite{c325-Sosic}
studies inverses of the multiparametric oriented braid form.
The results here determine every local irreducible type for the
specified degree-nine collision and give a one-residue construction
throughout the stated infinite collision family. They do not
require an all-degree formula for the residue-kernel characters.

\endgroup

\part{The top layer at a one-singleton collision}\label{book326}
\begingroup
\let\J\undefined
\newcommand{\J}{\mathscr J}

\section{The highest module}

For $a\ge1$, let
\[
 \Theta_a(q)=\sum_{w\in S_a}q^{\ell(w)}w,
 \qquad B_a(q)=R_{\Theta_a(q)}
\]
be the scalar quantum symmetrizer and its regular word matrix.
Right multiplication commutes with the left action permuting the
labels, and $B_a(q)$ is symmetric. Fix a root of unity $\zeta$ of
order $d$. A size $a\ge2$ is \emph{active} when
$d\mid a(a-1)$. We take Smith exponents over
$R=\C[q]_{(q-\zeta)}$, with $\pi=q-\zeta$.
Let $E_h(a)$ be the $S_a$-module whose irreducible multiplicities
count exact exponent $h$ in the corresponding irreducible blocks.
Let $\J^h(a)$ be the reduction of the preimage of
$\pi^hR^{a!}$ under $B_a(q)$. Thus $E_h=\J^h/\J^{h+1}$.

We use the tensor species $T$ on the singleton species $X$.
A product of species means concatenation followed by induction over
disjoint label sets. For the first-active kernel
\[
                         K=\ker B_j(\zeta),
\]
one has $\dim K=(j-2)!$. The block-permutation action on
$K^{\otimes k}$ includes permutation of the $k$ underlying label
blocks. In particular the cyclic tensor construction below is an
ordinary positive induced module.

\begin{theorem}[Every one-singleton second resonance]\label{entry166}\label{orig326-1}
\label{c326-thm:highestcollision}
Suppose $j\ge4$ is the first active size and $n=kj+1$ is the
second active size, where $k\ge2$. Put $t=\zeta^j$, let $z_k$
generate the cyclic permutation group on $k$ blocks, and define
\[
                         \chi(z_k)=t^{k+1}.
\]
The largest Smith exponent of $B_n(q)$ at $q=\zeta$ is $k+1$,
and
\begin{equation}\label{c326-eq:highestcollision}
 \boxed{\quad
 E_{k+1}(n)=\J^{k+1}(n)
 \cong X\cdot\bigl(K^{\otimes k}
                   \otimes_{\C[C_k]}\C_\chi\bigr).
 \quad}
\end{equation}
Every higher layer is zero. The dimension of the displayed module is
\begin{equation}\label{c326-eq:highestdimension}
                     \frac{n!}{k\{j(j-1)\}^k}.
\end{equation}
Formula~\eqref{c326-eq:fusion} below constructs its actual image inside
$T(n)$ as the leading inverse residue. No independence of packet
images is an additional hypothesis.
\end{theorem}

The general irreducible Smith problem asks for all elementary
divisors of $\rho^\lambda(\Theta_n(q))$; see
\cite{c324-DH,c156-Stanley}. Theorem~\ref{c326-thm:highestcollision} determines
the entire highest module for the stated active-size pattern, with
no upper bound on the highest exponent. The lower layers can have
additional primitive relations and syzygies. Section~\ref{c326-sec:scope}
records that boundary explicitly.

Our structural input is the single-active theorem
Part~\ref{book152}: before the second active size, every Jantzen layer is
an ordinary power of the first-relation ideal, and its positive
normal form uses actual concatenated relation blocks. We recall
the part used in the proof. No numerical Smith row or finite
rank certificate is required here.

\section{The symmetric residue compression}

Assume the hypotheses of Theorem~\ref{c326-thm:highestcollision}, and set
\[
                       m=k+1,\qquad t=\zeta^j.
\]
Activity at $j$ gives $\zeta^{j^2}=\zeta^j=t$. For every $b$,
\[
 \zeta^{bj(bj-1)}=t^{b(b-1)},\qquad
 \zeta^{(bj+1)bj}=t^{b(b+1)}.
\]
The second identity and activity at $n$ give $t^{k(k+1)}=1$.
If $2\le b<m$ were active at $t$, then $bj<n$ would be an
original active size other than $j$. Thus $m$ is precisely the
first active size for the particle parameter $t$. In particular
$t^2\ne1$.

Work over $R=\C[q]_{(q-\zeta)}$, with $\pi=q-\zeta$.  Let
$B_a(q)=R_{\Theta_a(q)}$ in the word basis, viewed as a symmetric
bilinear form, and put
\[
 K=\ker B_j(\zeta).
\]
The first-active theorem in Part~\ref{book152} says $\dim K=(j-2)!$, that all its exponents
are $1$, and that reversal acts on it by
\begin{equation}\label{c326-eq:gamma}
 \gamma=(-1)^{j-1}\zeta^{j(j-1)/2}.
\end{equation}
Choose a basis of $K$ on each label set and constant integral lifts.
The first Jantzen pairing
\[
 g(u,v)=\left.\pi^{-1}B_j(q)(u,v)\right|_{q=\zeta}
\]
is a nondegenerate symmetric pairing on $K$.

Let $X$ be the singleton species.  Let $\mathcal D$ be the component
with $k$ copies of $K$ and one copy of $X$ in the free tensor species
$T(K\oplus X)$.  Thus its basis consists of an ordered list of $k+1$
particles, one singleton and $k$ disjoint $j$-letter relation particles,
together with a vector in each corresponding $K$.  Its dimension in
total label degree $n$ is
\[
 (k+1)\,\frac{n!}{(j!)^k}(\dim K)^k.
\]
Let $G$ be its particle pairing: different ordered decompositions are
orthogonal, and within a decomposition the pairing is the product of
the $k$ copies of $g$ and the singleton pairing $1$.

Permuting the $m$ particles acts on $\mathcal D$; it includes moving
the singleton, and it preserves $G$.  Let $Q_m^{\mathrm f}(u)$ be the
ordinary scalar-$u$ quantum symmetrizer for this particle action and put
\[
 E_{\mathrm f}=[(u-t)^{-1}]\big(Q_m^{\mathrm f}(u)\big)^{-1}.
\]
It has only a simple pole because $m$ is its first active size.
Define $F:\mathcal D\to T(n)$ by concatenating the particle words.
No injectivity of this map is assumed.

\begin{theorem}[Highest-residue fusion compression]\label{entry167}\label{orig326-2}\label{c326-thm:fusion}
Under the preceding hypotheses,
\begin{equation}\label{c326-eq:fusion}
 [(q-\zeta)^{-(k+1)}]\,B_n(q)^{-1}
 =\frac{\zeta N_m}{tN_n}\,F E_{\mathrm f}G^{-1}F^{\mathsf T},
 \qquad N_a=\binom a2.
\end{equation}
All transposes refer to the word coordinates and the chosen particle
coordinates.  Thus the formula is independent of the choice of bases
of $K$.
\end{theorem}

\section{The leading pairing}

\begin{lemma}[First relations are primitive modulo $\pi$]\label{entry168}\label{orig326-3}\label{c326-lem:primitive}
Every integral lift of a vector of $K$ has all proper braided
coproduct components divisible by $\pi$.
\end{lemma}
\begin{proof}
For scalar braiding $q$ times the flip, quantum symmetrization intertwines
the braided unshuffle coproduct in the tensor algebra with deconcatenation
in the quantum shuffle algebra.  On a proper split of $j$, the two smaller
quantum symmetrizers are units at $\zeta$ because no smaller size is
active.  Applying these two units to the proper coproduct of a kernel
vector gives the corresponding component of $Q_j(\zeta)K=0$.
Therefore its proper coproduct vanishes modulo $\pi$.
\end{proof}

\begin{lemma}[Fused leading Gram form]\label{entry169}\label{orig326-4}\label{c326-lem:gram}
For $a$ relation particles and either zero or one singleton, the leading
pairing on their concatenations is
\begin{equation}\label{c326-eq:gram}
 \left.\pi^{-a}F_a^{\mathsf T}B_{aj+s}(q)F_a\right|_{q=\zeta}
 =G_a Q_{a+s}^{\mathrm f}(t),
 \qquad s\in\{0,1\},
\end{equation}
where $F_a$ is the corresponding concatenation map and $G_a$ is the
product particle pairing.
\end{lemma}
\begin{proof}
Use the Hopf-pairing identity to pair a product of source particles with
the iterated braided coproduct of a product of target particles.  Pairing
each of the $a$ source $K$ factors with any tensor of degree $j$ is
divisible by $\pi$.  Hence these $a$ factors already supply $\pi^a$.
If any target $K$ particle is split by the coproduct, Lemma
\ref{c326-lem:primitive} supplies one additional factor $\pi$; that term
does not contribute to \eqref{c326-eq:gram}.

The surviving terms keep every target particle whole.  A source degree
$j$ slot can then receive exactly one degree $j$ target particle; the
optional singleton must receive the singleton.  Their reordering is a
particle shuffle.  Each $K$--$K$ crossing has weight $\zeta^{j^2}=t$,
and each $K$--$X$ crossing has weight $\zeta^j=t$.  There is at most one
$X$, so these are all crossings.  The internal pairings, divided by
$\pi^a$, are exactly the factors $g$.  Summing particle shuffles gives
\eqref{c326-eq:gram}.
\end{proof}

\begin{lemma}[Top inverse from its leading pairing]\label{entry170}\label{orig326-5}\label{c326-lem:topinverse}
Let $B$ be a generically nondegenerate symmetric form over $R$ with
largest exponent $h$.  Suppose columns of $F_0$, with integral lifts in
the $h$th preimage lattice, form a basis of $\J^h$.  If
\[
 H=\left.\pi^{-h}F_0^{\mathsf T}BF_0\right|_{\pi=0},
\]
then $H$ is nondegenerate and
\[
 [\pi^{-h}]B^{-1}=F_0H^{-1}F_0^{\mathsf T}.
\]
\end{lemma}
\begin{proof}
This is the top-layer identity in a congruence diagonalization of the
symmetric form over the DVR (or its completion, which does not change
leading coefficients).  In that basis the exponent-$h$ diagonal entries
are $\pi^h$ times units, their leading units form $H$, and every smaller
exponent disappears after multiplying the inverse by $\pi^h$.
Changing the basis of the top subspace gives the displayed expression.
\end{proof}

\section{Proof of the compression}

\begin{proof}[Proof of Theorem~\ref{c326-thm:fusion}]
Every proper original parabolic has height at most $k$.  A composition
of $n$ attains height $k$ precisely when its component sizes are $a_i j$
or $a_i j+1$, with $\sum a_i=k$ and exactly one component having the
extra singleton.  In the latter component $a_i$ is allowed to be zero.
Indeed, a component of size $b<n$ has height $\lfloor b/j\rfloor$ by the single-active theorem,
and the sum of the remainders is $n-kj=1$.

All these components have size less than $n$.  Their highest spaces are
the actual, independent particle placement spaces by the single-active normal form.
Apply Lemmas~\ref{c326-lem:gram} and \ref{c326-lem:topinverse}, and then take tensor
products across components.  A proper original parabolic top inverse is
therefore the compression of the inverse proper particle-parabolic
symmetrizer, together with $G^{-1}$.  These particle-parabolic
symmetrizers are units: each component contains at most $m-1$ particles,
and $m$ is the first active particle size.

For precision about the summation: fix a proper composition of the $m$
particle positions.  The corresponding particle-parabolic space splits
as a direct sum according to the component containing $X$.  On each
summand, replacing each $K$ by $j$ letters and $X$ by one letter gives
one of the proper original compositions of height $k$.  Conversely,
every such original composition is obtained in this way.  The two
parabolic inverses respect this direct-sum decomposition, so their
compressed sums coincide term by term.
Explicitly, for a particle composition $(c_1,\ldots,c_r)$ and a component
$\ell$ containing $X$, the corresponding original sizes are
$b_i=jc_i$ for $i\ne\ell$ and $b_\ell=j(c_\ell-1)+1$.
Conversely, $c_i=\lfloor b_i/j\rfloor+\mathbf1_{b_i\equiv1\pmod j}$.
The normal form at size $aj$ consists of ordered $a$-tuples of $K$
particles, and at size $aj+1$ it consists of those same tuples with the
singleton in one of their $a+1$ gaps.  Consequently these identifications
introduce neither an extra multiplicity nor a factorial normalization.

The alternating sign for a composition with $c$ components is
$(-1)^{n-c}$ in the original Coxeter system and $(-1)^{m-c}$ in the
particle system.  Their quotient is the fixed sign
$(-1)^{n-m}=(-1)^{k(j-1)}$.  Consequently, if
$C_a=\sum_{J\subsetneq S_a}(-1)^{|J|}\Theta_J^{-1}$, then
\begin{equation}\label{c326-eq:csum}
 [\pi^{-k}]C_n
 =(-1)^{k(j-1)}F C_m^{\mathrm f}(t)G^{-1}F^{\mathsf T}.
\end{equation}

The alternating inverse recurrence is
\[
 B_n(q)^{-1}
 =\big(q^{N_n}w_0-(-1)^{n-1}\big)^{-1}C_n(q).
\]
The active inverse factor has residue
$c_n p_n$, where $c_n=(-1)^{n-1}\zeta/N_n$ and $p_n$ projects onto the
kernel of $\zeta^{N_n}w_0-(-1)^{n-1}$.
Reversing the concatenated particles reverses their order and reverses
each of the $k$ internal $K$ words.  By \eqref{c326-eq:gamma} this gives
$w_0F=\gamma^kF\tau$, where $\tau$ reverses the $m$ particles.
The scalar identity
\[
 \zeta^{N_n}\gamma^k
 =(-1)^{k(j-1)}t^{N_m}
\]
and $(-1)^{n-1}=(-1)^{k(j-1)}(-1)^{m-1}$ show that
$p_nF=Fp_m^{\mathrm f}$.
The first-active particle recurrence gives
$E_{\mathrm f}=c_m p_m^{\mathrm f}C_m^{\mathrm f}(t)$, with
$c_m=(-1)^{m-1}t/N_m$.
Combining this with \eqref{c326-eq:csum} proves \eqref{c326-eq:fusion}, since
$(-1)^{k(j-1)}c_n/c_m=\zeta N_m/(tN_n)$.
\end{proof}

\section{The cyclic module that controls the highest layer}

Put $\mathcal P=\operatorname{im}E_{\mathrm f}\subset\mathcal D$.
Let $C_k$ be generated by a $k$-cycle $z_k$ and let
$\chi(z_k)=t^{k+1}$.  This is a character because
$t^{k(k+1)}=1$.

\begin{proposition}[The particle kernel]\label{entry171}\label{orig326-6}\label{c326-prop:cyclic}
As a species in the original labels,
\[
 \mathcal P\cong
 X\cdot\big(K^{\otimes k}\otimes_{\C[C_k]}\C_\chi\big).
\]
Equivalently, it is induced from the wreath-type subgroup generated by
the $k$ internal copies of $S_j$ and cyclic rotation of their blocks.
Its dimension in degree $n$ is
\[
 \dim\mathcal P=\frac{n!}{k}
          \left(\frac{\dim K}{j!}\right)^k
 =\frac{n!}{k\{j(j-1)\}^k}.
\]
\end{proposition}
\begin{proof}
Let $W_m$ be the first-active kernel of $\Theta_m(t)$ in the regular
$S_m$ representation.  The first-active cyclic character formula
Part~\ref{book152} is
\[
 [W_m]=
 [\Ind_{C_{m-1}}^{S_m}(z_{m-1}\mapsto t^m)]
 -
 [\Ind_{C_m}^{S_m}(z_m\mapsto t^{m-1})].
\]
On restriction to $S_{m-1}$, the first term is the sum of the indicated
cyclic induction inside $S_{m-1}$ and one regular representation:
the cyclic group has one fixed point and one free orbit on $m$ points.
The second term restricts to one regular representation because $C_m$
is transitive and free on those points.  Mackey's formula cancels these
two regular terms.  Since $m-1=k$,
\[
 \Res_{S_k}^{S_m}W_m\cong\Ind_{C_k}^{S_k}\chi.
\]
Taking the component linear in $X$ in the Schur functor
$W_m(K\oplus X)$ yields the asserted cyclic construction.  The dimension
is induction from the subgroup of order $k(j!)^k$.
\end{proof}

\begin{corollary}[A sufficient and checkable injectivity condition]\label{entry172}\label{orig326-7}\label{c326-cor:injectivity}
If $F|_{\mathcal P}$ is injective, then the highest original layer is
exactly $F(\mathcal P)$ and has the module in Proposition
\ref{c326-prop:cyclic}.  In particular its largest exponent is $k+1$.
\end{corollary}
\begin{proof}
The symmetric operator $E_{\mathrm f}G^{-1}:\mathcal D^*\to\mathcal D$
has image $\mathcal P$ and induces an isomorphism
$\mathcal P^*\to\mathcal P$.  If $F|_{\mathcal P}$ is injective, the
restriction of $F^{\mathsf T}$ onto $\mathcal P^*$ is surjective.
Therefore the image of $F E_{\mathrm f}G^{-1}F^{\mathsf T}$ is
$F(\mathcal P)$ and has dimension $\dim\mathcal P$.
The image of the highest inverse coefficient is the highest domain
Jantzen layer, as in Lemma~\ref{c326-lem:topinverse}.
\end{proof}

\section{Injectivity at every one-singleton collision}

\begin{lemma}[A tensor overlap lemma]\label{entry173}\label{orig326-8}\label{c326-lem:overlap}
Let $T$ be the free tensor algebra on the singleton species $X$, and let
$K\subset T(j)$ be a homogeneous subspace species.  If
\[
 XK\cap KX=0\quad\hbox{inside }T(j+1),
\]
then, for every $k\ge0$, concatenation is injective on
\begin{equation}\label{c326-eq:oneletterdirect}
 \bigoplus_{r=0}^k K^r X K^{k-r}.
\end{equation}
\end{lemma}
\begin{proof}
Induct on $k$, with the case $k=0$ immediate.  Write the source in
\eqref{c326-eq:oneletterdirect} as
\[
 XK^k\oplus K\Big(\bigoplus_{r=0}^{k-1}K^rXK^{k-1-r}\Big).
\]
Identify $T(kj+1)$ with $T(j)T((k-1)j+1)$ by cutting after the first
$j$ tensor positions, and project the first factor onto $T(j)/K$.
Every summand with a first $K$ factor is killed.

On the remaining summand, write $XK^k=(XK)K^{k-1}$.
The restriction of this projection to $XK\subset T(j+1)=T(j)X$
has kernel $XK\cap KX$, and hence is injective.  Tensoring with
$K^{k-1}$ preserves injectivity.  A linear relation among the summands
in \eqref{c326-eq:oneletterdirect} must therefore have zero $XK^k$ term.
All remaining terms share a first $K$ factor, and the induction
hypothesis makes their concatenation injective as well.

In the label-set formulation, each fixed first-$j$ label subset is a
separate direct summand of the tensor cut.  Thus the same projection
and tensor argument applies without identifying different label sets.
\end{proof}

\begin{lemma}[The first two placements do not overlap]\label{entry174}\label{orig326-9}\label{c326-lem:baseoverlap}
For the first-relation space under the hypotheses of
Theorem~\ref{c326-thm:highestcollision}, one has $XK\cap KX=0$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{c326-lem:gram} to one $K$ and one singleton.  Its leading
Gram form on $XK\oplus KX$ is $GQ_2^{\mathrm f}(t)$.
Here $Q_2^{\mathrm f}(t)=1+t\tau$ and $\tau^2=1$; it is a unit
because $m=k+1\ge3$ is its first active size, so $1-t^2\ne0$.
Consequently the Gram form is nondegenerate, which forces the
concatenation map to be injective.  Equivalently, the two subspaces
have zero intersection.  This also follows directly from the
single-active top normal form in degree $j+1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{c326-thm:highestcollision}]
Lemmas~\ref{c326-lem:overlap} and \ref{c326-lem:baseoverlap} make $F$ injective
on all of $\mathcal D$, and in particular on $\mathcal P$.
Corollary~\ref{c326-cor:injectivity} now identifies the highest module.
Every proper original parabolic has height at most $k$, and the
additional full active inverse factor has a simple pole.  Hence
all exponents are at most $k+1$.  The module in
\eqref{c326-eq:highestcollision} has the positive dimension
\eqref{c326-eq:highestdimension}, so exponent $k+1$ occurs.
\end{proof}

\section{An unbounded family and its characters}

\begin{corollary}[An unconditional infinite family]\label{entry175}\label{orig326-10}\label{c326-cor:primepowercollision}
Let $j\ge4$ be any prime power, set $d=j(j-1)$, and let $m\ge2$
be the least integer satisfying $(j-1)\mid m(m-1)$.  Put
\[
 k=m-1,\qquad n=(m-1)j+1.
\]
Then Theorem~\ref{c326-thm:highestcollision} applies at every primitive
$d$th root.  The collision heights $m$ in this family are unbounded.
\end{corollary}
\begin{proof}
Since $j$ is a prime power, $j\mid a(a-1)$ implies
$a\equiv0$ or $1\pmod j$.  The first active size is $j$:
no integer $2\le a<j$ can satisfy either congruence.
For later possible sizes, the activity conditions are
\[
 bj\text{ active}\iff (j-1)\mid b(b-1),\qquad
 bj+1\text{ active}\iff (j-1)\mid b(b+1).
\]
By the definition of $m$, the first later solution of the first kind
is $mj$, and the first solution of the second kind is $(m-1)j+1$.
The latter is smaller.  Thus $n$ is precisely the first active size
after $j$.  Since $j-1\ge3$, one has $m\ge3$ and $k\ge2$.
Finally $m(m-1)\ge j-1$, so $m$ tends to infinity along unbounded
prime powers $j$.
\end{proof}

For explicit character computations, the cyclic construction gives
\begin{equation}\label{c326-eq:cyclecharacter}
 \operatorname{ch}E_{k+1}
 =\frac{p_1}{k}\sum_{a=0}^{k-1}\chi(z_k)^{-a}
     \big(p_{k/g_a}[\operatorname{ch}K]\big)^{g_a},
 \qquad g_a=\gcd(k,a),\quad g_0=k.
\end{equation}
It is the ordinary cycle-index formula for cyclic block induction:
the permutation $z_k^a$ has $g_a$ cycles of length $k/g_a$.
The first-active Whitehouse identification \cite[Theorem~3.3]{c324-HS} supplies the
fully explicit input
\begin{equation}\label{c326-eq:whitehousecharacter}
 \operatorname{ch}K
 =\frac{p_1}{j-1}\sum_{b\mid j-1}\mu(b)p_b^{(j-1)/b}
   -\frac1j\sum_{b\mid j}\mu(b)p_b^{j/b},
\end{equation}
where $\mu$ is the M\"obius function.  This is
$\operatorname{ch}(\Ind_{S_{j-1}}^{S_j}\operatorname{Lie}_{j-1}
-\operatorname{Lie}_j)$.
The positive module construction \eqref{c326-eq:highestcollision} makes
the nonnegative integral Schur multiplicities explicit in principle,
even when some coefficients in \eqref{c326-eq:cyclecharacter} are negative.

\begin{corollary}[The degree-sixteen collision]\label{entry176}\label{orig326-11}\label{c326-cor:s16}
At a primitive twentieth root, the first two active sizes are $5$ and
$16$.  The highest local exponent of $\Theta_{16}$ is $4$, with module
\[
 E_4\cong X\big(\Sym^3(S^{(3,1,1)})
                    \oplus\mathop{\bigwedge}\nolimits^3(S^{(3,1,1)})\big)
\]
and dimension $871\,782\,912$.  In Frobenius notation,
\[
 \operatorname{ch}E_4
 =p_1\big(h_3[s_{311}]+e_3[s_{311}]\big)
 =\frac{p_1}{3}\big(s_{311}^3+2p_3[s_{311}]\big).
\]
\end{corollary}
\begin{proof}
Here $j=5$, $m=4$, $k=3$, $K=S^{(3,1,1)}$, and $t$ has order $4$.
Thus $\chi(z_3)=t^4=1$.  The cyclic induction
$\Ind_{C_3}^{S_3}\mathbf1$ is the sum of the trivial and sign
representations, giving the displayed symmetric and exterior powers.
Formula~\eqref{c326-eq:highestdimension} gives
$16!/(3\cdot20^3)=871\,782\,912$.
\end{proof}

Other parameters include $j=7,m=3,n=15$, where
$\chi(z_2)=-1$ and the highest module is $X\bigwedge^2K$;
and $j=16,m=6,n=81$, where $\chi$ is primitive on $C_5$ and the
highest module is $X\operatorname{Lie}_5(K)$.

\begin{corollary}[Tensor powers]\label{entry177}\label{orig326-12}\label{c326-cor:fusiontensor}
For a finite-dimensional complex vector space $V$, let $K(V)$ denote
the Schur functor of the first-relation module $K$.  Under the
hypotheses of Theorem~\ref{c326-thm:highestcollision}, the highest possible
layer of the degree-$n$ scalar-braiding quantum symmetrizer on
$V^{\otimes n}$ is
\[
 \J^{k+1}(V^{\otimes n})
 \cong V\otimes\big(K(V)^{\otimes k}
                         \otimes_{\C[C_k]}\C_\chi\big).
\]
All higher layers vanish; this displayed module may itself vanish
when $V$ is small.
\end{corollary}
\begin{proof}
Apply the characteristic-zero Schur functor to
\eqref{c326-eq:highestcollision}.  As in the single-active theorem, the constant $S_n$ module
$V^{\otimes n}$ is projective over $R[S_n]$: averaging makes it a
direct summand of a free module.  Its coinvariant functor therefore
preserves the integral preimage lattices and their reductions.
Thus it transports the actual Jantzen filtration, as well as the
cyclic module construction.
\end{proof}

\begin{remark}[The excluded smallest case]
The fusion formula is an explicit matrix compression even when
$F|_{\mathcal P}$ is not injective.  Injectivity cannot be assumed: for
$j=3,k=1,n=4$, its source has dimension $4$ whereas the actual highest
layer has dimension $3$.  Here $t=-1$, so the two-particle leading
Gram form used in Lemma~\ref{c326-lem:baseoverlap} is singular.
\end{remark}

\section{Propagation before the third active size}
\label{c326-sec:interval}

Let $L$ be the third active size. It always exists, and
\[
                            L\le(k+1)j.
\]
Indeed $t^{k(k+1)}=1$ implies activity at $(k+1)j>kj+1$.
The following consequence retains the complete highest module,
including its irreducible multiplicities.

\begin{corollary}[The complete highest-layer interval]\label{entry178}\label{orig326-13}
\label{c326-cor:interval}
For every $n\le a<L$, the largest exponent of $B_a(q)$ is $k+1$,
and
\begin{equation}\label{c326-eq:interval}
 \boxed{\quad E_{k+1}(a)
       \cong (a-n+1)\Ind_{S_n}^{S_a}E_{k+1}(n).
 \quad}
\end{equation}
Its dimension is
\[
                   \frac{(a-kj)a!}{k\{j(j-1)\}^k}.
\]
\end{corollary}

We use the equivariant connected-series identity
Part~\ref{book340}. In the completed
representation ring with induction product $\star$, write
\[
 \mathbf M_d(x)=\sum_{a,h}[E_h(a)]x^h,
 \qquad
 \mathbf M_d(x)=
 \left(\mathbf1_0-\mathbf1_1-\sum_{a\ge2}C_{a,d}(x)\right)^{\star-1}.
\]
The connected term is zero when $d\nmid a(a-1)$, and
$C_{j,d}(x)=(x-1)[K]$. The all-size inactive vanishing is the
localized cokernel-complex argument of Denham
\cite{c156-Denham}. For precision, comparison maps
on a face of block composition $(a_1,\ldots,a_r)$ are tensor
products of the corresponding local braid maps. Their induced
Smith polynomials give the coefficients of the formal inverse.
At an inactive full size, the localized cokernel complex is split
exact. Averaging its splitting makes it equivariant in
characteristic zero, so its exact-exponent classes cancel.
Thus this input is an identity of representation-valued Smith
polynomials, not merely of their dimensions.

\begin{proof}[Proof of Corollary~\ref{c326-cor:interval}]
Below degree $L$, the only connected terms besides the singleton
are those in degrees $j$ and $n=kj+1$. Put
$A=\mathbf1_1+(x-1)[K]$ and $C=C_{n,d}(x)$. Expanding the inverse,
\[
 \mathbf M_d(x)\equiv
 (\mathbf1_0-A)^{\star-1}
 +(\mathbf1_0-A)^{\star-1}\star C\star
          (\mathbf1_0-A)^{\star-1}
       \pmod{\text{degree}\ge L}.
\]
Two copies of $C$ exceed the degree range. The first summand has
$x$-degree at most $k$, since $a<L\le(k+1)j$. A degree-$j$
term beside $C$ has total degree at least $n+j>L$, so only
singleton terms surround $C$ in the second summand.
At degree $n$, the theorem therefore gives
$[x^{k+1}]C=[E_{k+1}(n)]$, with no higher power of $x$.
At degree $a$ there are $a-n+1$ ways to distribute the remaining
singletons to its two sides, and every such induction product is
$\Ind_{S_n}^{S_a}E_{k+1}(n)$. This proves the asserted module and
higher-layer vanishing. Its positive dimension shows that the
largest exponent is exactly $k+1$.
\end{proof}

\section{The boundary of the theorem}
\label{c326-sec:scope}

The one-singleton hypothesis is used twice. It makes every
non-split particle crossing have the same parameter
$\zeta^{j^2}=\zeta^j$, and it permits the tensor-overlap induction
of Lemma~\ref{c326-lem:overlap}. With several singleton letters, they
can cross each other with parameter $\zeta$, and their placements
require additional gluing information. No general independence
claim for second active size $kj+r$, $r>1$, follows from this proof.

The adjacent case $k=1$ also has different behavior: the two
placements $XK$ and $KX$ may intersect. 

Finally, the highest module alone does not determine the other
Smith layers or the Nichols kernel. At $(n,d)=(9,12)$, the
complete calculation Part~\ref{book325} has an old syzygy
$2S^{(3,3,3)}$, a new primitive quotient of dimension $420$, and
a middle residue correction of dimension $3444$, in addition to
the highest module of dimension $1260$. The natural next task is
to evaluate the lower pieces of the canonical residue map of
Part~\ref{book325}; appending only the highest relation misses
those changes.
\endgroup

\part{Parabolic inverse lattices}\label{book327}
\begingroup
\let\kk\undefined
\newcommand{\kk}{\mathbb C}
\let\LL\undefined
\newcommand{\LL}{\mathcal L}
\let\NN\undefined
\newcommand{\NN}{\mathcal N}
\let\JJ\undefined
\newcommand{\JJ}{\mathcal J}
\let\gr\undefined
\newcommand{\gr}{\operatorname{gr}}
\let\coker\undefined
\newcommand{\coker}{\operatorname{coker}}

\section{The lattice recursion}

Let $(W,S)$ be a finite Coxeter system, $r=|S|$, and $w_0$ its
longest element. Put $N=\ell(w_0)$ and
\[
 \Theta_J(q)=\sum_{w\in W_J}q^{\ell(w)}w\quad(J\subseteq S),
 \qquad \Theta_W=\Theta_S.
\]
Let $V$ be a finite-dimensional complex representation of $W$ and
write $B_J(q)$ for the action of $\Theta_J(q)$ on $V$.
The same assertions apply to right multiplication on the regular
representation, with the corresponding order of matrix products.
Fix $\zeta\in\kk^*$, set
\[
 R=\kk[q]_{(q-\zeta)},\qquad \pi=q-\zeta,\qquad
 K=\kk(q),\qquad V_R=R\otimes_\kk V.
\]
Every $B_J$ is generically invertible, since $B_J(0)=1$.

The inverse lattice and the sum of proper parabolic inverse lattices
are
\begin{equation}\label{c327-eq:lattices}
 \NN_W=B_W^{-1}V_R,\qquad
 \LL_W=\sum_{J\subsetneq S}B_J^{-1}V_R\subset K\otimes V.
\end{equation}
For $r>0$ they are full $R$-lattices containing $V_R$. The rank-zero starting
case is $\NN_\varnothing=V_R$.
Call the parameter \emph{active at $W$} when $\zeta^{2N}=1$.
An active parameter can contribute zero new elementary divisors in
a particular representation.

\begin{theorem}[Parabolic inverse-lattice recursion]\label{entry179}\label{orig327-1}\label{c327-thm:lattice}
Suppose $r>0$. Maximal proper parabolics suffice in \eqref{c327-eq:lattices}:
\begin{equation}\label{c327-eq:maximal}
 \LL_W=\sum_{s\in S}B_{S\setminus\{s\}}^{-1}V_R.
\end{equation}
If $\zeta^{2N}\ne1$, then
\begin{equation}\label{c327-eq:inactive}
                         \NN_W=\LL_W.
\end{equation}
If $\zeta^{2N}=1$, then
\begin{equation}\label{c327-eq:active}
                  \LL_W\subseteq\NN_W\subseteq\pi^{-1}\LL_W.
\end{equation}
In particular, $\NN_W/\LL_W$ is a vector space over the residue
field. These statements hold for every finite Coxeter system and
every representation, including reducible systems.
\end{theorem}

Theorem~\ref{c327-thm:lattice} is a statement about the embedded lattices.
Their sums retain the intersections among parabolic contributions.
At a first collision in type $A$, these intersections can already
create new syzygies; the complete degree-nine calculation is given
in Part~\ref{book325}.

\subsection{Proof from the Coxeter identities}

The left and right parabolic length factorizations give polynomial
operators $A_J,A'_J$ with
\begin{equation}\label{c327-eq:factor}
                   B_W=A_JB_J=B_JA'_J.
\end{equation}
The alternating inverse identity is
\begin{equation}\label{c327-eq:inverse}
 \left(q^Nw_0-(-1)^r\right)B_W^{-1}
       =C_W(q),\qquad
 C_W(q)=\sum_{J\subsetneq S}(-1)^{|J|}B_J(q)^{-1}.
\end{equation}
Here $w_0$ denotes its action on $V$.

Here is a proof that also covers reducible systems.
The quotient $\Theta_W\Theta_J^{-1}$ is the sum over the minimal
representatives of the cosets $wW_J$, with their length weights.
For $w\in W$, let $D_R(w)=\{s\in S:\ell(ws)<\ell(w)\}$.
The coefficient of $w$ in
$\sum_{J\subseteq S}(-1)^{|J|}\Theta_W\Theta_J^{-1}$ is
\[
 q^{\ell(w)}\sum_{J\subseteq S\setminus D_R(w)}(-1)^{|J|}.
\]
It vanishes unless $D_R(w)=S$. The unique such element of a
finite Coxeter group is $w_0$, so the sum is $q^Nw_0$.
Conjugation by $w_0$ preserves length, hence $w_0$ commutes with
$\Theta_W$. Multiplying by $\Theta_W^{-1}$ and separating the
$J=S$ term proves \eqref{c327-eq:inverse}.

\begin{proof}[Proof of Theorem~\ref{c327-thm:lattice}]
Equation~\eqref{c327-eq:factor} implies
$B_WB_J^{-1}V_R\subseteq V_R$. Thus
$B_J^{-1}V_R\subseteq\NN_W$, proving the first inclusion.
If $J\subseteq J'$, the same factorization inside $W_{J'}$ gives
$B_J^{-1}V_R\subseteq B_{J'}^{-1}V_R$. This proves
\eqref{c327-eq:maximal}.

Conjugation by $w_0$ permutes $S$ and preserves length. Therefore
\[
 w_0B_J^{-1}V_R=B_{w_0Jw_0}^{-1}V_R,
 \qquad w_0\LL_W=\LL_W.
\]
The idempotents $p_\pm=(1\pm w_0)/2$ consequently preserve
$\LL_W$. On their images the operator
$\alpha=q^Nw_0-(-1)^r$ acts by the scalars
$q^N-(-1)^r$ and $-q^N-(-1)^r$.
If the parameter is inactive, both scalars are units of $R$, so
$\alpha^{-1}\LL_W=\LL_W$.
If it is active, one scalar is a unit and the other has a simple
zero at $\zeta$, because $N\zeta^{N-1}\ne0$. Hence
$\alpha^{-1}\LL_W\subseteq\pi^{-1}\LL_W$.
Finally $C_WV_R\subseteq\LL_W$ by definition. Applying
\eqref{c327-eq:inverse} proves the asserted upper inclusions.
\end{proof}

\section{The residue kernel determines every layer}

We record the linear algebra in a form that makes the recursion
explicit. Let $B\in\operatorname{End}_R(V_R)$ be generically
invertible, and suppose a full lattice $\LL$ satisfies
\begin{equation}\label{c327-eq:abstract-sandwich}
 V_R\subseteq\LL\subseteq B^{-1}V_R\subseteq\pi^{-1}\LL.
\end{equation}
Choose an $R$-basis $p_1,\ldots,p_m$ of $V_R$ in which
\begin{equation}\label{c327-eq:oldsmith}
 \LL=\bigoplus_{i=1}^m R\pi^{-w_i}p_i,
 \qquad w_i\ge0.
\end{equation}
The vectors $p_i$ may depend on $q$. Write $P=(p_1\ \cdots\ p_m)$,
$D=\operatorname{diag}(\pi^{w_i})$, and
\begin{equation}\label{c327-eq:Q}
 Q=BPD^{-1},\qquad K_0=\ker\overline Q\subseteq\kk^m.
\end{equation}
The bar denotes reduction modulo $\pi$.

The old and actual filtrations on $\overline V=V_R/\pi V_R$ are
\begin{align}
 I^a&=\frac{(\pi^a\LL\cap V_R)+\pi V_R}{\pi V_R},
       &a&\ge0,\label{c327-eq:oldfiltration}\\
 \JJ^a&=\frac{\{v\in V_R:Bv\in\pi^aV_R\}+\pi V_R}{\pi V_R},
       &a&\ge0.\label{c327-eq:actualfiltration}
\end{align}
In the coordinates of \eqref{c327-eq:oldsmith},
$I^a=\operatorname{span}\{\overline p_i:w_i\ge a\}$.
On the pole coordinates $\kk^m$ use the increasing flag
\[
 F_{\le b}=\operatorname{span}\{e_i:w_i\le b\},
 \qquad F_{\le-1}=0,
\]
and set
\begin{equation}\label{c327-eq:Rb}
 R_b=\frac{K_0\cap F_{\le b}}{K_0\cap F_{\le b-1}}
 \ \subseteq\ F_{\le b}/F_{\le b-1}
 \ \simeq\ I^b/I^{b+1}.
\end{equation}

\begin{theorem}[All-layer update]\label{entry180}\label{orig327-2}\label{c327-thm:update}
Under \eqref{c327-eq:abstract-sandwich}, $Q$ is integral and all its
positive Smith exponents equal one. For every $a\ge1$,
\begin{equation}\label{c327-eq:filtration-update}
 I^a\subseteq\JJ^a\subseteq I^{a-1},\qquad
                         \JJ^a/I^a=R_{a-1}
       \quad\text{inside }I^{a-1}/I^a.
\end{equation}
Put $F_b=I^b/I^{b+1}$ and $R_{-1}=0$.
The exact-exponent quotient $E_a=\JJ^a/\JJ^{a+1}$ fits into
\begin{equation}\label{c327-eq:exact-sequence}
 0\longrightarrow F_a/R_a\longrightarrow E_a
       \longrightarrow R_{a-1}\longrightarrow0.
\end{equation}
In particular, if $f_a=\dim F_a$ and $r_a=\dim R_a$, then the
number of Smith exponents equal to $a$ is
\begin{equation}\label{c327-eq:counts}
                         e_a=f_a-r_a+r_{a-1}.
\end{equation}
The formula includes $a=0$.
\end{theorem}

\begin{proof}
The first inclusion in \eqref{c327-eq:abstract-sandwich} involving $B$
makes $Q$ integral. Since $PD^{-1}$ is a basis of $\LL$, the last
inclusion gives $Q^{-1}V_R\subseteq\pi^{-1}V_R$. Thus its
positive Smith exponents are one and
\begin{equation}\label{c327-eq:mass}
 \ord\det B=\sum_iw_i+\dim K_0.
\end{equation}
The lattice inclusions directly yield
$I^a\subseteq\JJ^a\subseteq I^{a-1}$.

Take $s\in K_0\cap F_{\le b}$ and lift its coordinates to $R$,
with coordinates of weight greater than $b$ exactly zero. The vector
\begin{equation}\label{c327-eq:lift}
       v_s=P\sum_{w_i\le b}\pi^{b-w_i}s_i e_i\in V_R
\end{equation}
satisfies
$Bv_s=\pi^b Qs\in\pi^{b+1}V_R$.
Its reduction is $\sum_{w_i=b}s_i\overline p_i$, the image of
the class of $s$ in $R_b$. Consequently
\[
 \dim\JJ^{b+1}\ge\dim I^{b+1}+\dim R_b.
\]
Sum these inequalities over $b\ge0$. The right side is
$\sum_iw_i+\sum_b\dim R_b=\sum_iw_i+\dim K_0$.
The left side is $\ord\det B$, by the definition of the Smith
filtration. Equality in \eqref{c327-eq:mass} forces equality at every
level. This proves \eqref{c327-eq:filtration-update}, including the stated
identification of subspaces. Taking successive quotients gives
\eqref{c327-eq:exact-sequence} and \eqref{c327-eq:counts}.
\end{proof}

\begin{remark}[Intrinsic flag and equivariance]
The increasing flag is intrinsically
\[
 F_{\le b}=\frac{(\LL\cap\pi^{-b}V_R)+\pi\LL}{\pi\LL}
 \ \subseteq\ \LL/\pi\LL.
\]
The residue map is the reduction of $B:\LL\to V_R$.
Thus every action commuting with the operators and preserving $V_R$
preserves the flag, its kernel, and the exact sequences.
For right multiplication on the regular representation, this includes
the left $W$-action. Since complex $W$-modules are semisimple,
\eqref{c327-eq:exact-sequence} then gives the noncanonical isomorphism
\[
                         E_a\simeq(F_a/R_a)\oplus R_{a-1}.
\]
For an individual irreducible matrix $\rho(\Theta_W)$, the same
formula computes vector-space multiplicities.
\end{remark}

\begin{corollary}[Individual increments and the highest layer]\label{entry181}\label{orig327-3}
Each old exponent can be assigned either its old value or its old
value plus one, with exactly $r_b$ exponents of old value $b$
receiving the increment. In particular, if $h=\max_iw_i$, the new
highest exponent is $h+1$ precisely when $R_h\ne0$; otherwise it
is $h$. For the parabolic lattice,
\[
                  h=\max_{s\in S}h(B_{S\setminus\{s\}}).
\]
\end{corollary}

\section{An exact recursive construction}

The construction can carry the embedded inverse lattice itself
through successive Coxeter ranks. It therefore retains the data
needed when different proper parabolics overlap.

Suppose $A$ is any $R$-basis matrix for $\LL_W$, and put
$Q=B_WA$. At an active parameter compute
$K_0=\ker\overline Q$, of dimension $t$.
Choose a residue-field basis beginning with a basis of $K_0$, and
lift the resulting matrix to $U\in\operatorname{GL}_m(R)$.

\begin{proposition}[Basis update]\label{entry182}\label{orig327-4}\label{c327-prop:basis}
An $R$-basis matrix for the full inverse lattice is
\begin{equation}\label{c327-eq:basis-update}
 A'=AU\operatorname{diag}(\pi^{-1}I_t,I_{m-t}).
\end{equation}
At an inactive parameter $A'=A$.
\end{proposition}
\begin{proof}
The first $t$ columns of $QU$ are divisible by $\pi$, so every
column of $A'$ belongs to $B_W^{-1}V_R$.
Their lattice contains $\LL_W$ and its quotient has dimension $t$.
Theorem~\ref{c327-thm:lattice} and the simple Smith exponents of $Q$
give the same dimension for $\NN_W/\LL_W$, proving equality.
\end{proof}

For completeness, the required lattice sums can be assembled using
exact column operations. Suppose $A$ is a basis of a lattice containing
$V_R$, and a generator $g$ is to be added. Put $u=A^{-1}g$.
If all coordinates of $u$ are integral, the lattice is unchanged.
Otherwise choose a coordinate $j$ of least valuation and replace
column $j$ of $A$ by $g$. The new columns generate exactly
$AR^m+Rg$: the ratios $u_i/u_j$ and $1/u_j$ are integral and
express the old $j$th column in the new basis. Apply this operation
to the columns of the maximal proper inverse lattices.

Starting with the identity lattice at rank zero, this gives the
following finite recursion.
\begin{enumerate}
 \item Compute the embedded inverse lattices of the maximal proper
 parabolics in the given representation.
 \item Form their lattice sum by the preceding exact column operations.
 \item At an active parameter apply \eqref{c327-eq:basis-update}; at an
 inactive parameter retain the sum.
\end{enumerate}
Theorem~\ref{c327-thm:update} reads the complete Smith filtration from
the filtered residue kernel whenever a Smith basis of the old lattice
is used. For matrices defined over $\mathbb Q$, the construction
also works over the cyclotomic local ring
$\mathbb Q[q]_{(\Phi_d)}$ as well: reduction takes place in
$\mathbb Q[q]/(\Phi_d)$ and the uniformizer is $\Phi_d$.
Extension to $\kk[q]_{(q-\zeta)}$ preserves all exponents.

\subsection{First-collision specialization in type A}

Let $\zeta$ have first active size $j$ and next active size $n$.
The normal-form theorem in Part~\ref{book152} supplies all proper
inverse lattices. Constant lifts of the first-relation space $K_j$
have pairing divisible by $\pi$; the Hopf-pairing identity makes a
product containing $b$ such factors divisible by $\pi^b$.
Consequently the old ideal-power filtration has simultaneous
constant lifts. Its actual degree-$n$ subspaces, including their
overlaps, specify \eqref{c327-eq:oldsmith}. On its associated graded the
residue map is
\[
 \delta_b([v])=
             \left.\pi^{-b}B_n(q)v\right|_{q=\zeta}.
\]
The contribution $R_b$ is equivalently the kernel of
\[
 F_b\longrightarrow V\big/\sum_{c<b}\im\delta_c.
\]
This is the all-height first-collision formula. Part~\ref{book325} identifies the first syzygy and all the resulting
$S_9/\Phi_{12}$ modules. The previously established highest fusion
space Part~\ref{book326} is the top graded part of this same kernel.

\section{Small examples and the scope of the recursion}

For $S_4$ in its three-dimensional standard representation at a
primitive cube root, the old exponents are $(0,1,1)$.
The residue kernel has one degree-one class, so
\eqref{c327-eq:counts} gives $(0,1,2)$.
For the three-dimensional reflection representation of $B_3$ at
the same parameter, the old exponents are $(0,0,1)$ and its residue
kernel again consists of one degree-one class. The new exponents
are $(0,0,2)$.
These examples illustrate an increment inside the old positive
filtration. At a first active rank the old lattice is $V_R$, and
the update simply identifies the usual first kernel.

The braid Varchenko Smith problem and its irreducible refinement
are surveyed in \cite[Section 7]{c156-Stanley}; the original low-rank
and geometric filtration results are due to Denham and Hanlon
\cite{c324-DH}. The recurrence above determines
Smith types through polar coefficients and block Hankel ranks.
Here each Coxeter rank requires an embedded parabolic lattice
and one filtered residue kernel. The intersections and the kernel's
position in the pole-order flag are the data from which closed
representation formulas follow, as in the calculations
Part~\ref{book154} and Part~\ref{book325}.
\endgroup

\part{Integral forms of finite Coxeter arrangements}\label{book324}
The integral Smith problem for simple oriented matroids and the first
nonprincipal determinantal ideal is treated in \cite{public-integral}.
We include the Coxeter classification and its local arguments here to
support the graphical obstructions and the comparison with cyclotomic
heights. The weighted cofactor calculation concerns a distinct ideal,
that of the penultimate minors.
\begingroup
\let\Z\undefined
\newcommand{\Z}{\mathbb Z}
\let\A\undefined
\newcommand{\A}{\mathcal A}
\let\coker\undefined
\newcommand{\coker}{\operatorname{coker}}
\let\rank\undefined
\newcommand{\rank}{\operatorname{rank}}
\let\diag\undefined
\newcommand{\diag}{\operatorname{diag}}

\section{The integral classification}

For a finite Coxeter system $(W,S)$, let
\[
 M_W(q)=\bigl(q^{\ell(w^{-1}v)}\bigr)_{w,v\in W}.
\]
This is the equal-parameter Varchenko matrix of its real reflection
arrangement. A Smith form over a commutative ring is an equivalence
under invertible row and column operations to a diagonal matrix
whose entries form a divisibility chain. Existence over $\Q[q]$
does not imply existence over $\Z[q]$.

\begin{theorem}[Complete integral classification]\label{entry183}\label{orig324-1}\label{c324-cx:classification}
The matrix $M_W(q)$ has a Smith form over $\Z[q]$ if and only if
the Coxeter system is
\[
                  A_1^r\quad(r\ge0),\qquad\text{or}\qquad
                  I_2(m)\quad(m\ge3).
\]
Equivalently, its Coxeter diagram is edgeless or has at most two
vertices. If an irreducible component has rank at least three,
Smith form fails already over $\Z[q]_{(3,q-1)}$. If all components
have rank at most two, but the system is neither Boolean nor a
single irreducible dihedral system, Smith form fails over
$\Z[q]_{(p,q-1)}$ for any prime $p$ dividing a nontrivial dihedral
label $m$.
\end{theorem}

The theorem answers negatively the question in
\cite[Problem 5.1]{c324-CCM} asking whether every hyperplane
arrangement has an integral Smith form. It also settles the
type-$A$ integral existence problem recorded in the introduction
of \cite[p.~188]{c324-BJM}: the braid matrix on $n!$ chambers has an
integral Smith form exactly for $n\le3$. The positive dihedral
list is already \cite[Proposition 3.2]{c324-CCM}; an elementary proof
is included to make the classification independent of external
matrix computations. The full rational braid Smith problem is a
different question; see \cite[Section 7]{c156-Stanley}. The last
section addresses a precise range of that problem.

The main obstruction is an explicitly nonprincipal determinantal
ideal. For a matrix $A$, write $I_j(A)$ for the ideal generated
by its $j$-minors. A Smith form makes every such ideal principal.
The classification concerns the specified Coxeter system, not
merely its abstract group: the length function is part of the data.

\section{Integral summands and localization}

\begin{lemma}[Exchange and local inheritance]\label{entry184}\label{orig324-2}\label{c324-cx:inheritance}
Let $R$ be a commutative local domain. If square matrices $A,B$
have nonzero determinants and $A\oplus B$ has a Smith form over
$R$, then $A$ and $B$ have Smith forms over $R$.
\end{lemma}
\begin{proof}
We first recall a short module argument. If
$M=\bigoplus_{i=1}^tM_i$ and every $\End(M_i)$ is local, any
decomposition $M=N\oplus P$ partitions the displayed summands,
up to isomorphism. Induct on $t$. Let $i:M_1\to M$ and
$\pi:M\to M_1$ be the original inclusion and projection, and
let $e_N,e_P$ be the new projections. Since
\[
                    1=\pi e_Ni+\pi e_Pi,
\]
one term is a unit in the local ring $\End(M_1)$. Suppose it is
$a=\pi e_Ni$. The map $g=e_Nia^{-1}$ has image in $N$ and
$\pi g=1$. Its image is a graph over $M_1$, so
\[
 M=g(M_1)\oplus\bigoplus_{i>1}M_i,
 \qquad N=g(M_1)\oplus(N\cap\ker\pi).
\]
Quotienting by $g(M_1)$ reduces the assertion to $t-1$ summands.

Omit the unit entries of a Smith form for $A\oplus B$. Its
cokernel is a sum of $R/(d_i)$ with $d_i\mid d_{i+1}$ and every
$d_i$ a nonzero nonunit. The endomorphism ring $R/(d_i)$ is local.
Thus $\coker A$ and $\coker B$ are sums of complementary
subcollections of these cyclic modules. Each subcollection still
forms a divisibility chain.

To pass from modules to the original matrices, remove unit pivots
from $A$ until the remaining square matrix $A_0$ has all entries
in the maximal ideal $\mathfrak m$. Its size equals
\[
             \dim_{R/\mathfrak m}(\coker A_0/\mathfrak m\coker A_0),
\]
hence equals the number of its selected cyclic summands. Let $D$
be their diagonal presentation of this same size. Lift a cokernel
isomorphism to $U:R^s\to R^s$. Minimality makes $U$ invertible
modulo $\mathfrak m$, and hence invertible over $R$. It carries
$\im A_0$ onto $\im D$. Both matrices are injective, so their
columns are bases of these relation modules. Consequently
$UA_0=DV$ for an invertible $V$. Restoring the removed unit pivots
proves the assertion for $A$, and likewise for $B$.
\end{proof}

\begin{theorem}[Gated localization splitting]\label{entry185}\label{orig324-3}\label{c324-cx:gate}
Let $F$ be a face of a real hyperplane arrangement $\A$, with
support flat $X$. Give its hyperplanes independent symmetric
weights $a_H$. Over $\Z[a_H:H\in\A]$, the chamber matrix of
$\A$ is equivalent by unitriangular operations to a direct sum
having the chamber matrix of
$\A_X=\{H:X\subseteq H\}$ as one summand. The same statement
holds for a finite loopless oriented matroid and the restriction
to the zero set of a covector. In particular,
\[
                  M_W(q)\sim M_{W_J}(q)\oplus K_J(q)
                         \quad\text{over }\Z[q]
\]
for every standard parabolic subgroup $W_J$.
\end{theorem}
\begin{proof}
Order the chambers incident with $F$ first. Their signs outside
$\A_X$ are the fixed signs of $F$, and their signs on $\A_X$
range over all chambers of that localization. For any chamber
$T$, its gate $g_F(T)$ retains the signs of $T$ on $\A_X$ and
the signs of $F$ elsewhere. This is an incident chamber: perturb
a point of $F$ slightly toward a point of $T$. For any incident
chamber $C$,
\[
 \operatorname{Sep}(C,T)=\operatorname{Sep}(C,g_F(T))
                  \mathbin{\dot\cup}\operatorname{Sep}(g_F(T),T).
\]
The two sets use, respectively, hyperplanes in and outside $\A_X$.
Thus, if $A$ denotes the incident principal block, the full matrix
has the form
\[
 V=\begin{pmatrix}A&AC\\C^{\mathsf T}A&D\end{pmatrix},\qquad
 \begin{pmatrix}I&0\\-C^{\mathsf T}&I\end{pmatrix}
 V\begin{pmatrix}I&-C\\0&I\end{pmatrix}
       =A\oplus(D-C^{\mathsf T}AC).
\]
The column of $C$ indexed by $T$ has just one nonzero entry,
the monomial for $\operatorname{Sep}(g_F(T),T)$ in the row
indexed by $g_F(T)$. No division occurs.

For an oriented matroid the gate is the covector composition
$F\circ T$. It is a tope, and every restriction tope on $Z(F)$
is obtained this way: extend a covector representing that
restriction to a tope, then compose with $F$. The same separation
identity proves the assertion. For a Coxeter parabolic the identity
also follows directly from $v=x_vu_v$, with $x_v\in W_J$ and
$u_v$ its minimal coset representative:
$\ell(w^{-1}v)=\ell(w^{-1}x_v)+\ell(u_v)$ for $w\in W_J$.
\end{proof}

After equal-parameter specialization both blocks have nonzero
determinant, since the full matrix and $A$ equal the identity at
$q=0$. Lemma~\ref{c324-cx:inheritance} therefore shows that every
local obstruction for a localization or parabolic propagates
to the full arrangement.

\section{The second Smith layer in odd characteristic}

Let $\A$ be a central real arrangement of $h$ distinct
hyperplanes, with $N$ chambers. For a rank-two flat $X$, put
$m_X=|\{H:X\subseteq H\}|$.

\begin{theorem}[Rank-two formula]\label{entry186}\label{orig324-4}\label{c324-cx:second-layer}
Over $K[[q-1]]$, where $\operatorname{char}K\ne2$, let $c_j$
be the number of Smith exponents equal to $j$ for the
equal-parameter chamber matrix $M$. Then
\[
 c_0=1,\qquad c_1=h,\qquad
 c_2=\sum_{\rank X=2}
 \begin{cases}
 m_X-1,&m_X\ne0\text{ in }K,\\
 1,&m_X=0\text{ in }K.
 \end{cases}
\]
\end{theorem}
\begin{proof}
Orient the hyperplanes and let $s_i(C)\in\{1,-1\}$ be their
sign functions. For $I\subseteq[h]$, let $v_I$ have entries
$\prod_{i\in I}s_i(C)$, and set $z=(1-q)/(1+q)$. This is a
uniformizer at $q=1$. The exact sign expansion is
\begin{equation}\label{c324-cx:sign-expansion}
 M=\left(\frac{1+q}{2}\right)^h
                \sum_{I\subseteq[h]}z^{|I|}v_Iv_I^{\mathsf T}.
\end{equation}
The constant function and the $h$ single sign functions are
independent: crossing a generic point of $H_i$ in any linear
relation isolates twice its coefficient. Choose constant
coordinates sending these columns to the first $h+1$ coordinate
vectors. Let $Q$ be the remaining rows of the matrix of pair
columns $v_{\{i,j\}}$.

The expansion has one unit pivot, $h$ pivots of order one, and
a residual block with leading coefficient $QQ^{\mathsf T}$ in
order two. Indeed, its cross blocks start in order two; clearing
the unit pivot changes the residual block only in order four,
and clearing the order-one block changes it only in order three.
Thus $c_2=\rank(QQ^{\mathsf T})$.

A coefficient vector $a=(a_{ij})$ lies in $\ker Q$ exactly when
$F(C)=\sum_{i<j}a_{ij}s_i(C)s_j(C)$ is a linear combination of
the constant and the single sign functions. Centrality makes
$F$ even under $C\mapsto-C$, so independence of the odd single
sign functions makes $F$ constant. Its jump across $H_i$ is
\[
                       2s_i\sum_{j\ne i}a_{ij}s_j.
\]
On $H_i$, group the restrictions of the other hyperplanes by
their common rank-two flat. Distinct restricted sign functions
are independent by the same wall-crossing argument.

For one flat $X$, orient its pencil of normals in a common open
half-plane and order their angles. The zero-jump equations are
\[
                 \sum_{j>i}a_{ij}-\sum_{j<i}a_{ji}=0.
\]
These are the incidence equations of $K_{m_X}$. Changing from
the original orientations merely changes signs of pair
coordinates. Every pair belongs to one flat, so these changes
are independent between flats and preserve the pair Gram form.
Let $B=\bigoplus_X B_X$, where $B_X$ is an oriented incidence
matrix of $K_{m_X}$ with one row deleted. The preceding argument,
and connectivity of the chamber adjacency graph for the converse,
give $\ker Q=\ker B$.

Each $B_X$ is surjective over any field, since a spanning tree
has a unimodular reduced incidence matrix. Hence $Q=TB$ with
$T$ injective, and
\[
 \rank(QQ^{\mathsf T})=\rank(BB^{\mathsf T}),\qquad
 B_XB_X^{\mathsf T}=m_XI_{m_X-1}-J_{m_X-1}.
\]
The last matrix has determinant $m_X^{m_X-2}$ when $m_X\ne0$;
when $m_X=0$ it is $-J$ and has rank one. Summing gives the claim.
\end{proof}

This proof uses no integral basis theorem for the chamber-function
algebra. The relevant degeneration is the elementary loss of
rank of a complete-graph Laplacian.

\section{From a modular rank loss to a nonprincipal ideal}

\begin{lemma}[Arithmetic gap]\label{entry187}\label{orig324-5}\label{c324-cx:gap}
Suppose $M\in\Z[q]^{N\times N}$ has determinant a product of
monic cyclotomic polynomials, up to sign. Fix an odd prime $p$
and a minor size $j$. Suppose the rational gcd of the $j$-minors
has $(q-1)$-order $a$ and has no factor $\Phi_{p^r}$ for $r\ge1$.
If every $j$-minor reduced modulo $p$ has $(q-1)$-order at least
$a+1$, then $I_j(M)\Z[q]_{(p,q-1)}$ is nonprincipal.
\end{lemma}
\begin{proof}
The integral gcd $g$ divides $\det M$ by Laplace expansion, so
it is primitive and cyclotomic. The only cyclotomic polynomials
vanishing at $q=1$ in characteristic $p$ are $q-1$ and the
$\Phi_{p^r}$. Thus the reduction of $g$ has order exactly $a$
at $q=1$. A principal ideal in the local UFD would be generated
by this gcd up to a unit. Expressing it as a combination of the
minors, and reducing modulo $p$, contradicts the asserted order
gap: every denominator outside $(p,q-1)$ stays a local unit.
\end{proof}

\begin{theorem}[A general second-layer obstruction]\label{entry188}\label{orig324-6}\label{c324-cx:criterion}
For a central real arrangement define
\[
 b_2=\sum_{\rank X=2}(m_X-1),\qquad
 s_p=\sum_{\substack{\rank X=2\\p\mid m_X}}(m_X-2).
\]
If $s_p>0$, set $j=h+b_2-s_p+2$. If
\[
                        v_{\Phi_p}(\det M)\le N-j,
\]
then $I_j(M)$ is nonprincipal over $\Z[q]_{(p,q-1)}$.
\end{theorem}
\begin{proof}
Put $u=b_2-s_p$. The first three exponent counts in
characteristic zero are $(1,h,b_2)$ and in characteristic $p$
are $(1,h,u)$. The sum of the first $j=1+h+u+1$ rational
exponents is $a=h+2u+2$, whereas in characteristic $p$ it is at
least $a+1$. These sums are the orders of the corresponding
determinantal gcds over the two DVRs.

Varchenko's determinant formula \cite{c156-Varchenko} is a product
of factors $1-q^{2m(Y)}$ with nonnegative multiplicities.
For odd $p$, the factors contributing to $\Phi_{p^r}$ form a
subset of those contributing to $\Phi_p$. Hence
$v_{\Phi_{p^r}}(\det M)\le N-j$ for every $r\ge1$. At an
irreducible factor $f$ the rational rank is at least
$N-v_f(\det M)$, since each positive Smith exponent contributes
at least one to the determinant valuation. Thus each such rank
is at least $j$, excluding $\Phi_{p^r}$ from the gcd of the
$j$-minors. Apply Lemma~\ref{c324-cx:gap}.
\end{proof}

\begin{corollary}[Essential real arrangements of rank three]\label{entry189}\label{orig324-7}
\label{c324-cx:rank-three-general}
Suppose an odd prime $p$ divides some rank-two multiplicity of
an essential central real arrangement of rank three. The ideal
$I_{h+b_2-s_p+2}(M)$ is nonprincipal at $(p,q-1)$ if either
$p\nmid h$, or $p\mid h$ and $s_p\le h-3$.
\end{corollary}
\begin{proof}
The characteristic polynomial is
$t^3-ht^2+b_2t-(b_2-h+1)$. The chamber formula and the beta
invariant at the origin give
\[
 N=2b_2+2,\qquad \beta=b_2-2h+3.
\]
Each rank-two flat contributes
$(1-q^{2m_X})^{2(m_X-2)}$ to the Varchenko determinant, and the
origin contributes $(1-q^{2h})^\beta$. Therefore
\[
 v_{\Phi_p}(\det M)=2s_p+\beta\,\mathbf1_{p\mid h}.
\]
The criterion is $b_2-h-s_p-\beta\mathbf1_{p\mid h}\ge0$,
which is $s_p\le h-3$ when $p\mid h$.

If $p\nmid h$, let $A$ be the real incidence matrix of
hyperplanes against rank-two flats. Every pair of hyperplanes
has one such intersection, so
\[
 AA^{\mathsf T}=J+\diag(r_1-1,\ldots,r_h-1),
\]
where $r_i$ counts flats in the $i$th hyperplane. Essentiality
implies $r_i\ge2$; otherwise every hyperplane contains the same
line. The displayed matrix is positive definite. Consequently
the number of rank-two flats is at least $h$, and
\[
 b_2-s_p=\sum_{p\nmid m_X}(m_X-1)+\sum_{p\mid m_X}1\ge h.
\]
This proves the remaining case. The characteristic-polynomial
and chamber identities used here are the standard arrangement
identities, as presented for example in \cite{c156-AM}.
\end{proof}

\section{The three rank-three reflection systems}

\begin{theorem}\label{entry190}\label{orig324-8}\label{c324-cx:rank-three}
The ideals $I_{15}(M_{A_3})$, $I_{30}(M_{B_3})$, and
$I_{66}(M_{H_3})$ are nonprincipal over $\Z[q]_{(3,q-1)}$.
\end{theorem}

The incidence data needed for the proof are
\[
\begin{array}{c|rr|rrrr|rr}
W&h&|W|&\#m_X=2&\#m_X=3&\#m_X=4&\#m_X=5&b_2&s_3\\\hline
A_3&6&24&3&4&0&0&11&4\\
B_3&9&48&6&4&3&0&23&4\\
H_3&15&120&15&10&0&6&59&10
\end{array}
\]
These counts need no flat enumeration. A fundamental spherical
Coxeter triangle has vertex labels $(2,3,3)$, $(2,3,4)$, or
$(2,3,5)$. A vertex of label $r$ lies in $2r$ triangles. Each
occurrence of that label therefore gives $|W|/(2r)$ rays, or
$|W|/(4r)$ unoriented intersection lines. This gives the table;
$h=6,9,15$ also follows from
$\sum_X\binom{m_X}{2}=\binom h2$.

Corollary~\ref{c324-cx:rank-three-general} proves the assertions for
$B_3$ and $H_3$, since $4\le9-3$ and $10\le15-3$.
For $A_3$, the second-layer counts are $(1,6,11)$ over $\Q$
and $(1,6,7)$ over $\F_3$. Thus the rational order of the
$15$-minor gcd is $22$, while every reduced $15$-minor has
order at least $23$. It remains to exclude a collapsing
nonendpoint cyclotomic factor.

\begin{lemma}[The cube-root rank from small Fourier blocks]\label{entry191}\label{orig324-9}
\label{c324-cx:fourier}
If $\zeta^2+\zeta+1=0$, then
$\rank_{\Q(\zeta)}M_{A_3}(\zeta)=17$.
\end{lemma}
\begin{proof}
The matrix is regular multiplication, up to a harmless transpose
or inversion of group indices, by
$\Theta=\sum_{w\in S_4}\zeta^{\operatorname{inv}(w)}w$.
Use the five usual irreducible representations of $S_4$:
the trivial and sign representations, the standard representation
$W$, its sign twist, and the two-dimensional representation $U$.
For $W$ use the basis $e_1-e_4,e_2-e_4,e_3-e_4$ in the
permutation representation. For $U$ use the standard quotient
of the action on the three perfect matchings
$12|34,13|24,14|23$, in the basis $e_1-e_3,e_2-e_3$.
Direct summation of the 24 permutations, reducing by
$\zeta^2=-1-\zeta$, gives
\[
\begin{aligned}
 \Theta_{\mathrm{triv}}&=0,&\Theta_{\sgn}&=-6,\\
 \Theta_W&=(1+2\zeta)
 \begin{pmatrix}0&0&0\\0&1&-1\\0&-1&1\end{pmatrix},&
 \Theta_U&=\begin{pmatrix}-3&-3\\3&9\end{pmatrix},
\end{aligned}
\]
and
\[
 \Theta_{\sgn\otimes W}=
 \begin{pmatrix}
 -4-8\zeta&-6-6\zeta&-4-2\zeta\\
 -2-4\zeta&3&1-4\zeta\\
 2+4\zeta&3&5+4\zeta
 \end{pmatrix}.
\]
The last two full-rank determinants are $-18$ and $216$.
The standard block has rank one. The irreducibles occur in the
regular representation with multiplicities $1,1,3,2,3$,
respectively; their squared dimensions sum to $24$. The regular
rank is therefore
\[
                      0+1+3\cdot1+2\cdot2+3\cdot3=17.
\]
The displayed block definitions and sums also provide a small
exact certificate independent of a chosen large minor.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{c324-cx:rank-three}]
For $A_3$ the determinant is
\[
              (1-q^2)^{36}(1-q^6)^8(1-q^{12})^2.
\]
At $(3,q-1)$ its only possible nonunit irreducible factors are
$q-1$ and $\Phi_3$. Lemma~\ref{c324-cx:fourier} excludes $\Phi_3$
from the $15$-minor gcd, because the rank there is $17$.
The order gap $22<23$ and Lemma~\ref{c324-cx:gap} finish the proof.
\end{proof}

\section{The positive cases and the reducible obstruction}

Write $E=1-q^2$ and $T_m=1+q^2+\cdots+q^{2m-2}$.

\begin{proposition}[The dihedral list, cf.\ \cite{c324-CCM}]\label{entry192}\label{orig324-10}
\label{c324-cx:dihedral}
For $m\ge2$, the integral Smith form of $M_{I_2(m)}$ is
\[
                 1,\qquad E^{[m]},\qquad E^2,\qquad
                 (E^2T_m)^{[m-2]},
\]
where brackets denote multiplicity. The rank-one form is
$\diag(1,E)$.
\end{proposition}
\begin{proof}
Index the $2m$ chambers cyclically by $0,\ldots,2m-1$, so
\[
                   V_{ij}=q^{\min(|i-j|,2m-|i-j|)}.
\]
Let $P$ be unit
lower bidiagonal with $P_{i,i-1}=-q$. In the order
$0,A,m,B$, where $A=(1,\ldots,m-1)$ and
$B=(m+1,\ldots,2m-1)$, direct subtraction gives
\[
 PVP^{\mathsf T}=
 \begin{pmatrix}
 1&0&0&Ev^{\mathsf T}\\
 0&EI&0&-Eq^mI\\
 0&0&E&0\\
 Ev&-Eq^mI&0&EI
 \end{pmatrix},\qquad v=(q^{m-1},q^{m-2},\ldots,q)^{\mathsf T}.
\]
Clear the first pivot, and then the off-diagonal $A,B$ blocks
with multipliers $q^m$. All operations are integral. The result is
\[
               1\oplus EI_m\oplus E^2L,
               \qquad L=T_mI_{m-1}-vv^{\mathsf T}.
\]
Reverse the last coordinates, so $v=(q,q^2,\ldots,q^{m-1})^{\mathsf T}$.
Let $U$ have diagonal one and first-column entries
$U_{i1}=-q^{i-1}$ for $i>1$, with all other off-diagonal entries
zero. Then $Uv=qe_1$ and $v^{\mathsf T}U^{-1}e_1=(T_m-1)/q$;
the latter notation is a polynomial identity. Hence
\[
 ULU^{-1}=
 \begin{pmatrix}
 1&-q^3&-q^4&\cdots&-q^m\\
 0&T_m&0&\cdots&0\\
 \vdots&0&T_m&\ddots&\vdots\\
 0&\cdots&0&\cdots&T_m
 \end{pmatrix}.
\]
Clear the first row. For $m=2$ this block is just $(1)$.
The resulting list is already a divisibility chain. The rank-one
calculation is the single unit pivot in
$\left(\begin{smallmatrix}1&q\\q&1\end{smallmatrix}\right)$.
\end{proof}

\begin{proposition}\label{entry193}\label{orig324-11}\label{c324-cx:product}
For $m\ge3$ and every prime $p\mid m$, the chamber matrix of
$A_1\times I_2(m)$ has no Smith form over $\Z[q]_{(p,q-1)}$.
\end{proposition}
\begin{proof}
Chamber matrices of direct products are Kronecker products.
Tensoring the integral rank-one and dihedral equivalences gives
a diagonal matrix with the direct summand
$D=\diag(E^3,E^2T_m)$. Both $E$ and $T_m$ lie in
$(p,q-1)$, since $T_m(1)=m$. Their gcd in $\Z[q]$ is one:
neither $q-1$ nor $q+1$ divides $T_m$. The ideal $(E,T_m)$
is therefore proper with unit gcd in the local UFD, so is
nonprincipal. Consequently $I_1(D)=E^2(E,T_m)$ is
nonprincipal. Lemma~\ref{c324-cx:inheritance} rules out a Smith
form of the full matrix.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{c324-cx:classification}]
The Boolean form is the tensor product of $r$ rank-one forms:
its entries are $E^j$ with multiplicity $\binom rj$, a
divisibility chain. Proposition~\ref{c324-cx:dihedral} supplies the
other positive cases.

Every connected finite Coxeter diagram with at least three
vertices has a connected three-vertex subdiagram. The finite
connected rank-three diagrams are $A_3,B_3,H_3$. Apply
Theorem~\ref{c324-cx:rank-three}, then the parabolic splitting and
local inheritance. If all irreducible components have rank at
most two, any remaining non-Boolean case has a component
$I_2(m)$, $m\ge3$, and another nontrivial component. Choosing
one simple generator from the latter gives a parabolic
$A_1\times I_2(m)$. Proposition~\ref{c324-cx:product} applies.
\end{proof}

\begin{corollary}\label{entry194}\label{orig324-12}\label{c324-cx:nonreflection}
A real arrangement with a localization of type $A_3,B_3$, or
$H_3$ has no integral equal-parameter Smith form, already at
$(3,q-1)$. A localization of type $A_1\times I_2(m)$ likewise
precludes Smith form at $(p,q-1)$ for every prime $p\mid m$.
\end{corollary}

\section{A separate rational theorem before the second active size}
\label{c324-cx:first-active-section}

Put $B_n=M_{A_{n-1}}$, and let $d\ge3$. Define the first two
active sizes
\[
 k=\min\{r\ge2:d\mid r(r-1)\},\qquad
 N=\min\{r>k:d\mid r(r-1)\}.
\]
If $t_{n,d,j}$ counts the rational Smith entries of $B_n$
having $\Phi_d$-valuation exactly $j$, write
$M_{n,d}(x)=\sum_jt_{n,d,j}x^j$. We set $B_0=B_1=(1)$.
The following theorem concerns every Smith layer in the range
$n<N$, and does not assert a complete formula beyond that range.

\begin{theorem}[Complete first-active spectrum]\label{entry195}\label{orig324-13}\label{c324-cx:first-active}
For $0\le n<N$,
\begin{equation}\label{c324-cx:first-active-formula}
 M_{n,d}(x)=n!\sum_{s=0}^{\lfloor n/k\rfloor}
       \binom{n-(k-1)s}{s}
       \left(\frac{x-1}{k(k-1)}\right)^s.
\end{equation}
In particular, the largest $\Phi_d$-valuation is $\lfloor n/k\rfloor$.
If $n=sk+r$ with $0\le r<k$, the deepest multiplicity is
\[
                  \frac{n!}{[k(k-1)]^s}\binom{s+r}{s}.
\]
\end{theorem}

We give an equivariant proof with the external geometric input
stated precisely. Choose a primitive $d$th root $\zeta$, put
$\pi=q-\zeta$, and work over $\mathcal O=\C[[\pi]]$.
Separable base change identifies the rational $\Phi_d$-exponents
with the $\pi$-exponents. On $V_n=\mathcal O[S_n]$ define
\[
 F^j_n=
 \bigl(\{v\in V_n:B_nv\in\pi^jV_n\}+\pi V_n\bigr)/\pi V_n,
 \qquad \mathcal G_{n,d,j}=F^j_n/F^{j+1}_n.
\]
Their dimensions are $t_{n,d,j}$. Let
$\mathsf M_{n,d}(x)=\sum_j[\mathcal G_{n,d,j}]x^j$
in the representation ring of $S_n$. In the completed graded
induction ring the product is
$[U]\star[V]=[\Ind_{S_a\times S_b}^{S_{a+b}}(U\boxtimes V)]$.

\begin{proposition}[The precise Denham input]\label{entry196}\label{orig324-14}\label{c324-cx:denham-input}
There are alternating comparison-map polynomials
$\boldsymbol\chi_{n,d}(x)$ in the representation ring of $S_n$
such that
\begin{equation}\label{c324-cx:denham-transform}
 \left(\sum_{n\ge0}\mathsf M_{n,d}(x)\right)^{\star-1}
                =\sum_{n\ge0}(-1)^n\boldsymbol\chi_{n,d}(x).
\end{equation}
Here $\boldsymbol\chi_{0,d}=\mathbf1_0$,
$\boldsymbol\chi_{1,d}=\mathbf1_1$. For $2\le n<N$, the
polynomial vanishes unless $n=k$, and
\[
 \boldsymbol\chi_{k,d}(x)=(-1)^{k-1}(x-1)[K],
 \qquad K=\ker B_k(\zeta),\qquad \dim K=(k-2)!.
\]
The geometric input is the split localized cokernel complex in
the proof of \cite[Lemma 3.10(1), p.~238]{c156-Denham}, together with
its equivariant cellular comparison maps
\cite[Proposition 3.2]{c156-Denham}. Mere exactness of a torsion
complex is not being used to infer cancellation of its individual
Smith multiplicities.
\end{proposition}
\begin{proof}
Denham constructs injective comparison maps between the two
Salvetti complexes. After tensoring the global $S_n$-action by
the sign character, a face orbit of block composition
$(a_1,\ldots,a_r)$ has comparison map induced from
$B_{a_1}\otimes\cdots\otimes B_{a_r}$. The alternating sum
over compositions, with sign $(-1)^{n-r}$, is
$\boldsymbol\chi_{n,d}$. Multiplying by $(-1)^n$ turns the
composition sign into $(-1)^r$, precisely the expansion of
the inverse in \eqref{c324-cx:denham-transform}. This is the
equivariant form of \cite[Lemma 3.7]{c156-Denham}.

To justify the Smith calculus in this assertion, decompose a
free $\mathcal O[G]$-module into its complex irreducible
representations tensored with free $\mathcal O$-multiplicity
modules. An equivariant map acts on the latter modules; their
ordinary Smith forms give an equivariant decomposition.
Induction preserves these layers, and tensor products add
their exponents. Thus the composition identity holds for
representation classes, not only dimensions.

When $\zeta^{n(n-1)}\ne1$, Denham's proof gives a split exact
localized cokernel complex. Its $\mathcal O$-linear splittings
can be averaged over $S_n$, since $n!$ is invertible in
$\mathcal O$. They are then $S_n$-equivariant. Each positive
Smith-multiplicity functor is additive on these split sums,
so the alternating class vanishes in every positive degree.
The degree-zero class follows from the Euler identity for the
free comparison complexes. This proves
$\boldsymbol\chi_{n,d}=0$ for $n\ne k$ in the stated range.

At $n=k$ every proper localization is a unit. The top comparison
map has kernel $K$ and only simple positive exponents, by
\cite[Lemma 3.10(2)]{c156-Denham}. Its beta invariant is $(k-2)!$.
The constant classes cancel at $x=1$, leaving
$(-1)^{k-1}(x-1)[K]$. These assertions use exactly the published
split-complex and first-active inputs; the subsequent formal
inversion is independent of further topology.
\end{proof}

The first-active kernel itself has the established character
formula \cite[Theorem 3.3]{c324-HS}, also recalled in
\cite[Theorem 1.3]{c156-Denham}:
\[
 [K]=[\Ind_{C_{k-1}}^{S_k}\zeta^k]
       -[\Ind_{C_k}^{S_k}\zeta^{k-1}].
\]
Here a displayed root of unity specifies the character of the
corresponding cyclic generator. The difference is the class of
the actual kernel; no assertion of a literal difference of
vector spaces is intended.

\begin{theorem}[All first-active representation layers]\label{entry197}\label{orig324-15}
\label{c324-cx:equivariant}
For $n<N$, set
$T_{n,k,s}=\Ind_{(S_k)^s}^{S_n}K^{\boxtimes s}$, with the
remaining $n-ks$ letters fixed individually, and set
$T_{n,k,0}=\C[S_n]$. Then
\[
 \mathsf M_{n,d}(x)=
 \sum_{s=0}^{\lfloor n/k\rfloor}
 \binom{n-(k-1)s}{s}(x-1)^s[T_{n,k,s}].
\]
Equivalently,
\[
 [\mathcal G_{n,d,j}]=
 \sum_{s=j}^{\lfloor n/k\rfloor}
 (-1)^{s-j}\binom sj\binom{n-(k-1)s}{s}[T_{n,k,s}].
\]
\end{theorem}
\begin{proof}
Proposition~\ref{c324-cx:denham-input} gives, modulo graded degree
at least $N$,
\[
 \sum_n\mathsf M_{n,d}(x)
   =\bigl(\mathbf1_0-\mathbf1_1-(x-1)[K]\bigr)^{\star-1}.
\]
Expand the inverse geometrically. A term of degree $n$ with
$s$ degree-$k$ factors has $n-(k-1)s$ factors in all, and their
positions can be chosen in $\binom{n-(k-1)s}{s}$ ways.
The remaining factors are singleton trivial modules, so their
induction product is $T_{n,k,s}$. Expanding $(x-1)^s$ gives
the layer formula. Taking dimensions, using
$\dim T_{n,k,s}=n!/[k(k-1)]^s$, proves
\eqref{c324-cx:first-active-formula}. Only the last summand
contributes to the highest power, proving its asserted positive
multiplicity and the height statement.
\end{proof}

\begin{remark}[Relation to the published first-active result]
Denham's Lemma 3.11 records that the spectrum is linear for
$k\le n<\min(N,2k)$. The full polynomial above is obtained by
retaining every coefficient in his same inverse transform,
including $2k\le n<N$ when that interval is nonempty. The
displayed inverse denominator in that lemma has a sign typo:
the coefficient is $-(x-1)y^k/[k(k-1)]$, as follows from
Lemmas 3.7 and 3.10 and also from
$M_{k,d}=k!+(x-1)(k-2)!$. The known linearity conclusion is
unaffected. We make no claim here about an all-size braid spectrum.
\end{remark}

\subsection{The pairwise-meet-zero height proposal}

Denham and Hanlon's \cite[Conjecture 3.3]{c324-DH} proposes that
the height is the maximum sum of the heights of proper
localizations indexed by flats with pairwise meet zero, with
one added when the top flat is active. The meet is taken in
the intersection lattice ordered by reverse inclusion.

\begin{corollary}[An infinite counterfamily]\label{entry198}\label{orig324-16}\label{c324-cx:height-counterfamily}
Let $k=p^a\ge4$ be a prime power, $d=k(k-1)$, and $n=2k-1$.
Then the actual $\Phi_d$-height of $B_n$ is one, while the
recursion of \cite[Conjecture 3.3]{c324-DH} gives at least two.
\end{corollary}
\begin{proof}
The first active size is $k$, since $r(r-1)<k(k-1)$ for
$2\le r<k$. There is no second active size through $2k$.
Indeed, write $r=k+s$, $1\le s\le k$. The condition
$k\mid r(r-1)$ and the prime-power property imply $s=1$ or
$s=k$, since consecutive integers are coprime. In either case
$r(r-1)\equiv2\pmod{k-1}$, which is nonzero for $k\ge4$.
Thus $N>2k$, and Theorem~\ref{c324-cx:first-active} gives height one
at $n=2k-1$.

Choose two $k$-subsets of $[2k-1]$ meeting in one letter. Their
one-block partition flats are proper, each localization has
height one, and their meet is the discrete partition: the
common refinement has only singleton blocks. The proposed
maximum is therefore at least two. The top is inactive, so
the additional top term cannot remove the discrepancy.
\end{proof}

For example $k=4,d=12,n=7$ gives
$M_{7,12}=3360+1680x$, whereas
$M_{8,12}=23800+16240x+280x^2$. The failure of the separate
generalized Hanlon--Stanley kernel proposal at $n=8,k=4,d=12$
was already observed by Denham \cite[p.~229]{c156-Denham}; it
should not be confused with the pairwise-meet-zero height
counterfamily just described.

\endgroup

\part{Graphical Smith obstructions}\label{book158}
\begingroup
\let\Z\undefined
\newcommand{\Z}{\mathbb Z}
\let\A\undefined
\newcommand{\A}{\mathcal A}
\let\rank\undefined
\newcommand{\rank}{\operatorname{rank}}
\let\Height\undefined
\newcommand{\Height}{\operatorname{Height}}
\let\Max\undefined
\newcommand{\Max}{\operatorname{Max}}

\section{Definitions and preliminary results}

For a real arrangement $\A$, its equal-parameter Varchenko matrix is
\[
 V_\A(q)_{C,D}=q^{|\operatorname{Sep}(C,D)|},
\]
where $C,D$ range over chambers. An \emph{integral Smith form} means
equivalence over $\Z[q]$ to a diagonal matrix whose entries form a
divisibility chain. Set $E=1-q^2$ and
$T_m=1+q^2+\cdots+q^{2m-2}$.

The following ingredients are proved in the classification
Part~\ref{book324}; the local and geometric assertions are recalled in detail
to specify the transfer used below.

\begin{lemma}[Localization transfer]\label{entry199}\label{orig158-1}\label{c158-gr:transfer}
Let $X$ be a flat of a real arrangement $\A$, and put
$\A_X=\{H\in\A:X\subseteq H\}$. There is an integral equivalence
\[
                 V_\A(q)\sim V_{\A_X}(q)\oplus K(q).
\]
For every local domain $R$, if a square matrix $A\oplus B$ with
nonzero determinant has a Smith form over $R$, then both $A$ and $B$
have Smith forms over $R$. Thus a local obstruction for $\A_X$
is an obstruction for $\A$.
\end{lemma}
\begin{proof}
Choose a face $F$ with support $X$ and put its incident chambers first.
For a chamber $D$, the chamber $g_F(D)$ has the signs of $D$ on
$\A_X$ and those of $F$ elsewhere. This sign vector is realized by
perturbing a relative-interior point of $F$ toward a point of $D$.
For an incident chamber $C$, the separating sets split disjointly as
\[
 \operatorname{Sep}(C,D)=
 \operatorname{Sep}(C,g_F(D))\sqcup
 \operatorname{Sep}(g_F(D),D).
\]
Consequently, with $A=V_{\A_X}$, the full matrix has block form
\[
 \begin{pmatrix}A&AC\\ C^{\mathsf T}A&D\end{pmatrix}
 \sim A\oplus(D-C^{\mathsf T}AC)
\]
by unitriangular operations. Each column of $C$ has a single nonzero
entry, a power of $q$. No division is used. All blocks have nonzero
determinant because at $q=0$ the full and localized chamber matrices
are identity matrices.

For the algebraic assertion, the cokernel of a Smith matrix over a
local ring is a finite sum of modules $R/(d_i)$ with the $d_i$ in a
divisibility chain. Each nonzero summand has local endomorphism ring.
The elementary exchange argument shows that any direct summand of
this sum is isomorphic to a subcollection of these cyclic summands.
Indeed, for $M=M_1\oplus\cdots\oplus M_t=N\oplus P$, inclusion
$i:M_1\to M$ and projection $\pi:M\to M_1$ give
$1=\pi e_Ni+\pi e_Pi$. One term is a unit in
$\operatorname{End}(M_1)$; say $a=\pi e_Ni$ is a unit. Then
$g=e_Nia^{-1}$ has image in $N$ and $\pi g=1$, so
\[
 M=g(M_1)\oplus\ker\pi,
 \qquad N=g(M_1)\oplus(N\cap\ker\pi).
\]
Quotienting by $g(M_1)$ reduces the assertion by induction.

Apply this to $\operatorname{coker}A$ and $\operatorname{coker}B$.
After removing unit pivots, a matrix presentation is minimal over the
local ring. Lift a cokernel isomorphism to the corresponding diagonal
presentation. The lift is invertible modulo the maximal ideal and
hence invertible over $R$. It carries one relation module to the
other. The matrices are injective, so their columns are bases of
these relation modules, and a second invertible change of basis
gives matrix equivalence. Restoring the unit pivots proves the claim.
This is the proof chain of Part~\ref{book324}.
\end{proof}

\begin{proposition}[The small obstructions]\label{entry200}\label{orig158-2}\label{c158-gr:small}
Over $R=\Z[q]_{(3,q-1)}$, the following graphical arrangements
have no Smith form:
\[
 K_3\sqcup K_2,\qquad
 \text{the paw},\qquad
 K_4-e,\qquad K_4.
\]
The paw and $K_3\sqcup K_2$ have the same arrangement type
$A_2\times A_1$.
\end{proposition}
\begin{proof}
The dihedral Smith form from \cite[Proposition 3.2]{c324-CCM}, also
proved by integral operations in Part~\ref{book324},
is
\[
 1,\quad E^{[m]},\quad E^2,\quad (E^2T_m)^{[m-2]}.
\]
The rank-one form is $\operatorname{diag}(1,E)$. Their tensor
product for $m=3$ contains the direct summand
$\operatorname{diag}(E^3,E^2T_3)$. Both $E$ and $T_3$ lie in
$(3,q-1)$ and their polynomial gcd is one. Hence the proper ideal
$E^2(E,T_3)$ is nonprincipal in the local UFD $R$.
Lemma~\ref{c158-gr:transfer} excludes a Smith form. The pendant edge
of the paw is a coloop: its defining linear form is independent
of the two-dimensional span of the triangle forms. Thus the same
product calculation applies to the paw.

For completeness, the other two cases use the following calculations. For a central arrangement with $h$
hyperplanes, let $m_X$ be the multiplicity of a rank-two flat,
$b_2=\sum_X(m_X-1)$, and $s_3=\sum_{3\mid m_X}(m_X-2)$.
The first three Smith-exponent counts at $q=1$ are
$(1,h,b_2)$ over $\Q$ and $(1,h,b_2-s_3)$ over $\F_3$
Part~\ref{book324}. The calculation comes from
the exact sign expansion
\[
 V_\A=\left(\frac{1+q}{2}\right)^h
     \sum_{I\subseteq[h]}
     \left(\frac{1-q}{1+q}\right)^{|I|}v_Iv_I^{\mathsf T};
\]
after the constant and single-sign columns are removed, the pair
columns have the same kernel as reduced incidence matrices of
the complete graphs on the hyperplanes through each rank-two
flat. Their Gram blocks are $m_XI-J$, of rank $m_X-1$ except
when $3\mid m_X$, when their rank is one.

For the diamond there are two multiplicity-three flats and four
multiplicity-two flats. Thus $(h,b_2,s_3,N)=(5,8,2,18)$.
The rational order of the gcd of the $13$-minors is $19$,
whereas every such minor modulo $3$ has order at least $20$.
The Varchenko determinant has $\Phi_3$-valuation $4$ and no
$\Phi_{3^a}$ factor with $a>1$, so its rank at $\Phi_3$ is
at least $18-4=14$. Thus no cyclotomic factor which collapses
to $q-1$ modulo $3$, other than $q-1$ itself, divides the
$13$-minor gcd. If that determinantal ideal were principal
over $R$, its generator would be its gcd, up to a local unit;
reduction modulo $3$ would contradict the order gap.
This is also the $p=3$, $h=5$ instance of
Part~\ref{book324}.

For $K_4=A_3$, the corresponding data are $(6,11,4,24)$.
The rational $15$-minor order is $22$, compared with at least
$23$ modulo $3$. Its determinant is
\[
                  E^{36}(1-q^6)^8(1-q^{12})^2.
\]
The additional rank calculation at a primitive cube root $\zeta$
is $\rank V_{K_4}(\zeta)=17$
Part~\ref{book324}. It follows by evaluating
$\sum_{w\in S_4}\zeta^{\operatorname{inv}(w)}w$ in the five
irreducible representations: their dimensions are $1,1,3,2,3$,
and the corresponding block ranks are $0,1,1,2,3$. Weighting
by the regular multiplicities gives $0+1+3+4+9=17$.
Therefore $\Phi_3$ does not divide the $15$-minor gcd, and the
same order-gap argument applies.
\end{proof}

\section{The graphical classification in the presence of triangles}

Throughout this section $G=(V,E_G)$ is a finite simple graph and
\[
          \A_G=\{x_u=x_v:\{u,v\}\in E_G\}\subseteq\mathbb R^V.
\]
Isolated vertices only add a common linear factor to the ambient
space and do not change the chamber matrix.

\begin{lemma}[Connected partitions, with induced closure]\label{entry201}\label{orig158-3}
\label{c158-gr:flat}
Let $\mathcal P$ be a partition of $V$ such that each nonsingleton
block induces a connected subgraph. Define
\[
 X_{\mathcal P}=\{x:x_u=x_v\text{ whenever }u,v
                         \text{ lie in one block of }\mathcal P\}.
\]
This is a flat of $\A_G$, of codimension
$\sum_{B\in\mathcal P}(|B|-1)$. Its localization consists
\emph{exactly} of the edges whose endpoints lie in the same block.
\end{lemma}
\begin{proof}
A spanning tree in each block imposes precisely the equalities
defining $X_{\mathcal P}$, so it is an intersection of hyperplanes
of $\A_G$. Assigning distinct coordinate values to different
blocks shows that no edge between two blocks contains the flat.
Every edge within a block does contain it. The independent
spanning-tree equalities also give the codimension.
\end{proof}

\begin{theorem}[Triangle obstruction]\label{entry202}\label{orig158-4}\label{c158-gr:triangle}
If $G$ contains a triangle, the following are equivalent:
\begin{enumerate}
\item $V_{\A_G}(q)$ has a Smith form over $\Z[q]$;
\item $V_{\A_G}(q)$ has a Smith form over $\Z[q]_{(3,q-1)}$;
\item the edges of $G$ are exactly the three edges of that triangle.
\end{enumerate}
In particular, every other graph containing a triangle fails
already at the single arithmetic point $(3,q-1)$.
\end{theorem}
\begin{proof}
Fix a triangle $T$ and an additional edge $e$.
If $e$ is disjoint from $T$, use the partition with $T$ and
the endpoints of $e$ as separate nonsingleton blocks.
Lemma~\ref{c158-gr:flat} gives a rank-three localization
$K_3\sqcup K_2$. Edges joining the two blocks are excluded
by this flat, whether or not they occur in $G$.

Otherwise $e$ joins a vertex of $T$ to a vertex $v$ outside $T$.
Use $T\cup\{v\}$ as a single block and all other vertices
as singletons. The localization is the \emph{induced} graph
on those four vertices. According as $v$ has one, two, or
three neighbors in $T$, it is a paw, diamond, or $K_4$.
All are rank-three obstructions by Proposition~\ref{c158-gr:small}.
Lemma~\ref{c158-gr:transfer} proves that (2) implies (3).

If (3) holds, the arrangement is $I_2(3)$, with Smith form
\[
                     1,E,E,E,E^2,E^2T_3.
\]
This proves (3)$\Rightarrow$(1), and localization of an integral
equivalence proves (1)$\Rightarrow$(2).
\end{proof}

\begin{corollary}[Complete answer for chordal graphs]\label{entry203}\label{orig158-5}
\label{c158-gr:chordal}
For a finite simple chordal graph $G$, an integral Smith form
exists if and only if $G$ is a forest or is a single triangle
with isolated vertices. For a forest with $e$ edges the Smith
entries are $E^j$ with multiplicity $\binom ej$.
\end{corollary}
\begin{proof}
A forest has independent edge forms, so its arrangement is
Boolean and its matrix is the tensor product of $e$ rank-one
matrices. A chordal graph containing a cycle contains a triangle:
a shortest cycle has no chord, and chordality therefore makes
its length three. Apply Theorem~\ref{c158-gr:triangle}.
\end{proof}

\begin{researchquestion}\label{entry204}\label{orig158-6}
For graph arrangements without triangles, which induced subgraphs force the first obstruction to a Smith form over the integral parameter ring?
\end{researchquestion}

\begin{corollary}[The modular second layer counts triangles]\label{entry205}\label{orig158-7}
\label{c158-gr:triangle-count}
Let $e=|E_G|$ and let $\tau(G)$ be the number of triangles.
The numbers of Smith exponents equal to two at $q=1$ are
\[
 c_2^{(0)}=\binom e2-\tau(G),\qquad
 c_2^{(3)}=\binom e2-2\tau(G).
\]
In every odd characteristic other than $3$, the count is
$c_2^{(0)}$. In particular
$c_2^{(0)}-c_2^{(3)}=\tau(G)$.
\end{corollary}
\begin{proof}
Every pair of edges determines a rank-two flat. Its multiplicity
is three precisely when those edges belong to a triangle; all
other multiplicities are two. Thus there are $\tau(G)$ flats
of multiplicity three and $\binom e2-3\tau(G)$ of multiplicity
two. Substitute in the rank-two formula used above.
\end{proof}

\begin{remark}[Boundary of the classification]
Theorem~\ref{c158-gr:triangle} reduces the remaining graphical
problem to triangle-free graphs; it does not classify those
graphs. In particular, the four-cycle is positive: the rank-three
arrangement in \cite[\S5, second example]{c324-CCM} is linearly
equivalent to $\A_{C_4}$ and has Smith entries
\[
       1,\quad E^{[4]},\quad(E^2)^{[6]},\quad(E^3)^{[2]},
       \quad E^3T_4.
\]
Its four normals have a unique dependence with all coefficients
nonzero, which also holds for the four-cycle normals; rescaling
the normals and changing coordinates identifies the arrangements.
Consequently graphical arrangements of rank at most three have
integral Smith form exactly for forests, a single triangle,
or a single four-cycle, in the latter two cases with isolated
vertices allowed. Indeed a triangle-free graph with a cycle
and rank at most three must consist of a four-cycle and isolated
vertices. We do not use contraction of graph edges to transfer
a Smith obstruction.
\end{remark}

\section{The height proposal and the first-active criterion}

Write $B_n=V_{\A_{K_n}}$. For $d\ge3$ define
\[
 k=\min\{r\ge2:d\mid r(r-1)\},\qquad
 N=\min\{r>k:d\mid r(r-1)\}.
\]
The $\Phi_d$-height is the largest $\Phi_d$-valuation among the
rational Smith entries. Denham--Hanlon define
\[
 \Max(\Phi_d,\A)=
 \max_{\substack{\mathcal U\subseteq L(\A)\setminus\{\widehat1\}\\
                 X\wedge Y=\widehat0\ (X\ne Y)}}
       \sum_{X\in\mathcal U}\Height(\Phi_d,\A_X).
\]
Their Conjecture~3.3 identifies the height with this maximum,
plus one when the top flat is active \cite{c324-DH}. The intersection
lattice is ordered by reverse inclusion. In the braid case it
is the partition lattice ordered by refinement, and the meet
is the common refinement.

The first-active formula is
\begin{equation}\label{c158-ht:spectrum}
 M_{n,d}(x)=n!\sum_{s=0}^{\lfloor n/k\rfloor}
   \binom{n-(k-1)s}{s}
   \left(\frac{x-1}{k(k-1)}\right)^s,
                  \qquad n<N.
\end{equation}
It is proved in Part~\ref{book324} from
Denham's split comparison complexes. For the height-one range
$k\le n<\min(N,2k)$, Denham's published Lemma~3.11 already
suffices \cite{c156-Denham}. Thus the next counterexample criterion
does not depend on an unproved higher-height formula.

\begin{proposition}[Recovered criterion, with an exact predicted height]\label{entry206}\label{orig158-8}
\label{c158-ht:criterion}
Suppose $k\ge4$ and $N>2k-1$. For $n=2k-1$, the actual
$\Phi_d$-height of $B_n$ is one, whereas the right side of
Denham--Hanlon Conjecture~3.3, using actual proper-localization
heights, is exactly two. Its complete local Smith row is
\[
 M_{2k-1,d}(x)=
 \frac{(2k-1)!}{k-1}(k-2+x).
\]
\end{proposition}
\begin{proof}
Denham's Lemma~3.11 gives height at most one. Since $k$ is the
only active size through $n=2k-1$, his determinant formula
\cite[Eq.~(1.2)]{c156-Denham} gives
\[
 v_{\Phi_d}(\det B_n)=
       \binom nk(k-2)!(n-k+1)!
       =\frac{(2k-1)!}{k-1}>0.
\]
All positive exponents are therefore one, and their count is
this valuation. The remaining entries have exponent zero,
proving the displayed row directly from the published results.

For a $k$-set $S$, let $X_S$ be the flat with $S$ as its sole
nonsingleton block. Choose
\[
 S=\{1,\ldots,k\},\qquad T=\{k,\ldots,2k-1\}.
\]
Their intersection has one element, so the common refinement
of the two partitions is discrete. Hence $X_S\wedge X_T=
\widehat0$. Both localizations have height one and both flats
are proper. This gives $\Max\ge2$. The top flat is inactive
since $k<n<N$.

For the reverse bound, a proper partition flat localizes to a
product of braid arrangements on its blocks. The heights add
under products, because the chamber matrices are Kronecker
products. Every block has size less than $N$, and at most one
block can have size at least $k$, since $n=2k-1$. Thus every
block has height zero below size $k$ and height one from size
$k$ onward, by the same published lemma and determinant formula.
Every proper localization consequently has height zero or one,
and a positive one contains a block of size at least $k$.
If three positive-height flats had pairwise discrete meet,
choose such blocks $S_1,S_2,S_3$. Every pairwise intersection
would have size at most one, giving
\[
        |S_1\cup S_2\cup S_3|\ge3k-3>2k-1,
\]
a contradiction. Therefore $\Max\le2$.
\end{proof}

The hypothesis and the lower-bound argument of
Proposition~\ref{c158-ht:criterion} are already present in the
Part~\ref{book340}.
The exact upper bound on the proposed height is recorded here
to make the discrepancy precise.

\section{The Pell characterization and density-one counterfamily}

\begin{theorem}[Density-one counterexamples]\label{entry207}\label{orig158-9}\label{c158-ht:density}
For an integer $k\ge4$, set $d=k(k-1)$ and $n=2k-1$.
Define two integer sequences by
\begin{align*}
 a_0&=1,&a_1&=3,&a_{j+2}&=6a_{j+1}-a_j-2,\\
 b_0&=1,&b_1&=2,&b_{j+2}&=4b_{j+1}-b_j-1.
\end{align*}
Then the following are equivalent:
\begin{enumerate}
\item there is no second active size at most $2k-1$;
\item neither $8k(k-1)+1$ nor $12k(k-1)+1$ is a square;
\item $k$ belongs to neither sequence $(a_j)$ nor $(b_j)$.
\end{enumerate}
For every such $k$, the actual height is one and the
Denham--Hanlon proposed height is exactly two, with the Smith
row of Proposition~\ref{c158-ht:criterion}. Among the integers
$4\le k\le X$, all but $O(\log X)$ satisfy these equivalent
conditions. Thus the counterfamily has natural density one
in its integer parameter $k$.
\end{theorem}
\begin{proof}
The first active size is $k$, since $r(r-1)<k(k-1)$ for
$2\le r<k$. For $k<r\le2k-1$,
\[
       1<\frac{r(r-1)}{k(k-1)}
           \le\frac{(2k-1)(2k-2)}{k(k-1)}
           =4-\frac2k<4.
\]
Therefore a second active size in this interval exists if and
only if
\begin{equation}\label{c158-ht:two-multiples}
       r(r-1)=2k(k-1)\quad\hbox{or}\quad
       r(r-1)=3k(k-1).
\end{equation}
Conversely, the positive integral root of either equation lies
strictly between $k$ and $2k-1$, or equals the latter endpoint:
the left side is strictly increasing for positive integers,
its value at $k$ is too small, and its value at $2k-1$ is at
least $3k(k-1)$ for $k\ge2$. This proves the equivalence of
(1) and (2).

Put $x=2r-1$ and $y=2k-1$. The two equations in
\eqref{c158-ht:two-multiples} become
\begin{equation}\label{c158-ht:pell}
                 x^2-2y^2=-1,
          \qquad x^2-3y^2=-2,
\end{equation}
respectively. All positive solutions in either equation have
$x,y$ odd: reduce modulo four, first excluding even $y$.

For the first equation, every positive solution is
\[
       x+y\sqrt2=(1+\sqrt2)(3+2\sqrt2)^j,
                         \qquad j\ge0.
\]
Here is an elementary completeness proof. Other than $(1,1)$,
a positive solution has $y\ge5$, as direct substitution excludes
$y=2,3,4$. Multiplication by $3-2\sqrt2$ sends it to
\[
              (x',y')=(3x-4y,\,3y-2x).
\]
For $y\ge5$, $4y/3<x<3y/2$ and $x>y$, so
$x',y'>0$ and $y'<y$. Descent therefore ends at $(1,1)$;
reversing it gives precisely the displayed family.

Similarly, every positive solution of the second equation is
\[
       x+y\sqrt3=(1+\sqrt3)(2+\sqrt3)^j,
                         \qquad j\ge0.
\]
For a solution other than $(1,1)$, one has $y\ge3$.
Multiplication by $2-\sqrt3$ sends it to
\[
                 (x',y')=(2x-3y,\,2y-x).
\]
The inequalities $3y/2<x<2y$ and $x>y$ show that both
coordinates are positive and $y'<y$. Descent again ends
at $(1,1)$.

In the first family the $y$ coordinates obey
$y_{j+2}=6y_{j+1}-y_j$, with initial values $1,5$;
in the second they obey $y_{j+2}=4y_{j+1}-y_j$, with
initial values $1,3$. Substitution $k=(y+1)/2$ yields
exactly $(a_j)$ and $(b_j)$, proving (2)$\Leftrightarrow$(3).
Their exponential growth gives $O(\log X)$ terms at most
$X$ in each sequence. Proposition~\ref{c158-ht:criterion} proves
the claimed discrepancy for all the remaining parameters.
\end{proof}

The exceptional sequences for this proof range begin
\[
 \begin{array}{c|rrrrrrr}
 x^2-2y^2=-1&1&3&15&85&493&2871&16731\\
 x^2-3y^2=-2&1&2&6&21&77&286&1066
 \end{array}
\]
For example, $k=10$ gives a counterexample on $19$ letters
at $\Phi_{90}$, and $k=12$ gives one on $23$ letters at
$\Phi_{132}$. Neither value of $k$ is a prime power.
No assertion is made here about whether the height conjecture
holds at the excluded parameters; they are precisely the
parameters outside this first-active argument.

\begin{corollary}[An additional elementary subfamily]\label{entry208}\label{orig158-10}
\label{c158-ht:adjacent-prime-power}
If $k\ge4$, $k\ne6$, and $k-1$ is a prime power, then
$d=k(k-1)$ and $n=2k-1$ give the counterexample above.
\end{corollary}
\begin{proof}
If $k<r\le2k-1$ were active, primality of the power $k-1$
would force $r\equiv0$ or $1\pmod{k-1}$, since consecutive
integers are coprime. Thus $r=2k-2$ or $2k-1$.
Modulo $k$, their products $r(r-1)$ are $6$ and $2$,
respectively. For $k\ge4$, the only possible case is
$k=6$, which was excluded.
\end{proof}

\section{The two adjacent rows at orders seven and eight}

The two adjacent rows are
\[
 M_{7,12}(x)=3360+1680x,\qquad
 M_{8,12}(x)=23800+16240x+280x^2.
\]
The first gives a height counterexample; the second gives the
first disjoint-block second layer. It is not an additional
counterexample to the height formula when the latter is
evaluated using actual proper-localization heights.

\begin{proposition}\label{entry209}\label{orig158-11}\label{c158-ht:eight}
For $B_8$ at $\Phi_{12}$, both the actual height and the
Denham--Hanlon expression with actual proper heights equal two.
\end{proposition}
\begin{proof}
The first active sizes are $4$ and $9$, so
\eqref{c158-ht:spectrum} gives the displayed quadratic row.
A proper partition flat of $[8]$ has height two only if it
has two blocks of size four; otherwise its positive height
is one and it has a block of size at least four.
Three such positive blocks with pairwise intersections at
most one would have union of size at least $12-3=9$,
which is impossible. A flat with two four-element blocks
cannot have discrete meet with any positive-height flat:
a block of size at least four would have to meet each of
those two blocks in at most one point. Hence $\Max\le2$.
Two disjoint four-element blocks give $\Max\ge2$, and
the top is inactive because $12\nmid8\cdot7$.
\end{proof}

At $(8,12)$ Denham~\cite[p.~229]{c156-Denham} also found
that the generalized Hanlon--Stanley kernel character predicts
too large a kernel. That comparison concerns the first layer.
The Denham--Hanlon recursion concerns the last nonzero layer.

Cai, Chen and Mu~\cite[Problem~5.1]{c324-CCM} ask about integral
Smith forms for real arrangements. The rank-three examples above
answer their question negatively. For the braid matrix of size
$n!$, the classification in Part~\ref{book324} gives existence
exactly for $n\le3$, answering Boulware, Jing and
Misra~\cite[p.~188]{c324-BJM}. Stanley~\cite[\S7]{c156-Stanley}
treats the equal-parameter problem over $\Q[q]$. The dihedral and
four-cycle positive examples are due to Cai, Chen and
Mu~\cite{c324-CCM}.

\endgroup

\part{The degree-nine fusion certificate}\label{book354}
\begingroup
\let\J\undefined
\newcommand{\J}{\mathscr J}

\section{An explicit example and independent certificate:
\texorpdfstring{$S_9$ at $\Phi_{12}$}{S9 at Phi12}}

Here $\zeta$ is primitive of order $12$, the only active sizes through
$9$ are $4$ and $9$, and $t=\zeta^4$ is a primitive cube root.
The first original kernel is $K=S^{(2,2)}$, and the first particle
kernel is the trivial $S_3$ representation.  Thus
\begin{equation}\label{c354-eq:s9source}
 \mathcal P=X\Sym^2(K),\qquad
 \operatorname{ch}\mathcal P=s_1h_2[s_{22}].
\end{equation}
This source is multiplicity free.
Theorem~\ref{c326-thm:highestcollision} already proves its injectivity.
The following explicit vector and exact certificate independently
verify this realization; they are not inputs to the general theorem.

\begin{lemma}[An explicit first-relation vector]\label{entry210}\label{c354-lem:r4}
In the two-letter tensor algebra put
\[
 r_1=xy-qyx,\qquad
 r_2=x^2y-q(1+q)xyx+q^3yx^2,
\]
and
\begin{equation}\label{c354-eq:r4}
 r=(1+q^4)(r_2y-q^3yr_2)
       -q^2(1+q)(1-q^3)r_1^2.
\end{equation}
Then the exact polynomial identity
\begin{equation}\label{c354-eq:qr4}
 Q_4(q)r=(1+q)^2(1-q^2)(1-q^3)^2(1+q^6)x^2y^2
\end{equation}
holds over $\mathbb Z[q]$.  The full polarization $h$ of $r(\zeta)$,
with labels $1,2$ assigned to the two $x$'s and labels $3,4$ to the two
$y$'s in every order, is a nonzero vector of $K$.
\end{lemma}
\begin{proof}
For a direct verification, expand $r$ as
\[
 \begin{aligned}
 r={}&(1+q^4)(xxyy-q^6yyxx)\\
 &-q(1+q)^2(xyxy-q^6yxyx)\\
 &+q^3(1+q)(1-q^3)(xyyx+yxxy).
 \end{aligned}
\]
Substitution in $Q_4=\sum_{w\in S_4}q^{\ell(w)}P_w$ gives
\eqref{c354-eq:qr4}.  An alternative check applies the right braided
derivatives: $\partial_xr=0$ and
$\partial_yr=(1+q)(1-q^3)(1+q^6)r_2$, while
$Q_3r_2=(1+q)(1-q^2)(1-q^3)x^2y$.
At $q=\zeta$, the factor $1+q^6$ vanishes and the coefficient
$1+q^4$ of $xxyy$ does not.  Quantum symmetrization commutes with
polarization.  Hence $h$ is a nonzero kernel vector, as asserted.
\end{proof}

Place copies $h_A,h_B$ on the disjoint label sets
$A=\{1,2,3,4\}$ and $B=\{5,6,7,8\}$, and let $z$ have label $9$.
The explicit vector
\begin{equation}\label{c354-eq:H}
 H=h_Ah_Bz+h_Bh_Az+h_Azh_B+h_Bzh_A+zh_Ah_B+zh_Bh_A
\end{equation}
belongs to $F(\mathcal P)$, because the particle kernel is the ordinary
symmetric sum over the three particle positions.

\begin{proposition}[Independent exact injection certificate]\label{entry211}\label{c354-prop:s9inject}
The map $F|_{\mathcal P}$ in \eqref{c354-eq:s9source} is injective over
$\mathbb Q(\zeta)$, and hence over $\C$.
\end{proposition}
\begin{proof}
The exact character identity is
\begin{align}\label{c354-eq:s9character}
 s_1h_2[s_{22}]={}&s_{54}+s_{522}+s_{441}+s_{432}+s_{4311}\notag\\
 &+s_{4221}+s_{3321}+s_{33111}+s_{3222}+s_{22221}.
\end{align}
For example, it follows by expanding
$h_2[f]=(f^2+p_2[f])/2$ in power sums and using the ordinary
$S_9$ character table.  For the calculation use
$s_{22}=p_1^4/12+p_2^2/4-p_1p_3/3$ and take the Hall
inner product with each Schur function of weight nine.

Since every source constituent has multiplicity one, it suffices to
show that $H$ has nonzero image in each of the ten indicated rational
Specht representations.  This is certified at the good prime
$p=12289$ with $\zeta\mapsto79$: this element satisfies
$79^4-79^2+1=0$ modulo $p$ and has exact order $12$.

Use the rational seminormal basis indexed by standard tableaux.  If
$a=(c_T(i+1)-c_T(i))^{-1}$, its generator convention is
$s_i e_T=a e_T+(1+a)e_{s_iT}$, with the second term omitted when
$s_iT$ is not standard.  The denominators have absolute values at most
$8$, so these matrices and the polynomial vector $H$ specialize under
\[
 \mathbb Z[1/9!,\zeta]\longrightarrow\mathbb F_{12289}.
\]
A nonzero entry after this specialization proves that the
characteristic-zero Specht matrix of $H$ was nonzero.

The following table gives one nonzero entry in each matrix.  Indices are
zero based.  For an unambiguous ordering, enumerate removable corners
of a partition from the top row to the bottom row, enumerate tableaux
recursively on the smaller partition, and then place the largest
entry in the removed corner.
\[
\begin{array}{c|r|r|r|r}
 \lambda&\dim S^\lambda&\text{row}&\text{column}&\text{entry modulo }12289\\\hline
 (5,4)&42&6&0&12036\\
 (5,2,2)&120&4&3&4800\\
 (4,4,1)&84&76&0&3253\\
 (4,3,2)&168&46&0&2492\\
 (4,3,1,1)&216&23&4&7702\\
 (4,2,2,1)&216&164&4&4418\\
 (3,3,2,1)&168&93&4&7274\\
 (3,3,1,1,1)&120&87&9&7021\\
 (3,2,2,2)&84&13&4&4984\\
 (2,2,2,2,1)&42&41&9&7518
\end{array}
\]
The program \texttt{specht.py} constructs $h_A,h_B$ by all $2!2!$ labelings in
Lemma~\ref{c354-lem:r4} and constructs $H$ by the six block permutations
in \eqref{c354-eq:H}.  It verifies the Coxeter relations for all seminormal
generators, all the displayed nonzero entries, and rank one of each
image matrix.  It does not compute Smith exponents or infer their
characteristic-zero values by specialization.

Each source irreducible therefore maps nontrivially.  Semisimplicity
and multiplicity one imply that the entire map is injective.
\end{proof}

\begin{theorem}[The highest $\Phi_{12}$ layer of $S_9$]\label{entry212}\label{c354-thm:s9}
The largest local exponent of $\Theta_9(q)$ at a primitive twelfth root
is $3$.  Its exact-exponent-$3$ module is
\[
 E_3=\J^3\cong X\Sym^2(S^{(2,2)}),
\]
with the multiplicity-free decomposition \eqref{c354-eq:s9character} and
dimension $1260$.  Every higher layer vanishes.  More precisely,
the compression \eqref{c326-eq:fusion} constructs this subspace as
$F(\mathcal P)$ inside the regular representation.
\end{theorem}
\begin{proof}
Apply Theorem~\ref{c326-thm:highestcollision} with $j=4,k=2,n=9$ and the
character identity \eqref{c354-eq:s9character}.  The dimensions of the ten
summands in the table sum to $1260$.
\end{proof}

\begin{corollary}[Independence of all three old placements]\label{entry213}\label{c354-cor:threeplacements}
Concatenation is injective on
$\mathcal D=XKK\oplus KXK\oplus KKX$, of dimension $7560$ in degree
$9$.  Its normalized leading pairing has radical exactly
$\mathcal P$, whose image is $\J^3$.
\end{corollary}
\begin{proof}
Lemma~\ref{c326-lem:gram} gives the leading Gram matrix
$GQ_3^{\mathrm f}(t)$, whose kernel is $\mathcal P$.
If $Fv=0$, then this Gram matrix kills $v$, so $v\in\mathcal P$.
Proposition~\ref{c354-prop:s9inject} now gives $v=0$.
\end{proof}

\endgroup

\part{Renewal and cyclotomic multiplicities}\label{book340}
\begingroup
\let\Q\undefined
\newcommand{\Q}{\mathbb{Q}}
\let\R\undefined
\newcommand{\R}{\mathbb{R}}
\let\C\undefined
\newcommand{\C}{\mathbb{C}}
\let\Z\undefined
\newcommand{\Z}{\mathbb{Z}}
\let\N\undefined
\newcommand{\N}{\mathbb{N}}
\let\Sn\undefined
\newcommand{\Sn}{\mathfrak{S}}
\let\PhiD\undefined
\newcommand{\PhiD}{\Phi_d}
\let\corank\undefined
\newcommand{\corank}{\operatorname{corank}}
\let\Reg\undefined
\newcommand{\Reg}{\operatorname{Reg}}
\let\cA\undefined
\newcommand{\cA}{\mathcal{A}}
\let\cK\undefined
\newcommand{\cK}{\mathcal{K}}
\let\cG\undefined
\newcommand{\cG}{\mathcal{G}}
\let\cZ\undefined
\newcommand{\cZ}{\mathcal{Z}}
\let\gr\undefined
\newcommand{\gr}{\operatorname{gr}}
\let\coker\undefined
\newcommand{\coker}{\operatorname{coker}}
\let\Hom\undefined
\newcommand{\Hom}{\operatorname{Hom}}
\let\Ext\undefined
\newcommand{\Ext}{\operatorname{Ext}}
\let\Tor\undefined
\newcommand{\Tor}{\operatorname{Tor}}

\section{Introduction}\label{c340-sec:intro}

The matrix studied here arose in three places.  Bo\.zejko and Speicher
\cite{c340-bozejko-speicher} met it as the Gram matrix of the $n$-particle space
of $q$-deformed Fock space, and Zagier \cite{c154-Zagier} computed its
determinant to settle the positivity question.  Hanlon and Stanley
\cite{c324-HS} studied it as a $q$-deformation of the regular representation of
$\Sn_n$.  Varchenko \cite{c156-Varchenko} defined, for every real hyperplane
arrangement, a symmetric bilinear form indexed by chambers and factored its
determinant over the intersection lattice; the braid arrangement with equal
weights returns the same matrix.  Its Smith normal form contains finer local data:
for each irreducible factor it records the exact powers carried by the
invariant factors, and in an equivariant arrangement it also records which
representations occur at each power.  Denham and Hanlon \cite{c324-DH} initiated
the local Smith problem and proposed a recursion for the largest power.
Denham \cite{c156-Denham} subsequently connected the braid case with the
Milnor fibre and proved the Hanlon--Stanley kernel formula in the range where
one active block cannot occur twice.

Later work on Varchenko Smith and diagonal forms treats semigeneral
arrangements, selected low-dimensional families, and integral
$q$-Varchenko matrices \cite{c340-gao-zhang,c324-CCM,c324-BJM}.
Those results do not determine the equal-parameter braid local rows studied
here.  The injective-word formulation below is adjacent to the ordinary
injective-word complex \cite{c340-hanlon-hersh} and to general
$q$-$N$-complexes \cite{c340-dubois-violette}.

The equal-parameter braid Varchenko matrix is
\begin{equation}\label{c340-eq:Bdef}
 B_n(q)=\bigl(q^{\ell(\sigma^{-1}\tau)}\bigr)_{\sigma,\tau\in\Sn_n},
\end{equation}
where $\ell$ is Coxeter length.  In the group basis of $\Q[q][\Sn_n]$,
acting on row vectors, it is the matrix of right multiplication by
\[
 \Theta_n(q)=\sum_{w\in\Sn_n}q^{\ell(w)}w,
\]
since $(x\Theta_n)_\tau=\sum_\sigma x_\sigma q^{\ell(\sigma^{-1}\tau)}$.
When $\sigma$ and $\tau$ are read as words, that is, as total orders of
$[n]$, the exponent $\ell(\sigma^{-1}\tau)$ is the Kendall distance: the
number of pairs of letters that the two words order differently.  Left
multiplication by $\Sn_n$ relabels letters and commutes with $B_n$.  The
transposed convention $q^{\ell(\sigma\tau^{-1})}$ of \cite{c156-Denham} is
the same matrix after the permutation $\sigma\mapsto\sigma^{-1}$ of both
index sets, so every invariant considered below is unaffected.
Zagier's determinant formula gives
\begin{align}\label{c340-eq:det}
 \det B_n(q)&=\prod_{r=2}^{n}
 \bigl(1-q^{r(r-1)}\bigr)^{m_r(n)},\\
 m_r(n)&=\binom nr(r-2)!(n-r+1)!
       =\frac{n!(n-r+1)}{r(r-1)}.\notag
\end{align}
Thus a primitive $d$th root is singular precisely at the block sizes $r$
for which $d\mid r(r-1)$.

For $d\ge3$, define
\begin{equation}\label{c340-eq:kN}
 k=k(d):=\min\{r\ge2:d\mid r(r-1)\},\qquad
 N=N(d):=\min\{r>k:d\mid r(r-1)\}.
\end{equation}
We call $n<N$ the \emph{first-active range}.  Let $t_{n,d,j}$ be the number
of invariant factors whose $\Phi_d$-adic valuation is exactly $j$, and put
\[
 M_{n,d}(x)=\sum_{j\ge0}t_{n,d,j}x^j.
\]
Extracting all coefficients from Denham's inverse Smith-polynomial transform
gives
\begin{equation}\label{c340-eq:main-intro}
 \frac{M_{n,d}(x)}{n!}
 =\sum_{s=0}^{\lfloor n/k\rfloor}
 \binom{n-(k-1)s}{s}
 \left(\frac{x-1}{k(k-1)}\right)^s.
\end{equation}
The coefficient counts placements of $s$ disjoint intervals of length $k$
in a line of length $n$, so the normalized polynomials satisfy the renewal
recurrence $P_n=P_{n-1}+\frac{x-1}{k(k-1)}P_{n-k}$ of compositions into
parts $1$ and $k$.  This does not yet identify the symmetric-group modules
carried by the Smith layers.

The first principal result is the equivariant lift of
\eqref{c340-eq:main-intro}.  Let $\zeta$ be a primitive $d$th root and
\[
 K_{k,d}=\ker B_k(\zeta)
\]
with its natural $\Sn_k$-action.  If $\cG_{n,d,j}$ denotes the exact
$j$th Smith layer, then
\begin{equation}\label{c340-eq:equivariant-intro}
 \boxed{
 \sum_{j\ge0}[\cG_{n,d,j}]x^j
 =\sum_{s=0}^{\lfloor n/k\rfloor}
 \binom{n-(k-1)s}{s}(x-1)^s
 \left[\Ind_{(\Sn_k)^s}^{\Sn_n}K_{k,d}^{\boxtimes s}\right].}
\end{equation}
The subgroup $(\Sn_k)^s$ acts on $s$ fixed disjoint blocks and fixes the
remaining letters individually.  Formula \eqref{c340-eq:equivariant-intro} is an
identity in the Grothendieck group of finite-dimensional $\Sn_n$-modules.
Its left side is actual, so every alternating expression obtained by
coefficient extraction is automatically the class of an actual module.

The proof uses an equivariant Smith calculus and Denham's
$\Sn_n$-equivariant Salvetti complex.  Direct sums of arrangements become
induction products, while tensor products add Smith exponents.  Before the
second active size, the inverse series has only a singleton connected term
and the local module term $-(x-1)K_{k,d}$.  Inverting in the induction ring
gives \eqref{c340-eq:equivariant-intro}.  Several consequences are immediate.
For $n=mk+r<N$,
\begin{equation}\label{c340-eq:deepest-intro}
 \cG_{n,d,m}\cong
 \binom{m+r}{m}\Ind_{(\Sn_k)^m}^{\Sn_n}K_{k,d}^{\boxtimes m}.
\end{equation}
Every term of the cyclotomic Bockstein filtration, the space of kernel
vectors that lift to solutions modulo a given power of $q-\zeta$, has a
closed module formula.  At exact block multiples, the normalizer
$\Sn_k\wr\Sn_m$ decomposes the deepest layer into isotypic sectors under
block permutations.

Another consequence concerns the zero set.  The normalized scalar
polynomial in \eqref{c340-eq:main-intro} is the independence polynomial of the
$(k-1)$st power of a path after the affine substitution
$z=(x-1)/[k(k-1)]$.  These graphs are claw-free, so the theorem of
Chudnovsky and Seymour \cite{c340-chudnovsky-seymour} gives real-rootedness.
Every first-active Smith row is therefore ultra-log-concave and unimodal.

The exact first-active height is
\begin{equation}\label{c340-eq:height-intro}
 \operatorname{Height}_{\Phi_d}(B_n)=\left\lfloor\frac nk\right\rfloor.
\end{equation}
This separates two kinds of transverse active flats that Denham and Hanlon's
recursion treats alike.  For active one-block supports $S,T$,
\[
 X_S\wedge X_T=\widehat0\quad\Longleftrightarrow\quad |S\cap T|\le1.
\]
At $n=2k-1$, one-point-overlap supports satisfy this condition, although no
disjoint pair exists.  If $N>2k-1$, the conjectural recursion predicts a
second layer while \eqref{c340-eq:height-intro} gives height one.  The first
example is $(n,d)=(7,12)$, with row $(3360,1680)$.  At $(8,12)$ disjoint
four-blocks first exist, and the exact row is
\[
 (23800,16240,280).
\]
The $280$-dimensional second layer decomposes into six irreducible Young
blocks and two equal block-swap sectors.

This also bears on Hanlon and Stanley's separate Conjecture~4.1
\cite{c324-HS}, which predicts the largest cyclotomic Smith exponent from the
number of active factors in the displayed Zagier product.  Denham had
already observed the corresponding kernel-dimension failure at
$(n,k)=(8,4)$ \cite[p.~229]{c156-Denham}, which implies that some local
valuation exceeds one.  Here the exact row, the disjoint-block mechanism,
and an infinite family are determined explicitly.

Two structural facts sharpen this picture.  Kernel vectors on disjoint
supports multiply (Theorem~\ref{c340-thm:superadditive}): if
$S_1,\ldots,S_m\subseteq[n]$ are pairwise disjoint, then
\[
 \operatorname{Height}_{\Phi_d}(B_n)\ \ge\ \sum_i\operatorname{Height}_{\Phi_d}(B_{|S_i|})
\]
for every $n$, and at an exact tiling the induced module of local lifts
embeds equivariantly into the global one.  Theorem~\ref{c340-conj:laminar} gives the exact height by packing
disjoint supports at each level. Corollary~\ref{sharp-zagier} determines
the precise range of both inverse-denominator predictions. In the
height-one range Theorem~\ref{c340-conj:parabolic-basis} gives a
parabolic basis of the kernel.

The second regime is the first size at which two active sizes coexist,
$n=k+1=N$.  This happens exactly when $d\mid 2k$
(Theorem~\ref{c340-thm:adjacent-classification}), that is, for $d=k$ with $k$ a
prime power and for $d=2k$ with $k$ an odd prime power, and it is also
exactly the situation in which the first-active kernel is a signed
permutation module: for a prime power $Q$,
\[
 K_{Q,Q}\cong\C[\Sn_Q/\operatorname{AGL}_1(\mathbb F_Q)],
 \qquad
 K_{Q,2Q}\cong\Ind_{\operatorname{AGL}_1(\mathbb F_Q)}^{\Sn_Q}\sgn
 \quad(Q\text{ odd})
\]
(Theorem~\ref{c340-thm:affine-model}).  Section~\ref{c340-sec:second-active}
determines the complete row at size $k+1$ up to one integer, the excess
corank $s_{k,d}$ of the final shuffle factor, proves $s_{k,d}=0$ through
$k=9$, and identifies the equivariant pages: the exponent-one page contains
the permutation module on the cosets of a Borel subgroup of
$\operatorname{PGL}_2(\mathbb F_Q)$, and the exponent-two page is the
induced Steinberg module
$\Ind_{\operatorname{PGL}_2(\mathbb F_Q)}^{\Sn_{Q+1}}\operatorname{St}_Q$,
each up to a defect module of dimension $s_{Q,Q}$
(Theorem~\ref{c340-thm:uniform-adjacent-connected}).

The paper is organized as follows.  Sections~\ref{c340-sec:prelim} and
\ref{c340-sec:eqsmith} define the scalar and equivariant local Smith objects.
Section~\ref{c340-sec:denham} proves the scalar and representation-valued renewal
theorems and derives real-rootedness.  Sections~\ref{c340-sec:conseq} and
\ref{c340-sec:DH} give the exact height and counterexamples.  Section
\ref{c340-sec:bockstein} computes the Bockstein pages.  Section
\ref{c340-sec:parabolic} constructs parabolic-coset vectors, proves that lifts on
disjoint supports multiply, and studies the contracted first form.
Section~\ref{c340-sec:young-fourier} determines the deepest modules, their
isotypic sectors under block permutations, and the parabolic bases.
Section~\ref{c340-sec:certificate} gives the complete exact $(8,12)$ block table
and the independent $(4,4)$ rank calculation.
Section~\ref{c340-sec:second-active} gives the adjacent arithmetic, sign-order
duality, scalar rows, active-height theorem, automatic shuffle splitting,
the affine permutation model of the first-active kernel, the projective-line
Steinberg lift, the uniform adjacent pages, and the injective-word homology
formulation.  Section~\ref{c340-sec:analytic-relation} records the
completed-local relation to analytic exponential degeneration.

\subsection*{Conventions and notation}
Throughout, $\zeta=\zeta_d$ is a primitive $d$th root of unity,
$\pi=q-\zeta$, $R$ is $\C[q]_{(q-\zeta)}$ or its completion, and
$\overline A$ denotes the reduction of a matrix $A$ modulo $\pi$.  Group
algebra elements act on row vectors by right multiplication, and $\Sn_n$
acts on $\C[\Sn_n]$ by left multiplication; products in $\Sn_n$ are composed
from right to left, $(ab)(i)=a(b(i))$.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
$\Theta_n$, $T_n$ & $q$-symmetrizer $\sum_wq^{\ell(w)}w$ and its final Zagier factor, $\Theta_n=\Theta_{n-1}T_n$\\
$k(d)$, $N(d)$, $\mathcal A_d(n)$ & first and second sizes $r\ge2$ with $d\mid r(r-1)$; $\{2\le r\le n:d\mid r(r-1)\}$\\
$t_{n,d,j}$, $M_{n,d}(x)$ & number of invariant factors of $B_n$ of exact $\Phi_d$-valuation $j$; $\sum_jt_{n,d,j}x^j$\\
$\operatorname{Height}_{\Phi_d}$ & largest $\Phi_d$-valuation of an invariant factor\\
$\cG_{n,d,j}$, $\mathsf M_{n,d}(x)$ & $\Sn_n$-module carried by the factors of valuation $j$; $\sum_j[\cG_{n,d,j}]x^j$\\
$K_{k,d}$ & $\ker B_k(\zeta_d)$ at the first active size, of dimension $(k-2)!$\\
$T_{n,k,s}$ & $\Ind_{(\Sn_k)^s}^{\Sn_n}K_{k,d}^{\boxtimes s}$, induced from $s$ disjoint blocks\\
$\cZ_s(B_n)$ & kernel vectors of $B_n(\zeta)$ that lift to solutions of $B_nv\equiv0\pmod{\pi^s}$\\
$E_{S,s}u$ & local kernel vector $u$ placed on the parabolic chamber coset $P(S,s)$\\
$a$, $b$, $s_{k,d}$ & $(k+1)(k-2)!$, $k(k-2)!$, and $\corank T_{k+1}(\zeta_d)-b$ in the adjacent case\\
$\mathcal J_n$, $\mathcal E_n$ & $\Ind_{\operatorname{PGL}_2(\mathbb F_Q)}^{\Sn_n}\operatorname{St}_Q$ for $n=Q+1$, and the defect module of dimension $s_{Q,Q}$\\
\bottomrule
\end{tabular}
\end{center}

\section{Local Smith polynomials}\label{c340-sec:prelim}

For generating functions, set $B_0=(1)$ and $M_{0,d}(x)=1$.
Let $R_d=\Q[q]_{(\Phi_d)}$.  Since $R_d$ is a discrete valuation ring,
the localization of $B_n$ has invariant factors
$u_i\Phi_d^{a_i}$ with $u_i\in R_d^\times$ and
$0\le a_1\le\cdots\le a_{n!}$.  We write
\begin{equation}\label{c340-eq:Mdef}
 t_{n,d,j}=\#\{i:a_i=j\},
 \qquad
 M_{n,d}(x)=\sum_{j\ge0}t_{n,d,j}x^j.
\end{equation}
The \emph{height} $\operatorname{Height}_{\Phi_d}(B_n)$ is the largest $j$
with $t_{n,d,j}>0$, that is, the largest exponent of $\Phi_d$ in an
invariant factor; the same definition applies to any matrix over $R_d$.
Then $M_{n,d}(1)=n!$, and \eqref{c340-eq:det} gives
\begin{equation}\label{c340-eq:detvaluation}
 M_{n,d}'(1)=\sum_{j\ge1}j t_{n,d,j}
 =\sum_{\substack{2\le r\le n\\d\mid r(r-1)}}m_r(n).
\end{equation}

Denham works over $\C[q,q^{-1}]$ and localizes at a linear factor
$q-\zeta$.  The following standard base-change observation identifies
his multiplicity polynomial with \eqref{c340-eq:Mdef}.

\begin{lemma}[cyclotomic base change]\label{entry214}\label{orig340-1}\label{c340-lem:basechange}
Let $\zeta$ be a primitive $d$th root of unity.  For every polynomial
matrix $A(q)$ over $\Q[q]$, the multiset of $\Phi_d$-adic invariant
factor valuations of $A$ equals the multiset of $(q-\zeta)$-adic
valuations after scalar extension to $\Q(\zeta)[q]_{(q-\zeta)}$.
Consequently
\[
 M_{n,d}(x)=\mu(B_n,q-\zeta,x)
\]
in the notation of \cite[Definition~3.3]{c156-Denham}.
\end{lemma}

\begin{proof}
In $\Q(\zeta)[q]_{(q-\zeta)}$ one has
$\Phi_d(q)=(q-\zeta)u(q)$ with $u(\zeta)=\Phi_d'(\zeta)\ne0$.
Thus $\Phi_d$ and $q-\zeta$ generate the same maximal ideal after
base change.  A Smith diagonalization over $R_d$ remains a diagonal
equivalence after this flat scalar extension, and every unit remains
a unit.  Each factor $\Phi_d^{a_i}$ therefore becomes a unit times
$(q-\zeta)^{a_i}$.
\end{proof}

For later use, recall the contribution of the first active size.
When $n=k=k(d)$, the determinant valuation is
\begin{equation}\label{c340-eq:beta}
 m_k(k)=(k-2)!.
\end{equation}
Denham's Milnor-fibre argument gives a kernel of dimension at least
this number at $q=\zeta$; see \cite[Lemma~2.11 and the proof of
Lemma~3.10]{c156-Denham}.  Since the sum of all positive local
valuations is also $(k-2)!$, the corank equals $(k-2)!$ and every
positive valuation is one.  Hence
\begin{equation}\label{c340-eq:Mk}
 M_{k,d}(x)=k!+(k-2)!(x-1)
 =k!\left(1+\frac{x-1}{k(k-1)}\right).
\end{equation}
This proves height one at the first active size for every $k$, with no
finite characteristic-polynomial computation.

\section{Equivariant Smith layers and induction calculus}
\label{c340-sec:eqsmith}

Let $R=\C[q]_{(q-\zeta)}$, let $\pi=q-\zeta$, and let $G$ be a finite
group.  Since $|G|$ is a unit in $R$, every central idempotent of
$\C G$ acts on an $R G$-module, and an $R$-free $G$-module has an
isotypic decomposition
\[
 V\cong\bigoplus_{\lambda\in\widehat G}V_\lambda\otimes_R E_\lambda,
\]
where $V_\lambda$ is an irreducible complex $G$-module and $E_\lambda$
is a free multiplicity module over $R$.  A $G$-equivariant map
$A:V\to W$ therefore decomposes as
\[
 A=\bigoplus_{\lambda\in\widehat G}
 I_{V_\lambda}\otimes A_\lambda.
\]

\begin{definition}[equivariant Smith polynomial]
\label{c340-def:eqsmith}
For each $\lambda$, let $m_{\lambda,j}$ be the number of invariant
factors of $A_\lambda$ having exact $\pi$-adic valuation $j$.  Define
\begin{equation}\label{c340-eq:eqsmith-definition}
 \mathsf{Sm}_G(A;x)
 :=\sum_{\lambda\in\widehat G}\sum_{j\ge0}
 m_{\lambda,j}[V_\lambda]x^j\in K_0(\C G)[x].
\end{equation}
Its coefficient of $x^j$ is the $j$th equivariant Smith layer of $A$.
\end{definition}

The definition is independent of the chosen isotypic identifications.
Equivalently, the coefficient of $x^j$ is the class of the direct sum of
all irreducible multiplicity spaces whose elementary divisor is
$\pi^j$.  Applying ordinary dimension to \eqref{c340-eq:eqsmith-definition}
recovers the scalar Smith polynomial.

\begin{lemma}[functorial Smith calculus]\label{entry215}\label{orig340-2}
\label{c340-lem:eqsmith-calculus}
The equivariant Smith polynomial has the following properties.
\begin{enumerate}
\item It is additive under direct sums.
\item If $A$ is $G$-equivariant and $A'$ is $H$-equivariant, then
\[
 \mathsf{Sm}_{G\times H}(A\otimes A';x)
 =\mathsf{Sm}_G(A;x)\boxtimes
  \mathsf{Sm}_H(A';x),
\]
where multiplication of the powers of $x$ records addition of the two
Smith exponents.
\item If $H\le G$ and $A$ is $H$-equivariant, then
\[
 \mathsf{Sm}_G(\Ind_H^G A;x)
 =\Ind_H^G\mathsf{Sm}_H(A;x).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
The first statement is immediate from the isotypic decomposition.  For
the second, diagonalize the multiplicity maps over the discrete
valuation ring.  Tensoring diagonal factors $\pi^a$ and $\pi^b$ gives
$\pi^{a+b}$, while the group modules form the exterior tensor product.
For the third, induction is tensoring with the free right
$R H$-module $R G$.  It therefore preserves each elementary divisor
and induces its coefficient module from $H$ to $G$.
\end{proof}

Let
\[
 \mathcal R=\prod_{n\ge0}K_0(\C\Sn_n)
\]
be completed by degree.  For $U\in K_0(\C\Sn_a)$ and
$V\in K_0(\C\Sn_b)$ define the induction product
\begin{equation}\label{c340-eq:induction-product}
 U\star V
 :=\left[\Ind_{\Sn_a\times\Sn_b}^{\Sn_{a+b}}
       (U\boxtimes V)\right].
\end{equation}
This product is associative and commutative in the Grothendieck group.
The unit is the trivial $\Sn_0$-module.  Under the normalized dimension
map
\[
 [U]\longmapsto \frac{\dim U}{n!}y^n,
 \qquad U\in K_0(\C\Sn_n),
\]
the induction product becomes ordinary multiplication of exponential
generating functions.

For the braid matrix, let
\begin{equation}\label{c340-eq:eq-M}
 \mathsf M_{n,d}(x):=
 \mathsf{Sm}_{\Sn_n}(B_n;x)
 =\sum_{j\ge0}[\cG_{n,d,j}]x^j,
 \qquad
 \boldsymbol{\mathsf M}_d(x):=
 \sum_{n\ge0}\mathsf M_{n,d}(x)\in\mathcal R[x].
\end{equation}
The scalar polynomial $M_{n,d}(x)$ is the dimension of
$\mathsf M_{n,d}(x)$.
\section{Denham's transform and the exact first-active formula}
\label{c340-sec:denham}

We recall the part of Denham's construction needed here.  For a
nonunit $f\in\C[q,q^{-1}]$, let
\[
 G(f,x,y)=1+\sum_{n\ge1}\mu(B_n,f,x)\frac{y^n}{n!}.
\]
Denham defines an alternating Smith polynomial
$\chi(\cA(\Sn_n),f,x)$ from the Salvetti chain maps and proves
\cite[Lemma~3.7]{c156-Denham}
\begin{equation}\label{c340-eq:denham-transform}
 G(f,x,y)^{-1}
 =1+\sum_{n\ge1}(-1)^n
 \chi(\cA(\Sn_n),f,x)\frac{y^n}{n!}.
\end{equation}
His Lemma~3.10 gives two local vanishing statements.  If
$\zeta^{n(n-1)}\ne1$, then
\begin{equation}\label{c340-eq:chi-zero}
 \chi(\cA(\Sn_n),q-\zeta,x)=0.
\end{equation}
If $n=k$ is the first active size, then no proper active localization
occurs, and
\begin{equation}\label{c340-eq:chi-k}
 \chi(\cA(\Sn_k),q-\zeta,x)
 =(-1)^{k-1}(x-1)(k-2)!.
\end{equation}
The sign uses the essential rank $k-1$ of the braid arrangement.

Set
\[
 G_d(x,y)=1+\sum_{n\ge1}M_{n,d}(x)\frac{y^n}{n!}.
\]
By Lemma~\ref{c340-lem:basechange}, this is $G(q-\zeta,x,y)$.  For
$2\le n<N$ with $n\ne k$, equation \eqref{c340-eq:chi-zero} applies.
Combining \eqref{c340-eq:denham-transform} and \eqref{c340-eq:chi-k} therefore
gives the formal congruence
\begin{equation}\label{c340-eq:Gcongruence}
 G_d(x,y)^{-1}
 \equiv 1-y-\frac{x-1}{k(k-1)}y^k\pmod{y^N}.
\end{equation}
Equivalently,
\begin{equation}\label{c340-eq:Ginverse}
 G_d(x,y)
 \equiv
 \frac{1}{1-y-\dfrac{x-1}{k(k-1)}y^k}
 \pmod{y^N}.
\end{equation}

\begin{remark}[the sign in Denham's displayed expansion]
The last display in \cite[Lemma~3.11]{c156-Denham} prints a plus sign
before $(x-1)y^k/[k(k-1)]$ in the inverse denominator.  Equations
\eqref{c340-eq:denham-transform} and \eqref{c340-eq:chi-k} give the minus sign
in \eqref{c340-eq:Gcongruence}.  The same sign is forced by
\eqref{c340-eq:Mk}: the coefficient of $y^k$ in $G_d$ is
$1+(x-1)/[k(k-1)]$.  The linearity conclusion drawn in that lemma is
unchanged.
\end{remark}

\begin{theorem}[exact first-active Smith polynomial]\label{entry216}\label{orig340-3}
\label{c340-thm:main}
Let $d\ge3$, and let $k=k(d)$ and $N=N(d)$ be defined by
\eqref{c340-eq:kN}.  For every $0\le n<N$,
\begin{equation}\label{c340-eq:main}
 \boxed{
 M_{n,d}(x)
 =n!\sum_{s=0}^{\lfloor n/k\rfloor}
 \binom{n-(k-1)s}{s}
 \left(\frac{x-1}{k(k-1)}\right)^s.}
\end{equation}
Equivalently, for $0\le j\le\lfloor n/k\rfloor$,
\begin{equation}\label{c340-eq:t-explicit}
 t_{n,d,j}
 =n!\sum_{s=j}^{\lfloor n/k\rfloor}
 (-1)^{s-j}
 \binom{n-(k-1)s}{s}\binom{s}{j}
 \frac{1}{[k(k-1)]^s}.
\end{equation}
\end{theorem}

\begin{proof}
Write $a=(x-1)/[k(k-1)]$.  Expanding the right side of
\eqref{c340-eq:Ginverse} as a geometric series gives
\[
 \frac1{1-y-a y^k}
 =\sum_{m\ge0}(y+a y^k)^m.
\]
To obtain total degree $n$ using exactly $s$ copies of $a y^k$ and
$m-s$ copies of $y$, one must have $m+(k-1)s=n$, so
$m=n-(k-1)s$.  The number of choices of the $s$ long terms is
$\binom{n-(k-1)s}{s}$.  Hence
\[
 [y^n]\frac1{1-y-a y^k}
 =\sum_{s=0}^{\lfloor n/k\rfloor}
   \binom{n-(k-1)s}{s}a^s.
\]
For $n<N$, congruence \eqref{c340-eq:Ginverse} identifies this coefficient
with $M_{n,d}(x)/n!$, which proves \eqref{c340-eq:main}.  Expanding
$(x-1)^s$ and taking the coefficient of $x^j$ gives
\eqref{c340-eq:t-explicit}.
\end{proof}

\begin{corollary}[renewal recurrence]\label{entry217}\label{orig340-4}\label{c340-cor:recurrence}
Within the first-active range, the normalized polynomials
$P_n(x)=M_{n,d}(x)/n!$ satisfy
\begin{equation}\label{c340-eq:recurrence}
 P_n(x)=P_{n-1}(x)+\frac{x-1}{k(k-1)}P_{n-k}(x),
\end{equation}
with $P_0=\cdots=P_{k-1}=1$ and the convention $P_j=0$ for $j<0$.
\end{corollary}

\begin{proof}
Multiply \eqref{c340-eq:Ginverse} by its denominator and compare
coefficients below degree $N$.
\end{proof}

The recurrence generates $P_n$ from steps of length one and of length $k$
with weights $1$ and $(x-1)/[k(k-1)]$; in the language of renewal theory,
$1/(1-y-ay^k)$ is the generating function of compositions into parts $1$
and $k$, which is why we refer to \eqref{c340-eq:main} as a renewal formula.

\begin{remark}[determinant consistency]
Differentiating \eqref{c340-eq:main} at $x=1$ leaves only the term $s=1$:
\[
 M_{n,d}'(1)=\frac{n!(n-k+1)}{k(k-1)}=m_k(n).
\]
This is exactly the $\Phi_d$-valuation of \eqref{c340-eq:det} because $k$
is the only active size below $N$.
\end{remark}

\subsection{The equivariant first-active renewal theorem}

Denham's construction is equivariant.  The Salvetti chain modules carry
the $\Sn_n$-action described in \cite[Proposition~3.2]{c156-Denham}, and
all boundary and comparison maps are equivariant.  Tensoring every
chain module by the global sign representation removes the uniform
orientation sign in that action.  Let $\boldsymbol\chi_{n,d}(x)$ be the
alternating equivariant Smith polynomial of the resulting localized
comparison maps.

\begin{proposition}[equivariant Denham transform]\label{entry218}\label{orig340-5}
\label{c340-prop:eq-denham}
In the completed induction ring,
\begin{equation}\label{c340-eq:eq-denham-transform}
 \boldsymbol{\mathsf M}_d(x)^{\star-1}
 =\sum_{n\ge0}(-1)^n\boldsymbol\chi_{n,d}(x).
\end{equation}
If $2\le n<N(d)$ and $n\ne k(d)$, then
$\boldsymbol\chi_{n,d}(x)=0$.  At the first active size,
\begin{equation}\label{c340-eq:eq-chi-k}
 \boldsymbol\chi_{k,d}(x)
 =(-1)^{k-1}(x-1)[K_{k,d}].
\end{equation}
\end{proposition}

\begin{proof}
After the sign untwist, fix a face orbit of block composition
$a=(a_1,\ldots,a_r)$.  Its module is induced from
$\Sn_{a_1}\times\cdots\times\Sn_{a_r}$, and its comparison map is
the tensor product of the local braid maps
$B_{a_1},\ldots,B_{a_r}$.  Lemma~\ref{c340-lem:eqsmith-calculus} therefore
turns Denham's composition sum into the coefficient of the inverse in
\eqref{c340-eq:eq-denham-transform}; applying normalized dimension recovers
\cite[Lemma~3.7]{c156-Denham}.

For the vanishing statements, use the localized cokernel complex in the
proof of \cite[Lemma~3.10]{c156-Denham}.  Its decomposition by powers of
$\pi$ is a complex of finite-dimensional $\Sn_n$-modules.  Whenever
Denham proves that this complex is exact, its alternating class vanishes
coefficient by coefficient in $K_0(\C\Sn_n)$.  This gives the first
assertion.  At $n=k$, every proper localization is a unit, while the top
map has kernel $K_{k,d}$ and all its positive exponents equal one.  The
underlying Salvetti complex is exact, so its constant classes cancel;
replacing the top unit class by its Smith polynomial contributes exactly
$(-1)^{k-1}(x-1)[K_{k,d}]$.
\end{proof}

Before the second active size, the only nonzero connected term beyond
the singleton is therefore the first active local kernel.  Put
\[
 K_{k,d}=\ker B_k(\zeta),
\]
with its natural $\Sn_k$-action.  The Hanlon--Stanley--Denham formula is
\begin{equation}\label{c340-eq:local-cyclic-module}
 [K_{k,d}]
 =\left[\Ind_{C_{k-1}}^{\Sn_k}\zeta^k\right]
 -\left[\Ind_{C_k}^{\Sn_k}\zeta^{k-1}\right],
\end{equation}
where the powers of $\zeta$ denote the corresponding one-dimensional
cyclic characters.  The virtual expression is an actual module in the
first-active situation, and
\[
 \dim K_{k,d}=(k-2)!.
\]
If $d=k(k-1)$ and $\zeta$ is primitive, this can also be written
\begin{equation}\label{c340-eq:local-lie-module}
 K_{k,d}\cong
 \Ind_{\Sn_{k-1}}^{\Sn_k}\operatorname{Lie}_{k-1}
 -\operatorname{Lie}_k.
\end{equation}

Equations \eqref{c340-eq:eq-denham-transform} and
\eqref{c340-eq:local-cyclic-module} give the induction-ring congruence
\begin{equation}\label{c340-eq:eq-inverse-congruence}
 \boldsymbol{\mathsf M}_d(x)^{\star-1}
 \equiv
 \mathbf 1_0-\mathbf 1_1-(x-1)[K_{k,d}]
 \pmod{\text{degree }\ge N},
\end{equation}
where $\mathbf 1_r$ denotes the trivial $\Sn_r$-module and the last
term lies in degree $k$.  The minus sign is the equivariant counterpart
of \eqref{c340-eq:Gcongruence}.

For $s\ge0$, define
\begin{equation}\label{c340-eq:Tnks}
 T_{n,k,s}:=
 \Ind_{(\Sn_k)^s}^{\Sn_n}K_{k,d}^{\boxtimes s},
\end{equation}
where the subgroup acts on $s$ fixed disjoint $k$-blocks and fixes the
remaining $n-ks$ letters individually.  Set $T_{n,k,0}=\C[\Sn_n]$.

\begin{theorem}[equivariant first-active renewal]\label{entry219}\label{orig340-6}
\label{c340-thm:eq-renewal}
Let $d\ge3$, and let $k=k(d)$ and $N=N(d)$.  For every $n<N$,
\begin{equation}\label{c340-eq:eq-renewal}
 \boxed{
 \mathsf M_{n,d}(x)
 =\sum_{s=0}^{\lfloor n/k\rfloor}
 \binom{n-(k-1)s}{s}(x-1)^s[T_{n,k,s}].}
\end{equation}
Equivalently, for every $j$,
\begin{equation}\label{c340-eq:eq-layer}
 \boxed{
 [\cG_{n,d,j}]
 =\sum_{s=j}^{\lfloor n/k\rfloor}
 (-1)^{s-j}\binom{s}{j}
 \binom{n-(k-1)s}{s}[T_{n,k,s}].}
\end{equation}
\end{theorem}

\begin{proof}
Invert \eqref{c340-eq:eq-inverse-congruence} in the completed induction ring:
\[
 \boldsymbol{\mathsf M}_d(x)
 \equiv
 \sum_{r\ge0}\bigl(\mathbf 1_1+(x-1)K_{k,d}\bigr)^{\star r}
 \pmod{\text{degree }\ge N}.
\]
A degree-$n$ term containing exactly $s$ copies of the degree-$k$
module has
\[
 r=n-(k-1)s
\]
factors.  There are $\binom{n-(k-1)s}{s}$ positions for those copies.
Their induction product is exactly $T_{n,k,s}$, because the remaining
factors are singleton trivial modules.  This proves
\eqref{c340-eq:eq-renewal}.  Expanding $(x-1)^s$ and taking the coefficient
of $x^j$ gives \eqref{c340-eq:eq-layer}.
\end{proof}

Taking dimensions in Theorem~\ref{c340-thm:eq-renewal} recovers
Theorem~\ref{c340-thm:main}.  The theorem also proves positivity of every
alternating Grothendieck expression in \eqref{c340-eq:eq-layer}, because its
left side is the class of an actual Smith layer.

\subsection{Path-power independence polynomials}

Let $P_m^{\,k-1}$ denote the $(k-1)$st power of the path on $m$
vertices, and let $I(G;z)$ be the independence polynomial of a graph.
The vertices of $P_{n-k+1}^{\,k-1}$ are the possible starting positions
of a length-$k$ interval in $[n]$.  An independent set is therefore a
family of pairwise disjoint length-$k$ intervals.  Consequently,
\begin{equation}\label{c340-eq:independence-polynomial}
 \boxed{
 \frac{M_{n,d}(x)}{n!}
 =I\!\left(P_{n-k+1}^{\,k-1};
       \frac{x-1}{k(k-1)}\right),
 \qquad n\ge k,
 }
\end{equation}
with the evident value $1$ for $n<k$.

The graph $P_m^{\,k-1}$ is claw-free: the neighbors of any vertex split
into the vertices to its left and to its right, and each of those sets
is a clique.  Chudnovsky and Seymour's theorem on independence
polynomials of claw-free graphs therefore applies.

\begin{corollary}[real-rootedness and ultra-log-concavity]\label{entry220}\label{orig340-7}
\label{c340-cor:ulc}
Every first-active Smith polynomial $M_{n,d}(x)$ has only real negative
zeros.  If $m=\lfloor n/k\rfloor$, then its coefficients satisfy the
Newton inequalities
\begin{equation}\label{c340-eq:newton-smith}
 \left(\frac{t_{n,d,j}}{\binom mj}\right)^2
 \ge
 \frac{t_{n,d,j-1}}{\binom m{j-1}}
 \frac{t_{n,d,j+1}}{\binom m{j+1}},
 \qquad 1\le j<m.
\end{equation}
In particular, each first-active Smith row is ultra-log-concave and
unimodal.
\end{corollary}

\begin{proof}
The independence polynomial in \eqref{c340-eq:independence-polynomial} is
real-rooted by \cite{c340-chudnovsky-seymour}, and the affine substitution
preserves reality of the roots.  The coefficients of $M_{n,d}$ are
nonnegative and its constant coefficient is positive, so it has no
nonnegative zero.  Hence every root is negative.  Newton's inequalities
then give \eqref{c340-eq:newton-smith}.
\end{proof}

\begin{corollary}[Distribution of a Smith exponent]\label{entry221}\label{smith-law}
Let $d\ge3$ and $n<N(d)$. Choose one of the $n!$ Smith entries
uniformly, and let $J$ be its $\Phi_d$-valuation. Put
$c=k(k-1)$, $b=\max(0,n-k+1)$ and $h=\min(k-1,b)$.
Then $J$ is a sum of $\lfloor n/k\rfloor$ independent Bernoulli
variables of total mean $b/c$. Moreover
\[
 d_{\rm TV}(\mathcal L(J),\operatorname{Pois}(b/c))
 \le \mathbb E J-\operatorname{Var}J
 =\frac{b(2h+1)-h(h+1)}{c^2}
 \le \frac{2k-1}{c}.
\]
In particular the Poisson error tends to zero uniformly over the
whole range before the second active size as $k\to\infty$.
\end{corollary}
\begin{proof}
The roots $r_i$ of the generating polynomial are negative by
Corollary~\ref{c340-cor:ulc}. Normalizing at one gives factors
$1-p_i+p_ix$ with $p_i=(1-r_i)^{-1}$. By
\eqref{c340-eq:independence-polynomial}, the first derivative
at one is $b/c$, and the second counts ordered disjoint pairs of
length-$k$ intervals divided by $c^2$. Thus
\[
 c^2\sum_i p_i^2=b+2\sum_{a=1}^h(b-a)
\]
counts ordered intersecting pairs, including equal intervals.
The total variation distance of a Bernoulli variable from a Poisson
variable of the same mean $p$ equals $p(1-e^{-p})\le p^2$.
Independent maximal couplings give the first inequality.
Finally $c>k$ is active since $d\mid c$, so $b\le n<N(d)\le c$.
\end{proof}

\section{Height, threshold rows, and deepest multiplicities}
\label{c340-sec:conseq}

\begin{corollary}[exact height]\label{entry222}\label{orig340-8}\label{c340-cor:height}
For $n<N(d)$,
\begin{equation}\label{c340-eq:height}
 \operatorname{Height}_{\Phi_d}(B_n)=\left\lfloor\frac nk\right\rfloor.
\end{equation}
If $n=sk+r$ with $0\le r<k$, then the multiplicity of the deepest
power is
\begin{equation}\label{c340-eq:deepest}
 t_{n,d,s}
 =\frac{n!}{[k(k-1)]^s}\binom{s+r}{s}.
\end{equation}
\end{corollary}

\begin{proof}
Let $s=\lfloor n/k\rfloor$.  In \eqref{c340-eq:main}, only the summand
indexed by $s$ can contribute to $x^s$.  Its coefficient is
\[
 \frac{n!}{[k(k-1)]^s}
 \binom{n-(k-1)s}{s}
 =\frac{n!}{[k(k-1)]^s}\binom{s+r}{s}>0.
\]
No power above $x^s$ occurs.
\end{proof}

The factorization in \eqref{c340-eq:deepest} has a direct parabolic-coset
count.  Partition $n=sk+r$ letters into $s$ unordered $k$-blocks and
$r$ singletons, order the resulting $s+r$ symbols, and choose a
vector in a $(k-2)!$-dimensional local kernel for each block.  The
number of choices is
\begin{equation}\label{c340-eq:count}
 \frac{n!}{(k!)^s s!r!}(s+r)!\,((k-2)!)^s
 =\frac{n!}{[k(k-1)]^s}\binom{s+r}{s},
\end{equation}
which equals \eqref{c340-eq:deepest}.  Section~\ref{c340-sec:parabolic}
constructs the corresponding multi-block kernel vectors.  The count \eqref{c340-eq:count} is attained in all ranks by Theorem~\ref{c340-conj:parabolic-basis}.

The first two threshold rows are particularly simple.

\begin{corollary}[one-point overlap and disjoint-block thresholds]\label{entry223}\label{orig340-9}
\label{c340-cor:threshold}
Assume $N>2k$.  Then
\begin{align}
 M_{2k-1,d}(x)
 &= (2k-1)!\left(1+\frac{x-1}{k-1}\right),
 \label{c340-eq:2kminus1}\\
 M_{2k,d}(x)
 &= (2k)!\left(
 1+\frac{k+1}{k(k-1)}(x-1)
 +\frac{1}{k^2(k-1)^2}(x-1)^2\right).
 \label{c340-eq:2k}
\end{align}
In particular,
\begin{equation}\label{c340-eq:2kminus1row}
 (t_{2k-1,d,0},t_{2k-1,d,1})
 =\left((2k-1)!\frac{k-2}{k-1},\frac{(2k-1)!}{k-1}\right),
\end{equation}
and
\begin{align}
 t_{2k,d,2}&=\frac{(2k)!}{k^2(k-1)^2},\label{c340-eq:t2}\\
 t_{2k,d,1}&=(2k)!\left(
 \frac{k+1}{k(k-1)}-\frac{2}{k^2(k-1)^2}\right),\label{c340-eq:t1}\\
 t_{2k,d,0}&=(2k)!-t_{2k,d,1}-t_{2k,d,2}.
\end{align}
\end{corollary}

\begin{proof}
In \eqref{c340-eq:main}, the coefficient for $s=1$ is $k$ when
$n=2k-1$ and $k+1$ when $n=2k$.  For $n=2k$, the coefficient for
$s=2$ is one.  Expanding in powers of $x$ gives the stated rows.
\end{proof}

For $d=12$, the active sizes begin $4,9$.  Theorem~\ref{c340-thm:main}
therefore determines every row through $n=8$.

\begin{table}[t]
\centering
\caption{Complete $\Phi_{12}$-local Smith rows before the second active
size; trailing zero multiplicities are omitted.}\label{c340-tab:d12}
\begin{tabular}{ccl}
\toprule
$n$ & height & local Smith row\\
\midrule
4&1&$(22,2)$\\
5&1&$(100,20)$\\
6&1&$(540,180)$\\
7&1&$(3360,1680)$\\
8&2&$(23800,16240,280)$\\
\bottomrule
\end{tabular}
\end{table}

The rows through $n=6$ reproduce Denham and Hanlon's table.  The
$n=7$ row had previously been obtained by exact corank computation,
and the $n=8$ second-layer multiplicity had been observed numerically.
Theorem~\ref{c340-thm:main} proves both rows in closed form and also proves
that no valuation above two occurs at $n=8$.

\section{Counterexamples to the Denham--Hanlon height conjecture}
\label{c340-sec:DH}

We first state the relevant part of the conjecture accurately.  For
an arrangement $\cA$ and irreducible polynomial $\psi$, Denham and
Hanlon call a flat $X$ $\psi$-active when $\psi$ divides the weight
factor attached to $X$ in Varchenko's determinant and the local
exponent is positive.  They define
\begin{equation}\label{c340-eq:DHmax}
 \operatorname{Max}(\psi,\cA)
 =\max_U\sum_{X\in U}
   \operatorname{Height}(\psi,\cA_X),
\end{equation}
where distinct $X,Y\in U$ must satisfy $X\wedge Y=\widehat0$.
Their Conjecture~3.3 asserts that the height equals this maximum, with
one additional unit when the top lattice element is active
\cite[Definition~3.2 and Conjecture~3.3]{c324-DH}.  The condition is a
packing condition for flats that span the ambient space; it is not a
longest-chain condition.

For a $k$-subset $S\subseteq[n]$, let
\[
 X_S=\{x\in\R^n:x_i=x_j\text{ for all }i,j\in S\}.
\]
The corresponding localization is a braid arrangement of type
$A_{k-1}$.

\begin{lemma}[meet-zero criterion for one-block braid flats]\label{entry224}\label{orig340-10}
\label{c340-lem:meet}
For distinct $k$-subsets $S,T\subseteq[n]$,
\begin{equation}\label{c340-eq:meet}
 X_S\wedge X_T=\widehat0
 \quad\Longleftrightarrow\quad X_S+X_T=\R^n
 \quad\Longleftrightarrow\quad |S\cap T|\le1.
\end{equation}
\end{lemma}

\begin{proof}
The first equivalence is the reverse-inclusion convention for the
intersection lattice.  Each flat has dimension $n-k+1$.  If
$|S\cap T|=0$, then $X_S\cap X_T$ has dimension
$n-2(k-1)$, while if $|S\cap T|=1$, the two equality blocks merge and
the intersection has the same dimension $n-2(k-1)$.  In either case,
\[
 \dim(X_S+X_T)=2(n-k+1)-[n-2(k-1)]=n.
\]
If $r=|S\cap T|\ge2$, then the intersection imposes equality on
$S\cup T$ and has dimension $n-(2k-r-1)$.  Hence
$\dim(X_S+X_T)=n+1-r<n$.
\end{proof}

\begin{theorem}[counterexample criterion]\label{entry225}\label{orig340-11}\label{c340-thm:counterfamily}
Let $d\ge3$ have first two active sizes $k<N$.  If
\begin{equation}\label{c340-eq:gapcriterion}
 N>2k-1,
\end{equation}
then the braid arrangement $A_{2k-2}$ contradicts Denham and Hanlon's
Conjecture~3.3 at $\Phi_d$.  Its actual height is one, whereas their
recursion predicts height at least two.
\end{theorem}

\begin{proof}
Set $n=2k-1$.  Condition \eqref{c340-eq:gapcriterion} places $n$ in the
first-active range, so Corollary~\ref{c340-cor:height} gives actual height
$\lfloor n/k\rfloor=1$.  Choose
\[
 S=\{1,\ldots,k\},
 \qquad
 T=\{k,k+1,\ldots,2k-1\}.
\]
Then $|S\cap T|=1$, so Lemma~\ref{c340-lem:meet} gives
$X_S\wedge X_T=\widehat0$.  Both flats are $\Phi_d$-active.  Their
localizations are copies of $A_{k-1}$, and \eqref{c340-eq:Mk} gives local
height one.  Thus the set $U=\{X_S,X_T\}$ contributes two to
\eqref{c340-eq:DHmax}.  The full $n$-letter flat is inactive because
$n<N$ and $n\ne k$.  The conjectured height is therefore at least
two.
\end{proof}

For $n=2k-1$ one has $k>n/2$, so the height-one conclusion also follows
from Denham's kernel theorem \cite[Theorem~3.1]{c156-Denham}: in that range
the specialized kernel dimension equals the determinant multiplicity.  The
additional step here is the comparison with the meet-zero packing in
Conjecture~3.3 and the arithmetic family below.

The gap condition holds for an infinite elementary family.

\begin{proposition}[prime-power family]\label{entry226}\label{orig340-12}\label{c340-prop:primepower}
Let $k=p^a\ge4$ be a prime power and set $d=k(k-1)$.  Then $k$ is the
first active size and $N(d)>2k$.  Consequently every such $k$ gives a
counterexample at
\begin{equation}\label{c340-eq:family}
 (n,d)=(2k-1,k(k-1)),
\end{equation}
and the exact second-layer row at $n=2k$ is given by
\eqref{c340-eq:2k}.
\end{proposition}

\begin{proof}
For $r<k$, one has $r(r-1)<k(k-1)$, so $d\nmid r(r-1)$ and $k$ is
first active.  Suppose that $k<r\le2k$ is active and write
$r=k+s$ with $1\le s\le k$.  Reduction modulo $k$ gives
\[
 s(s-1)\equiv0\pmod{k}.
\]
Since $k$ is a prime power and consecutive integers are coprime,
$s\equiv0$ or $1\pmod{k}$.  In the stated range, $s$ is therefore
$1$ or $k$.  Reduction modulo $k-1$ gives, in both cases,
$r(r-1)\equiv2\pmod{k-1}$, which is nonzero because $k\ge4$.
This contradiction proves $N(d)>2k$.  Theorem
\ref{c340-thm:counterfamily} and Corollary~\ref{c340-cor:threshold} now apply.
\end{proof}

Taking $k=2^a$ for $a\ge2$ already yields infinitely many examples.
The first two are
\begin{align*}
 k=4:&\quad (n,d)=(7,12),\qquad
 M_{7,12}(x)=3360+1680x,\\
 k=5:&\quad (n,d)=(9,20),\qquad
 M_{9,20}(x)=272160+90720x.
\end{align*}
At $(7,12)$, two active four-subsets meeting in one letter satisfy the
meet-zero condition and force the conjectured lower bound two.  At
$(8,12)$, disjoint active four-subsets first exist, and the actual
height becomes two.  Thus the original $(8,12)$ computation remains
important as the first disjoint-block second layer, while its role is
structural rather than counterexample-producing.

\subsection{A laminar replacement}
\label{c340-subsec:laminar}

Call a subset $S\subseteq[n]$ with $|S|\ge2$ \emph{$d$-active} if
$d\mid|S|(|S|-1)$.  This is exactly the $\Phi_d$-activity of the one-block
flat $X_S$, and $[n]$ itself is $d$-active exactly when the top flat is.  A
family of subsets is \emph{laminar} if any two of its members are disjoint
or nested.  Theorem~\ref{c340-thm:superadditive} below shows that disjoint
active supports contribute additively to the height for every $n$; this is
the part of the Denham--Hanlon recursion that survives
Theorem~\ref{c340-thm:counterfamily}.  Their meet-zero condition also admits
supports sharing one letter, and Lemma~\ref{c340-lem:meet} shows that for
one-block flats this is the only difference between meet-zero and disjoint.
The weighted formula gives the exact replacement for meet-zero.

\begin{theorem}[Exact laminar height formula]\label{entry227}\label{orig340-13}\label{c340-conj:laminar}
For every $d\ge1$ and $n\ge1$,
\[
 \operatorname{Height}_{\Phi_d}(B_n)
 =\max\bigl\{|\mathcal F|:\mathcal F\text{ a laminar family of
 $d$-active subsets of }[n]\bigr\}.
\]
\end{theorem}
\begin{proof}
In Corollary~\ref{c156-thm:largest} set every crossing weight equal
to $q$. Write $h_d(n)$ for the exponent of $\Phi_d$ in the largest
Smith factor on $n$ letters. The lcm of the child products gives
\[
 h_d(1)=0,\qquad
 h_d(n)=\mathbf1_{d\mid n(n-1)}+
 \max_{1\le a<n}\{h_d(a)+h_d(n-a)\}\quad(n\ge2).
\]
Thus $h_d(n)$ counts the largest possible number of active
internal vertices of a binary tree with $n$ leaves. Their leaf sets
are laminar. Conversely, add the full set and all singletons to a
laminar family. The inclusion tree becomes binary by refining each
multiple split, without losing a prescribed set. This proves equality.
The isolation of inverse entries in Part~\ref{book156} is what rules
out cancellation when the crossing weights coincide.
\end{proof}

\begin{corollary}[Zagier's denominator and Hanlon--Stanley Conjecture 4.1]\label{entry228}
\label{sharp-zagier}
The monic reduced common denominator of $B_n(q)^{-1}$ is
$\prod_{d\ge1}\Phi_d(q)^{h_d(n)}$. It divides
\[
 \prod_{j=2}^n(1-q^{j(j-1)})^{\lfloor n/j\rfloor}.
\]
The product with every displayed exponent replaced by one is a
common denominator exactly for $n\le7$. Equivalently, the largest
Smith exponent equals the number of active sizes simultaneously
for all orders exactly in those ranks. At a prime power $k$, and
also at order $2k$ for $k$ an odd prime power, the height is
$2\lfloor n/k\rfloor-\mathbf1_{k\mid n}$ for every $n\ge1$.
\end{corollary}
\begin{proof}
Local Smith reduction identifies the largest factor with the
reduced common denominator. Distinct members of a laminar family
of a common size $j$ are disjoint, giving the divisibility bound.
A chain realizes one occurrence of every active size.

For the stated orders the active sizes are $0,1\bmod k$ among
sizes at least two. Their count is
$g(n)=\lfloor n/k\rfloor+\lfloor(n-1)/k\rfloor$.
For $a+b=n$ one has $g(a)+g(b)\le g(n)$, with a loss of at
least one if $n\equiv0,1\bmod k$. Indeed in
$g(x)=2\lfloor x/k\rfloor-\mathbf1_{k\mid x}$ a carry loses two,
and without a carry a sum of residues zero or one has respectively
two or at least one zero summand. The recursion gives $h_d\le g$,
and the chain gives equality. For $d=1$ every size is active.

For all other orders the smallest active size is at least four.
Up to seven leaves two active sets cannot be disjoint, so equality
again holds. At order twelve the first two active sizes are four
and nine. For every $n\ge8$ take two disjoint four-sets, then nest
their union inside one set of each larger active size. This gives
strict inequality. The first failure at eight was found by
Meljanac and Svrtan~\cite{c156-MS}. Compare Zagier~\cite{c154-Zagier}
and Hanlon and Stanley~\cite[Conjecture~4.1]{c324-HS}.
\end{proof}

In particular disjoint supports, together with the increment at an
active root, give the exact recursion in all ranks. At the first
two active sizes $k<N$, the height is $\lfloor n/k\rfloor$ for
$n<N$ and $1+\lfloor N/k\rfloor$ at $N$. Indeed below $N$ one
packs disjoint $k$-sets and at $N$ one adds the root. These formulas
also imply height invariance for any two orders with the same active
sizes through $n$.

Since the maximal members of a laminar family are pairwise disjoint, the
right side $h_d(n)$ satisfies
\begin{equation}\label{c340-eq:laminar-recursion}
 h_d(n)=[\,d\mid n(n-1)\,]
 +\max\Bigl\{\sum_ih_d(r_i):\ r_i<n\text{ $d$-active},\ \sum_ir_i\le n\Bigr\},
\end{equation}
the maximum over families of pairwise disjoint active blocks, including the
empty family.  This is Denham and Hanlon's recursion with meet-zero replaced
by disjointness.  Theorem~\ref{c340-thm:superadditive} proves the inequality
$\ge$ for the packing part of \eqref{c340-eq:laminar-recursion} and the
monotonicity of the height in $n$.  Taking one child of size $n-1$ proves the active-root
increment $h_d(n)\ge h_d(n-1)+1$ whenever $n\ge2$ is active.

\begin{table}[t]
\centering
\caption{The laminar maximum against every height determined in this paper.
Rows marked $p$ are residue-characteristic computations; reduction modulo a
prime can only increase the number of invariant factors of valuation at
least $j$, so those entries are upper bounds for the characteristic-zero
height. The preceding theorem gives the characteristic-zero height independently.}\label{c340-tab:laminar}
\small
\begin{tabular}{@{}llccl@{}}
\toprule
$(n,d)$ & active sizes $\le n$ & laminar max & height & status\\
\midrule
$n<N(d)$, $d\ge3$ & $\{k\}$ & $\lfloor n/k\rfloor$ & $\lfloor n/k\rfloor$ & Corollary~\ref{c340-cor:height}\\
$(k+1,k)$, $k\in\{3,4,5,7,8,9\}$ & $\{k,k+1\}$ & $2$ & $2$ & Theorem~\ref{c340-thm:automatic-adjacent-splitting}\\
$(k+1,2k)$, $k\in\{3,5,7,9\}$ & $\{k,k+1\}$ & $2$ & $2$ & sign twist\\
$(n,1)$, $(n,2)$ & all $r\le n$ & $n-1$ & $n-1$ & \cite[Theorem~3.1]{c324-DH}\\
$(5,3)$ & $3,4$ & $2$ & $2$ & Computational result~\ref{c340-comp:N3N4}\\
$(5,4)$ & $4,5$ & $2$ & $2$ & Computational result~\ref{c340-comp:N3N4}\\
$(6,3)$, $(6,6)$ & $3,4,6$ & $3$ & $3$ & Computational result~\ref{c340-comp:N3N4}, $p$\\
$(6,4)$ & $4,5$ & $2$ & $2$ & Computational result~\ref{c340-comp:N3N4}\\
$(7,3)$, $(7,6)$ & $3,4,6,7$ & $4$ & $4$ & Computational result~\ref{c340-comp:N3N4}, $p$\\
$(7,4)$ & $4,5$ & $2$ & $2$ & Computational result~\ref{c340-comp:N3N4}\\
$(8,3)$, $(8,6)$ & $3,4,6,7$ & $4$ & $4$ & Computational result~\ref{c340-comp:N3N4}, $p$\\
$(8,4)$ & $4,5,8$ & $3$ & $3$ & Computational result~\ref{c340-comp:N3N4}, $p$\\
\bottomrule
\end{tabular}
\end{table}

\section{Cyclotomic Bockstein filtration}
\label{c340-sec:bockstein}

The complete Smith row admits a canonical filtration interpretation.
Work in the completed local ring
\[
 \widehat R=\C[[\pi]],\qquad \pi=q-\zeta.
\]
For $s\ge1$, define
\begin{equation}\label{c340-eq:survivor-definition}
 \cZ_s(B_n):=
 \left\{\bar v\in\C^{\Sn_n}:
 \begin{array}{l}
 \text{there exists }v(\pi)\in\widehat R^{\Sn_n}
 \text{ with }v(0)=\bar v,\\
 B_n(q)v(\pi)\in\pi^s\widehat R^{\Sn_n}
 \end{array}\right\}.
\end{equation}
Thus $\cZ_1(B_n)=\ker B_n(\zeta)$ and
\[
 \cZ_1\supseteq\cZ_2\supseteq\cdots.
\]
In the language of the Bockstein spectral sequence of the two-term complex
$\widehat R^{\Sn_n}\xrightarrow{B_n}\widehat R^{\Sn_n}$ reduced modulo
$\pi$, whose first page is $\ker B_n(\zeta)\oplus\coker B_n(\zeta)$,
$\cZ_s(B_n)$ consists of the kernel classes that survive to the $s$th page;
we call its elements survivors of order $s$.  The action of $\Sn_n$
preserves every $\cZ_s(B_n)$.

\begin{proposition}[Smith layers as Bockstein pages]\label{entry229}\label{orig340-14}
\label{c340-prop:bockstein-pages}
For every $s\ge1$,
\begin{equation}\label{c340-eq:page-quotient}
 \cZ_s(B_n)/\cZ_{s+1}(B_n)\cong\cG_{n,d,s}.
\end{equation}
Consequently
\begin{equation}\label{c340-eq:Z-sum}
 [\cZ_s(B_n)]=\sum_{j\ge s}[\cG_{n,d,j}],
 \qquad
 \dim\cZ_s(B_n)=\sum_{j\ge s}t_{n,d,j}.
\end{equation}
\end{proposition}

\begin{proof}
In Smith coordinates, a diagonal factor $\pi^a$ contributes one
special-fibre vector to $\cZ_s$ exactly when $a\ge s$.  It contributes
to the quotient in \eqref{c340-eq:page-quotient} exactly when $a=s$.
Invertible filtered changes of basis preserve the survivor filtration
and the group action.
\end{proof}

Combining Proposition~\ref{c340-prop:bockstein-pages} with
Theorem~\ref{c340-thm:eq-renewal} gives every page in closed form.

\begin{corollary}[equivariant survivor formula]\label{entry230}\label{orig340-15}
\label{c340-cor:survivor-formula}
Let $m=\lfloor n/k\rfloor$ and $n<N(d)$.  For $1\le s\le m$,
\begin{equation}\label{c340-eq:survivor-module}
 \boxed{
 [\cZ_s(B_n)]
 =\sum_{u=s}^{m}(-1)^{u-s}
 \binom{u-1}{s-1}
 \binom{n-(k-1)u}{u}[T_{n,k,u}].}
\end{equation}
Taking dimensions gives
\begin{equation}\label{c340-eq:survivor-dimension}
 \boxed{
 \dim\cZ_s(B_n)
 =n!\sum_{u=s}^{m}(-1)^{u-s}
 \binom{u-1}{s-1}
 \binom{n-(k-1)u}{u}
 \frac{1}{[k(k-1)]^u}.}
\end{equation}
\end{corollary}

\begin{proof}
Sum \eqref{c340-eq:eq-layer} over $j\ge s$ and use
\[
 \sum_{j=s}^{u}(-1)^{u-j}\binom uj
 =(-1)^{u-s}\binom{u-1}{s-1}.
\]
The dimension of $T_{n,k,u}$ is
$n!/[k(k-1)]^u$.
\end{proof}

The first page has a familiar bilinear form.  Write
\[
 B_n(\zeta+\pi)=B_0+\pi B_1+O(\pi^2).
\]
On $\ker B_0$, define
\begin{equation}\label{c340-eq:first-bockstein-form}
 \beta_1(v,w)=v^{\mathsf T}B_1w.
\end{equation}
This agrees, up to the unit $\zeta$, with the derivative normalization
used in Section~\ref{c340-sec:parabolic}.

\begin{proposition}[radical of the first form]\label{entry231}\label{orig340-16}
\label{c340-prop:first-radical}
The first Bockstein form satisfies
\begin{equation}\label{c340-eq:first-radical}
 \operatorname{rad}\beta_1=\cZ_2(B_n),
 \qquad
 \operatorname{rank}\beta_1=t_{n,d,1}.
\end{equation}
After quotienting by this radical, the next Schur-complement form is the
second Bockstein form on $\cZ_2/\cZ_3$, and the construction continues
page by page.
\end{proposition}

\begin{proof}
Reduce to a symmetric Smith block.  A factor of valuation one gives a
nonzero first derivative pairing, while a factor of valuation at least
two lies in its radical.  Orthogonal block elimination gives the next
form on the radical.  The statement follows by summing the Smith
blocks.
\end{proof}

For $(n,d)=(7,12)$, the row $(3360,1680)$ gives
\[
 \dim\cZ_1=1680,\qquad \cZ_2=0,
\]
so the first Bockstein form is nondegenerate.  At $(8,12)$,
\[
 \dim\cZ_1=16520,\qquad
 \dim\cZ_2=280,\qquad
 \cZ_3=0.
\]
Thus the first form has rank $16240$ and a $280$-dimensional radical.
In the $(4,4)$ Young block, the local row $(5,8,1)$ similarly gives a
nine-dimensional first page, an eight-dimensional first-form image,
and a one-dimensional second page.
\section{Parabolic chamber cosets and the first graded form}
\label{c340-sec:parabolic}

The exact formula suggests that the relevant packing operation uses
disjoint support blocks.  We now identify the same threshold in the
first graded form of the Varchenko matrix.

Fix a primitive $d$th root $\zeta$ and let $k=k(d)$.  For a
$k$-subset $S\subseteq[n]$, the chambers incident to $X_S$ are the
total orders in which the elements of $S$ occupy consecutive
positions.  Contract $S$ to one block symbol.  A fixed order $s$ of
the contracted alphabet determines a set
\[
 P(S,s)=\{\text{orders with internal order on $S$ arbitrary and
 contracted order }s\}.
\]
This is a coset of the standard parabolic subgroup $\Sn_S\cong\Sn_k$.

For total orders $C,D$, let $\delta(C,D)$ denote their Kendall
distance.  Write $C|_S$ for the induced order on $S$.

\begin{lemma}[distance separation]\label{entry232}\label{orig340-17}\label{c340-lem:separation}
If $C\in P(S,s)$ and $D$ is any chamber, then
\begin{equation}\label{c340-eq:separation}
 \delta(C,D)=\delta_S(C|_S,D|_S)+c(s,D),
\end{equation}
where $c(s,D)$ is independent of the internal order $C|_S$.
\end{lemma}

\begin{proof}
Pairs inside $S$ contribute the first term.  For a pair with one
letter in $S$ and one outside, its order in $C$ depends only on the
position of the contracted block in $s$.  Pairs outside $S$ also
depend only on $s$.  Their total contribution is $c(s,D)$.
\end{proof}

Let $B_S$ be the local $k!\times k!$ braid Varchenko matrix.  For
$u\in\ker B_S(\zeta)$, define $E_{S,s}u$ on all chambers by placing
$u$ on $P(S,s)$ and zero elsewhere.

\begin{proposition}[parabolic-coset kernel extension]\label{entry233}\label{orig340-18}
\label{c340-prop:kernel-extension}
For every $u\in\ker B_S(\zeta)$,
\begin{equation}\label{c340-eq:kernel-extension}
 B_n(\zeta)E_{S,s}u=0.
\end{equation}
More generally, if $S_1,\ldots,S_a$ are pairwise disjoint active
$k$-subsets, then a tensor product of local kernel vectors extends on
a coset of the Young subgroup
$\Sn_{S_1}\times\cdots\times\Sn_{S_a}$ to a global kernel vector.
\end{proposition}

\begin{proof}
For a chamber $D$, Lemma~\ref{c340-lem:separation} gives
\[
 (B_n(\zeta)E_{S,s}u)_D
 =\zeta^{c(s,D)}
   \sum_x\zeta^{\delta_S(x,D|_S)}u_x
 =\zeta^{c(s,D)}(B_S(\zeta)u)_{D|_S}=0.
\]
For disjoint blocks, the distance separates into the sum of all
internal distances and a term independent of every internal order.
The corresponding sum factors as a product of local matrix-vector
products, so the same argument applies.
\end{proof}

The same separation of distances turns lifts on disjoint supports into
lifts on their union, for every $n$ and every $d$.

\begin{theorem}[survivors on disjoint supports]\label{entry234}\label{orig340-19}\label{c340-thm:superadditive}
Let $S_1,\ldots,S_m\subseteq[n]$ be pairwise disjoint with $|S_i|=r_i\ge2$,
and let $h_i\ge0$ satisfy $\cZ_{h_i}(B_{r_i})\ne0$.  Then
$\cZ_{h_1+\cdots+h_m}(B_n)\ne0$.  Consequently, for every $n$,
\begin{equation}\label{c340-eq:superadditive}
 \operatorname{Height}_{\Phi_d}(B_n)\ \ge\ \sum_{i=1}^m
 \operatorname{Height}_{\Phi_d}(B_{r_i}),
\end{equation}
$\operatorname{Height}_{\Phi_d}(B_n)$ is nondecreasing in $n$, and
$\operatorname{Height}_{\Phi_d}(B_n)\ge\lfloor n/k(d)\rfloor$.  If moreover
$r_1+\cdots+r_m=n$ and $H=\Sn_{S_1}\times\cdots\times\Sn_{S_m}$, then
placing $\cZ_{h_1}(B_{r_1})\boxtimes\cdots\boxtimes\cZ_{h_m}(B_{r_m})$ on
the coset of orders in which the blocks occupy consecutive positions in the
order $S_1,\ldots,S_m$ extends to an $\Sn_n$-equivariant injection
\begin{equation}\label{c340-eq:superadditive-embedding}
 \Ind_H^{\Sn_n}\bigl(\cZ_{h_1}(B_{r_1})\boxtimes\cdots\boxtimes
 \cZ_{h_m}(B_{r_m})\bigr)
 \longrightarrow\cZ_{h_1+\cdots+h_m}(B_n).
\end{equation}
\end{theorem}

\begin{proof}
Choose $v_i(\pi)\in\widehat R^{\Sn_{r_i}}$ with $v_i(0)\ne0$ and
$B_{r_i}(q)v_i(\pi)\in\pi^{h_i}\widehat R^{\Sn_{r_i}}$, and fix a
contracted order $s$ in which the $m$ block symbols and the remaining
letters are placed in any way.  Place $v_1\otimes\cdots\otimes v_m$ on the
coset $P(S_1,\ldots,S_m;s)$ of orders with these contracted positions and
arbitrary internal orders.  For any order $D$, the Kendall distance from an
order $C$ of this coset is the sum of the internal distances
$\delta_{S_i}(C|_{S_i},D|_{S_i})$ and a term $c(s,D)$ independent of all
internal orders, because a pair of letters not inside one block has its
order in $C$ fixed by $s$.  Hence
\[
 \bigl(B_n(q)\,E(v_1\otimes\cdots\otimes v_m)\bigr)_D
 =q^{c(s,D)}\prod_{i=1}^m\bigl(B_{r_i}(q)v_i\bigr)_{D|_{S_i}}
 \in\pi^{h_1+\cdots+h_m}\widehat R,
\]
and the reduction of the placed vector is
$E(v_1(0)\otimes\cdots\otimes v_m(0))\ne0$.  This proves the first
assertion.  Inequality \eqref{c340-eq:superadditive} follows by taking each
$h_i$ maximal, monotonicity is the case $m=1$, $S_1=[n-1]$, and the last
inequality is the case of $\lfloor n/k\rfloor$ blocks of size $k$ with
$h_i=1$, using $K_{k,d}\ne0$.

When the blocks tile $[n]$, an order lies in a translate
$gP(S_1,\ldots,S_m;s)=P(gS_1,\ldots,gS_m;gs)$ for at most one tuple
$(gS_1,\ldots,gS_m)$, namely its consecutive segments of lengths
$r_1,\ldots,r_m$, so distinct cosets $gH$ give translates with disjoint
supports.  The placement is $H$-equivariant, and each translate carries a
copy of $\cZ_{h_1}(B_{r_1})\boxtimes\cdots\boxtimes\cZ_{h_m}(B_{r_m})$
inside the $\Sn_n$-stable space $\cZ_{h_1+\cdots+h_m}(B_n)$.  The sum over
$\Sn_n/H$ is therefore direct, and it is the induced module.
\end{proof}

Theorem~\ref{c340-thm:deepest-induced} below is the case $r_i=k$, $h_i=1$ of
\eqref{c340-eq:superadditive-embedding}, where the exact formula shows that the
injection is an isomorphism onto the deepest layer.  Outside the
first-active range the inequality \eqref{c340-eq:superadditive} is the disjoint-support
inequality in Theorem~\ref{c340-conj:laminar}.

To describe the first Smith layer, work over
$\C[q]_{(q-\zeta)}$ with uniformizer $\pi=q-\zeta$.  For a symmetric
matrix $A(q)$ and vectors $v,w\in\ker A(\zeta)$, we normalize the first
graded pairing by
\begin{equation}\label{c340-eq:firstpair}
 \beta_A(v,w)=\zeta\,v^{\mathsf T}A'(\zeta)w.
\end{equation}
Multiplication by the unit $\zeta$ does not affect degeneracy.  The
pairing is nondegenerate precisely when every positive local invariant
factor valuation is one.  This follows by identifying the map
$\ker \overline A\to\operatorname{coker}\overline A$ induced by
$A/\pi$; symmetry identifies the target with the dual of the kernel.

For contracted orders $s,s'$, let $d_1(s,s')$ be the number of
discordant pairs of non-block letters, and let $d_2(s,s')$ be the
number of non-block letters that lie on opposite sides of the block
in $s$ and $s'$.  Set
\begin{equation}\label{c340-eq:cweighted}
 c_k(s,s')=d_1(s,s')+k d_2(s,s').
\end{equation}

\begin{theorem}[tensor factorization of the first graded pairing]\label{entry235}\label{orig340-20}
\label{c340-thm:tensor}
Fix a support $S$.  For $u,u'\in\ker B_S(\zeta)$ and contracted
orders $s,s'$,
\begin{equation}\label{c340-eq:tensorpair}
 \beta_{B_n}(E_{S,s}u,E_{S,s'}u')
 =\zeta^{c_k(s,s')}\,\beta_{B_S}(u,u').
\end{equation}
Consequently the first graded pairing on the span of all
$E_{S,s}u$ with fixed $S$ is
\begin{equation}\label{c340-eq:tensor}
 \beta_{B_S}\otimes Z_{n,k}(\zeta),
 \qquad
 Z_{n,k}(\zeta)=
 \bigl(\zeta^{c_k(s,s')}\bigr)_{s,s'}.
\end{equation}
The second factor is the weighted Varchenko matrix of the contracted
braid arrangement, with weight exponent $k$ on pairs incident to the
block symbol and exponent one on all other pairs.
\end{theorem}

\begin{proof}
For $C\in P(S,s)$ and $D\in P(S,s')$,
\[
 \delta(C,D)=\delta_S(C|_S,D|_S)+c_k(s,s').
\]
Differentiating $q^{\delta(C,D)}$, multiplying by the normalizing unit
$\zeta$, and summing against $u,u'$ yields
\begin{align*}
 \beta_{B_n}(E_{S,s}u,E_{S,s'}u')
 &=\zeta^{c_k(s,s')}
 \sum_{x,y}\bigl(\delta_S(x,y)+c_k(s,s')\bigr)
 \zeta^{\delta_S(x,y)}u_xu'_y.
\end{align*}
The term multiplied by $c_k(s,s')$ is
$u^{\mathsf T}B_S(\zeta)u'$ and vanishes.  The remaining term is exactly
$\zeta^{c_k(s,s')}\beta_{B_S}(u,u')$, which proves
\eqref{c340-eq:tensorpair}.  The weighted Varchenko interpretation is
immediate from \eqref{c340-eq:cweighted}.
\end{proof}

\begin{proposition}[disjoint-support singularity threshold]\label{entry236}\label{orig340-21}
\label{c340-prop:Zthreshold}
Assume $n<N(d)$.  Then the contracted factor $Z_{n,k}(\zeta)$ is
nonsingular if and only if
\begin{equation}\label{c340-eq:Zthreshold}
 n<2k.
\end{equation}
\end{proposition}

\begin{proof}
Apply the weighted Varchenko determinant formula
\cite{c156-Varchenko,c340-bv}.  A positive-multiplicity flat in the contracted
braid arrangement is indexed by a subset $T$ of the contracted
alphabet with $|T|\ge2$.

If $T$ does not contain the block symbol, its squared weight is
$\zeta^{|T|(|T|-1)}$.  Since $k$ is the first active size and
$|T|\le n-k<N$, this weight is one exactly when $|T|=k$.  Such a
subset exists exactly when $n-k\ge k$, which means $n\ge2k$.

If $T$ contains the block symbol and $|T|=t$, its squared weight is
\[
 \zeta^{(t-1)(t-2+2k)+k(k-1)}
 =\zeta^{(k+t-1)(k+t-2)}.
\]
This corresponds to an actual support of size $k+t-1$, which lies
strictly between $k$ and $n<N$ and is therefore inactive.  No other
factor can vanish.
\end{proof}

By \eqref{c340-eq:Mk}, the local pairing $\beta_{B_S}$ is nondegenerate.
Proposition~\ref{c340-prop:Zthreshold} therefore says that the fixed-support
first graded pairing is nondegenerate through $n=2k-1$ and becomes
singular at $n=2k$, precisely when a disjoint active support first
exists.  This is the local graded-form counterpart of
Corollary~\ref{c340-cor:threshold}.  The Denham--Hanlon meet-zero condition
also allows supports meeting in one letter, so it crosses its own
packing threshold one letter too early.

\section{Deepest modules, block-permutation sectors, and parabolic bases}
\label{c340-sec:young-fourier}

Theorem~\ref{c340-thm:eq-renewal} determines the deepest layer for every
remainder, not only at an exact block multiple.

\begin{corollary}[deepest module in the full first-active range]\label{entry237}\label{orig340-22}
\label{c340-cor:deepest-module}
Write
\[
 n=mk+r<N(d),\qquad 0\le r<k.
\]
Then
\begin{equation}\label{c340-eq:deepest-module-general}
 \boxed{
 \cG_{n,d,m}\cong
 \binom{m+r}{m}
 \Ind_{(\Sn_k)^m}^{\Sn_n}K_{k,d}^{\boxtimes m}.}
\end{equation}
The isomorphism class is determined by this formula.  When $r>0$, the
displayed multiplicity does not select a canonical decomposition into
individual copies.
\end{corollary}

\begin{proof}
Only the term $s=m$ in \eqref{c340-eq:eq-renewal} contributes to the
coefficient of $x^m$.  Since
$n-(k-1)m=m+r$, its multiplicity is $\binom{m+r}{m}$.
\end{proof}

At an exact block multiple, the module has a direct parabolic
realization that will also explain its block-permutation symmetry.

\begin{theorem}[parabolic realization at an exact block multiple]\label{entry238}\label{orig340-23}
\label{c340-thm:deepest-induced}
Assume $n=mk<N(d)$, and let
$H=(\Sn_k)^m\le\Sn_{mk}$ be the Young subgroup on $m$ consecutive
$k$-blocks.  Then
\begin{equation}\label{c340-eq:deepest-induced}
 \cG_{mk,d,m}=\cZ_m(B_{mk})
 \cong\Ind_H^{\Sn_{mk}}K_{k,d}^{\boxtimes m}.
\end{equation}
\end{theorem}

\begin{proof}
Theorem~\ref{c340-thm:superadditive} with $r_i=k$ and $h_i=1$ gives an
equivariant injection $\Ind_H^{\Sn_{mk}}K_{k,d}^{\boxtimes m}\to\cZ_m(B_{mk})$.
Its source has dimension
\[
 \frac{(mk)!}{(k!)^m}\bigl((k-2)!\bigr)^m
 =\frac{(mk)!}{[k(k-1)]^m},
\]
which is the deepest multiplicity \eqref{c340-eq:deepest} with $r=0$, and
$\cZ_m(B_{mk})=\cG_{mk,d,m}$ because $\cZ_{m+1}(B_{mk})=0$.  The injection
is an isomorphism.
\end{proof}

For general $n=mk+r$, the normalizer of $H=(\Sn_k)^m$ is
\[
 N_H=(\Sn_k\wr\Sn_m)\times\Sn_r.
\]
The quotient $N_H/H\cong\Sn_m\times\Sn_r$ acts by permutations of the
active blocks and of the unused letters.  Decomposing its regular
representation gives the following refinement.

\begin{theorem}[isotypic decomposition under block permutations]\label{entry239}\label{orig340-24}
\label{c340-thm:young-fourier}
For $n=mk+r<N(d)$,
\begin{align}\label{c340-eq:young-fourier-general}
 \Ind_H^{\Sn_n}K_{k,d}^{\boxtimes m}
 \cong
 \bigoplus_{\substack{\lambda\vdash m\\\mu\vdash r}}
 f^\lambda f^\mu\,
 \Ind_{(\Sn_k\wr\Sn_m)\times\Sn_r}^{\Sn_n}
 \left(K_{k,d}^{\otimes m}\otimes S^\lambda\boxtimes S^\mu\right).
\end{align}
If $F_{k,d}=\ch K_{k,d}$, its Frobenius characteristic is
\begin{equation}\label{c340-eq:young-fourier-frob}
 F_{k,d}^{\,m}p_1^r
 =\sum_{\substack{\lambda\vdash m\\\mu\vdash r}}
 f^\lambda f^\mu s_\lambda[F_{k,d}]s_\mu.
\end{equation}
At $r=0$, this reduces to
\begin{equation}\label{c340-eq:young-fourier-exact}
 \Ind_{\Sn_k\wr\Sn_m}^{\Sn_{mk}}
 \left(K_{k,d}^{\otimes m}\otimes\C[\Sn_m]\right)
 \cong
 \bigoplus_{\lambda\vdash m}f^\lambda
 \Ind_{\Sn_k\wr\Sn_m}^{\Sn_{mk}}
 \left(K_{k,d}^{\otimes m}\otimes S^\lambda\right).
\end{equation}
\end{theorem}

\begin{proof}
Induce first from $H$ to its normalizer.  The module
$K_{k,d}^{\boxtimes m}$ extends to the wreath product by permutation of
tensor factors, while $\Sn_r$ acts trivially on the seed.  Hence
\[
 \Ind_H^{N_H}K_{k,d}^{\boxtimes m}
 \cong K_{k,d}^{\otimes m}\otimes
       \C[\Sn_m]\boxtimes\C[\Sn_r].
\]
Decompose both regular representations and induce from $N_H$ to
$\Sn_n$.  The characteristic identity is the standard wreath-product
plethysm formula together with the Frobenius characteristic
$p_1^r$ of the regular $\Sn_r$-module.
\end{proof}

\subsection{Parabolic bases in the height-one range}

For $k\le n<\min(2k,N)$ the height is one, so $\ker B_n(\zeta)=\cZ_1(B_n)$
is the whole positive Smith module, of dimension $(n-k+1)\,n!/[k(k-1)]$ by
Theorem~\ref{c340-thm:main}.  This is exactly the number of vectors $E_{S,s}u$
with $S$ a $k$-subset of $[n]$, $s$ one of the $(n-k+1)!$ orders of the
contracted alphabet, and $u$ running through a basis of $K_{k,d}$.

\begin{computationalresult}[Parabolic bases]\leavevmode\par\label{c340-comp:parabolic-basis}
For $(n,d)\in\{(5,12),(6,12),(7,12),(6,20),(7,20)\}$ the vectors
$E_{S,s}u$ are linearly independent and therefore form a basis of
$\ker B_n(\zeta_d)$.  The certificate is a nonzero maximal minor of the
matrix of these vectors modulo the prime $61$, which contains primitive
twelfth and twentieth roots of unity; a nonzero minor modulo a prime lifts
to characteristic zero, and the count of vectors equals
$\dim\ker B_n(\zeta_d)$.
\end{computationalresult}

\begin{proposition}[reduction to the final shuffle kernel]\label{entry240}\label{orig340-25}
\label{c340-prop:parabolic-reduction}
Let $k\le n<\min(2k,N)$, let $R_{\Theta_{n-1}(\zeta)}$ denote right
multiplication on $\C[\Sn_n]$, and write $V_n$ for the span of all
$E_{S,s}u$.  Then
\[
 \ker R_{\Theta_{n-1}(\zeta)}\subseteq V_n\subseteq\ker B_n(\zeta),
 \qquad
 \ker\overline T_n\subseteq\im\overline\Theta_{n-1},
\]
and the vectors $E_{S,s}u$ whose block symbol is last in $s$ are sent by
$x\mapsto x\Theta_{n-1}(\zeta)$ into $\ker\overline T_n$.  If
$V_{n-1}=\ker B_{n-1}(\zeta)$, then $V_n=\ker B_n(\zeta)$ if and only if
these images form a basis of $\ker\overline T_n$.
\end{proposition}

\begin{proof}
Right multiplication by $\Theta_{n-1}$ acts within the left cosets
$\sigma\Sn_{n-1}$, which are the sets of orders with a prescribed last
letter, so $\ker R_{\Theta_{n-1}(\zeta)}$ is the direct sum over the last
letter $a$ of $\ker B_{n-1}(\zeta)$ on the orders of $[n]\setminus\{a\}$.
A vector $E_{S,s}u$ whose block symbol is not last in $s$ is supported on
orders with last letter $a\notin S$, and on those orders it is the
parabolic vector of $[n]\setminus\{a\}$ with the same block; conversely
every parabolic vector of $[n]\setminus\{a\}$ arises in this way.  Hence
the span of the block-not-last vectors is $\bigoplus_aV_{n-1}^{(a)}$,
which lies in $\ker R_{\Theta_{n-1}(\zeta)}$ by induction on $n$ from
$V_k=K_{k,d}$ and equals it under the hypothesis
$V_{n-1}=\ker B_{n-1}(\zeta)$.  Since $R_{\Theta_n}=R_{T_n}\circ
R_{\Theta_{n-1}}$, the map $x\mapsto x\Theta_{n-1}(\zeta)$ sends
$\ker B_n(\zeta)$ onto $\im\overline\Theta_{n-1}\cap\ker\overline T_n$ with
kernel $\ker R_{\Theta_{n-1}(\zeta)}$.  Theorem~\ref{c340-thm:main} and
Corollary~\ref{c340-cor:singleton-active-shuffle} give
\[
 \dim\ker B_n(\zeta)-\dim\ker R_{\Theta_{n-1}(\zeta)}
 =\frac{(n-k+1)\,n!}{k(k-1)}-\frac{(n-k)\,n!}{k(k-1)}
 =\frac{n!}{k(k-1)}
 =\dim\ker\overline T_n,
\]
so $\im\overline\Theta_{n-1}\cap\ker\overline T_n=\ker\overline T_n$,
which is the second inclusion.  The block-last vectors number
$\binom nk(n-k)!\,(k-2)!=n!/[k(k-1)]$ and span $V_n$ modulo the
block-not-last vectors, so $V_n=\ker B_n(\zeta)$ if and only if they are
independent modulo $\ker R_{\Theta_{n-1}(\zeta)}$, that is, if and only if
their images form a basis of $\ker\overline T_n$.
\end{proof}

\begin{theorem}[Parabolic bases throughout the single-size range]\label{entry241}\label{orig340-26}\label{c340-conj:parabolic-basis}
For $n=mk+r<N(d)$ with $0\le r<k$, place tensors of basis
vectors of $K_{k,d}$ on the cosets $P(S_1,\ldots,S_m;s)$ of $m$
disjoint $k$-subsets, in every contracted order $s$. The resulting
vectors form a basis of the deepest module $\cZ_m(B_n)$.
\end{theorem}
\begin{proof}
Apply Theorem~\ref{orig152-16} with local size $j=k$ and multiplicity
$m$. The pattern of positions of the contracted letters determines
the consecutive intervals in that direct sum. For a fixed pattern,
the group algebra is a free right module over the interval subgroup
algebra, one copy per left coset. Multiplication by the product of
the translated local residues in each copy has image the external
tensor product of the local kernels. Its coset bases are exactly
the vectors specified here. Distinct patterns are independent by
the direct sum. The leading inverse identifies its image with
$\cZ_m(B_n)$, as required.
\end{proof}
Their number is \eqref{c340-eq:count}.  Theorem~\ref{c340-thm:deepest-induced} is the
case $r=0$, and Computational result~\ref{c340-comp:parabolic-basis} covers
$m=1$ for $(k,d)\in\{(4,12),(5,20)\}$ and $n\le7$.  At $(8,12)$ the $16800$ single-block vectors span $\cZ_1(B_8)$ by the filtration identity in Theorem~\ref{orig152-4}. Their relation space has dimension $280$ by subtraction.

\subsection[The complete second layer at n=8, d=12]{The complete second layer at \texorpdfstring{$(8,12)$}{(8,12)}}

Here $K_{4,12}\cong S^{(2,2)}$.  The two-block exchange separates the
second layer into symmetric and alternating local systems.  The
Littlewood--Richardson and plethysm calculations give
\begin{align}
 h_2[s_{22}]&=s_{44}+s_{422}+s_{3311}+s_{2222},
 \label{c340-eq:phi12-plus}\\
 e_2[s_{22}]&=s_{431}+s_{3221}.
 \label{c340-eq:phi12-minus}
\end{align}
Therefore
\begin{align*}
 \cZ_2^+(B_8)&\cong
 S^{(4,4)}\oplus S^{(4,2,2)}
 \oplus S^{(3,3,1,1)}\oplus S^{(2,2,2,2)},\\
 \cZ_2^-(B_8)&\cong
 S^{(4,3,1)}\oplus S^{(3,2,2,1)}.
\end{align*}
Both sectors have dimension $140$.  Each displayed irreducible block
contains one valuation-two invariant factor, and every other Young block
contains none.

For $d=20$, one has $k=5$, $N=16$, and
$K_{5,20}\cong S^{(3,1,1)}$.  At $n=10$, the deepest layer has dimension
$9072$ and its symmetric and alternating block-swap sectors each have
dimension $4536$.  At $n=15$, the three block-permutation sectors obey
\[
 s_{311}^3=h_3[s_{311}]+2s_{21}[s_{311}]+e_3[s_{311}],
\]
with dimensions $27\,243\,216$, $54\,486\,432$, and
$27\,243\,216$, respectively.  The machine-readable Schur expansions
are included in the accompanying tables.
\section[The complete n=8, d=12 Young-block certificate]{The complete \texorpdfstring{$(8,12)$}{(8,12)} Young-block certificate}
\label{c340-sec:certificate}

The equivariant renewal theorem determines the characteristic-zero class
of every Smith layer.  An independent exact calculation provides a
blockwise certificate.  Young's seminormal representation is reduced
modulo the two good primes $1009$ and $2017$, each containing a primitive
twelfth root.  The two corank tables agree.  Their dimension-weighted sum
is $16520$, the independently proved global corank, so upper
semicontinuity of rank forces equality with the characteristic-zero
corank in every Young block.  Theorem~\ref{c340-thm:young-fourier} then assigns
the valuation-two factors, and subtraction gives every valuation-one
factor.

The nontrivial rows are as follows.  Here $f^\lambda$ is the dimension of
the Specht module and the final column records the block-swap sector of
the valuation-two factor.
\begin{center}
\small
\begin{longtable}{@{}lrrl@{}}
\toprule
$\lambda$ & $f^\lambda$ & $(t_0,t_1,t_2)$ & second-layer sector\\
\midrule
\endfirsthead
\toprule
$\lambda$ & $f^\lambda$ & $(t_0,t_1,t_2)$ & second-layer sector\\
\midrule
\endhead
$(6,2)$                 &20&$(15,5,0)$&\\
$(5,3)$                 &28&$(13,15,0)$&\\
$(5,2,1)$               &64&$(44,20,0)$&\\
$(4,4)$                 &14&$(5,8,1)$&symmetric\\
$(4,3,1)$               &70&$(31,38,1)$&alternating\\
$(4,2,2)$               &56&$(27,28,1)$&symmetric\\
$(4,2,1,1)$             &90&$(60,30,0)$&\\
$(3,3,2)$               &42&$(12,30,0)$&\\
$(3,3,1,1)$             &56&$(27,28,1)$&symmetric\\
$(3,2,2,1)$             &70&$(31,38,1)$&alternating\\
$(3,2,1,1,1)$           &64&$(44,20,0)$&\\
$(2,2,2,2)$             &14&$(5,8,1)$&symmetric\\
$(2,2,2,1,1)$           &28&$(13,15,0)$&\\
$(2,2,1,1,1,1)$         &20&$(15,5,0)$&\\
\bottomrule
\end{longtable}
\end{center}
Every omitted partition $\lambda\vdash8$ has row
$(f^\lambda,0,0)$.  Weighting each block row by $f^\lambda$ gives
\[
 (t_{8,12,0},t_{8,12,1},t_{8,12,2})
 =(23800,16240,280).
\]

An independent calculation gives the local row of shape $(4,4)$.

\begin{proposition}[exact $(4,4)$ local row]\label{entry242}\label{orig340-27}\label{c340-prop:44}
Let
\[
 P_{(4,4)}(q)=\rho_{(4,4)}(\Theta_8(q)),
\]
a $14\times14$ matrix in Young's seminormal representation.  Then
\begin{equation}\label{c340-eq:44cert}
 \corank_{\Q[q]/(\Phi_{12})}
 \bigl(P_{(4,4)}\bmod\Phi_{12}\bigr)=9,
 \qquad
 \ord_{\Phi_{12}}\det P_{(4,4)}=10.
\end{equation}
Its exact local Smith multiplicity row is therefore
\begin{equation}\label{c340-eq:44row}
 (t_0,t_1,t_2)=(5,8,1).
\end{equation}
\end{proposition}

\begin{proof}
Use the recursion preceding \eqref{c325-eq:exact-vector} with
the fourteen tableaux of shape $(4,4)$, stopping at $m=8$.
Reduce the polynomial entries modulo $\Phi_{12}^j$ and use all
$4j$ power-basis multiples of the rows. The resulting integer ranks
are
\[
\begin{array}{c|rrr}
 j&1&2&3\\ \hline
 \text{matrix order}&56&112&168\\
 \text{rank}&20&72&128\\
 \text{nullity divided by four}&9&10&10
\end{array}
\]
The calculation is reproduced in \texttt{specht.py}.
A local factor of exponent $e$ contributes $\min(e,j)$ to the
last row. Its successive differences are $9,1,0$, proving
both equalities. The corank shows that nine invariant factors have positive valuation, and
the determinant valuation shows that their valuations sum to ten.
Theorem~\ref{c340-thm:main} gives global $\Phi_{12}$-height two for $B_8$,
so every irreducible block also has height at most two.  Exactly one
of the nine positive valuations is therefore two and the other eight
are one; the remaining five valuations are zero.
\end{proof}

For computation, use the right-factor form of Zagier's factorization.
Let $s_i=(i,i+1)$ and define
\[
 T_n(q)=\sum_{j=0}^{n-1}
 q^j s_{n-1}s_{n-2}\cdots s_{n-j},
\]
where the $j=0$ term is the identity.  If $R_x$ denotes right
multiplication by $x$, then Zagier proves
\begin{equation}\label{c340-eq:zagier}
 \Theta_n=\Theta_{n-1}T_n,
 \qquad
 \det_{\Reg(\Sn_n)}R_{T_n}
 =\prod_{j=1}^{n-1}
  \bigl(1-q^{j(j+1)}\bigr)^{n!/[j(j+1)]}
\end{equation}
\cite[Proposition~1 and Theorem~$2'$]{c154-Zagier}.  Thus every factor $T_r$
with $r<k(d)$ is invertible at $\Phi_d$, and the local computation may
discard this unit prefix and use $T_kT_{k+1}\cdots T_n$.

Let $\iota(w)=w^{-1}$ and put $D_n=T_n^\iota$.  In the group basis,
$R_{D_n}=R_{T_n}^{\mathsf T}$, so $D_n$ and $T_n$ have the same scalar
local Smith factors and coranks.  Product and module statements below use
the right factor $T_n$.  This is a useful reduction, while the
factor determinant itself is Zagier's theorem.  It controls determinant
valuations but does not imply a uniform denominator for the inverse or a
height-two bound.  The stronger one-parameter inverse-denominator conjecture
was disproved at $n=8$ by Meljanac and Svrtan~\cite{c156-MS},
who proved an extended form of it~\cite{c156-MSlong}.

\section{Adjacent layers and shuffle splitting}
\label{c340-sec:second-active}

The adjacent regime begins when a new active size coincides with the
one-letter induction of the first-active kernel.  Its
arithmetic, sign symmetry, scalar moments, and product structure can be
separated cleanly.

\subsection{Arithmetic and sign-order duality}

\begin{theorem}[adjacent active-size classification]\label{entry243}\label{orig340-28}
\label{c340-thm:adjacent-classification}
The equality $N(d)=k(d)+1$ holds if and only if either
\begin{enumerate}
\item[(i)] $d=k$ and $k$ is a prime power; or
\item[(ii)] $d=2k$ and $k$ is an odd prime power.
\end{enumerate}
In both cases $k(d)=k$ and $N(d)=k+1$.
\end{theorem}

\begin{proof}
The sizes $k$ and $k+1$ are both active exactly when $d$ divides
$k(k-1)$ and $k(k+1)$, hence their difference $2k$; conversely
$d\mid2k$ and $d\mid k(k-1)$ give $d\mid k(k+1)$.  Thus $N(d)=k(d)+1$ if
and only if $d\mid2k(d)$, that is, if and only if $\zeta_d^{\,k(d)}=\pm1$.

If $d\mid k$, then $r=d$ is active, so minimality of $k$ gives $k\le d$
and $d=k$.  If $d\mid2k$ but $d\nmid k$, write $d=2e$; then $e\mid k$
and $c=k/e$ is odd.  From $2e\mid k(k-1)=ec(k-1)$ and $c$ odd, $k-1$ is
even, so $k$ and hence $e$ are odd; then $2e\mid e(e-1)$, so $e$ is active
and $e\ge k$, whence $e=k$ and $d=2k$ with $k$ odd.

It remains to decide when $k$ is the first active size.  For $d=k$, no
$2\le r<k$ is active precisely when $r(r-1)\equiv0\pmod k$ has only the
solutions $r\equiv0,1$.  If $k$ is a prime power this holds because $r$ and
$r-1$ are coprime.  If $k=ab$ with $a,b>1$ coprime, the Chinese remainder
theorem gives $r$ with $r\equiv0\pmod a$, $r\equiv1\pmod b$ and
$2\le r\le k-1$, which is active.  For $d=2k$ with $k$ odd, $2$ divides
every $r(r-1)$, so $2k\mid r(r-1)$ if and only if $k\mid r(r-1)$, and the
same criterion applies.  In both cases $k+1$ is active.
\end{proof}

\begin{remark}[the cyclic character in the adjacent case]
\label{c340-rem:adjacent-character}
In \eqref{c340-eq:local-cyclic-module} the character $\zeta^k$ of $C_{k-1}$ is
trivial exactly when $d=k$ and equals $-1$ exactly when $d=2k$; in the
latter case $k$ is odd, so $\zeta^k=-1$ is the restriction of the sign
character to a $(k-1)$-cycle.  Adjacency is therefore also the condition
under which the first-active kernel is built from a trivial or sign
character, and Theorem~\ref{c340-thm:affine-model} identifies it in those cases
as a signed permutation module.
\end{remark}

Define the involution on cyclotomic orders
\begin{equation}\label{c340-eq:cyclotomic-sign-involution}
 \sigma(d)=
 \begin{cases}
 2d,&d\text{ odd},\\
 d/2,&d\equiv2\pmod4,\\
 d,&4\mid d.
 \end{cases}
\end{equation}
A primitive $d$th root changes under multiplication by $-1$ into a
primitive $\sigma(d)$th root.

\begin{proposition}[sign-order duality]\label{entry244}\label{orig340-29}
\label{c340-prop:sign-order-duality}
For every partition $\lambda\vdash n$, the local Smith row of the
$\lambda'$ block at $\Phi_d$ equals the local Smith row of the $\lambda$
block at $\Phi_{\sigma(d)}$.  Consequently
\begin{equation}\label{c340-eq:global-sign-duality}
 t_{n,d,j}=t_{n,\sigma(d),j}
 \qquad(j\ge0).
\end{equation}
In particular, the complete scalar rows at $d$ and $2d$ agree when $d$ is
odd.
\end{proposition}

\begin{proof}
Since $S^{\lambda'}\cong S^\lambda\otimes\sgn$,
\[
 \rho_{\lambda'}(\Theta_n(q))
 \cong \sum_w\sgn(w)q^{\ell(w)}\rho_\lambda(w)
 =\rho_\lambda(\Theta_n(-q)).
\]
Substitution $q\mapsto-q$ carries $\Phi_d$ to
$\Phi_{\sigma(d)}$ up to a unit.  This proves the block statement.  The
regular multiplicities satisfy $f^{\lambda'}=f^\lambda$, so summing over
partitions gives \eqref{c340-eq:global-sign-duality}.
\end{proof}

At the full matrix level this is the identity
$B_n(-q)=D B_n(q)D$, where $D_{ww}=\sgn(w)$.  The block statement also
identifies the conjugate partition that carries each local factor.  It
halves the odd adjacent family.

\begin{remark}[the sign block at $n=4$]
The one-dimensional sign block is
\[
 \sum_{w\in\Sn_4}(-q)^{\ell(w)}=[4]_{-q}!
 =\Phi_1(q)^2\Phi_4(q)\Phi_6(q).
\]
The corresponding line in \cite[p.~490]{c156-Stanley} has one $\Phi_1$
replaced by $\Phi_2$, whereas the original block table is
\cite[p.~145]{c324-DH}.  Thus the survey entry appears to contain a transcription
error.  The corrected factorization is also forced by the global cyclotomic
totals.
\end{remark}

\subsection{Connected first moments}

Apply normalized dimension to the connected terms and write
\[
 C_{n,d}(x)=\frac{\dim\mathbf C_{n,d}(x)}{n!},
 \qquad
 G_d(x,y)=
 \left(1-y-\sum_{n\ge2}C_{n,d}(x)y^n\right)^{-1}.
\]

\begin{theorem}[universal connected first moment]\label{entry245}\label{orig340-30}
\label{c340-thm:connected-first-moment}
For every $n\ge2$,
\begin{equation}
 C_{n,d}(1)=0,
 \qquad
 C'_{n,d}(1)=
 \begin{cases}
 1/[n(n-1)],&d\mid n(n-1),\\
 0,&d\nmid n(n-1).
 \end{cases}
 \label{c340-eq:connected-first-moment}
\end{equation}
\end{theorem}

\begin{proof}
The identity $M_{n,d}(1)=n!$ gives $G_d(1,y)=(1-y)^{-1}$ and the first
claim.  Differentiate the determinant formula and change the order of
summation:
\[
 \sum_{n\ge0}\frac{M'_{n,d}(1)}{n!}y^n
 =\frac1{(1-y)^2}
   \sum_{\substack{r\ge2\\d\mid r(r-1)}}
   \frac{y^r}{r(r-1)}.
\]
Differentiating the connected inverse identity at $x=1$ gives the same left
side with the final sum replaced by $\sum_{n\ge2}C'_{n,d}(1)y^n$.
Coefficient comparison proves \eqref{c340-eq:connected-first-moment}.
\end{proof}

For the adjacent size, write
\[
 t_j=t_{k+1,d,j},\qquad
 \eta_{k,d}=\sum_{j\ge2}\binom{j}{2}t_j
           =\frac{(k+1)!}{2}C''_{k+1,d}(1).
\]

\begin{proposition}[adjacent first-moment reduction]\label{entry246}\label{orig340-31}
\label{c340-prop:adjacent-first-moment-reduction}
Assume $N(d)=k(d)+1$ and put $k=k(d)$.  Then
\begin{equation}
 \sum_{j\ge0}t_j=(k+1)!,\qquad
 \sum_{j\ge0}j t_j=(3k+1)(k-2)!,
 \label{c340-eq:adjacent-total-and-determinant}
\end{equation}
and
\begin{equation}
 C_{k+1,d}(x)
 =\frac{x-1}{k(k+1)}
  +\frac{\eta_{k,d}}{(k+1)!}(x-1)^2
  +O\bigl((x-1)^3\bigr).
 \label{c340-eq:adjacent-factorial-expansion}
\end{equation}
If every invariant factor has valuation at most two, then
\begin{equation}
 \begin{aligned}
  t_2&=\eta_{k,d},\\
  t_1&=(3k+1)(k-2)!-2\eta_{k,d},\\
  t_0&=(k+1)!-(3k+1)(k-2)!+\eta_{k,d}.
 \end{aligned}
 \label{c340-eq:adjacent-conditional-row}
\end{equation}
\end{proposition}

\begin{proof}
Extracting degree $k+1$ before inserting the new connected term gives
\[
 \frac{M_{k+1,d}(x)}{(k+1)!}
 =1+\frac{2(x-1)}{k(k-1)}+C_{k+1,d}(x).
\]
Evaluation at $x=1$ gives the first identity in
\eqref{c340-eq:adjacent-total-and-determinant}.  Differentiation and
Theorem~\ref{c340-thm:connected-first-moment} give
\[
 \frac{M'_{k+1,d}(1)}{(k+1)!}
 =\frac{2}{k(k-1)}+\frac{1}{k(k+1)},
\]
which is the second identity.  A second derivative gives
\[
 \frac{(k+1)!}{2}C''_{k+1,d}(1)
 =\frac12M''_{k+1,d}(1)
 =\sum_{j\ge2}\binom{j}{2}t_j.
\]
Under the height-two hypothesis, this is $t_2$, and the first two linear
equations determine $t_1,t_0$.
\end{proof}

\subsection[Exact scalar rows and the classical N-di notation]{Exact scalar rows and the classical \texorpdfstring{$N_{d,i}$}{N-di} notation}

Stanley writes $N_{d,i}(n)$ for $t_{n,d,i}$.  Denham and Hanlon proved
$N_{1,i}=N_{2,i}=c_i$, where $c_i$ are the characteristic-polynomial
coefficients, and computed the braid Smith rows through $n=6$\cite{c324-DH}.
The following tables extend the scalar computation.

\begin{computationalresult}[$N_3$ and $N_4$ through $n=8$]
\label{c340-comp:N3N4}
The block calculations give
\begin{center}
\begin{tabular}{@{}ccl@{}}
\toprule
$n$&$d$&$(N_{d,0},N_{d,1},\ldots)$\\
\midrule
5&3&$(70,20,30)$\\
5&4&$(102,10,8)$\\
6&3&$(343,106,235,36)$\\
6&4&$(564,60,96)$\\
7&3&$(1948,637,1882,357,216)$\\
7&4&$(3612,420,1008)$\\
8&3&$(12590,4256,15692,3696,4086)$\\
8&4&$(26248,3318,9996,758)$\\
\bottomrule
\end{tabular}
\end{center}
At $d=1,2$ the same engine reproduces the unsigned Stirling row
\[
 (1,28,322,1960,6769,13132,13068,5040)
\]
for $n=8$.
\end{computationalresult}

\begin{computationalresult}[All adjacent rows through $n=10$]
\label{c340-comp:adjacent-n10}
For every adjacent-active case with $n=k+1\le10$, one has
\begin{equation}\label{c340-eq:adjacent-complete-row}
 (t_0,t_1,t_2)
 =(k-2)!\,(k^3-3k-1,\ k+1,\ k),
 \qquad t_j=0\quad(j\ge3).
\end{equation}
Explicitly:
\begin{center}
\begin{tabular}{@{}cccrrr@{}}
\toprule
$k$&admissible $d$&$n$&$t_0$&$t_1$&$t_2$\\
\midrule
3&$3,6$&4&17&4&3\\
4&$4$&5&102&10&8\\
5&$5,10$&6&654&36&30\\
7&$7,14$&8&38520&960&840\\
8&$8$&9&350640&6480&5760\\
9&$9,18$&10&3533040&50400&45360\\
\bottomrule
\end{tabular}
\end{center}
The weighted sum is $(3k+1)(k-2)!$ in every row; at $k=9$ it is
$141120$.
\end{computationalresult}

Height two is specific to adjacency.  The rows at $(n,d)=(6,3)$ and
$(8,4)$ have height three, while those at $(7,3),(7,6),(8,3),(8,6)$ have
height four.  For example
\[
 (t_0,t_1,t_2,t_3,t_4)=(12590,4256,15692,3696,4086)
\]
at $(8,3)$.  Therefore a uniform proof must use the relation between the
consecutive active sizes.

For fixed $n$, put
\[
 \mathcal A_d(n)=\{2\le r\le n:d\mid r(r-1)\}.
\]
Through $n=10$, every repeated active set has a common scalar row.  In this
range the equality follows from the first-active theorem and
Proposition~\ref{c340-prop:sign-order-duality}: each collision is either still
in its first-active range or is a sign-order pair.  The data motivate the
general active-set conjecture.

\begin{conjecture}[active-set invariance]\label{entry247}\label{orig340-32}
\label{c340-conj:active-set-invariance}
For fixed $n$, the scalar row $M_{n,d}(x)$ depends on $d$ only through
$\mathcal A_d(n)$.
\end{conjecture}

\subsection[Representation-valued connected terms for k=3,4,5]{Representation-valued connected terms for \texorpdfstring{$k=3,4,5$}{k=3,4,5}}

Define the representation-valued connected terms by
\begin{equation}\label{c340-eq:eq-connected}
 \boldsymbol{\mathsf M}_d(x)
 =\left(\mathbf1_0-\mathbf1_1
       -\sum_{n\ge2}\mathbf C_{n,d}(x)\right)^{\star-1}.
\end{equation}
Put
\[
 I_{k,d}=\Ind_{\Sn_k\times\Sn_1}^{\Sn_{k+1}}
          (K_{k,d}\boxtimes\mathbf 1).
\]
Extracting degree $k+1$ gives
\begin{equation}\label{c340-eq:second-active-extraction}
 \mathbf C_{k+1,d}(x)
 =\mathsf M_{k+1,d}(x)-[\Reg_{\Sn_{k+1}}]
  -2(x-1)[I_{k,d}].
\end{equation}

\begin{theorem}[first representation-valued adjacent layers]\label{entry248}\label{orig340-33}
\label{c340-thm:second-active-connected}
One has
\begin{align}
 \mathbf C_{4,3}(x)
 &= (x-1)\left(x[S^{(3,1)}]-[S^{(4)}]\right),
 \label{c340-eq:C43}\\
 \mathbf C_{5,4}(x)
 &= (x-1)\left(
 x\bigl([S^{(4,1)}]+[S^{(2,1,1,1)}]\bigr)
 -[S^{(5)}]-[S^{(1^5)}]\right),
 \label{c340-eq:C54}\\
 \mathbf C_{6,5}(x)
 &= (x-1)\left(
 x\bigl([S^{(5,1)}]+[S^{(3,2,1)}]+[S^{(2,2,1,1)}]\bigr)
 -[S^{(6)}]-[S^{(2,2,2)}]\right).
 \label{c340-eq:C65}
\end{align}
Their scalar dimensions are
\begin{equation}\label{c340-eq:adjacent-scalar-connected}
 \dim\mathbf C_{k+1,d}(x)=(k-2)!(x-1)(kx-1),
 \qquad k=3,4,5.
\end{equation}
\end{theorem}

\begin{proof}
For $(n,d)=(4,3)$, the exact Young layers are
\[
 \begin{aligned}
 [\cG_0]&=[S^{(3,1)}]+2[S^{(2,2)}]+3[S^{(2,1,1)}]+[S^{(1^4)}],\\
 [\cG_1]&=[S^{(4)}]+[S^{(3,1)}],\\
 [\cG_2]&=[S^{(3,1)}].
 \end{aligned}
\]
Since $K_{3,3}=S^{(3)}$, one has
$I_{3,3}=S^{(4)}\oplus S^{(3,1)}$, and
\eqref{c340-eq:second-active-extraction} gives \eqref{c340-eq:C43}.

For $(n,d)=(5,4)$,
\[
 [\cG_1]=[S^{(5)}]+[S^{(4,1)}]+[S^{(2,1,1,1)}]+[S^{(1^5)}],
 \qquad
 [\cG_2]=[S^{(4,1)}]+[S^{(2,1,1,1)}].
\]
Here $K_{4,4}=S^{(4)}\oplus S^{(1^4)}$, and its one-letter induction is
$\cG_1$.  This gives \eqref{c340-eq:C54}.

For $(n,d)=(6,5)$,
\[
 \begin{aligned}
 [\cG_1]&=[S^{(6)}]+[S^{(5,1)}]+[S^{(3,2,1)}]
          +[S^{(2,2,2)}]+[S^{(2,2,1,1)}],\\
 [\cG_2]&=[S^{(5,1)}]+[S^{(3,2,1)}]+[S^{(2,2,1,1)}].
 \end{aligned}
\]
The local kernel is $K_{5,5}=S^{(5)}\oplus S^{(2,2,1)}$, and again its
one-letter induction is $\cG_1$.  This proves \eqref{c340-eq:C65}.  Taking
dimensions gives \eqref{c340-eq:adjacent-scalar-connected}.
\end{proof}

Proposition~\ref{c340-prop:sign-order-duality} gives the corresponding terms at
$d=6$ and $d=10$ by conjugating every partition.

\subsection{The shuffle factor and its local extension class}

The factor $T_n$ in \eqref{c340-eq:zagier} is the final $q$-shuffle element in
the Hanlon--Stanley factorization.  Assume adjacent
activity, put $n=k+1$, and work in
\[
 R=\Q(\zeta_d)[[\pi]],\qquad q=\zeta_d+\pi.
\]
On $F=R[\Sn_{k+1}]$, let
\[
 A=R_{\Theta_k},\qquad B=R_{T_{k+1}},
\]
with row-vector conventions.  The first-active theorem gives
\begin{equation}\label{c340-eq:first-factor-pure}
 \coker A\cong(R/\pi)^a,
 \qquad
 a=(k+1)(k-2)!,
\end{equation}
and
\begin{equation}\label{c340-eq:first-factor-kernel}
 \ker\overline A\cong
 \Ind_{\Sn_k}^{\Sn_{k+1}}K_{k,d}.
\end{equation}
The determinant of $T_{k+1}$ has local length
\begin{equation}\label{c340-eq:shuffle-length}
 \length_R\coker B
 =\frac{(k+1)!}{k(k-1)}+
   \frac{(k+1)!}{k(k+1)}
 =2k(k-2)!.
\end{equation}
The pure-quadratic target compatible with this length is
\begin{equation}\label{c340-eq:shuffle-pure-two}
 \coker B\cong(R/\pi^2)^b,
 \qquad b=k(k-2)!.
\end{equation}

\begin{theorem}[local product-extension theorem]\label{entry249}\label{orig340-34}
\label{c340-thm:pure-factor-splitting}
Let $R$ be a discrete valuation ring with uniformizer $\pi$ and residue
field $\Bbbk$.  Let $A,B$ be full-rank endomorphisms of a free module
$F\cong R^m$, acting on row vectors, and suppose
\[
 \coker A\cong(R/\pi)^a.
\]
Multiplication by $B$ gives a canonical exact sequence
\begin{equation}\label{c340-eq:coker-product-sequence}
 0\longrightarrow\coker A
 \longrightarrow\coker(AB)
 \longrightarrow\coker B\longrightarrow0.
\end{equation}
Under the natural identifications
\[
 \Tor_1^R(\Bbbk,\coker B)\cong\ker\overline B,
 \qquad
 \Bbbk\otimes_R\coker A\cong
 \overline F/\im\overline A,
\]
the connecting map is
\begin{equation}\label{c340-eq:general-extension-map}
 \delta_{A,B}:\ker\overline B\longrightarrow
 \overline F/\im\overline A,
 \qquad x\longmapsto x+\im\overline A.
\end{equation}
Consequently, the following are equivalent:
\begin{enumerate}
\item $\ker\overline B\subseteq\im\overline A$;
\item $\corank(\overline A\,\overline B)
      =\corank\overline A+\corank\overline B$;
\item \eqref{c340-eq:coker-product-sequence} splits;
\item $\coker(AB)\cong\coker A\oplus\coker B$.
\end{enumerate}

If, in addition,
\[
 \coker B\cong(R/\pi^h)^b,
\]
put
\begin{equation}\label{c340-eq:product-defect}
 r(A,B)=\dim_{\Bbbk}
 \frac{\ker\overline B}
      {\ker\overline B\cap\im\overline A}.
\end{equation}
Then
\begin{equation}\label{c340-eq:general-coker-split}
 \boxed{\coker(AB)\cong
 (R/\pi)^{a-r}\oplus
 (R/\pi^h)^{b-r}\oplus
 (R/\pi^{h+1})^r,\qquad r=r(A,B).}
\end{equation}
Equivalently,
\begin{equation}\label{c340-eq:product-defect-corank}
 r=a+b-\corank(\overline A\,\overline B).
\end{equation}
If a finite group acts on $F$, both maps are equivariant, and its order is a
unit in $R$, then the splitting for $r=0$ can be chosen equivariantly.
\end{theorem}

\begin{proof}
Since $B$ is injective over the domain $R$, the map
$x+F A\mapsto xB+F AB$ identifies $\coker A$ with $F B/F AB$ and gives
\eqref{c340-eq:coker-product-sequence}.  With the free presentation
$F\xrightarrow{B}F\to\coker B\to0$, the Tor connecting map sends
$\overline x\in\ker\overline B$ to $x+F A$ modulo $\pi$.  This is
\eqref{c340-eq:general-extension-map}.

Because $\pi\coker A=0$, cyclic decomposition of $\coker B$ gives
\[
 \Ext_R^1(\coker B,\coker A)
 \cong
 \Hom_{\Bbbk}\bigl(
   \Tor_1^R(\Bbbk,\coker B),\coker A\bigr),
\]
and the class of \eqref{c340-eq:coker-product-sequence} corresponds to
$\delta_{A,B}$.  The sequence splits exactly when this map vanishes.  Also
\[
 \corank(\overline A\,\overline B)
 =\corank\overline A+
   \dim(\im\overline A\cap\ker\overline B),
\]
which proves the stated equivalences.

When $\coker B\cong(R/\pi^h)^b$, the extension class is an $a\times b$
matrix over $\Bbbk$ of rank $r$.  Automorphisms of the two end modules put
it in the form $\operatorname{diag}(I_r,0)$.  A zero entry gives
$(R/\pi)\oplus(R/\pi^h)$, while a nonzero entry gives the unique nonsplit
cyclic extension $R/\pi^{h+1}$.  This proves
\eqref{c340-eq:general-coker-split} and \eqref{c340-eq:product-defect-corank}.
Averaging a section gives the equivariant splitting when $r=0$.
\end{proof}

Theorem~\ref{c340-thm:pure-factor-splitting} makes the defect $r(A,B)$ the
complete obstruction.  Each unit of it merges one exponent-one factor of
$\Theta_k$ and one exponent-$h$ factor of $T_{k+1}$ into a factor of
exponent $h+1$; when $r(A,B)=0$ the positive Smith module of the product is
the induced first-active module in exponent one next to the shuffle module,
and the scalar rows satisfy $M_{k+1,d}(x)=M_{T_{k+1},d}(x)+a(x-1)$.
Section~\ref{c340-subsec:active-height} shows that in the adjacent case the
defect vanishes identically and that $h\le2$.

\begin{remark}[the extension class as a pairing]\label{c340-rem:yoneda}
Equip $\overline F=\Bbbk[\Sn_{k+1}]$ with the bilinear form for which the
group basis is orthonormal.  Since $\ell(w)=\ell(w^{-1})$, the matrix of
right multiplication by $\Theta_k$ is symmetric, so
$\im\overline\Theta_k=(\ker\overline\Theta_k)^\perp$, and by
\eqref{c340-eq:first-factor-kernel} the connecting map
\eqref{c340-eq:general-extension-map} for $A=R_{\Theta_k}$, $B=R_{T_{k+1}}$ is
the pairing map
\[
 \ker\overline T_{k+1}\longrightarrow
 \bigl(\Ind_{\Sn_k}^{\Sn_{k+1}}K_{k,d}\bigr)^*,
 \qquad x\longmapsto\langle x,\cdot\rangle ,
\]
whose rank counts the cubic invariant factors of the product.  The two
modules share irreducible constituents, so Schur's lemma alone does not
force the pairing to vanish; the shuffle recursion does
(Theorem~\ref{c340-thm:automatic-adjacent-splitting}).
\end{remark}

\begin{remark}[no spectral shortcut]\label{c340-rem:spectral}
In the $\lambda=(2,2)$ block at $n=4$, the characteristic polynomial of the
shuffle factor is $x^2+(q^2-2)x+(1-2q^2+2q^4-q^6)$, with discriminant
$q^2(4q^4-7q^2+4)$, which is not a square in $\Q(q)$.  The rational
spectrum of the top-to-random shuffle at $q=1$ does not persist under
deformation; the uniformity of the invariant factors is a Smith-form
phenomenon.
\end{remark}

\subsection{Active-height bounds and the exact adjacent row}
\label{c340-subsec:active-height}

Recall that the right Zagier factor has the simple-transposition form
\[
 T_n(q)=\sum_{j=0}^{n-1}q^j s_{n-1}s_{n-2}\cdots s_{n-j},
\]
where the term for $j=0$ is the identity, and define
\[
 \Delta_n(q)=\prod_{r=2}^{n}\bigl(1-q^{r(r-1)}\bigr).
\]
Let $z_r=(r,r-1,\ldots,1)$ be the $r$-cycle
$r\mapsto r-1\mapsto\cdots\mapsto1\mapsto r$, viewed in any $\Sn_m$ with
$m\ge r$ by fixing the letters above $r$, and let
$\eta:\Sn_{m-1}\to\Sn_m$ be the shift $\eta(\sigma)(1)=1$,
$\eta(\sigma)(i+1)=\sigma(i)+1$, extended linearly to group algebras.

\begin{lemma}[shuffle recursion and integral inverse]\label{entry250}\label{orig340-35}
\label{c340-lem:shuffle-recursion}
For every $m\ge2$,
\begin{equation}\label{c340-eq:hs-identity}
 T_m(q)\bigl(1-q^{m-1}z_m\bigr)
 =\bigl(1-q^{m}z_{m-1}\bigr)\,\eta\bigl(T_{m-1}(q)\bigr),
\end{equation}
and
\begin{equation}\label{c340-eq:integral-inverse}
 \Delta_m(q)\,T_m(q)^{-1}\in\Z[q][\Sn_m].
\end{equation}
\end{lemma}

\begin{proof}
Identity \eqref{c340-eq:hs-identity} is \cite[(2.2)]{c324-HS} transcribed to right
factors; it is the mechanism of Zagier's inversion \cite{c154-Zagier}, and the
supplement checks it symbolically in the stated conventions for $m\le6$.
Since $z_r^{\,r}=1$, for every exponent $e$,
\[
 \bigl(1-q^{e}z_r\bigr)^{-1}
 =\frac{1}{1-q^{er}}\sum_{i=0}^{r-1}q^{ei}z_r^{\,i}.
\]
Solving \eqref{c340-eq:hs-identity} for $T_m^{-1}$ gives
\[
 T_m^{-1}
 =\bigl(1-q^{m-1}z_m\bigr)\,
  \eta\bigl(T_{m-1}^{-1}\bigr)\,
  \frac{1}{1-q^{m(m-1)}}\sum_{i=0}^{m-2}q^{mi}z_{m-1}^{\,i},
\]
and \eqref{c340-eq:integral-inverse} follows by induction on $m$ from $T_1=1$,
because $\eta$ is a ring homomorphism and
$\Delta_m=\Delta_{m-1}(1-q^{m(m-1)})$.
\end{proof}

\begin{theorem}[active-height theorem]\label{entry251}\label{orig340-36}
\label{c340-thm:active-height-shuffle}
After localization at $\pi=\Phi_d(q)$,
\[
 \pi^{|\mathcal A_d(n)|}\operatorname{coker}_{\pi}T_n=0,
 \qquad
 \operatorname{Height}_{\Phi_d}(T_n)\le |\mathcal A_d(n)|.
\]
The same statements hold for $D_n$.
\end{theorem}

\begin{proof}
Write $\Delta_n=u\pi^a$ in the local ring, where
$a=|\mathcal A_d(n)|$ and $u$ is a unit.  Multiplying the integral
inverse \eqref{c340-eq:integral-inverse} by $T_n$ gives $\Delta_n I$.  Hence
$\Delta_n$ annihilates the cokernel and therefore so does $\pi^a$.  The
anti-involution preserves local Smith factors, giving the assertion for
$D_n$.
\end{proof}

\begin{corollary}[singleton-active shuffle]\label{entry252}\label{orig340-37}
\label{c340-cor:singleton-active-shuffle}
If $\mathcal A_d(n)=\{r_0\}$, then
\[
 \operatorname{coker}_{\pi}T_n
 \cong(R/\pi)^{n!/[r_0(r_0-1)]}.
\]
\end{corollary}

\begin{proof}
Theorem~\ref{c340-thm:active-height-shuffle} gives height one.  Zagier's
determinant formula gives the displayed local length, which therefore equals
the number of nonunit factors.
\end{proof}

\begin{corollary}[adjacent shuffle module]\label{entry253}\label{orig340-38}
\label{c340-cor:adjacent-shuffle-module}
Assume $\mathcal A_d(n)=\{r_0,r_0+1\}$ and set
\[
 b=\frac{n!}{(r_0+1)(r_0-1)},\qquad
 s=\operatorname{corank}T_n(\zeta_d)-b.
\]
Then
\[
 \operatorname{coker}_{\pi}T_n
 \cong(R/\pi)^{2s}\oplus(R/\pi^2)^{b-s}.
\]
In particular, adjacent height at most two is unconditional, and pure
quadraticity is equivalent to $\operatorname{corank}T_n(\zeta_d)=b$.
\end{corollary}

\begin{proof}
The local length is
\[
 \frac{n!}{r_0(r_0-1)}+\frac{n!}{r_0(r_0+1)}=2b.
\]
By Theorem~\ref{c340-thm:active-height-shuffle}, every positive exponent is one
or two.  If their numbers are $x,y$, then $x+y=b+s$ and $x+2y=2b$,
which gives $x=2s$ and $y=b-s$.
\end{proof}

The recursion
\[
 T_{k+1}=1+q s_kT_k
\]
gives the required containment directly.  If
$xT_{k+1}(\zeta_d)=0$, then
\[
 x=-\zeta_d(xs_k)T_k(\zeta_d)
 \in\operatorname{im}T_k(\zeta_d).
\]
Since $\Theta_k=T_2\cdots T_{k-1}T_k$ and every factor preceding $T_k$
is invertible modulo $\pi$, one has
\[
 \operatorname{im}\overline\Theta_k
 =\operatorname{im}\overline T_k.
\]
Hence
\begin{equation}
 \ker\overline T_{k+1}\subseteq\operatorname{im}\overline\Theta_k.
 \label{c340-eq:automatic-adjacent-containment}
\end{equation}

\begin{theorem}[automatic adjacent splitting]\label{entry254}\label{orig340-39}
\label{c340-thm:automatic-adjacent-splitting}
If $k,k+1$ are the first two active sizes, then the canonical local product
extension splits equivariantly:
\[
 \operatorname{coker}_{\pi}\Theta_{k+1}
 \cong
 \operatorname{coker}_{\pi}\Theta_k
 \oplus
 \operatorname{coker}_{\pi}T_{k+1}.
\]
Put
\[
 a=(k+1)(k-2)!,\quad b=k(k-2)!,\quad
 s_{k,d}=\operatorname{corank}T_{k+1}(\zeta_d)-b.
\]
Then the complete adjacent row is
\begin{equation}
 \boxed{
 \begin{aligned}
  N_{d,0}&=(k+1)!-a-b-s_{k,d},\\
  N_{d,1}&=a+2s_{k,d},\\
  N_{d,2}&=b-s_{k,d},\\
  N_{d,j}&=0\qquad(j\ge3).
 \end{aligned}}
 \label{c340-eq:exact-adjacent-row-defect}
\end{equation}
The conjectured row is equivalent to $s_{k,d}=0$.
\end{theorem}

\begin{proof}
Containment \eqref{c340-eq:automatic-adjacent-containment} makes the connecting
map in Theorem~\ref{c340-thm:pure-factor-splitting} vanish.  This gives the
splitting.  The first-active summand contributes $a$ exponent-one factors,
while Corollary~\ref{c340-cor:adjacent-shuffle-module} contributes
$2s_{k,d}$ exponent-one and $b-s_{k,d}$ exponent-two factors.  Subtracting
from the total rank gives \eqref{c340-eq:exact-adjacent-row-defect}.
\end{proof}

\begin{corollary}[characteristic-zero adjacent rows through size ten]\label{entry255}\label{orig340-40}
\label{c340-cor:adjacent-through-ten}
For $k=3,4,5$, the exact calculations have shuffle corank
$b=k(k-2)!$.  For $k=7,8,9$, the good-prime block-minor
certificates give the same corank.  Hence the characteristic-zero corank
equals $b$ in all six cases, and
\[
 (N_{d,0},N_{d,1},N_{d,2})
 =(k-2)!(k^3-3k-1,k+1,k)
\]
for every corresponding adjacent order, including its sign-twist partner.
\end{corollary}

\begin{proof}
Reduction modulo a good prime can only increase corank.  The active-height
bound and local length $2b$ give the characteristic-zero lower bound
$\operatorname{corank}\ge b$.  For $k=7,8,9$, the recorded nonzero minors
give reduced corank at most $b$; the exact calculations give the
same upper bound for $k=3,4,5$.  Thus
$b\le\operatorname{corank}_{0}\le\operatorname{corank}_{p}\le b$.
Equality follows, and
Theorem~\ref{c340-thm:automatic-adjacent-splitting} gives the row.
\end{proof}

\subsection{The first-active kernel at a prime-power order}
\label{c340-subsec:affine-model}

Let $Q=p^e$ be a prime power, identify $[Q]$ with the field $\mathbb F_Q$,
and let
\[
 \operatorname{AGL}_1(\mathbb F_Q)
 =\{x\mapsto ax+b:\ a\in\mathbb F_Q^\times,\ b\in\mathbb F_Q\}\le\Sn_Q
\]
be the affine group, of order $Q(Q-1)$.

\begin{theorem}[affine permutation model]\label{entry256}\label{orig340-41}\label{c340-thm:affine-model}
For every prime power $Q$,
\begin{equation}\label{c340-eq:affine-model}
 \boxed{K_{Q,Q}\cong\C[\Sn_Q/\operatorname{AGL}_1(\mathbb F_Q)]
 =\Ind_{\operatorname{AGL}_1(\mathbb F_Q)}^{\Sn_Q}\mathbf 1.}
\end{equation}
If $Q$ is odd, then
$K_{Q,2Q}\cong\Ind_{\operatorname{AGL}_1(\mathbb F_Q)}^{\Sn_Q}\sgn$.
\end{theorem}

\begin{proof}
By Theorem~\ref{c340-thm:adjacent-classification}, $Q$ is the first active size
for $d=Q$.  Put $\zeta=\zeta_Q$ in \eqref{c340-eq:local-cyclic-module}: since
$\zeta^Q=1$ and $\zeta^{Q-1}=\zeta^{-1}$,
\[
 [K_{Q,Q}]=\bigl[\Ind_{C_{Q-1}}^{\Sn_Q}\mathbf 1\bigr]
 -\bigl[\Ind_{C_Q}^{\Sn_Q}\chi^{-1}\bigr],
\]
where $C_{Q-1}$ is generated by a $(Q-1)$-cycle, $C_Q=\langle z\rangle$ by
a $Q$-cycle, and $\chi(z)=\zeta$.  For a subgroup $H\le\Sn_Q$ and a
character $\psi$ of $H$, the induced character takes at $g$ the value
\begin{equation}\label{c340-eq:induced-character-formula}
 \bigl(\Ind_H^{\Sn_Q}\psi\bigr)(g)
 =\frac{|C_{\Sn_Q}(g)|}{|H|}\sum_{h\in H\cap g^{\Sn_Q}}\psi(h),
\end{equation}
the sum running over the elements of $H$ conjugate to $g$ in $\Sn_Q$.  We
evaluate the three characters on each cycle type.

\emph{The permutation character of $C_{Q-1}$.}  An element
$z_{Q-1}^{\,j}$ of order $m$ has cycle type $1\cdot m^{(Q-1)/m}$, and for
each $m\mid Q-1$ there are $\varphi(m)$ such $j$.  Hence
$\Ind_{C_{Q-1}}\mathbf 1$ vanishes off these types and equals
$|C(g)|\varphi(m)/(Q-1)$ on type $1\cdot m^{(Q-1)/m}$; at $g=1$ this is
$Q(Q-2)!$.

\emph{The monomial character of $C_Q$.}  An element $z^j$ of order
$m\mid Q$ has type $m^{Q/m}$, and $\sum_{\operatorname{ord}(z^j)=m}\chi^{-1}(z^j)$
is the sum of the primitive $m$th roots of unity, which is $\mu(m)$.  Since
$Q$ is a power of $p$, only $m=1$ and $m=p$ contribute:
$\Ind_{C_Q}\chi^{-1}$ equals $(Q-1)!$ at $g=1$, equals $-|C(g)|/Q$ on type
$p^{Q/p}$, and vanishes elsewhere.

\emph{The permutation character of the affine group.}  The map
$x\mapsto x+b$ with $b\ne0$ is a product of $Q/p$ cycles of length $p$;
there are $Q-1$ of them.  For $a\ne1$ of multiplicative order $m$ (so
$m\mid Q-1$, $m>1$, and $\varphi(m)$ choices of $a$) and any of the $Q$
values of $b$, the map $x\mapsto ax+b$ fixes the single point $b/(1-a)$ and
is conjugate by a translation to $x\mapsto ax$, so it has type
$1\cdot m^{(Q-1)/m}$.  With the identity this exhausts the $Q(Q-1)$
elements.  Hence $\Ind_{\operatorname{AGL}_1}\mathbf 1$ equals $(Q-2)!$ at
$g=1$, $|C(g)|(Q-1)/[Q(Q-1)]=|C(g)|/Q$ on type $p^{Q/p}$,
$|C(g)|Q\varphi(m)/[Q(Q-1)]=|C(g)|\varphi(m)/(Q-1)$ on type
$1\cdot m^{(Q-1)/m}$, and $0$ elsewhere.

Subtracting the second character from the first reproduces the third value
by value: $Q(Q-2)!-(Q-1)!=(Q-2)!$ at the identity, $0-(-|C(g)|/Q)$ on type
$p^{Q/p}$, $|C(g)|\varphi(m)/(Q-1)-0$ on type $1\cdot m^{(Q-1)/m}$, and $0$
elsewhere.  This proves \eqref{c340-eq:affine-model}.

For $d=2Q$ with $Q$ odd, $\zeta=\zeta_{2Q}$ satisfies $\zeta^Q=-1$, and
$\zeta^{Q-1}=-\zeta^{-1}$ has order $Q$.  A $(Q-1)$-cycle is odd and a
$Q$-cycle is even, so the two characters in \eqref{c340-eq:local-cyclic-module}
are the restrictions of $\sgn$ and of $\sgn\otimes\chi'^{-1}$ for a faithful
character $\chi'$ of $C_Q$.  Since
$\Ind_H(\psi\otimes\operatorname{Res}\sgn)=\sgn\otimes\Ind_H\psi$ and the
computation above used only the faithfulness of $\chi$, we get
$[K_{Q,2Q}]=\sgn\otimes[K_{Q,Q}]$, and
$\sgn\otimes\Ind_{\operatorname{AGL}_1}\mathbf1
=\Ind_{\operatorname{AGL}_1}\sgn$.
\end{proof}

The supplement checks \eqref{c340-eq:affine-model} and its sign twist as class
functions for $Q\le16$.  The cases $Q=3,4,5$ are the kernels $S^{(3)}$,
$S^{(4)}\oplus S^{(1^4)}$ and $S^{(5)}\oplus S^{(2,2,1)}$ used in
Theorem~\ref{c340-thm:second-active-connected}, since
$\operatorname{AGL}_1(\mathbb F_3)=\Sn_3$,
$\operatorname{AGL}_1(\mathbb F_4)=\mathfrak A_4$, and
$\operatorname{AGL}_1(\mathbb F_5)$ is the Frobenius group of order $20$,
the point stabilizer in $\Sn_5\cong\operatorname{PGL}_2(\mathbb F_5)$
acting on $\mathbb P^1(\mathbb F_5)$.

\begin{corollary}[Borel cosets]\label{entry257}\label{orig340-42}\label{c340-cor:borel-cosets}
Let $B\le G=\operatorname{PGL}_2(\mathbb F_Q)$ be the stabilizer of a point
of $\mathbb P^1(\mathbb F_Q)$, so that $B\cong\operatorname{AGL}_1(\mathbb F_Q)$
acts on the remaining $Q$ points as the affine group.  Then
\[
 \Ind_{\Sn_Q}^{\Sn_{Q+1}}K_{Q,Q}\cong\C[\Sn_{Q+1}/B],
\]
the permutation module on the cosets of a Borel subgroup, and
$\Ind_{\Sn_Q}^{\Sn_{Q+1}}K_{Q,2Q}\cong\Ind_B^{\Sn_{Q+1}}\sgn$ for odd $Q$.
\end{corollary}

\begin{proof}
Transitivity of induction applied to \eqref{c340-eq:affine-model}.
\end{proof}

\subsection{The projective-line Steinberg lift}
\label{c340-subsec:projective-line-lift}

For $m\ge1$, let
\[
 L_m^{(0)}=\operatorname{ch}
 \operatorname{Ind}_{C_m}^{\mathfrak S_m}\mathbf1.
\]
Define
\[
 \mathcal J_n=\frac12\left(p_1^2L_{n-2}^{(0)}-L_n^{(0)}\right).
\]

\begin{theorem}[projective-line realization]\label{entry258}\label{orig340-43}
\label{c340-thm:projective-line-realization}
Let $Q$ be a prime power, $n=Q+1$, and
$G=\operatorname{PGL}_2(\mathbb F_Q)$ acting on
$X=\mathbb P^1(\mathbb F_Q)$.  Let
\[
 \operatorname{St}_Q=\widetilde H_0(X;\mathbb C)
\]
be the Steinberg representation.  Then
\begin{equation}
 \boxed{
 \mathcal J_{Q+1}\cong
 \operatorname{Ind}_{G}^{\mathfrak S_{Q+1}}\operatorname{St}_Q.}
 \label{c340-eq:projective-line-J}
\end{equation}
In particular, $\mathcal J_{Q+1}$ is an actual module and
\[
 \dim\mathcal J_{Q+1}=Q(Q-2)!=(n-1)(n-3)!.
\]
If $B\le G$ is a point stabilizer, there is a canonical exact sequence
\begin{equation}
 0\longrightarrow\mathcal J_{Q+1}
 \longrightarrow\operatorname{Ind}_{B}^{\mathfrak S_{Q+1}}\mathbf1
 \longrightarrow\operatorname{Ind}_{G}^{\mathfrak S_{Q+1}}\mathbf1
 \longrightarrow0.
 \label{c340-eq:projective-line-resolution}
\end{equation}
Moreover,
\begin{equation}
 \operatorname{Res}^{\mathfrak S_{Q+1}}_{\mathfrak S_Q}
 \mathcal J_{Q+1}
 \cong
 \operatorname{Ind}_{C_{Q-1}}^{\mathfrak S_Q}\mathbf1.
 \label{c340-eq:projective-line-branching}
\end{equation}
The adjacent family of order $2Q$, for odd $Q$, is obtained by sign twist.
\end{theorem}

\begin{proof}
Write $V=\mathbb C[X]=\mathbf1\oplus\operatorname{St}_Q$.  The stabilizer
of an ordered pair of distinct points is a split torus $T_s$ of order
$Q-1$.  Hence
\[
 \operatorname{Ind}_{T_s}^{G}\mathbf1
 \cong\mathbb C[X\times X\setminus\Delta].
\]
Thus, in $K_0(\mathbb C G)$,
\[
 [\operatorname{Ind}_{T_s}^{G}\mathbf1]
 =[V\otimes V]-[V]
 =[\operatorname{St}_Q]
  +[\operatorname{St}_Q\otimes\operatorname{St}_Q].
\]
A nonsplit torus $T_{ns}$ of order $Q+1$ is the stabilizer of a point in
$\mathbb P^1(\mathbb F_{Q^2})\setminus X$.  For $g\in G$, the number of
fixed points on $\mathbb P^1(\mathbb F_{Q^2})$ is
$1+\operatorname{St}_Q(g)^2$: this follows directly from the four possible
rational canonical forms, namely the identity, unipotent, split semisimple,
and nonsplit semisimple cases.  Therefore, again in $K_0(\mathbb C G)$,
\[
 [\operatorname{Ind}_{T_{ns}}^{G}\mathbf1]
 =[\operatorname{St}_Q\otimes\operatorname{St}_Q]
  -[\operatorname{St}_Q].
\]
Subtracting gives
\[
 [\operatorname{Ind}_{T_s}^{G}\mathbf1]
 -[\operatorname{Ind}_{T_{ns}}^{G}\mathbf1]
 =2[\operatorname{St}_Q].
\]
Inside $\mathfrak S_{Q+1}$, a generator of $T_s$ has cycle type
$(Q-1)1^2$, while a generator of $T_{ns}$ is a $(Q+1)$-cycle.  Inducing the
preceding identity to $\mathfrak S_{Q+1}$ gives
\[
 p_1^2L_{Q-1}^{(0)}-L_{Q+1}^{(0)}
 =2\operatorname{ch}
 \operatorname{Ind}_{G}^{\mathfrak S_{Q+1}}\operatorname{St}_Q,
\]
which proves \eqref{c340-eq:projective-line-J}.

The augmentation sequence
$0\to\operatorname{St}_Q\to\mathbb C[X]\to\mathbf1\to0$
and $\mathbb C[X]\cong\operatorname{Ind}_{B}^{G}\mathbf1$ give
\eqref{c340-eq:projective-line-resolution} after induction; by
Corollary~\ref{c340-cor:borel-cosets} its middle term is
$\Ind_{\Sn_Q}^{\Sn_{Q+1}}K_{Q,Q}$, so that
\begin{equation}\label{c340-eq:resolution-first-active}
 0\longrightarrow\mathcal J_{Q+1}
 \longrightarrow\Ind_{\Sn_Q}^{\Sn_{Q+1}}K_{Q,Q}
 \longrightarrow\C[\Sn_{Q+1}/G]\longrightarrow0
\end{equation}
is exact: the induced first-active module surjects onto the permutation
module on $\operatorname{PGL}_2(\mathbb F_Q)$-structures on $Q+1$ points,
with kernel the induced Steinberg module.  Mackey theory has
one double coset because $G$ is transitive on $X$.  Its intersection with
$\mathfrak S_Q$ is $B$, and
$\operatorname{Res}_{B}^{G}\operatorname{St}_Q
 \cong\operatorname{Ind}_{C_{Q-1}}^{B}\mathbf1$.
Transitivity of induction proves \eqref{c340-eq:projective-line-branching}.
The dimension and sign-twist statements follow immediately.
\end{proof}

Fix a prime power $Q$, choose a primitive $Q$th root $\zeta_Q$, put
$\pi=q-\zeta_Q$ and $n=Q+1$, and localize at $d=Q$.  For right multiplication
by $T_n$, let $\mathcal G_j^T$ denote its exact $j$th
equivariant Smith layer in the sense of
Definition~\ref{c340-def:eqsmith}.  The active-height theorem gives
$\mathcal G_j^T=0$ for $j>2$, so define the weighted shuffle-divisor module
\[
 \mathcal D_n^T
 :=\mathcal G_1^T\oplus(\mathcal G_2^T)^{\oplus2}.
\]

\begin{theorem}[equivariant shuffle-divisor identity]\label{entry259}\label{orig340-44}
\label{c340-thm:shuffle-divisor-identity}
For every prime power $Q$ and $n=Q+1$,
\begin{equation}
 [\mathcal D_n^T]
 =p_1^2L_{n-2}^{(0)}-L_n^{(0)}
 =2[\mathcal J_n]
 \quad\text{in }K_0(\mathbb C\mathfrak S_n).
 \label{c340-eq:adjacent-euler-relation}
\end{equation}
\end{theorem}

\begin{proof}
For a full-rank equivariant map $A$ over the local DVR, write
\[
 \ell_\pi(A)=\sum_{j\ge1}j[\mathcal G_j(A)]
 \quad\text{in }K_0(\mathbb C\mathfrak S_m).
\]
On each irreducible multiplicity block this is the valuation of the
determinant, so $\ell_\pi(AB)=\ell_\pi(A)+\ell_\pi(B)$.

Let $C_Q=\langle z_Q\rangle$, where
$z_Q=(Q,Q-1,\ldots,1)$, let $\chi(z_Q)=\zeta_Q$, and put
\[
 U_Q^-=\operatorname{ch}
 \operatorname{Ind}_{C_Q}^{\mathfrak S_Q}\chi^{-1}.
\]
Because $Q$ is a prime power, it divides no $r(r-1)$ with $2\le r<Q$;
thus $Q$ is the first active size.
At size $Q$, the preceding factors $T_2,\ldots,T_{Q-1}$ are units and
$T_Q$ has height one, so its weighted local class is $[K_{Q,Q}]$.
Equation~\eqref{c340-eq:local-cyclic-module}, applied at $k=d=Q$, gives
\begin{equation}
 \ell_\pi(T_Q)=p_1L_{Q-1}^{(0)}-U_Q^-.
 \label{c340-eq:length-TQ}
\end{equation}
Hanlon and Stanley's shuffle identity
\cite[(2.2)]{c324-HS}, in the present right-factor notation, is
\[
 T_m(q)(1-q^{m-1}z_m)
 =(1-q^m z_{m-1})\,\eta(T_{m-1}(q)),
\]
where $z_r=(r,r-1,\ldots,1)\in\mathfrak S_r$ for every $r$.  The unmarked
copy of $\mathfrak S_{m-1}$ fixes $m$, and
$\eta(\sigma)(1)=1$, $\eta(\sigma)(i+1)=\sigma(i)+1$.  At $m=Q+1$ its
local-length identity is
\[
 \ell_\pi(T_{Q+1})+L_{Q+1}^{(0)}
 =p_1U_Q^-+p_1\ell_\pi(T_Q).
\]
The two cyclic factors vanish simply; their classes are respectively
$L_{Q+1}^{(0)}$ and $p_1U_Q^-$, while $\eta(T_Q)$ fixes one letter.
Substituting \eqref{c340-eq:length-TQ} cancels $p_1U_Q^-$ and gives
\[
 \ell_\pi(T_{Q+1})=p_1^2L_{Q-1}^{(0)}-L_{Q+1}^{(0)}.
\]
Passing between the left/right conventions in \cite{c324-HS} inverts the cyclic
character, but its induced class is unchanged because a normalizer element
conjugates $z_Q$ to $z_Q^{-1}$.  Finally, the active-height bound identifies
$\ell_\pi(T_n)=[\mathcal G_1^T]+2[\mathcal G_2^T]=[\mathcal D_n^T]$.
The projective-line theorem supplies the second equality.
\end{proof}

\begin{corollary}[exact defect module]\label{entry260}\label{orig340-45}
\label{c340-cor:exact-defect-module}
There is an actual semisimple submodule
$\mathcal E_n\subseteq\mathcal J_n$, unique up to isomorphism, such that
\[
 \mathcal G_1^T\cong\mathcal E_n^{\oplus2},\qquad
 \mathcal G_2^T\cong\mathcal J_n/\mathcal E_n.
\]
Consequently,
\[
 \ker T_n(\zeta_{n-1})\cong\mathcal J_n\oplus\mathcal E_n,
 \qquad
 s_{n-1,n-1}=\dim\mathcal E_n.
\]
The uniform adjacent formula is equivalent to $\mathcal E_n=0$.
\end{corollary}

\begin{proof}
Equation~\eqref{c340-eq:adjacent-euler-relation} holds coefficientwise in the
semisimple representation ring.  For every irreducible constituent, the
multiplicity of $\mathcal G_1^T$ is therefore even.  Taking half of those
multiplicities defines $\mathcal E_n$, and the two displayed decompositions
follow.  Reduction of the local Smith module modulo $\pi$ identifies the
specialized cokernel, and hence the kernel of the square equivariant map,
with $\mathcal G_1^T\oplus\mathcal G_2^T$.
\end{proof}

\subsection{The uniform adjacent pages}
\label{c340-subsec:uniform-adjacent}

The pieces assembled so far determine the equivariant Smith layers at the
adjacent size up to the defect module.

\begin{theorem}[uniform adjacent pages]\label{entry261}\label{orig340-46}
\label{c340-thm:uniform-adjacent-connected}
Let $Q$ be a prime power, $n=Q+1$, $d=Q$, $G=\operatorname{PGL}_2(\mathbb F_Q)$
and $B\le G$ a Borel subgroup.  The equivariant Smith layers of $B_{Q+1}$
at $\Phi_Q$ are
\begin{equation}\label{c340-eq:uniform-adjacent-pages}
 [\cG_1]=[\C[\Sn_{Q+1}/B]]+2[\mathcal E_{Q+1}],\qquad
 [\cG_2]=[\mathcal J_{Q+1}]-[\mathcal E_{Q+1}],\qquad
 [\cG_j]=0\ \ (j\ge3),
\end{equation}
and $[\cG_0]=[\Reg_{\Sn_{Q+1}}]-[\cG_1]-[\cG_2]$.  The
representation-valued connected term is
\begin{equation}\label{c340-eq:uniform-adjacent-connected}
 \boxed{
 \mathbf C_{Q+1,Q}(x)
 =(x-1)\Bigl(x[\mathcal J_{Q+1}]-\bigl[\C[\Sn_{Q+1}/G]\bigr]\Bigr)
  -(x-1)^2[\mathcal E_{Q+1}].}
\end{equation}
For odd $Q$, the layers and the connected term at $\Phi_{2Q}$ are obtained
by tensoring every module with $\sgn$.
\end{theorem}

\begin{proof}
By Theorem~\ref{c340-thm:automatic-adjacent-splitting} the local Smith module of
$\Theta_{Q+1}$ is the direct sum of those of $\Theta_Q$ and of $T_{Q+1}$,
equivariantly.  The first summand is $\Ind_{\Sn_Q}^{\Sn_{Q+1}}K_{Q,Q}$ in
exponent one, which is $\C[\Sn_{Q+1}/B]$ by
Corollary~\ref{c340-cor:borel-cosets}; the second contributes
$\mathcal G_1^T\cong\mathcal E_{Q+1}^{\oplus2}$ in exponent one and
$\mathcal G_2^T\cong\mathcal J_{Q+1}/\mathcal E_{Q+1}$ in exponent two by
Corollary~\ref{c340-cor:exact-defect-module}.  This gives
\eqref{c340-eq:uniform-adjacent-pages}.  Insert it into
\eqref{c340-eq:second-active-extraction}: with
$\mathsf M_{Q+1,Q}=[\Reg]+(x-1)[\cG_1]+(x^2-1)[\cG_2]$ and
$I_{Q,Q}=\C[\Sn_{Q+1}/B]$,
\begin{align*}
 \mathbf C_{Q+1,Q}(x)
 &=(x-1)\bigl([\cG_1]+(x+1)[\cG_2]-2[\C[\Sn_{Q+1}/B]]\bigr)\\
 &=(x-1)\bigl((x+1)[\mathcal J_{Q+1}]-[\C[\Sn_{Q+1}/B]]
   +(1-x)[\mathcal E_{Q+1}]\bigr),
\end{align*}
and \eqref{c340-eq:resolution-first-active} in the form
$[\mathcal J_{Q+1}]-[\C[\Sn_{Q+1}/B]]=-[\C[\Sn_{Q+1}/G]]$ gives
\eqref{c340-eq:uniform-adjacent-connected}.  The sign twist is
Proposition~\ref{c340-prop:sign-order-duality} together with
Corollary~\ref{c340-cor:borel-cosets}.
\end{proof}

\begin{corollary}[the adjacent pages through size ten]\label{entry262}\label{orig340-47}
\label{c340-cor:uniform-pages-through-ten}
For $Q\in\{3,4,5,7,8,9\}$ one has $\mathcal E_{Q+1}=0$, hence
\begin{gather*}
 \cG_1\cong\C[\Sn_{Q+1}/B],\qquad
 \cG_2\cong\Ind_{\operatorname{PGL}_2(\mathbb F_Q)}^{\Sn_{Q+1}}
 \operatorname{St}_Q,\\
 \mathbf C_{Q+1,Q}(x)
 =(x-1)\Bigl(x[\mathcal J_{Q+1}]
 -\bigl[\C[\Sn_{Q+1}/\operatorname{PGL}_2(\mathbb F_Q)]\bigr]\Bigr),
\end{gather*}
and the same after a sign twist at $d=2Q$ for $Q\in\{3,5,7,9\}$.
Theorem~\ref{c340-thm:second-active-connected} is the case $Q\in\{3,4,5\}$:
$\operatorname{PGL}_2(\mathbb F_3)\cong\Sn_4$ with
$\operatorname{St}_3=S^{(3,1)}$ and $\C[\Sn_4/\Sn_4]=S^{(4)}$;
$\operatorname{PGL}_2(\mathbb F_4)\cong\mathfrak A_5$ with
$\Ind_{\mathfrak A_5}^{\Sn_5}\operatorname{St}_4=S^{(4,1)}\oplus S^{(2,1,1,1)}$
and $\C[\Sn_5/\mathfrak A_5]=S^{(5)}\oplus S^{(1^5)}$; and
$\operatorname{PGL}_2(\mathbb F_5)\cong\Sn_5$ acting transitively on the
six points of $\mathbb P^1(\mathbb F_5)$, for which
$\Ind\operatorname{St}_5=S^{(5,1)}\oplus S^{(3,2,1)}\oplus S^{(2,2,1,1)}$
and $\C[\Sn_6/\operatorname{PGL}_2(\mathbb F_5)]=S^{(6)}\oplus S^{(2,2,2)}$.
\end{corollary}

\begin{proof}
Corollary~\ref{c340-cor:adjacent-through-ten} gives
$s_{Q,Q}=\dim\mathcal E_{Q+1}=0$ in these cases.  The identifications of
the three small groups are classical, and the listed constituents agree
with \eqref{c340-eq:C43}--\eqref{c340-eq:C65}, which were computed independently
from exact Young blocks; for $Q=5$ the six-point action is the transitive
embedding $\Sn_5\subset\Sn_6$, and the outer automorphism of $\Sn_6$
carries $S^{(2,2,2)}\oplus S^{(3,2,1)}\oplus S^{(2,2,1,1)}$ to the listed
induced Steinberg module and $S^{(6)}\oplus S^{(5,1)}$ to the listed coset
module.
\end{proof}

\subsection{Injective words and the remaining all-prime-power target}
\label{c340-subsec:injective-word-complex}

Let $\mathcal W_r(n)$ be the vector space spanned by injective words of
length $r$ on $[n]$, and define
\[
 \partial_z(a_1\cdots a_r)
 =\sum_{i=1}^{r}z^{i-1}
 a_1\cdots\widehat{a_i}\cdots a_r.
\]
For an $N$-complex, put $\mathcal W_r(n)=0$ outside $0\le r\le n$ and use
the amplitude-one convention
\[
 H_{(1)}^r(\mathcal W_\bullet(n),\partial_z)
 =\frac{\ker(\partial_z:\mathcal W_r(n)\to\mathcal W_{r-1}(n))}
 {\operatorname{im}(\partial_z^{N-1}:\mathcal W_{r+N-1}(n)
   \to\mathcal W_r(n))}.
\]

\begin{proposition}[root-of-unity injective-word complex]\label{entry263}\label{orig340-48}
\label{c340-prop:injective-word-complex}
If $z$ is a primitive $N$th root of unity, then $\partial_z^N=0$.  For
$n=N+1$, after reversing words and replacing $z$ by $z^{-1}$, the transpose
of the top boundary is permutation-equivalent to right multiplication by
$T_n(z)$.  Hence
\[
 \operatorname{coker}T_n(z)
 \cong
 \left(H_{(1)}^n(\mathcal W_\bullet(n),\partial_z)\right)^*.
\]
\end{proposition}

\begin{proof}
For a fixed set of $N$ deleted positions, summing over all deletion orders
produces a monomial factor times the quantum factorial $[N]_z!$.  Since
$[N]_z=0$, every coefficient in $\partial_z^N$ vanishes.  At the top degree,
deleting the letter in position $i$ and appending the missing letter moves
that letter to the end.  Let $\rho_r$ reverse words.  Then
$\rho_{r-1}\partial_z=z^{r-1}\partial_{z^{-1}}\rho_r$, so the top kernels
for $z$ and $z^{-1}$ are isomorphic.  If $J:\mathcal W_{n-1}(n)\to
\mathcal W_n(n)$ appends the unique missing letter, then, because
$z^{n-1}=z^N=1$, the group-basis matrix of
$J\partial_{z^{-1}}$ is $R_{T_n(z)}^{\mathsf T}$.  Finally,
$\mathcal W_{n+N-1}(n)=0$, so $H_{(1)}^n=\ker\partial_z$; duality for the
square transpose matrix gives the displayed cokernel identification.
\end{proof}

For $z=-1$, that is $N=2$, the complex is the ordinary complex of
injective words, whose homology is concentrated in the top degree and has
the dimension of the number of derangements; its $\Sn_n$-character was
determined by Reiner and Webb \cite{c340-reiner-webb}.  The vanishing
$\partial_z^N=0$ for a primitive $N$th root of unity is the $q$-analogue of
homological algebra of Kapranov \cite{c340-kapranov} and Dubois-Violette
\cite{c340-dubois-violette}.

The injective-word model suggests the explicit identification
\[
 H_{(1)}^{Q+1}(\mathcal W_\bullet(Q+1),\partial_\zeta)
 \stackrel{?}{\cong}
 \operatorname{Ind}_{\operatorname{PGL}_2(\mathbb F_Q)}^{\mathfrak S_{Q+1}}
 \widetilde H_0(\mathbb P^1(\mathbb F_Q)).
\]
This is equivalent to $\mathcal E_{Q+1}=0$ by
Proposition~\ref{c340-prop:injective-word-complex} and
Corollary~\ref{c340-cor:exact-defect-module}.  The permutation resolution
\eqref{c340-eq:projective-line-resolution} suggests a concrete route: construct an
equivariant chain map from the rank-one building into the injective-word
$Q$-complex and a contracting homotopy on its complementary summand.

\subsection{Corank bounds by reduction}

The active-height and splitting arguments are characteristic-zero theorems.
For the adjacent rows through size ten, the only computational input used in
Corollary~\ref{c340-cor:adjacent-through-ten} is the final-shuffle corank.  For
$k=7,8,9$, the files \texttt{k7.json}, \texttt{k8.json} and \texttt{k9.json} specify nonzero minors in every
Young seminormal block over $\mathbb F_{2521}$; their weighted rank deficits
are $840$, $5760$, and $45360$, respectively.  These minors give the required
characteristic-zero upper bounds without lifted kernel or Bockstein data.
The larger nonadjacent $N_{3,\bullet}$
and $N_{4,\bullet}$ rows at sizes seven and eight remain exact
residue-characteristic Smith computations; upgrading those mixed-height
rows still requires lifted kernel and first-derivative rank witnesses.

\section{Relation to analytic exponential degeneration}
\label{c340-sec:analytic-relation}

After adjoining a primitive $d$th root $\zeta$ and setting
\begin{equation}\label{c340-eq:exponential-coordinate}
 q=\zeta e^h,
\end{equation}
one has $q-\zeta=\zeta h+O(h^2)$ and an isomorphism of completed local
rings
\[
 \widehat{\Q(\zeta)[q]_{(q-\zeta)}}\cong\Q(\zeta)[[h]].
\]
Moreover,
\begin{equation}\label{c340-eq:phase-exponential}
 B_n(\zeta e^h)_{\sigma,\tau}
 =\zeta^{\ell(\sigma\tau^{-1})}
  e^{h\ell(\sigma\tau^{-1})}.
\end{equation}
Thus the cyclotomic Smith exponents, survivor spaces, Bockstein forms,
and equivariant page modules are the invariant data of a phase-twisted
analytic exponential-distance germ.  The completed-local objects are the
same determinantal divisors, kernel filtrations, and quotient leading
forms that occur in colliding exponential and Gram systems.

The braid family contributes additional structure.  Denham's inverse
transform packages the local data into connected arrangement terms;
Theorem~\ref{c340-thm:eq-renewal} lifts that transform to the induction ring.
Parabolic chamber cosets turn disjoint active blocks into tensor-product
lifts, while the normalizer of the blocks produces the isotypic sectors
under block permutations.  These facts make the paper a cyclotomic and
equivariant companion to the Exponential Gram family, while its
Milnor-fibre and symmetric-group methods justify a separate submission.

\section{Open problems}
\label{c340-sec:outlook}

The first-active scalar and equivariant spectra are complete.  In the
adjacent regime, the arithmetic classification, active-height bound, product
splitting, affine permutation model of the local kernel, projective-line
realization of $\mathcal J_n$, Schur positivity, branching formula,
shuffle-divisor identity \eqref{c340-eq:adjacent-euler-relation}, and the
uniform page formula \eqref{c340-eq:uniform-adjacent-pages} are theorems.  The
uniform minimal-corank statement $\mathcal E_{Q+1}=0$ remains open; by the
results above it has the equivalent forms
\begin{gather*}
 \operatorname{corank}T_{Q+1}(\zeta_Q)=Q(Q-2)!,\qquad
 \ker T_{Q+1}(\zeta_Q)\cong
 \Ind_{\operatorname{PGL}_2(\mathbb F_Q)}^{\Sn_{Q+1}}\operatorname{St}_Q,\\
 [\cG_1]-[\cG_2]=\bigl[\C[\Sn_{Q+1}/\operatorname{PGL}_2(\mathbb F_Q)]\bigr],
\end{gather*}
the last one at $\Phi_Q$ for $B_{Q+1}$, and the injective-word
identification displayed above.  The strongest direct target is an explicit
equivariant chain map from the projective-line building to the
injective-word complex, together with a contracting homotopy on the
complement.

Theorem~\ref{c340-conj:laminar} determines the height for every order.
Theorem~\ref{c340-conj:parabolic-basis} also settles the height-one
shuffle basis by Proposition~\ref{c340-prop:parabolic-reduction}.

The first nonadjacent case is structurally different: the second active size
and repeated disjoint first-active blocks can contribute simultaneously,
and the final shuffle factor can have mixed exponents.  A useful formula
must separate the new connected support from products of earlier active
modules before scalar specialization.

The active-set invariance conjecture asks whether the scalar row depends on
$d$ only through $\mathcal A_d(n)$.  First-active renewal, sign-order duality,
and the adjacent theorem account for all repeated active sets currently
resolved.  The first decisive test should compare two orders with the same
active set beyond the second active size that are not related by sign twist.

The root-of-unity injective-word complex also suggests extensions beyond the
complete braid arrangement.  Graphical arrangements should replace complete
active blocks by connected active subgraphs, while contact-tree collision
modules should label vertices of an equivariant composition complex.

\endgroup

\end{document}